\documentclass[a4paper,reqno,11pt]{amsart}

\usepackage{silence}
\usepackage[english]{babel}
\usepackage{xcolor}
\usepackage{amsthm}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{a4wide}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{palatino}
\else
  \usepackage[no-math]{fontspec}
\fi
\usepackage{mathtools}
\mathtoolsset{showonlyrefs,showmanualtags}
\usepackage{esint}
\usepackage{etoolbox}
\AtBeginEnvironment{proof}{\setlength{\parindent}{0pt}}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{flafter}
\usepackage{enumitem}
\usepackage{listings}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\usepackage{needspace,graphicx}
\tikzset{
  mt base/.style={x=1cm,y=1cm,>=Latex,font=\footnotesize,line cap=round,line join=round},
  mt box/.style={draw=black,line width=0.5pt,fill=black!4,align=flush center,
                 inner sep=3.5pt,font=\scriptsize},
  mt leaf/.style={mt box,fill=black!10},
  mt alt/.style={mt box,fill=white},
  mt line/.style={draw=black,line width=0.6pt},
  mt arrow/.style={mt line,-{Latex[length=1.6mm,width=1.2mm]}},
  mt label/.style={font=\scriptsize,align=center},
}
\setlist{itemsep=3pt,topsep=5pt}
\definecolor{citegreen}{rgb}{0,0.6,0}
\definecolor{refred}{rgb}{0.8,0,0}
\usepackage[nospace,nocompress,nomove,noadjust]{cite}
\usepackage[colorlinks,citecolor=citegreen,linkcolor=refred]{hyperref}

\theoremstyle{plain}
\newtheorem{Teorema}{Theorem}[section]
\newtheorem{proposizione}[Teorema]{Proposition}
\newtheorem{lem}[Teorema]{Lemma}

\theoremstyle{definition}
\newtheorem{definizione}[Teorema]{Definition}

\theoremstyle{remark}
\newtheorem{oss}[Teorema]{Remark}

\numberwithin{equation}{section}
\numberwithin{figure}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathcal E}
\newcommand{\D}{\mathcal D}
\newcommand{\G}{\mathcal G}
\DeclareRobustCommand{\rchi}{{\mathpalette\irchi\relax}}
\newcommand{\irchi}[2]{\raisebox{1.5pt}{$#1\chi$}}

\title[A multiplicity--two singularity for network flow]{
An example of multiplicity--two singularity for the curvature flow of networks with loops}
\hypersetup{pdftitle={An example of multiplicity-two singularity for the curvature flow of networks with loops},pdfauthor={Marco Barchiesi, Carlo Mantegazza and Matteo Novaga}}
\date{Revised draft, December 14, 2026}
\dedicatory{In memory of Tom Ilmanen}

\author{Marco Barchiesi}
\address[Marco Barchiesi]{Dipartimento di Matematica, Informatica e Geoscienze,
Universit\`a degli Studi di Trieste,
Via Weiss 2, 34128 Trieste, Italy}
\email{barchies@gmail.com}

\author{Carlo Mantegazza}
\address[Carlo Mantegazza]{Dipartimento di Matematica e Applicazioni ``Renato Caccioppoli'',
Universit\`a degli Studi di Napoli Federico II,
Via Cintia, Monte S. Angelo, 80126 Napoli, Italy}
\email{carlo.mantegazza@unina.it}

\author{Matteo Novaga}
\address[Matteo Novaga]{Dipartimento di Matematica, Universit\`a di Pisa,
Largo Bruno Pontecorvo 5, 56127 Pisa, Italy}
\email{matteo.novaga@unipi.it}

\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{{\small\itshape Edited by}\par\vspace{3pt}\MakeUppercase{\authors}}{}{}
\makeatother

\makeatletter
\patchcmd{\@setaddresses}{\indent}{\noindent}{}{}
\patchcmd{\@setaddresses}{\indent}{\noindent}{}{}
\patchcmd{\@setaddresses}{\indent}{\noindent}{}{}
\makeatother

\newcommand{\preabstractsize}{\Small}
\newcommand{\preabstractmargin}{3pc}
\makeatletter
\newbox\preabstractbox
\newenvironment{preabstract}[1]{%
\global\setbox\preabstractbox=\vtop\bgroup
\normalfont\preabstractsize
\list{}{\labelwidth\z@
\leftmargin\preabstractmargin \rightmargin\leftmargin
\listparindent\normalparindent \itemindent\z@
\parsep\z@ \@plus\p@
}%
\ifblank{#1}{\item[]}{\item[\hskip\labelsep\scshape#1.]}%
}{%
\endlist\egroup
\ifx\@setabstract\relax\@setabstracta\fi}
\pretocmd{\@setabstracta}{%
\ifvoid\preabstractbox\else
\skip@20\p@ \advance\skip@-\lastskip
\advance\skip@-\baselineskip \vskip\skip@
\box\preabstractbox
\prevdepth\z@
\fi}{}{}
\makeatother


\newcommand{\MultiplicityNetworkGeometryFigure}{
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  x=0.94cm,y=0.94cm,
  font=\small,
  edge/.style={draw=black,line width=0.78pt,line cap=round,line join=round},
  core/.style={edge,line width=1.05pt},
  cell/.style={fill=black!4,draw=none},
  triple/.style={circle,fill=black,draw=black,inner sep=1.45pt},
  endpoint/.style={rectangle,fill=white,draw=black,line width=0.65pt,
                   inner sep=1.65pt},
  limitvertex/.style={circle,fill=white,draw=black,line width=0.75pt,
                     inner sep=1.65pt},
  doublemass/.style={draw=black,line width=1.85pt,line cap=round,
                    -{Latex[length=2.1mm,width=1.6mm]}},
  paneltitle/.style={font=\small,align=center},
  note/.style={font=\footnotesize,align=center}
]
\pgfmathsetmacro{\geomP}{2.15}
\pgfmathsetmacro{\geomQ}{0.62}
\pgfmathsetmacro{\geomE}{3.25}
\pgfmathsetmacro{\geomA}{\geomP-0.5*\geomQ*(cot(60)+cot(66))}
\pgfmathsetmacro{\geomCOne}{\geomA+\geomQ*cot(60)/3}
\pgfmathsetmacro{\geomCTwo}{\geomP-\geomQ*cot(66)/3}
\pgfmathsetmacro{\geomTop}{\geomQ+0.8*tan(54)}
\pgfmathsetmacro{\geomEndY}{\geomQ+(\geomE-\geomP)*tan(6)}
\begin{scope}[shift={(3.5,0)}]
  \node[paneltitle] at (0,2.02)
    {(a)\quad The network before the singular time};
  \foreach \sy in {-1,1}{
    \path[cell]
      ({-\geomA},0) -- ({\geomA},0)
      .. controls ({\geomCOne},{\sy*\geomQ/3})
              and ({\geomCTwo},{\sy*2*\geomQ/3})
      .. ({\geomP},{\sy*\geomQ})
      .. controls (1.35,{\sy*\geomTop})
              and (-1.35,{\sy*\geomTop})
      .. ({-\geomP},{\sy*\geomQ})
      .. controls ({-\geomCTwo},{\sy*2*\geomQ/3})
              and ({-\geomCOne},{\sy*\geomQ/3})
      .. ({-\geomA},0) -- cycle;
    \draw[edge]
      ({-\geomP},{\sy*\geomQ})
      .. controls (-1.35,{\sy*\geomTop})
              and (1.35,{\sy*\geomTop})
      .. ({\geomP},{\sy*\geomQ});
    \foreach \sx in {-1,1}{
      \draw[core]
        ({\sx*\geomA},0)
        .. controls ({\sx*\geomCOne},{\sy*\geomQ/3})
                and ({\sx*\geomCTwo},{\sy*2*\geomQ/3})
        .. ({\sx*\geomP},{\sy*\geomQ});
      \draw[edge]
        ({\sx*\geomP},{\sy*\geomQ})
          -- ({\sx*\geomE},{\sy*\geomEndY});
      \node[triple] at ({\sx*\geomP},{\sy*\geomQ}) {};
      \node[endpoint] at ({\sx*\geomE},{\sy*\geomEndY}) {};
    }
  }
  \draw[edge] ({-\geomA},0) -- ({\geomA},0);
  \foreach \sx in {-1,1}{
    \node[triple] at ({\sx*\geomA},0) {};
  }
  \node at (0,0.69) {$\mathcal C_+$};
  \node at (0,-0.69) {$\mathcal C_-$};
  \node[font=\footnotesize,anchor=north east]
    at ({\geomA-0.04},-0.10) {$A$};
  \node[font=\footnotesize,anchor=west]
    at ({\geomP+0.10},{\geomQ-0.17}) {$J$};
  \node[note] at (0,-1.94)
    {$\bullet$ $3$--point\qquad $\square$ fixed end--point};
\end{scope}
\draw[-{Latex[length=2mm]},line width=0.65pt]
  (7.03,1.40) -- (7.98,1.40);
\node[font=\footnotesize] at (7.50,1.71) {$q\downarrow0$};
\begin{scope}[shift={(11.5,0)}]
  \node[paneltitle] at (0,2.02)
    {(b)\quad The limit of the rescalings};
  \foreach \sy in {-1,1}{
    \path[cell]
      (-2.15,0)
      .. controls (-1.35,{\sy*0.8*tan(60)})
              and (1.35,{\sy*0.8*tan(60)})
      .. (2.15,0) -- cycle;
    \draw[edge]
      (-2.15,0)
      .. controls (-1.35,{\sy*0.8*tan(60)})
              and (1.35,{\sy*0.8*tan(60)})
      .. (2.15,0);
    \node[font=\footnotesize] at (0,{\sy*1.25}) {$1$};
  }
  \draw[edge] (-2.15,0) -- (2.15,0);
  \draw[doublemass] (2.15,0) -- (3.25,0);
  \draw[doublemass] (-2.15,0) -- (-3.25,0);
  \node[limitvertex] at (-2.15,0) {};
  \node[limitvertex] at (2.15,0) {};
  \node[font=\footnotesize] at (-2.78,0.25) {$2$};
  \node[font=\footnotesize] at (2.78,0.25) {$2$};
  \node[font=\footnotesize] at (0,0.24) {$1$};
  \node[font=\footnotesize,anchor=north west] at (2.30,-0.22) {$(l,0)$};
  \node[font=\footnotesize,anchor=north east] at (-2.30,-0.22) {$(-l,0)$};
  \node[note] at (0,-1.94)
    {$\Sigma=V_\Lambda+|\mathbb R e_1|$\qquad numerals denote multiplicity};
\end{scope}
\end{tikzpicture}
\caption{The symmetric network and the limit of its rescalings.
In~(a) the four short core curves are enlarged for visibility, the six black
dots are the $3$--points and the four squares are the fixed end--points.
The horizontal central curve separates the two bounded cells $\mathcal C_+$
and $\mathcal C_-$. In~(b) the lens arcs and the central segment have
multiplicity one, while each exterior ray has multiplicity two, and the two
white dots are the points where the core curves collapse. Both pictures are
schematic and not to scale.}
\label{fig:network-and-varifold-limit}
\end{figure}%
}

\newcommand{\MultiplicityTailDecompositionFigure}{%
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  x=1cm,y=1cm,font=\small,
  domainedge/.style={draw=black,line width=0.85pt,line cap=round},
  virtual/.style={draw=black,line width=0.85pt,
                  dash pattern=on 3.2pt off 2.3pt,
                  -{Latex[length=2mm,width=1.5mm]}},
  tick/.style={draw=black,line width=0.6pt},
  interface/.style={draw=black!55,line width=0.55pt,
                    dash pattern=on 1.2pt off 2.0pt},
  endpoint/.style={rectangle,fill=white,draw=black,line width=0.65pt,
                   inner sep=1.65pt},
  note/.style={font=\footnotesize,align=center},
  rowtitle/.style={font=\small,anchor=west,fill=white,inner sep=1pt},
  formula/.style={font=\small,align=center}
]
\def\tailStart{0.25}
\def\tailL{4.45}
\def\tailR{12.70}
\def\tailFar{14.65}
\def\tailTop{1.65}
\def\tailBottom{-0.65}
\draw[interface] (\tailL,{\tailTop-0.38})
                         -- (\tailL,{\tailBottom+0.17});
\node[rowtitle] at (0.25,2.51)
  {(a)\quad The inner problem, with the auxiliary continuation};
\node[rowtitle] at (0.25,0.21)
  {(b)\quad The actual network};
\draw[domainedge] (\tailStart,\tailTop) -- (\tailL,\tailTop);
\draw[virtual] (\tailL,\tailTop) -- (\tailFar,\tailTop);
\draw[domainedge] (\tailStart,\tailBottom) -- (\tailR,\tailBottom);
\node[endpoint] at (\tailR,\tailBottom) {};
\foreach \yy in {\tailTop,\tailBottom}{
  \draw[tick] (\tailStart,{\yy-0.10}) -- (\tailStart,{\yy+0.10});
  \draw[tick] (\tailL,{\yy-0.13}) -- (\tailL,{\yy+0.13});
  \node[font=\footnotesize,anchor=north]
    at (\tailStart,{\yy-0.17}) {$p$};
  \node[font=\footnotesize,anchor=north]
    at (\tailL,{\yy-0.17}) {$L$};
}
\node[note] at (2.30,{\tailTop+0.30}) {inner correction $X_-$};
\node[note] at (9.45,{\tailTop+0.40})
  {auxiliary continuation $X_+$ on $[L,+\infty)$,\quad
   $(\partial_\tau+A_O)X_+=0$};
\node[note] at (2.30,{\tailBottom+0.31}) {same inner curve};
\node[note] at (8.54,{\tailBottom+0.40})
  {boundary curve on $[L,R(\tau)]$,\quad $w_x=\tan Z$};
\node[font=\footnotesize,anchor=north]
  at (\tailR,{\tailBottom-0.17}) {$R(\tau)$};
\node[note,text width=3.40cm,anchor=north]
  at (12.70,{\tailBottom-0.50})
  {fixed end--point in the original coordinates};
\node[note,fill=white,inner sep=2.5pt,anchor=west]
  at ({\tailL+0.12},0.72) {common height $g(\tau)$ at $x=L$};
\node[formula] at (7.40,-2.20)
  {$g(\tau)=w_*(L,\tau)+X_-(L,\tau)=w_*(L,\tau)+X_+(L,\tau)=w(L,\tau)$};
\node[formula] at (7.40,-2.80)
  {$j(\mathfrak d)(\tau)=\tan Z(L,\tau)-\partial_x(w_*+X_+)(L,\tau)$};
\end{tikzpicture}
\caption{The two descriptions of a boundary curve in the rescaled coordinate $x$.
The inner problem extends the correction along the auxiliary ray $[L,+\infty)$
by the linear equation. The actual curve runs from $L$ to the end--point at
$R(\tau)$ and has angle $Z$. The common height $g$ supplies the Dirichlet
datum at $L$. The two slopes there determine the defect $j$.}
\label{fig:virtual-and-physical-tail}
\end{figure}%
}

\newcommand{\MultiplicityQuadrantFigure}{%
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
x=2.3cm,y=2.3cm,font=\small,
edge/.style={draw=black,line width=0.78pt,line cap=round,line join=round},
axis/.style={draw=black!45,line width=0.45pt,-{Latex[length=1.6mm,width=1.2mm]}},
limitarc/.style={draw=black!55,line width=0.6pt,dash pattern=on 2.4pt off 1.8pt},
guide/.style={draw=black!60,line width=0.6pt,dash pattern=on 0.6pt off 1.8pt},
dimline/.style={draw=black!60,line width=0.45pt,{Latex[length=1.4mm,width=1mm]}-{Latex[length=1.4mm,width=1mm]}},
triple/.style={circle,fill=black,draw=black,inner sep=1.45pt},
limitvertex/.style={circle,fill=white,draw=black,line width=0.75pt,inner sep=1.65pt},
paneltitle/.style={font=\small,anchor=west},
lab/.style={font=\footnotesize}
]
\node[paneltitle] at (-0.05,1.34) {(a)\quad The first quadrant};
\draw[axis] (0,0) -- (3.80,0) node[right,lab] {$x$};
\draw[axis] (0,0) -- (0,1.10) node[right,lab] {$y$};
\draw[limitarc] plot coordinates {(0.000,0.865) (0.034,0.865) (0.069,0.864) (0.103,0.863) (0.138,0.861) (0.172,0.859) (0.206,0.856) (0.241,0.852) (0.275,0.849) (0.310,0.844) (0.344,0.839) (0.378,0.834) (0.413,0.828) (0.447,0.821) (0.482,0.814) (0.516,0.806) (0.550,0.798) (0.585,0.789) (0.619,0.780) (0.654,0.770) (0.688,0.759) (0.723,0.747) (0.757,0.735) (0.791,0.723) (0.826,0.709) (0.860,0.695) (0.895,0.681) (0.929,0.665) (0.963,0.649) (0.998,0.631) (1.032,0.613) (1.067,0.594) (1.101,0.575) (1.135,0.554) (1.170,0.532) (1.204,0.509) (1.239,0.485) (1.273,0.459) (1.307,0.433) (1.342,0.405) (1.376,0.375) (1.411,0.344) (1.445,0.310) (1.479,0.275) (1.514,0.238) (1.548,0.197) (1.583,0.154) (1.617,0.107) (1.651,0.056) (1.686,0.000)};
\draw[edge] (0,0) -- (1.401,0);
\draw[edge] plot coordinates {(0.000,0.865) (0.035,0.865) (0.069,0.864) (0.104,0.863) (0.139,0.861) (0.173,0.859) (0.208,0.856) (0.242,0.853) (0.277,0.849) (0.312,0.845) (0.346,0.840) (0.381,0.835) (0.416,0.830) (0.450,0.823) (0.485,0.817) (0.520,0.810) (0.554,0.802) (0.589,0.794) (0.624,0.785) (0.658,0.775) (0.693,0.765) (0.727,0.755) (0.762,0.744) (0.797,0.732) (0.831,0.719) (0.866,0.706) (0.901,0.693) (0.935,0.678) (0.970,0.663) (1.005,0.647) (1.039,0.631) (1.074,0.613) (1.108,0.595) (1.143,0.575) (1.178,0.555) (1.212,0.534) (1.247,0.511) (1.282,0.488) (1.316,0.463) (1.351,0.437) (1.386,0.409) (1.420,0.380) (1.455,0.349) (1.490,0.316) (1.524,0.280)};
\draw[edge] plot coordinates {(1.401,0.000) (1.416,0.025) (1.429,0.051) (1.443,0.076) (1.455,0.102) (1.467,0.127) (1.478,0.153) (1.488,0.178) (1.498,0.204) (1.508,0.229) (1.516,0.255) (1.524,0.280)};
\draw[edge] plot coordinates {(1.524,0.280) (1.594,0.297) (1.664,0.313) (1.734,0.330) (1.804,0.347) (1.873,0.364) (1.943,0.381) (2.013,0.398) (2.083,0.416) (2.153,0.433) (2.223,0.451) (2.293,0.468) (2.362,0.486) (2.432,0.504) (2.502,0.522) (2.572,0.540) (2.642,0.558) (2.712,0.576) (2.782,0.595) (2.851,0.613) (2.921,0.632) (2.991,0.650) (3.061,0.669) (3.131,0.688) (3.201,0.707) (3.271,0.726) (3.340,0.745) (3.410,0.764) (3.480,0.783) (3.550,0.803)};
\draw[guide] (3.550,0.803) -- (3.760,0.860);
\node[triple] at (1.524,0.280) {};
\node[triple] at (1.401,0) {};
\node[limitvertex] at (1.686,0) {};
\node[lab,anchor=south] at (0.55,0.84) {$y=u(x)$};
\node[lab,anchor=east] at (1.37,0.15) {$x=v(y)$};
\node[lab,anchor=north west] at (2.70,0.50) {$y=w(x)$};
\node[lab,anchor=south west] at (1.58,0.40) {$J=(p,q)$};
\node[lab,anchor=north east] at (1.39,-0.04) {$A$};
\node[lab,anchor=north west] at (1.70,-0.04) {$(l,0)$};
\begin{scope}[shift={(10.75cm,1.25cm)},x=0.75cm,y=0.75cm]
\node[paneltitle] at (-1.45,2.45) {(b)\quad Near $A$, at the scale $q$};
\draw[edge] (-1.30,0) -- (0,0);
\draw[edge] (0,0) -- (0.577,1);
\draw[edge] (0,0) -- (0.577,-1);
\draw[edge] (0.577,1) -- (0.127,1.779);
\draw[edge] (0.577,-1) -- (0.127,-1.779);
\draw[edge] (0.577,1) -- (2.60,1);
\draw[edge] (0.577,-1) -- (2.60,-1);
\draw[dimline] (2.15,-0.93) -- (2.15,0.93);
\node[lab,anchor=west] at (2.20,0) {$2$};
\node[triple] at (0,0) {};
\node[triple] at (0.577,1) {};
\node[triple] at (0.577,-1) {};
\node[lab,anchor=north east] at (-0.06,-0.08) {$A$};
\node[lab,anchor=south west] at (0.62,1.06) {$J$};
\node[lab,anchor=east] at (0.24,1.45) {$u$};
\node[lab,anchor=west] at (0.36,0.42) {$v$};
\node[lab,anchor=south] at (1.55,1.04) {$w$};
\end{scope}
\end{tikzpicture}
\caption{The rescaled network near the right vertex of the lens. In~(a) the first
quadrant, where the lens curve $y=u(x)$, the core curve $x=v(y)$ and the boundary curve
$y=w(x)$ meet at the $3$--point $J=(p,q)$, and the core curve meets the
horizontal segment at the $3$--point $A=(v(0),0)$. The boundary curve continues up
to the abscissa $R(\tau)$ of the fixed end--point, the dashed curve is the arc of the
lens shrinker $\Lambda$ and the white dot is its vertex $(l,0)$. The height $q$ of
the $3$--point $J$ is enlarged for visibility. In~(b) the limit, as $q\to0$, of the
network near $A$, translated so that $A$ is at the origin and dilated by the factor
$1/q$: the $3$--points are at the origin and at the points $(1/\sqrt3,\pm1)$, the curves
are straight and meet at angles of $120$ degrees, and the two boundary curves are
parallel halflines at distance~$2$. At the scale of the lens they converge to the
same ray, which has multiplicity two in the limit~$\Sigma$.}
\label{fig:quadrant}
\end{figure}%
}

\newcommand{\MultiplicityScalesFigure}{%
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.45cm,y=1.45cm,font=\small,
edge/.style={draw=black,line width=0.78pt,line cap=round,line join=round},
double/.style={draw=black,line width=2.1pt,line cap=round},
frame/.style={draw=black!55,line width=0.5pt,dash pattern=on 2.4pt off 1.8pt},
dimline/.style={draw=black!60,line width=0.45pt,{Latex[length=1.4mm,width=1mm]}-{Latex[length=1.4mm,width=1mm]}},
paneltitle/.style={font=\small,anchor=west},
lab/.style={font=\footnotesize}]
\node[paneltitle] at (0.85,0.95) {(a)\quad At the scale $s$};
\draw[edge] plot coordinates {(0.929,0.665) (0.963,0.649) (0.998,0.631) (1.032,0.613) (1.067,0.594) (1.101,0.575) (1.135,0.554) (1.170,0.532) (1.204,0.509) (1.239,0.485) (1.273,0.459) (1.307,0.433) (1.342,0.405) (1.376,0.375) (1.411,0.344) (1.445,0.310) (1.479,0.275) (1.514,0.238) (1.548,0.197) (1.583,0.154) (1.617,0.107) (1.646,0.070)};
\draw[edge] plot coordinates {(0.929,-0.665) (0.963,-0.649) (0.998,-0.631) (1.032,-0.613) (1.067,-0.594) (1.101,-0.575) (1.135,-0.554) (1.170,-0.532) (1.204,-0.509) (1.239,-0.485) (1.273,-0.459) (1.307,-0.433) (1.342,-0.405) (1.376,-0.375) (1.411,-0.344) (1.445,-0.310) (1.479,-0.275) (1.514,-0.238) (1.548,-0.197) (1.583,-0.154) (1.617,-0.107) (1.646,-0.070)};
\draw[edge] (0.92,0) -- (1.605,0);
\draw[edge] (1.605,0) -- (1.646,0.070);
\draw[edge] (1.605,0) -- (1.646,-0.070);
\draw[edge] plot coordinates {(1.646,0.070) (1.686,0.070) (1.782,0.076) (1.879,0.081) (1.975,0.087) (2.072,0.093) (2.168,0.099) (2.264,0.105) (2.361,0.111) (2.457,0.117) (2.554,0.123) (2.650,0.130) (2.746,0.136) (2.843,0.142) (2.939,0.148) (3.036,0.155) (3.132,0.161) (3.229,0.168) (3.325,0.174) (3.421,0.181) (3.518,0.187) (3.614,0.194) (3.711,0.201) (3.807,0.207) (3.904,0.214) (4.000,0.221)};
\draw[edge] plot coordinates {(1.646,-0.070) (1.686,-0.070) (1.782,-0.076) (1.879,-0.081) (1.975,-0.087) (2.072,-0.093) (2.168,-0.099) (2.264,-0.105) (2.361,-0.111) (2.457,-0.117) (2.554,-0.123) (2.650,-0.130) (2.746,-0.136) (2.843,-0.142) (2.939,-0.148) (3.036,-0.155) (3.132,-0.161) (3.229,-0.168) (3.325,-0.174) (3.421,-0.181) (3.518,-0.187) (3.614,-0.194) (3.711,-0.201) (3.807,-0.207) (3.904,-0.214) (4.000,-0.221)};
\draw[frame] (2.32,-0.18) rectangle (2.68,0.18);
\node[lab,anchor=north] at (2.5,-0.20) {$(x_0,0)$};
\begin{scope}[shift={(5.0,0)}]
\node[paneltitle] at (-0.68,0.95) {(b)\quad At the scale $s\sqrt b$};
\draw[frame] (-0.65,-0.55) rectangle (0.65,0.55);
\draw[double] (-0.65,0) -- (0.65,0);
\node[lab,anchor=south] at (0.40,0.04) {$2$};
\end{scope}
\begin{scope}[shift={(7.65,0)}]
\node[paneltitle] at (-0.68,0.95) {(c)\quad At the scale $sb$};
\draw[frame] (-0.65,-0.55) rectangle (0.65,0.55);
\draw[edge] (-0.65,0.30) -- (0.65,0.30);
\draw[edge] (-0.65,-0.30) -- (0.65,-0.30);
\draw[dimline] (0.40,-0.28) -- (0.40,0.28);
\node[lab,anchor=west] at (0.72,0) {$2W_1(x_0)$};
\end{scope}
\end{tikzpicture}
\caption{The dilations of Remark~\ref{rem:double-line} around the point $(sx_0,0)$,
where $s=\sqrt{T-t}$ and $b=a(T-t)^\lambda$. In~(a) the rescaled network near the
right vertex of the lens, at the scale $s$: the upper and lower boundary curves are the
graphs of $w$ and $-w$, at a distance of order $b$ near the point $(x_0,0)$, and the
opening is enlarged for visibility. In~(b) and~(c) the dilations of a neighborhood
of this point at the scales $s\sqrt b$ and $sb$: as $t\to T$, the two curves converge
to a straight line with multiplicity two in~(b), and to two parallel lines at
distance $2W_1(x_0)$ in~(c).}
\label{fig:scales}
\end{figure}%
}

\newcommand{\MinimalityFigure}{%
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
edge/.style={draw=black,line width=0.78pt,line cap=round,line join=round},
core/.style={draw=black,line width=1.05pt,line cap=round},
doubleline/.style={draw=black,line width=1.85pt,line cap=round},
cell/.style={fill=black!6,draw=none},
disc/.style={draw=black!55,line width=0.55pt,dash pattern=on 2.2pt off 1.8pt},
triple/.style={circle,fill=black,draw=black,inner sep=1.45pt},
limitvertex/.style={circle,fill=white,draw=black,line width=0.75pt,inner sep=1.65pt},
paneltitle/.style={font=\small,anchor=west},
lab/.style={font=\footnotesize}]
\begin{scope}
\node[paneltitle] at (-2.15,2.25) {(a)\quad The support of $\Sigma$ near $p_+$};
\path[cell] (0,0) -- (-1.7,0) arc[start angle=180,end angle=122.76,radius=1.7]
  .. controls (-0.70,1.15) and (-0.42,0.727) .. (0,0) -- cycle;
\path[cell] (0,0) -- (-1.7,0) arc[start angle=180,end angle=237.24,radius=1.7]
  .. controls (-0.70,-1.15) and (-0.42,-0.727) .. (0,0) -- cycle;
\draw[disc] (0,0) circle[radius=1.7];
\draw[edge] (0,0) .. controls (-0.42,0.727) and (-0.70,1.15) .. (-0.92,1.43);
\draw[edge] (0,0) .. controls (-0.42,-0.727) and (-0.70,-1.15) .. (-0.92,-1.43);
\draw[edge] (0,0) -- (-1.7,0);
\draw[doubleline] (0,0) -- (1.7,0);
\node[limitvertex] at (0,0) {};
\node[lab,anchor=north west] at (0.06,-0.10) {$p_+$};
\node[lab] at (1.05,0.24) {$2$};
\node[lab] at (-0.80,0.48) {$Q_+$};
\node[lab] at (-0.80,-0.48) {$Q_-$};
\node[lab,anchor=south east] at (-0.92,1.47) {$\omega_+$};
\node[lab,anchor=north east] at (-0.92,-1.47) {$\omega_-$};
\node[lab,anchor=east] at (-1.76,0) {$-e_1$};
\node[lab,anchor=west] at (1.76,0) {$e_1$};
\end{scope}
\begin{scope}[shift={(5.6,0)}]
\node[paneltitle] at (-2.15,2.25) {(b)\quad The network $\Gamma_j$ near $p_+$};
\path[cell] (-0.12,0) -- (0.10,0.381) .. controls (-0.15,0.814) and (-0.48,1.183)
  .. (-0.798,1.501) arc[start angle=118,end angle=180,radius=1.7] -- cycle;
\path[cell] (-0.12,0) -- (0.10,-0.381) .. controls (-0.15,-0.814) and (-0.48,-1.183)
  .. (-0.798,-1.501) arc[start angle=242,end angle=180,radius=1.7] -- cycle;
\draw[disc] (0,0) circle[radius=1.7];
\draw[edge] (0.10,0.381) .. controls (-0.15,0.814) and (-0.48,1.183) .. (-0.798,1.501);
\draw[edge] (0.10,-0.381) .. controls (-0.15,-0.814) and (-0.48,-1.183) .. (-0.798,-1.501);
\draw[edge] (0.10,0.381) .. controls (0.60,0.381) and (1.10,0.36) .. (1.672,0.31);
\draw[edge] (0.10,-0.381) .. controls (0.60,-0.381) and (1.10,-0.36) .. (1.672,-0.31);
\draw[edge] (-0.12,0) -- (-1.7,0);
\draw[core] (-0.12,0) -- (0.10,0.381);
\draw[core] (-0.12,0) -- (0.10,-0.381);
\node[triple] at (-0.12,0) {};
\node[triple] at (0.10,0.381) {};
\node[triple] at (0.10,-0.381) {};
\node[lab,anchor=west,inner sep=1pt] at (0.03,0) {$A_+$};
\node[lab,anchor=south west] at (0.13,0.42) {$J_+$};
\node[lab,anchor=north west] at (0.13,-0.42) {$J'_+$};
\node[lab] at (-0.80,0.62) {$\mathcal C_+$};
\node[lab] at (-0.80,-0.62) {$\mathcal C_-$};
\end{scope}
\end{tikzpicture}
\caption{The proof of Theorem~\ref{thm:minimal} near the vertex $p_+=(l,0)$ of the
lens, in the ball $\overline B_\varrho(p_+)$. In~(a) the support of $\Sigma$: the two
arcs of the lens leave $p_+$ with the unit tangents $\omega_\pm$, the central segment
with $-e_1$, and the exterior halfline, which has multiplicity two, with $e_1$; the
shaded regions are contained in the region $Q_+$ bounded by the upper arc of the lens
and by the central segment, and in its reflection $Q_-$. In~(b) the network $\Gamma_j$
for $j$ large: a tree with the three $3$--points $A_+$, $J_+$ and $J'_+$ and five exits,
whose two core curves collapse to $p_+$ as $j\to+\infty$; the shaded regions are
contained in the cells $\mathcal C_+$ and $\mathcal C_-$. Both pictures are schematic
and not to scale.}
\label{fig:minimal}
\end{figure}%
}

\newcommand{\MultiplicityTerminalFigure}{%
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.25cm,y=1.25cm,font=\small,
edge/.style={draw=black,line width=0.78pt,line cap=round,line join=round},
core/.style={draw=black,line width=1.05pt,line cap=round},
cell/.style={fill=black!6,draw=none},
axis/.style={draw=black!45,line width=0.5pt,dash pattern=on 2.4pt off 1.8pt},
triple/.style={circle,fill=black,draw=black,inner sep=1.2pt},
limitvertex/.style={circle,fill=white,draw=black,line width=0.75pt,inner sep=1.65pt},
paneltitle/.style={font=\small,anchor=west},
lab/.style={font=\footnotesize}]
\begin{scope}
\node[paneltitle] at (-2.1,1.45) {(a)\quad Before the singular time};
\foreach \sy in {-1,1}{
\path[cell] (-0.40,0) -- (0.40,0) -- (0.52,{\sy*0.21})
  .. controls (0.30,{\sy*0.59}) and (-0.30,{\sy*0.59}) .. (-0.52,{\sy*0.21})
  -- cycle;
\draw[edge] (0.52,{\sy*0.21}) .. controls (0.30,{\sy*0.59}) and (-0.30,{\sy*0.59})
  .. (-0.52,{\sy*0.21});
\foreach \sx in {-1,1}{
\draw[core] ({\sx*0.40},0) -- ({\sx*0.52},{\sy*0.21});
\draw[edge,domain=0.002:1.58,samples=40,smooth,variable=\t]
  plot ({\sx*(0.52+\t)},{\sy*(0.21+0.28*pow(\t,1.24))});
\node[triple] at ({\sx*0.52},{\sy*0.21}) {};
}
}
\draw[edge] (-0.40,0) -- (0.40,0);
\node[triple] at (-0.40,0) {};
\node[triple] at (0.40,0) {};
\end{scope}
\begin{scope}[shift={(5.0,0)}]
\node[paneltitle] at (-2.1,1.45) {(b)\quad At the singular time};
\draw[axis] (-2.1,0) -- (2.1,0);
\foreach \sy in {-1,1}{
\foreach \sx in {-1,1}{
\draw[edge,domain=0.002:2.1,samples=40,smooth,variable=\t]
  plot ({\sx*\t},{\sy*0.28*pow(\t,1.24)});
}
}
\node[limitvertex] at (0,0) {};
\node[lab,anchor=west] at (2.15,0.70) {$y=F_T(|x|)$};
\node[lab,anchor=west] at (2.15,-0.70) {$y=-F_T(|x|)$};
\end{scope}
\end{tikzpicture}
\caption{The network near the singular point. In~(a) the network $\Gamma(t)$, for $t$
close to $T$, in a neighborhood of the origin: the lens curves, the four core curves and
the central segment are contained in a ball of radius of order $\sqrt{T-t}$, and they
are enlarged for visibility. In~(b) the network at the time $T$, given by
Theorem~\ref{thm:terminal}: the four boundary curves converge to the two graphs
$y=\pm F_T(|x|)$, which are curves of class $C^{1,2\lambda}$, tangent to each other and
to the horizontal axis at the origin, while all the other curves collapse to the origin.
Both pictures are schematic and not to scale.}
\label{fig:terminal}
\end{figure}%
}

\begin{document}

\begin{preabstract}{AI Statement}{\color[RGB]{200,32,80} This project, by Marco Barchiesi, Carlo Mantegazza and Matteo Novaga, aims at revising, clarifying and possibly simplifying results that were obtained by ChatGPT 6 Sol (OpenAI) over a series of chats, without significant human assistance. ChatGPT 6.2 Astra and Claude Fable 5.2 (Anthropic) were then used to check and improve the arguments and to reorganize the exposition. The idea of the counterexample is due to Tom Ilmanen and emerged in several discussions with him, Alessandra Pluda and Felix Schulze. The project is open: anyone interested in contributing is warmly welcome to contact us.}
\end{preabstract}

\begin{abstract}
We construct a smooth embedded planar network flow whose unique tangent flow
at its first singularity is the sum of the shrinking lens and a straight line.
Each exterior ray has multiplicity two. The example has six $3$--points,
two bounded cells and four fixed end--points on a strictly convex boundary.
Four short curves stay positive in length for every $t<T$ and collapse at $T$.

The opening of the two outer sheets is governed by the first eigenvalue
$\lambda\approx0.120$ of a Gaussian halfline problem.
The singularity is of Type~I, with an explicit limiting rescaled curvature.
At the singular time the surviving branches meet in tangent pairs and have optimal
regularity $C^{1,2\lambda}$. To construct the flow we resolve the lens vertices,
select two low modes of the inner problem, and match the outer slopes on an
expanding interval. Every connected flow with the same tangent profile satisfies
the lower bounds of six $3$--points and two independent cycles.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

The motion by curvature of a planar network couples the curve shortening flow of
its curves with the conditions that the curves stay concurrent at the $3$--points,
where they form angles of $120$ degrees. The local theory of such $3$--points
goes back to Bronsard and Reitich~\cite{BR}, the flow of regular networks with
fixed end--points was studied by Mantegazza, Novaga and Tortorelli~\cite{MNT} and by
Magni, Mantegazza and Novaga~\cite{MMN}, and the existence and uniqueness theory,
together with a general framework for the analysis of the singularities, is
developed in~\cite{GMP,MNPS}. By Huisken's monotonicity formula~\cite{Huisken},
every sequence of parabolic rescalings around a singular point has a subsequence
converging to a self--similarly shrinking, possibly degenerate, network flow,
counted with integer multiplicities \cite[Proposition~8.17]{MNPS},
and one of the central questions of the theory is whether these
multiplicities are always equal to one. This is the \emph{multiplicity--one
conjecture} \cite[Open Problem~10.1]{MNPS}, which is known to hold for networks
with at most two $3$--points in strictly convex domains~\cite{MNP2},
\cite[Corollary~14.10]{MNPS}, and for trees, by the companion
paper~\cite[Theorem~A and Corollary~B]{BMNtrees}.

In this paper we show that the conjecture does not hold in general for networks
with loops. We
construct a smooth embedded flow of a network with six $3$--points and two
bounded cells whose tangent flow at the singular point is the sum of the
lens--shaped shrinker and of a straight line, so that the two exterior rays of the
limit have multiplicity two. As the singular time approaches, four short curves
collapse and, on each side of the singular point, two distinct curves of the
network converge to the same ray (see Figure~\ref{fig:network-and-varifold-limit}).
The flow is obtained by solving a global problem with prescribed asymptotic
behavior, and its initial network and its fixed end--points are determined by the
construction.

The example is not generic: the two bounded cells have equal areas at every time,
as they must by Theorem~\ref{thm:minimal}(i), and there are arbitrarily small smooth
perturbations of the initial network which make these areas different, so that the
perturbed flow cannot have, at an interior point and at its first singular time, a
tangent flow obtained by rotating that of our example (see
Remark~\ref{rem:obstruction}). Whether the multiplicity--one conjecture holds for
generic initial networks remains open.

\subsection{Main result}

We recall that a \emph{regular network} is a connected finite union of embedded regular
curves, meeting only at their end--points, such that every end--point which is not
fixed is a $3$--point where the three outward unit tangent vectors of the
concurring curves sum to zero. A \emph{curvature flow} of regular networks is a
smooth family of regular networks whose curves move with normal velocity equal to
their curvature, while the fixed end--points do not move. We denote by $k$ the
signed curvature of a curve, by $\underline{k}=kN$ its curvature vector, where $N$ is
the unit normal, and by $x^\perp$ the normal component of the position vector.
For a network $\Gamma$ we let $V_\Gamma$ be the integral one--dimensional varifold
associated with $\Gamma$, in which every curve is counted once, and $\mu_\Gamma$
be its mass measure. For $r>0$ we let $D_r(x)=rx$ be the dilation of factor $r$
and $(D_r)_\#V$ the push--forward of a varifold $V$, whose mass is multiplied
by~$r$. Finally, a line or a halfline written between vertical bars, as
$|\R e_1|$, denotes the corresponding varifold with multiplicity one.

\Needspace{18\baselineskip}
\begin{Teorema}[A tangent flow with multiplicity two]\label{thm:main}
Let $\Lambda$ be the lens--shaped shrinker of Section~\ref{sec:lens}, normalized by
the equation $\underline{k}+x^\perp/2=0$, let $(\pm l,0)$ be its two vertices, and let
$\Sigma=V_\Lambda+|\R e_1|$. There exist a smooth, bounded, strictly convex open set
$\Omega\subseteq\R^2$, four distinct points of $\partial\Omega$, a time $T>0$ and a smooth curvature flow of
embedded regular networks $\Gamma(t)$, for $t\in[0,T)$, with six $3$--points,
two bounded cells and fixed end--points at the four given points, such that the
following properties hold.
\begin{enumerate}[label=(\roman*)]
\item For every $t<T$ all the curves of $\Gamma(t)$ have positive length.
\item The time $T$ is singular, the singularity is of Type~I and
\[
\lim_{t\to T}\sqrt{T-t}\,\sup_{\Gamma(t)}|k|=\frac{\sqrt3\,l}{4}\,.
\]
\item For every sequence $r_j\to+\infty$ and every $s<0$, we have
\[
(D_{r_j})_\#V_{\Gamma(T+s/r_j^2)}\to(D_{\sqrt{-s}})_\#\Sigma
\]
locally as integral varifolds, and the convergence is uniform for $s$ in compact
subsets of $(-\infty,0)$, when tested with any continuous function with compact
support. In particular, the tangent flow at the point $(0,T)$ is unique.
\item The two exterior rays of $\Sigma$ have multiplicity two, that is,
$\Theta^1(\mu_\Sigma,z)=2$ for every point $z=(x,0)$ with $|x|>l$.
\item There exist $R_1>0$ and a continuous function $F_T$ on $[0,R_1)$, smooth in
$(0,R_1)$, with $F_T(0)=0$, such that, as $t\to T$, the set of limit points of
$\Gamma(t)$ in $B_{R_1}(0)$ is the intersection of that ball with the two graphs
$y=\pm F_T(|x|)$, and the convergence is smooth away from the origin. Moreover, we
have
\[
F_T(r)=c_1r^{1+2\lambda}+c_2r^{1+4\lambda}+O\big(r^{1+2\nu}\big)\qquad
\text{as }r\to0\,,
\]
with $c_1>0$ and $c_2<0$, where $\lambda\approx0.120$ is the first eigenvalue of the
opening operator in formula~\eqref{eq:opening} and $\nu\in(2\lambda,3\lambda)$ is the
exponent fixed in formula~\eqref{eq:weights}. In particular, these graphs are curves
of class $C^{1,2\lambda}$, tangent to each other at the origin, and the exponent
$2\lambda$ is optimal.
\end{enumerate}
\end{Teorema}

The lens arcs and the central segment of the limit have multiplicity one, while
each exterior ray has multiplicity two. The constant in~(ii) is the maximum of the
curvature of the arcs of $\Lambda$, which is attained at the vertices of the lens,
and, after the parabolic rescaling, the absolute value of the curvature of the four
collapsing curves converges uniformly to it (see Theorem~\ref{thm:typeI}). In~(v), the
two graphs are the limits of the four curves of $\Gamma(t)$ which reach the fixed
end--points, while all the other curves collapse to the origin (see
Theorem~\ref{thm:terminal} and Figure~\ref{fig:terminal}).

\MultiplicityNetworkGeometryFigure

\subsection{Outline of the proof}

There are two length scales at a lens vertex. If $s=\sqrt{T-t}$, the
lens has physical scale $s$, whereas a short curve has physical scale $sb$,
where $b=ae^{-\lambda\tau}$, $\tau=-\log(T-t)$ and $a>0$ is the small parameter of
the construction (see the beginning of Section~\ref{sec:reference}).
At the lens scale the upper and lower outer sheets have the same limit.
At the scale of the short curves the three $3$--points on each side are distinct
(Figure~\ref{fig:quadrant}). The opening $b$ determines both the construction
and the exponent in the terminal trace. The main quantities of the construction are
collected in Table~\ref{tab:notation}.

Section~\ref{sec:lens} writes the rescaled flow of symmetric networks by means of
three graphs, constructs the lens--shaped shrinker, whose numerical bounds are
certified by the interval arithmetic program of Appendix~\ref{app:certificate}, and
studies the opening operator and the lens operator, whose spectra give the exponent
$\lambda$ and the weights of the construction.
Section~\ref{sec:reference} prepares a reference family through order $b^2$.
Section~\ref{sec:fixedpoint} then gives the construction. At the interface $x=L$
the inner and outer problems use the same height. The outer problem returns the
difference between the physical slope and the slope on an auxiliary ray.
Theorem~\ref{thm:fixedpoint} uses this difference to match the two curves by
a contraction.

Section~\ref{sec:construction-inputs} states the four inputs proved in Sections~\ref{sec:actualfamily}--\ref{sec:outer}.
Proposition~\ref{prop:aux-spectrum} isolates the two modes below the decay rate.
Decay at infinity selects their initial values, while the other modes evolve
forward from the initial slice. Theorem~\ref{thm:inverse} gives the corresponding
linear inverse in the spaces of Section~\ref{sec:spaces}.
Proposition~\ref{prop:inner-map} bounds the nonlinear inner data, and
Theorem~\ref{thm:outer} estimates the slope difference returned by the boundary curve.

The reader interested in the geometric conclusions can pass directly from
Theorem~\ref{thm:fixedpoint} to Section~\ref{sec:reconstruction}. The varifold limit follows by counting the two
outer graphs. The exact curvature rate requires separate control on the scale
$sb$, and the terminal trace follows from a comparison for the outer angle
in physical coordinates. Section~\ref{sec:minimal} starts with any connected
flow having the indicated tangent and proves that two quadrilateral cells
are forced. Figure~\ref{fig:tree} records these dependencies.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[mt base]
\node[mt box,text width=9.6cm] (lens) at (7.2,0)
  {\textbf{The limiting lens and its opening mode}\\
   Appendix~\ref*{app:certificate} and Lemmas~\ref*{lem:lens}--\ref*{lem:ou-recessive} give \(l,\lambda\) and a spectral gap.};
\node[mt box,text width=9.6cm] (prep) at (7.2,-1.42)
  {\textbf{A family with core height \(\overline q\sim b\)}\\
   Section~\ref*{sec:reference} prepares the graphs. Proposition~\ref*{prop:aux-spectrum} isolates two low modes.\\
   Definition~\ref*{def:phase} fixes the correction space.};
\draw[mt arrow] (lens)--(prep);
\node[mt box,text width=3.95cm,minimum height=1.3cm] (inv) at (2.35,-3.05)
  {\textbf{Linear inverse}\\Theorem~\ref*{thm:inverse}\\selects the initial low modes.};
\node[mt box,text width=3.95cm,minimum height=1.3cm] (inner) at (7.2,-3.05)
  {\textbf{Inner equations}\\Proposition~\ref*{prop:inner-map}\\bounds the nonlinear data.};
\node[mt box,text width=3.95cm,minimum height=1.3cm] (outer) at (12.05,-3.05)
  {\textbf{Physical boundary curves}\\Theorem~\ref*{thm:outer}\\returns the slope defect at \(L\).};
\draw[mt line] (prep.south)--++(0,-.17) coordinate (fork);
\draw[mt arrow] (fork)-|(inv.north);
\draw[mt arrow] (fork)--(inner.north);
\draw[mt arrow] (fork)-|(outer.north);
\node[mt leaf,text width=8.5cm] (fix) at (7.2,-4.82)
  {\textbf{Theorem~\ref*{thm:fixedpoint}\quad A fixed point gives the flow}\\
  \S\S\ref*{sec:matching}--\ref*{sec:cell-area} join the graphs\\ and establish regularity and embeddedness.};
\draw[mt line] (inv.south)--++(0,-.22) coordinate (join);
\draw[mt line] (outer.south)--(outer.south |- join)--(join);
\draw[mt arrow] (inner.south)--(fix.north);
\node[mt leaf,text width=3.95cm,minimum height=1.3cm] (var) at (2.35,-6.5)
  {\textbf{Theorems~\ref*{thm:varifold}--\ref*{thm:tangent}}\\Varifold limit and unique\\tangent flow at \((0,T)\)};
\node[mt leaf,text width=3.95cm,minimum height=1.3cm] (rate) at (7.2,-6.5)
  {\textbf{Theorem~\ref*{thm:typeI}}\\Exact Type~I constant\\\(\sqrt3\,l/4\)};
\node[mt leaf,text width=3.95cm,minimum height=1.3cm] (end) at (12.05,-6.5)
  {\textbf{Theorem~\ref*{thm:terminal}}\\Terminal branches of optimal\\regularity \(C^{1,2\lambda}\)};
\draw[mt line] (fix.south)--++(0,-.15) coordinate (forkb);
\draw[mt arrow] (forkb)-|(var.north);
\draw[mt arrow] (forkb)--(rate.north);
\draw[mt arrow] (forkb)-|(end.north);
\node[mt label] at (7.2,-7.47) {Together these conclusions give \textbf{Theorem~\ref*{thm:main}}.};
\draw[draw=black!30,line width=0.4pt] (.2,-7.85)--(14.2,-7.85);
\node[mt alt,text width=6.9cm] (hyp) at (3.85,-8.75)
  {\textbf{Any connected flow with a tangent}\\\textbf{generated by \(R_\#\Sigma\)}\\
   Labeled compactness and the cycle--area bound\\(Lemma~\ref*{lem:cycle-area})};
\node[mt alt,text width=5.1cm] (min) at (11.4,-8.75)
  {\textbf{Theorem~\ref*{thm:minimal}}\\Two quadrilateral cells, at least six $3$--points,
   and the equality case};
\draw[mt arrow] (hyp)--(min);
\end{tikzpicture}
\caption{The arrows show which estimates enter Theorem~\ref{thm:fixedpoint} and which
geometric conclusions follow. Theorems~\ref{thm:varifold}--\ref{thm:tangent} give the
fixed--center tangent and its multiplicities. Theorems~\ref{thm:typeI}
and~\ref{thm:terminal} use additional estimates for curvature and the terminal trace.
The lower branch starts from the hypothesis that a tangent is generated by a rotation of
\(\Sigma\). The constructed example attains its bounds.}\label{fig:tree}
\end{figure}

\begin{table}[ht]
\centering
{\small
\begin{tabular}{@{}lp{0.6\textwidth}@{}}\toprule
Quantity & Meaning\\\midrule
$s=\sqrt{T-t}$, $b=ae^{-\lambda\tau}$ & physical scale of the lens; opening of the
$3$--point in the rescaled variables\\
$\overline q,\ q$ & height of the $3$--point $J$ in the reference network and in the
constructed network, in the rescaled variables\\
$L,\ R_0,\ R(\tau)=R_0e^{\tau/2}$ & gluing abscissa; abscissa of the fixed end--points
in the physical and in the rescaled variables\\
$X_+,\ Z$ & continuation of the outer correction on the auxiliary ray
$[L,+\infty)$; angle of the physical boundary curve with the horizontal axis\\
$\nu_{\mathrm{out}},\ \nu$ & decay exponents of the outer angle $Z$ and of the
correction\\\bottomrule
\end{tabular}}
\caption{The main quantities used in the outline of the proof.}\label{tab:notation}
\end{table}
From the literature we use the construction of spectral projections by contour
integrals~\cite{Kato} in Section~\ref{sec:actualfamily}, the fractional product
estimates of~\cite{BCD} in Section~\ref{sec:nonlinear}, the local Schauder estimates
of~\cite{Lieberman} in Section~\ref{sec:outer} and, for the reconstructed network, the
existence and uniqueness theorem of~\cite{GMP} in Section~\ref{sec:reconstruction}.
The traces and the lifts of the boundary data and the nonautonomous problems
of Sections~\ref{sec:spaces} and~\ref{sec:linear} are treated directly: the theory
of~\cite{LM1,LM2} and the form method for nonautonomous equations of~\cite{ADLO} are
their background, and the statements that we need are proved in the text.

Unless a construction on a finite time interval is explicitly indicated, all the
constants are independent of the length of the collapsing curves and of the final
time of the interval under consideration, and the constants of the outer problem
are also independent of the radius $R_0$ chosen in Section~\ref{sec:fixedpoint}.
The letters $C$ and $C_L$ denote constants which may change from line to line. The
parameters of the construction are chosen in the order specified in
Theorem~\ref{thm:fixedpoint}.

\subsection{Relation to previous work}

The limit in Theorem~\ref{thm:main} is a degenerate regular network in the sense
of \cite[Definition~8.1]{MNPS}, whose underlying graph keeps the four collapsed
curves together with their limit unit tangent vectors, and in
Section~\ref{sec:reconstruction} we show that the rescaled networks converge to it
in the sense of \cite[Definition~8.4]{MNPS}. Hence Theorem~\ref{thm:main} is a
counterexample to the multiplicity--one conjecture \cite[Open Problem~10.1]{MNPS}
and to its strong version \cite[Open Problem~10.2]{MNPS}, which both hold for the
flows of trees in smooth strictly convex domains up to the first singular
time, by the companion paper~\cite[Theorem~A and Corollaries~B and~1.2]{BMNtrees}. It also answers the three
questions of \cite[Open Problem~8.28]{MNPS}: the limit is degenerate and it is not a
standard cross, its two exterior rays are curves with multiplicity two, and its two
cores, each formed by two collapsed curves, are located at the vertices $(\pm l,0)$ of
the lens, hence outside the origin. Moreover, in
Remark~\ref{rem:double-line} we show that the rescalings of the flow around suitable
moving points converge to a static straight line with multiplicity two, which
contradicts directly the formulation of the strong version as a no double--line
conjecture, and we compute the length of the collapsing curves. We remark that
in~\cite[Section~8.1]{MNPS} the shrinkers are normalized by the equation $\underline{k}+x^\perp=0$,
hence the limit network appearing there is $(D_{1/\sqrt2})_\#\Sigma$.

By~(ii), the singularity is of Type~I, in agreement with the Type~I conjecture
\cite[Open Problem~8.29]{MNPS}, although its blow--up limit has two cores and two
halflines of multiplicity two, while in \cite[Remark~8.27]{MNPS} the Type~I estimate
is obtained, under the uniqueness of the blow--up limit, for blow--up limits which are
regular shrinkers with multiplicity one (see Remark~\ref{rem:typeI}). By~(v), at the
singular time four curves of the network concur at the singular point with only two
distinct tangent directions, and their curvature is unbounded, while, under the
multiplicity--one conjecture and the uniqueness of the blow--up limit, the limit
curves at a singular point have mutually distinct tangent vectors
\cite[Proposition~10.35]{MNPS}, and the boundedness of their curvature is the subject
of \cite[Open Problem~10.39]{MNPS}. In particular, the short--time existence results
for nonregular networks \cite{INS}, \cite[Theorem~1.1]{LMPS},
\cite[Theorem~11.9 and Remark~11.19]{MNPS}, cannot
be used to continue the flow after the time $T$ (see Remark~\ref{rem:terminal}).

Theorem~\ref{thm:minimal} shows that every connected flow with a tangent
generated by a rotation of $\Sigma$ at an interior singular point has at least
two independent cycles and six $3$--points, and at least four end--points
if it has exactly two independent cycles. Our example attains the bounds, and
equality in the bounds on the cycles and on the $3$--points determines its graph and cyclic orders.
The two quadrilateral cells given by Theorem~\ref{thm:minimal}(i), which share a
curve, must have equal initial areas, and in our example an arbitrarily small smooth perturbation supported in the interior
of a curve bounding just one of the cells can destroy this equality.
Remark~\ref{rem:obstruction} gives the obstruction, and
Section~\ref{sec:cell-area} computes the area directly for the example.
Chang~\cite[Section~2]{Chang} uses a related area variation for regular shrinkers
with several bounded regions. The shrinkers of \cite[Conjecture~10.44]{MNPS}, which
are expected to describe the singularities of the flow for a dense set of initial
networks, do not include $\Sigma$, in agreement with the fact that our example is not
generic.

The self--similarly shrinking networks with two $3$--points were studied by Chen
and Guo~\cite{ChenGuo} and in~\cite{Lens}, and their classification was completed
in~\cite{BHM}, by excluding the
theta--shaped ones (see also \cite[Section~8.1]{MNPS}). The singularities of the flow
of symmetric networks with two
$3$--points were studied in~\cite{NS}. The Type--0 singularities analyzed in~\cite{MNP0}, produced
by the collapse of a curve with bounded curvature, are the only ones which can occur
in the flows of trees in smooth strictly convex domains, by the companion
paper~\cite[Corollary~1.1 and Proposition~7.1]{BMNtrees}, while in our
example the collapse of four short curves comes together with the disappearance of
two cells and with a blow--up of the curvature of Type~I. The lens--shaped shrinker is the classical
symmetric convex lens studied by Schn\"urer and coauthors~\cite{Lens}, and the
evolution of nonconvex lenses was treated by Bellettini and Novaga~\cite{BN}. We
obtain it by a quantitative shooting argument, in the angle--curvature
formulation of the self--similar solutions of the curve shortening flow introduced
by Abresch and Langer~\cite{AL}, since we need some explicit bounds on its geometry
for our spectral estimates. The varifold~$\Sigma$ appears, under the name of half lens,
among the degenerate regular shrinkers with two closed regions found by Chang and
Lue \cite[Section~7]{ChangLue}, who also proved that the only regular shrinker with
two closed regions is the cisgeminate eye proposed in the Appendix of~\cite{MNPS}.
This shrinker has the same graph as our networks, and its self--similar evolution,
restricted to a ball centered at the origin, is a flow with fixed end--points in which
the two cells vanish at the same time and the tangent flow has multiplicity one.

The selection of a solution with prescribed asymptotic behavior is related to the
stable manifold approach to the curve shortening flow of Epstein and
Weinstein~\cite{EW}. In our case the linearized problem has a collapsing curve and
a time--dependent weight, and we construct a right inverse with constants which
are uniform with respect to the length of the collapsing curve. Singular solutions
with a prescribed asymptotic behavior, suggested by matched asymptotic expansions, were
constructed by Angenent and Vel\'azquez for the degenerate neckpinches of the mean
curvature flow~\cite{AV2}; the same authors analyzed the asymptotic shape of the cusp
singularities of the curve shortening flow~\cite{AV1}. The stability of
regular shrinkers is studied in~\cite{Chang}, while the short--time existence
theories of~\cite{INS,LMPS} construct flows starting from nonregular networks, by
resolving their multi--points with expanders. The limit multiplicities are
naturally described by means of varifolds and of the Brakke formulation of the
flow~\cite{Brakke}, in the framework of the parabolic blow--up analysis based on
Huisken's monotonicity formula~\cite{Huisken}. For the mean curvature flow of
surfaces in $\R^3$ the multiplicity--one conjecture was proved by Bamler and
Kleiner~\cite{BK}, while Chen and Sun~\cite{ChenSun} constructed an immortal flow of
embedded surfaces which converges, as the time goes to infinity, to a plane with
multiplicity two. For the motion by curvature of networks, Pluda and
Pozzetta~\cite{PP} proved the uniqueness of the nondegenerate compact blow--up limits.
Global weak solutions for the flow
of grain boundaries were constructed in~\cite{KT}, and the local regularity near
$3$--points with multiplicity one is studied in~\cite{SW,ST}. Our construction
gives instead a classical embedded flow up to the singular time and identifies
its whole tangent flow and the network at the singular time.

\section{Graphs, rescaling and the limit lens}\label{sec:lens}

We consider flows whose normal velocity is equal to the curvature, we denote by
$t$ the time and we normalize the singular time to be $1$. The rescaled time and
the rescaled position are then
\[
\tau=-\log(1-t)\qquad\text{and}\qquad\widetilde X=(1-t)^{-1/2}X\,.
\]
If a curve of the network is the graph $y=F(X,t)$ of a function $F$, the function
$f(x,\tau)=(1-t)^{-1/2}F\big((1-t)^{1/2}x,t\big)$ describing the rescaled curve
satisfies
\begin{equation}\label{eq:graph}
f_\tau=\mathcal S[f]=a_0(f_x)f_{xx}-\frac{x}{2}f_x+\frac f2\,,\qquad\text{where}
\quad a_0(s)=\frac{1}{1+s^2}\,,
\end{equation}
as follows from the equation $F_t=F_{XX}/(1+F_X^2)$ by a direct computation.
The same equation holds, with the roles of the coordinates exchanged, for a
rescaled curve which is a graph $x=v(y,\tau)$ over the vertical axis. The
stationary solutions of equation~\eqref{eq:graph} are the graphs of the curves
satisfying $\underline{k}+x^\perp/2=0$.

We look for networks which are symmetric with respect to both coordinate axes.
In the first quadrant, such a rescaled network consists of the three graphs
\[
y=u(x)\,\text{ for }0\leqslant x\leqslant p\,,\qquad
x=v(y)\,\text{ for }0\leqslant y\leqslant q\,,\qquad
y=w(x)\,\text{ for }p\leqslant x\leqslant R(\tau)\,,
\]
which we call the lens curve, the core curve and the boundary curve, respectively, and
of the horizontal segment from the origin to the point $A=(v(0),0)$ (see
Figure~\ref{fig:quadrant}). The three
graphs meet at the $3$--point $J=(p,q)$, the boundary curve ends at a point which
corresponds to a fixed end--point of the network, and the whole network is obtained
by reflecting this configuration with respect to the two coordinate axes, the
segment on the horizontal axis being counted once. The symmetry and the
concurrency conditions are
\begin{equation}\label{eq:exact-boundary}
u_x(0)=0\,,\qquad v_y(0)=1/\sqrt3\,,\qquad u(p)=w(p)=q\,,\qquad v(q)=p\,,
\end{equation}
where the second one expresses the fact that, at the $3$--point $A$, the
three outward unit tangent vectors are $(-1,0)$ and $(1/2,\pm\sqrt3/2)$. At the
$3$--point $J$, if $\phi=\arctan w_x(p)$ is the angle formed by the boundary curve with
the horizontal axis, the other two curves leave $J$ with angles $\phi\pm2\pi/3$,
hence the lens curve has slope $\tan(\phi-\pi/3)$ and the core curve, as a graph
over the vertical axis, has slope $\cot(\phi+\pi/3)$. The angle conditions at $J$
are thus
\begin{equation}\label{eq:herring}
u_x(p)=H_1(w_x(p))\qquad\text{and}\qquad v_y(q)=H_2(w_x(p))\,,
\end{equation}
where
\[
H_1(m)=\frac{m-\sqrt3}{1+\sqrt3m}\qquad\text{and}\qquad
H_2(m)=\frac{1-\sqrt3m}{\sqrt3+m}\,.
\]

\MultiplicityQuadrantFigure

\subsection{The lens--shaped shrinker}

For $k_0>0$ we consider the solution $k$ of the problem
\begin{equation}\label{eq:curvature-ode}
k''=k^{-1}-k\,,\qquad k(0)=k_0\,,\qquad k'(0)=-k_0/\sqrt3\,,
\end{equation}
in the variable $\alpha\in[0,\pi/3]$. The numerical statements of the following
lemma are certified by the interval arithmetic program of
Appendix~\ref{app:certificate}, where we describe its rounding rules, the
enclosure argument and the recurrences used for the Taylor expansions.

\begin{lem}\label{lem:lens}
There exists $k_0^*\in(1.0323,1.0324)$ such that the solution $k$ of
problem~\eqref{eq:curvature-ode} with $k_0=k_0^*$ is positive and strictly
decreasing in $[0,\pi/3]$, with
\[
k'(\pi/3)=0\qquad\text{and}\qquad k(\alpha)>3/5\,\text{ for every }
\alpha\in[0,\pi/3]\,.
\]
Moreover, there exist $l\in(\sqrt2,17/10)$ and a smooth positive function $u_*$ on
$[0,l)$, which extends smoothly to $l$, such that
\begin{equation}\label{eq:lens-bvp}
\mathcal S[u_*]=0\,,\qquad u_*'(0)=0\,,\qquad u_*(l)=0\,,\qquad u_*'(l)=-\sqrt3\,,
\end{equation}
which is strictly decreasing in $(0,l]$ and has strictly negative second
derivative.
\end{lem}
\begin{proof}
The program of Appendix~\ref{app:certificate} computes intervals containing the
value of $k'(\pi/3)$ for $k_0=1.0323$ and for $k_0=1.0324$, which are
\[
\begin{array}{c|c}
k_0&k'(\pi/3)\\\hline
1.0323&[0.0000951355741015693,\ 0.0000951355741547240]\\
1.0324&[-0.0000542019208135390,\ -0.0000542019207603769]
\end{array}
\]
and, with the same validated integration performed simultaneously for all the
initial data $k_0\in[1.0323,1.0324]$, it shows that every such solution exists in
$[0,\pi/3]$ and satisfies
\begin{gather*}
k>0.6064579314612779\,,\qquad\sup_{[0,1]}k'<-0.0439321334759905\,,\\
\sup_{[1,\pi/3]}k<0.6179526931602926\,.
\end{gather*}
Since the solutions are bounded away from zero, they depend continuously on
$k_0$ and the intermediate value theorem gives $k_0^*\in(1.0323,1.0324)$ with
$k'(\pi/3)=0$, for which we fix the corresponding solution $k$ (we do not need the
uniqueness of $k_0^*$). We have $k'<0$ in $[0,1]$ and, since $k<1$ in $[1,\pi/3]$,
the function $k'$ is strictly increasing there, by the equation $k''=k^{-1}-k$.
As $k'(\pi/3)=0$, it follows that $k'<0$ in $[0,\pi/3)$, hence $k$ is strictly
decreasing.

Letting $\theta=2\pi/3+\alpha$, $T=(\cos\theta,\sin\theta)$ and
$N=(-\sin\theta,\cos\theta)$, we consider the curve
\[
X(\alpha)=\sqrt2\big(k'(\alpha)T-k(\alpha)N\big)\,,\qquad\alpha\in[0,\pi/3]\,.
\]
Since $T'=N$ and $N'=-T$, we have $X'=\sqrt2(k''+k)T=\sqrt2T/k$, hence $T$ is the
unit tangent vector of the curve, $\theta$ is its tangent angle and its
curvature, with respect to the unit normal $N$, is
$\theta'/|X'|=k/\sqrt2$. As $\langle X\,\vert\,N\rangle=-\sqrt2k$, the curve satisfies
$\underline{k}+X^\perp/2=0$. Its first end--point is $X(0)=(2\sqrt{2/3}k_0^*,0)$, where
the tangent vector is $(-1/2,\sqrt3/2)$, and its second end--point is
$X(\pi/3)=(0,\sqrt2k(\pi/3))$, where the tangent vector is horizontal. As
$\langle X'\,\vert\,e_1\rangle=\sqrt2\cos\theta/k<0$, the first coordinate is strictly decreasing,
hence the curve is the graph of a smooth function $u_*$ over the interval $[0,l]$,
with $l=2\sqrt{2/3}k_0^*$, whose slope $\tan\theta$ decreases from $0$ to $-\sqrt3$
as $x$ goes from $0$ to $l$. Since the curve is a shrinker, $u_*$ is a stationary
solution of equation~\eqref{eq:graph} and satisfies all the conditions in
formula~\eqref{eq:lens-bvp}. Its second derivative is negative, as the tangent
angle of the graph decreases strictly with $x$. Finally, the program gives
\[
1.6857388409833831<l<1.6859021402995688\,,
\]
in particular $\sqrt2<l<17/10$.
\end{proof}

Reflecting the graph of $u_*$ with respect to the two coordinate axes we obtain
the two arcs of a lens, and adding the two horizontal halflines
$\{(x,0)\,\,\vert\,\,|x|\geqslant l\}$ we obtain a regular shrinker, which we denote
by $\Lambda$. The integral varifold that we want to obtain as the limit of the
rescaled flow is
\begin{equation}\label{eq:target}
\Sigma=V_\Lambda+|\R e_1|\,,
\end{equation}
which consists of the two lens arcs and of the segment $[-l,l]\times\{0\}$, with
multiplicity one, and of the two halflines, with multiplicity two. All its
pieces satisfy the shrinker equation $\underline{k}+x^\perp/2=0$, and at the point
$(l,0)$ the outward unit tangent vectors, counted with their multiplicities,
satisfy
\[
(-1/2,\sqrt3/2)+(-1/2,-\sqrt3/2)+(-1,0)+2(1,0)=0\,,
\]
and the same holds at $(-l,0)$. Hence $\Sigma$ is stationary for the Gaussian
length $\int e^{-|x|^2/4}\,d\mu$, also at the two vertices $(\pm l,0)$ of the lens.
Each of these points is an end--point of the two arcs of the lens, of the central
segment and of the halfline, which is counted twice, hence the density of $\Sigma$
there is
$\Theta^1\big(\mu_\Sigma,(\pm l,0)\big)=5/2$, while it is equal to $2$ at the other
points of the two halflines and to $1$ at the other points of $\Sigma$.

\subsection{Two spectral problems}

Let $\rho(x)=e^{-x^2/4}$. The \emph{opening operator} is the operator
\begin{equation}\label{eq:opening}
A_O=-\partial_{xx}+\frac x2\partial_x-\frac12\quad\text{on }(l,+\infty)\,,
\qquad\text{with the boundary condition}\quad f'(l)=\frac l2f(l)\,,
\end{equation}
in the space $L^2(\rho\,dx)$. Since $\rho(-f''+xf'/2)=-(\rho f')'$, an
integration by parts shows that it is the self--adjoint operator associated with
the closed quadratic form
\[
a_O[f]=\int_l^{+\infty}\rho\big(|f'|^2-|f|^2/2\big)\,dx+\frac l2\rho(l)|f(l)|^2
\]
defined on $H^1(\rho\,dx)$. Writing $f=\rho^{-1/2}\psi$, the form becomes
\[
\int_l^{+\infty}\Big(|\psi'|^2+\Big(\frac{x^2}{16}-\frac34\Big)|\psi|^2\Big)\,dx
+\frac l4|\psi(l)|^2\,,
\]
which shows that $A_O$ is unitarily equivalent to the operator
$-\partial_{xx}+x^2/16-3/4$ in $L^2(dx)$, with a Robin condition at $l$, hence
it is bounded from below and has compact resolvent. We let $\lambda$ be its first
eigenvalue and $W_1$ the corresponding positive eigenfunction, normalized by
$W_1(l)=1$. The boundary condition in formula~\eqref{eq:opening} comes from the
geometry of the collapsing core curves, as we will see after
Lemma~\ref{lem:preparation} and in formula~\eqref{eq:aux-Q-limit}.

On the interval $[0,l]$ we let
\[
W_*=(1+u_*'^2)^{1/2}\,,\qquad M_*=\frac{e^{-(x^2+u_*^2)/4}}{W_*}\qquad\text{and}
\qquad\mathsf p_*=\frac{e^{-(x^2+u_*^2)/4}}{W_*^3}\,.
\]
The \emph{lens operator} is
\begin{equation}\label{eq:lens-operator}
A_L\eta=-M_*^{-1}(\mathsf p_*\eta')'-\frac12\eta\,,
\qquad\text{with the boundary conditions}\quad\eta'(0)=0\,,\quad\eta'(l)=2l\eta(l)\,,
\end{equation}
which is self--adjoint in $L^2(M_*\,dx)$. A direct computation, based on the
equation $\mathcal S[u_*]=0$, shows that $A_L\eta=-D\mathcal S[u_*]\eta$, that is,
$-A_L$ is the linearization of the operator $\mathcal S$ at $u_*$. The condition
at $l$ is the linearization of the requirement that the end--point of the lens curve
slides on the horizontal axis, keeping the slope $-\sqrt3$: if $u_*+\eta$ vanishes
at $l+\delta$ with slope $-\sqrt3$, then at first order $\eta(l)-\sqrt3\delta=0$
and $\eta'(l)+u_*''(l)\delta=0$, while the equation $\mathcal S[u_*]=0$ at $l$
gives $u_*''(l)=-2\sqrt3l$.

It is useful to write the eigenvalue problem $A_L\eta=\zeta\eta$ in the angle
variable $\alpha$ of problem~\eqref{eq:curvature-ode}. For the upward graph normal, the normal component of
the vertical variation $\eta e_2$ is $f=\eta/W_*$, and $-A_L$ corresponds to the
Jacobi operator $f\mapsto f_{ss}-\frac12\langle X\,\vert\,T\rangle f_s+\kappa^2f+\frac12f$ of the
shrinker, where $s$ is the arclength and $\kappa=k/\sqrt2$ is the curvature (here
the letter $k$ denotes the solution of problem~\eqref{eq:curvature-ode}, and not the
curvature of the network as in Section~\ref{sec:introduction}). Since
$ds/d\alpha=\sqrt2/k$ and $\langle X\,\vert\,T\rangle=\sqrt2k'$, the first order terms cancel and
the Jacobi operator becomes $\frac12k^2(f''+f)+\frac12f$, where the primes denote
derivatives with respect to $\alpha$. At the end--point $\alpha=0$, which
corresponds to $x=l$, we have $dx/d\alpha=-\sqrt2/(2k)$ and
$W_*^{-1}dW_*/d\alpha=\tan\theta=-\sqrt3$, hence the condition $\eta'(l)=2l\eta(l)$
becomes $f'(0)=\big(\sqrt3-\sqrt2l/k(0)\big)f(0)=-f(0)/\sqrt3$, by the relation
$l=2\sqrt{2/3}k(0)$. At $\alpha=\pi/3$ the symmetry condition gives $f'=0$. Hence
the eigenvalue problem $A_L\eta=\zeta\eta$ is equivalent to
\begin{equation}\label{eq:angle-spectrum}
-f''-f=(1+2\zeta)k^{-2}f\,,\qquad f'(0)=-f(0)/\sqrt3\,,\qquad f'(\pi/3)=0\,,
\end{equation}
which is a regular Sturm--Liouville problem with the positive weight $k^{-2}$.

\begin{lem}\label{lem:gap}
The first eigenvalue of the lens operator is $-1$ and its second eigenvalue
satisfies $\lambda_{L,1}>89/200$. The first two eigenvalues $\lambda$ and
$\lambda_{O,1}$ of the opening operator satisfy
\begin{equation}\label{eq:gap}
0<2\lambda<89/200\qquad\text{and}\qquad\lambda_{O,1}>1/2\,,
\end{equation}
and the first eigenvalue $\lambda_D$ of the operator $A_O$ with the Dirichlet
condition at $l$ is $\lambda_D=\lambda+1/2$.
\end{lem}
\begin{proof}
The quadratic form of problem~\eqref{eq:angle-spectrum} is
$\int_0^{\pi/3}(|f'|^2-|f|^2)\,d\alpha-|f(0)|^2/\sqrt3$, and its eigenvalues are
the numbers $\mu=1+2\zeta$. The positive function $k$ solves
problem~\eqref{eq:angle-spectrum} with $\zeta=-1$, by the equation $k''=k^{-1}-k$
and the conditions $k'(0)=-k(0)/\sqrt3$ and $k'(\pi/3)=0$, hence $-1$ is the first
eigenvalue of $A_L$. Equivalently, writing $f=kg$ and integrating by parts, we
obtain the identity
\[
\int_0^{\pi/3}\big(|f'|^2-|f|^2+k^{-2}|f|^2\big)\,d\alpha-\frac{|f(0)|^2}{\sqrt3}
=\int_0^{\pi/3}k^2|g'|^2\,d\alpha\,.
\]
To estimate the second eigenvalue, we consider the operator
$B=-\partial_{\alpha\alpha}$ on $[0,\pi/3]$ with the boundary conditions of
problem~\eqref{eq:angle-spectrum}. Its eigenfunctions are of the form
$\cos(\omega(\alpha-\pi/3))$ with eigenvalue $\omega^2$, the first eigenvalue is
negative and the second one is $d_1=(3x/\pi)^2$, where $x$ is the unique solution
in $(\pi/2,\pi)$ of the equation $x\tan x=-\pi/(3\sqrt3)$. Since the function
$x\tan x$ is strictly increasing in $(\pi/2,\pi)$ and its value at $5\pi/6$ is
$-5\pi/(6\sqrt3)<-\pi/(3\sqrt3)$, we have $x>5\pi/6$, that is, $d_1>25/4$.
As $k^{-2}<25/9$, by Lemma~\ref{lem:lens}, the min--max principle implies that the
second eigenvalue of the operator $B-1-(189/100)k^{-2}$ is larger than
\[
d_1-1-\frac{189}{100}\sup k^{-2}>\frac{25}{4}-1-\frac{189}{100}\cdot\frac{25}{9}=0\,.
\]
Hence every two--dimensional space of functions contains a function $f$ such that
$\int(|f'|^2-|f|^2)-|f(0)|^2/\sqrt3>(189/100)\int k^{-2}|f|^2$, and, by the
min--max characterization of the eigenvalues of problem~\eqref{eq:angle-spectrum},
its second eigenvalue satisfies $\mu_1>189/100$, that is,
$\lambda_{L,1}=(\mu_1-1)/2>89/200$.

Since $A_O x=0$, we write $f=xg$ in the form $a_O$ and, integrating by parts the
term $\int\rho x(g^2)'$, we obtain the identity
\begin{equation}
a_O[f]=\int_l^{+\infty}\rho x^2|g'|^2\,dx+\Big(\frac l2-\frac1l\Big)\rho(l)|f(l)|^2\,.
\end{equation}
As $l>\sqrt2$, both terms are nonnegative and their sum vanishes only if $f=0$.
Since the first eigenvalue is attained, we conclude that $\lambda>0$. Testing the
form with the function $f(x)=x$ and using the equality
$\int_l^{+\infty}\rho x^2\,dx=2l\rho(l)+2\int_l^{+\infty}\rho\,dx$, which follows
from the relation $x\rho=-2\rho'$, we get
\[
\lambda\leqslant\frac{l(l^2/2-1)\rho(l)}{\int_l^{+\infty}\rho x^2\,dx}
<\frac{l^2}{4}-\frac12\,,
\]
hence $2\lambda<l^2/2-1<89/200$, by the inequality $l<17/10$.

For the Dirichlet problem, we let $W_D=W_1'-\frac x2W_1$. The boundary condition
in formula~\eqref{eq:opening} gives $W_D(l)=0$, and the equation
$A_OW_1=\lambda W_1$ gives $W_D'=-(\lambda+1)W_1$, hence
\[
A_OW_D=-W_D''+\frac x2W_D'-\frac{W_D}2=(\lambda+1)\Big(W_1'-\frac x2W_1\Big)
-\frac{W_D}2=\Big(\lambda+\frac12\Big)W_D\,.
\]
Since $W_1$ is positive, the function $W_D$ is negative in $(l,+\infty)$, and,
since $W_1$ is a multiple of the function $\Phi_{1+2\lambda}$ of
Lemma~\ref{lem:ou-recessive} below, the functions $W_D$ and $W_D'$ grow at most
polynomially at infinity. Hence $W_D$ is an eigenfunction of the Dirichlet
problem, with eigenvalue $\lambda+1/2$, and $\lambda_D\leqslant\lambda+1/2$.
Conversely, if $f$ is a smooth function with compact support in $(l,+\infty)$,
writing $f=W_Dh$ and integrating by parts the term $\int\rho W_DW_D'(h^2)'$, we
obtain
\[
a_O[f]-\Big(\lambda+\frac12\Big)\int_l^{+\infty}\rho|f|^2\,dx
=\int_l^{+\infty}\rho W_D^2|h'|^2\,dx\geqslant0\,,
\]
and, since these functions are dense in the form domain of the Dirichlet problem,
we conclude that $\lambda_D=\lambda+1/2>1/2$. Finally, the form domain of the
Dirichlet problem has codimension one in $H^1(\rho\,dx)$, hence the min--max
principle gives $\lambda_{O,1}\geqslant\lambda_D>1/2$.
\end{proof}

A numerical computation, not needed in the sequel, gives $\lambda\approx0.120$,
hence $\lambda_D\approx0.620$, and $\lambda_{O,1}\approx1.36$,
$\lambda_{L,1}\approx1.42$.
We fix once and for all two exponents $\nu$ and $\nu_{\mathrm{out}}$ such that
\begin{equation}\label{eq:weights}
2\lambda<\nu<\min\{3\lambda,89/200\}\qquad\text{and}\qquad
0<\nu_{\mathrm{out}}<\lambda\,.
\end{equation}
The inequality $\nu>2\lambda$ means that the correction that we will construct
decays faster than $e^{-2\lambda\tau}$, that is, faster than the second order terms
of the reference network of Section~\ref{sec:reference}, the inequality
$\nu<3\lambda$ makes the residual of that network, which decays as
$e^{-3\lambda\tau}$, square integrable with the weight $e^{2\nu\tau}$, and the
inequality $\nu<1/2$ will be used in the comparison argument of
Section~\ref{sec:outer}. Finally, since $\lambda_{L,1}>89/200$ and $\lambda_{O,1}>1/2$,
by Lemma~\ref{lem:gap}, the inequality $\nu<89/200$ gives
$\nu<\min\{\lambda_{L,1},\lambda_{O,1}\}$, which places $\nu$ strictly below the
spectrum of the direct sum $A_L\oplus A_O$, except its eigenvalues $-1$ and $\lambda$,
as required in Section~\ref{sec:actualfamily} and Proposition~\ref{prop:aux-spectrum},
while the inequalities $0<2\lambda<89/200$ of
formula~\eqref{eq:gap} ensure that the interval for $\nu$ in
formula~\eqref{eq:weights} is nonempty.

\subsection{Recessive solutions of the Ornstein--Uhlenbeck equation}

\begin{lem}\label{lem:ou-recessive}
Let $\alpha$ belong to a compact subset of $(-\infty,2)$. There exists a solution
$\Phi_\alpha$ of the equation
\[
\Phi_\alpha''-\frac x2\Phi_\alpha'+\frac\alpha2\Phi_\alpha=0
\]
in $(0,+\infty)$, depending smoothly on $\alpha$ and such that
$\Phi_\alpha(x)/x^\alpha\to1$ as $x\to+\infty$, which satisfies, for every integer
$j\geqslant0$,
\[
|\partial_x^j\Phi_\alpha(x)|\leqslant C_j(1+x)^{\alpha-j}\qquad\text{for every }
x\geqslant6\,,
\]
with constants $C_j$ independent of $\alpha$. The solutions of the equation which
belong to $L^2(\rho\,dx)$ near $+\infty$ are the multiples of $\Phi_\alpha$.
\end{lem}
\begin{proof}
We let
\[
H_\alpha(x)=\frac1{\Gamma(2-\alpha)}\int_0^{+\infty}t^{\,1-\alpha}e^{-xt-t^2}\,dt
\qquad\text{and}\qquad\Phi_\alpha=(x^2-2\alpha+2)H_\alpha-2xH_\alpha'\,,
\]
where all the derivatives can be taken under the integral sign, uniformly for
$\alpha$ in the given compact set. Integrating on $(0,+\infty)$ the derivative of
the function $t\mapsto t^{\,2-\alpha}e^{-xt-t^2}$ we obtain
\[
H_\alpha''-\frac x2H_\alpha'+\frac{\alpha-2}{2}H_\alpha=0\,,
\]
and, differentiating the formula defining $\Phi_\alpha$ and using this equation,
we get the identities
\[
\Phi_\alpha'=\alpha(xH_\alpha-2H_\alpha')\qquad\text{and}\qquad
\Phi_\alpha''=\alpha(\alpha-1)H_\alpha\,,
\]
which imply that $\Phi_\alpha$ solves the equation, also when $\alpha=0$ or
$\alpha=1$. The estimate
\[
|H_\alpha^{(i)}(x)|\leqslant\frac{\Gamma(2-\alpha+i)}{\Gamma(2-\alpha)}
\,x^{\alpha-2-i}\,,
\]
which follows by neglecting the factor $e^{-t^2}$ in the integral, and the above
identities give the bounds on the derivatives of $\Phi_\alpha$. With the change
of variable $t=s/x$, we have
\[
H_\alpha(x)=\frac{x^{\alpha-2}}{\Gamma(2-\alpha)}\int_0^{+\infty}
s^{\,1-\alpha}e^{-s}e^{-s^2/x^2}\,ds\,,
\]
and the inequality $|1-e^{-s^2/x^2}|\leqslant s^2/x^2$ shows that
$H_\alpha(x)=x^{\alpha-2}(1+O(x^{-2}))$. The same argument applied to $H_\alpha'$
gives $H_\alpha'(x)=-(2-\alpha)x^{\alpha-3}(1+O(x^{-2}))$, hence
$\Phi_\alpha(x)=x^\alpha(1+O(x^{-2}))$, uniformly in $\alpha$.

For $x\geqslant6$ we have $H_\alpha>0$, $H_\alpha'<0$ and $x^2-2\alpha+2>0$, hence
$\Phi_\alpha>0$, and a second solution of the equation is given by
\[
\Phi_\alpha(x)\int_6^x\frac{e^{s^2/4}}{\Phi_\alpha(s)^2}\,ds\,.
\]
Estimating the integral from below on the interval $[x-1/x,x]$ and using the
asymptotic behavior of $\Phi_\alpha$, we see that this solution is larger than
$ce^{x^2/4}x^{-\alpha-1}$ for large $x$, with $c>0$, hence it does not belong to
$L^2(\rho\,dx)$ near $+\infty$, and neither does its sum with any multiple of
$\Phi_\alpha$. Thus the solutions in $L^2(\rho\,dx)$ near $+\infty$ form a
one--dimensional space.
\end{proof}

In particular, since the eigenvalue equation $A_Of=\lambda f$ is the equation of
Lemma~\ref{lem:ou-recessive} with $\alpha=1+2\lambda$, the eigenfunction $W_1$ is
a multiple of $\Phi_{1+2\lambda}$ and grows like $x^{1+2\lambda}$ at infinity.

\section{The reference network}\label{sec:reference}

In this section we construct a family of symmetric networks, depending on the
rescaled time, which satisfies exactly all the conditions at the $3$--points and
solves the rescaled flow up to an error of order three in the length of the core
curves. All the functions introduced here are fixed before solving any nonlinear
problem. We let
\[
b=ae^{-\lambda\tau}\,,
\]
where $a>0$ is a small parameter and $\lambda$ is the first eigenvalue of the
opening operator, and we prescribe the position of the $3$--point $J$ as
\begin{equation}\label{eq:reference-pq}
\overline q=b+q_2b^2\qquad\text{and}\qquad\overline p=l-b/\sqrt3+p_2b^2\,,
\end{equation}
where the constants $q_2$ and $p_2$ are defined in formula~\eqref{eq:profiles}
below. If $a$ is small, then $\overline q$ is comparable to $b$ and all the
logarithmic derivatives $\partial_\tau^i\overline q/\overline q$ are bounded.
Moreover, since $b_\tau=-\lambda b$, every coefficient of the construction is a
smooth function of $b$ and the $\tau$--derivatives of any fixed order of a
coefficient of order $b^m$ are still of order $b^m$.

\subsection{The lens and boundary curves}

We let $\mathcal L_0=-A_O=\partial_{xx}-\frac x2\partial_x+\frac12$, which is the
linearization of the operator $\mathcal S$ at zero, and
\[
\mathcal A_*\eta=\Big(\frac{\eta'}{1+u_*'^2}\Big)'-\frac x2\eta'+\frac\eta2\,,
\]
which is the linearization of $\mathcal S$ at $u_*$, that is, $\mathcal A_*=-A_L$.
We define the profiles $W_1$, $U_L$, $W_2$ and the constants $q_2$, $p_2$ by the
conditions
\begin{equation}\label{eq:profiles}
\begin{gathered}
(\mathcal L_0+\lambda)W_1=0\,,\qquad W_1(l)=1\,,\qquad W_1'(l)=l/2\,,\\
(\mathcal A_*+2\lambda)U_L=0\,,\qquad U_L'(0)=0\,,\qquad
U_L'(l)-2lU_L(l)=-4(2\lambda+1)/\sqrt3\,,\\
(\mathcal L_0+2\lambda)W_2=0\,,\qquad W_2'(l)-(l/2)W_2(l)=-\sqrt3(\lambda+1/2)\,,\\
q_2=W_2(l)-l/(2\sqrt3)\,,\qquad p_2=\big(U_L(l)-q_2-l/\sqrt3\big)/\sqrt3\,,
\end{gathered}
\end{equation}
where $W_1$ and $W_2$ are required to belong to $L^2(\rho\,dx)$ on $(l,+\infty)$.
The first line defines the eigenfunction $W_1$ of Section~\ref{sec:lens}. By
Lemma~\ref{lem:gap}, the number $2\lambda$ lies strictly between the first two
eigenvalues of $A_L$ and strictly between the first two eigenvalues of $A_O$,
hence the operators $A_L-2\lambda$ and $A_O-2\lambda$, with the Robin conditions
of formulas~\eqref{eq:lens-operator} and~\eqref{eq:opening}, are invertible and
the two inhomogeneous boundary value problems in formula~\eqref{eq:profiles} have
unique solutions. The solutions of these ordinary differential equations extend
uniquely to a fixed interval $(l-\epsilon,+\infty)$, and the functions $u_*$ and
$U_L$ extend smoothly to a neighborhood of $l$. We fix these extensions before
choosing $a$, so that all the resulting bounds are independent of $a$. Since
$\overline p<l$ if $a$ is small, by formula~\eqref{eq:reference-pq}, the boundary curve,
which starts at $\overline p$, uses the values of $W_1$ and $W_2$ also in
$(l-\epsilon,l)$, while the lens curve uses $u_*$ and $U_L$ on $[0,\overline p]$, and
their extensions beyond $l$ are used only when the constructions near the $3$--point
need values outside the original interval.

By Lemma~\ref{lem:ou-recessive}, the functions $W_j$ are multiples of
$\Phi_{1+2j\lambda}$ on $(l,+\infty)$, hence, for every integer $m\geqslant0$,
\begin{equation}\label{eq:reference-tail}
|\partial_x^mW_j(x)|\leqslant C_m(1+x)^{1+2j\lambda-m}\qquad\text{for }j=1,2\,,
\end{equation}
and $W_1(x)>0$, $W_1'(x)>0$ for every $x$ sufficiently large, since $W_1$ is a
positive multiple of $\Phi_{1+2\lambda}$. We fix a number $L\geqslant6$ such that
these inequalities hold in $[L,+\infty)$ and such that all the cut--off functions
used below are supported in $[0,L)$.

As a first approximation of the lens and boundary curves we take
\begin{equation}
u^0=u_*+b^2U_L\qquad\text{and}\qquad w^0=bW_1+b^2W_2\,.
\end{equation}
Since $u^0_\tau=-2\lambda b^2U_L$ and $\mathcal S[u^0]=b^2\mathcal A_*U_L+O(b^4)$,
the residual $u^0_\tau-\mathcal S[u^0]$ is of order $b^4$. Similarly, since
$\mathcal S[w]=\mathcal L_0w+\big(a_0(w_x)-1\big)w_{xx}$ and the last term is cubic,
the residual of $w^0$ is of order $b^3$ on every compact set. On the unbounded
part, the function $w^0$ solves exactly the linear equation
$w_\tau=\mathcal L_0w$, which is the only equation that we will use there for the
auxiliary continuation of the boundary curve in Section~\ref{sec:fixedpoint}.

We now check that the conditions at the $3$--point $J$ are satisfied up to errors of
order $b^3$. Differentiating the equation $\mathcal S[u_*]=0$ at $l$, where
$u_*=0$, $u_*'=-\sqrt3$ and $1+u_*'^2=4$, we obtain
\[
u_*'(l)=-\sqrt3\,,\qquad u_*''(l)=-2\sqrt3l\,,\qquad u_*'''(l)=-10\sqrt3l^2\,,
\]
and the functions of formula~\eqref{eq:herring} have the expansions
\[
H_1(m)=-\sqrt3+4m-4\sqrt3m^2+O(m^3)\,,\qquad
H_2(m)=\frac1{\sqrt3}-\frac{4m}{3}+\frac{4m^2}{3\sqrt3}+O(m^3)\,.
\]
At $x=\overline p$, the equation $(\mathcal L_0+\lambda)W_1=0$ gives
$W_1''(l)=l^2/4-1/2-\lambda$, hence
\[
w^0(\overline p)=b+\Big(W_2(l)-\frac{l}{2\sqrt3}\Big)b^2+O(b^3)\,,\qquad
w^0_x(\overline p)=\frac l2b+m_2b^2+O(b^3)\,,
\]
with $m_2=W_2'(l)-(l^2/4-1/2-\lambda)/\sqrt3$. The concurrency condition
$w(\overline p)=\overline q$ thus holds up to $O(b^3)$ by the definition of $q_2$.
In the same way we get
\[
\begin{gathered}
u^0(\overline p)=b+\Big(U_L(l)-\sqrt3p_2-\frac l{\sqrt3}\Big)b^2+O(b^3)\,,\\
u^0_x(\overline p)=-\sqrt3+2lb+\Big(U_L'(l)-2\sqrt3lp_2-\frac{5\sqrt3}{3}l^2\Big)b^2
+O(b^3)\,,
\end{gathered}
\]
and the concurrency condition $u(\overline p)=\overline q$ holds up to $O(b^3)$ by
the definition of $p_2$. In Lemma~\ref{lem:preparation} we will see that the core
curve forces the relation
\begin{equation}\label{eq:m2}
m_2=-\frac{2\lambda+1}{\sqrt3}+\frac l2q_2\,,
\end{equation}
which, by the definition of $q_2$, is equivalent to the boundary condition for
$W_2$ in formula~\eqref{eq:profiles}. Finally, the angle condition
$u_x(\overline p)=H_1(w_x(\overline p))$ holds up to $O(b^3)$ if and only if
$U_L'(l)-2\sqrt3lp_2-\frac{5\sqrt3}{3}l^2=4m_2-\sqrt3l^2$, and, substituting
$\sqrt3p_2=U_L(l)-q_2-l/\sqrt3$ and formula~\eqref{eq:m2}, this is the boundary
condition for $U_L$ in formula~\eqref{eq:profiles}. Hence the concurrency
conditions and the angle condition between the lens and the boundary curve hold at
$J$ up to errors of order $b^3$, while the angle condition involving the core curve
is discussed in Lemma~\ref{lem:preparation} below.

\subsection{The core curve}

On the core curve it is convenient to use the angle between the tangent and its
value at $A$. We let
\[
\mathcal U=\arctan(v_y)-\frac\pi6\,,\qquad\Psi(z)=\tan\Big(\frac\pi6+z\Big)
-\frac1{\sqrt3}\,,\qquad A(z)=\cos^2\Big(\frac\pi6+z\Big)\,,
\]
so that $v_y=1/\sqrt3+\Psi(\mathcal U)$ and $a_0(v_y)=A(\mathcal U)$.
Differentiating with respect to $y$ the equation
$v_\tau=a_0(v_y)v_{yy}-\frac y2v_y+\frac v2$, and using the identity
$\mathcal U_y=a_0(v_y)v_{yy}$, we obtain the equation
\begin{equation}
\mathcal U_\tau=A(\mathcal U)\mathcal U_{yy}-\frac y2\mathcal U_y\,,
\end{equation}
with the boundary conditions
\begin{equation}\label{eq:core-angle-bc}
\mathcal U(0)=0\qquad\text{and}\qquad\mathcal U_y(q)=-G+\Big(\frac q2-q_\tau\Big)
\Psi(\mathcal U(q))\,,\qquad\text{where}\quad
G=-p_\tau+\frac{q_\tau}{\sqrt3}+\frac p2-\frac q{2\sqrt3}\,.
\end{equation}
The second condition follows by differentiating in time the concurrency condition
$v(q,\tau)=p$, which gives $v_\tau(q)=p_\tau-v_y(q)q_\tau$, and by computing
$v_\tau(q)$ with the equation for $v$.

We let $c_0=A(0)=3/4$ and $a_1=A'(0)=-\sqrt3/2$, we denote by $\overline G$ the
quantity $G$ computed with $p=\overline p$ and $q=\overline q$, and we define
\[
\begin{gathered}
\gamma=\frac12-\frac{\overline q_\tau}{\overline q}\,,\qquad s_0=-\overline G\,,
\qquad d_0=\frac{(s_0)_\tau+s_0/2}{6c_0}\,,\qquad
e_0=-\frac{a_1s_0d_0}{2c_0}\,,\\
s_2=\frac43\gamma s_0-3d_0\,,\qquad s_3=\frac{4\gamma s_0^2}{3\sqrt3}-4e_0\,,\qquad
s_c=s_0+\overline q^{\,2}s_2+\overline q^{\,3}s_3\,,\\
d_c=\frac{(s_c)_\tau+s_c/2}{6c_0}\,,\qquad e_c=-\frac{a_1s_cd_c}{2c_0}\,.
\end{gathered}
\]
The reference core curve is then defined by
\begin{equation}\label{eq:core-reference}
\overline{\mathcal U}(y,\tau)=s_cy+d_cy^3+e_cy^4\qquad\text{and}\qquad
\overline v(y,\tau)=\overline p+\frac{y-\overline q}{\sqrt3}
-\int_y^{\overline q}\Psi\big(\overline{\mathcal U}(z,\tau)\big)\,dz\,,
\end{equation}
on a fixed enlargement $[0,C\overline q]$ of the interval $[0,\overline q]$. We
have $\overline v(\overline q)=\overline p$, $\overline v_y(0)=1/\sqrt3$ and
$\overline v_{yy}=\Psi'(\overline{\mathcal U})\overline{\mathcal U}_y\to-2l/3$ as
$b\to0$, since $s_c\to-l/2$. In particular, the axial vertex is
$A=(\overline v(0),0)$, with $\overline v(0)=l-2b/\sqrt3+O(b^2)$.

\begin{lem}\label{lem:preparation}
For every fixed number of derivatives with respect to $\tau$, uniformly on
$[0,C\overline q]$, we have
\begin{gather*}
\overline R_{\mathcal U}=\overline{\mathcal U}_\tau
-A(\overline{\mathcal U})\overline{\mathcal U}_{yy}
+\frac y2\overline{\mathcal U}_y=O(y^3)\,,\\
\partial_y\overline R_{\mathcal U}=O(y^2)\,,\qquad
\partial_{yy}\overline R_{\mathcal U}=O(y)\,,\qquad
\overline{\mathcal U}_{yy}=O(y)\,,\\
\overline B=\overline{\mathcal U}_y(\overline q)+\overline G
-\Big(\frac{\overline q}2-\overline q_\tau\Big)\Psi\big(\overline{\mathcal U}
(\overline q)\big)=O(\overline q^{\,4})\,,
\end{gather*}
and the residual $\overline R_v=\overline v_\tau-\mathcal S[\overline v]$ of the
graph equation satisfies
\begin{equation}\label{eq:graph-core-residual}
\overline R_v=O(\overline q^{\,4})\,,\qquad
\partial_y\overline R_v=O(y^3)\,,\qquad
\partial_{yy}\overline R_v=O(y^2)\,,
\end{equation}
in particular $\|\overline R_v\|_{H^1(0,\overline q)}\leqslant C\overline q^{\,7/2}$.
Moreover, if $m=H_2^{-1}(\overline v_y(\overline q))$, then
$m=\frac l2b+m_2b^2+O(b^3)$, with $m_2$ given by formula~\eqref{eq:m2}.
\end{lem}
\begin{proof}
Since $A(\overline{\mathcal U})=c_0+a_1s_cy+O(y^2)$ and
$\overline{\mathcal U}_{yy}=6d_cy+12e_cy^2$, the coefficients of $y$ and $y^2$ in
$\overline R_{\mathcal U}$ are $(s_c)_\tau+s_c/2-6c_0d_c$ and $-12c_0e_c-6a_1s_cd_c$, which vanish
by the definitions of $d_c$ and $e_c$, while all the other terms are of order $y^3$,
with bounded coefficients. This gives the estimates on $\overline R_{\mathcal U}$
and on $\overline{\mathcal U}_{yy}$. Since
$\Psi(z)=\frac43z+\frac{4}{3\sqrt3}z^2+O(z^3)$ and
$\overline q/2-\overline q_\tau=\gamma\overline q$, we have
\[
\overline B=s_c+\overline G+\overline q^{\,2}\Big(3d_c-\frac43\gamma s_c\Big)
+\overline q^{\,3}\Big(4e_c-\frac{4\gamma s_c^2}{3\sqrt3}\Big)+O(\overline q^{\,4})\,,
\]
and the choice of $s_2$ and $s_3$ cancels the terms of order two and three, since
$s_c+\overline G=\overline q^{\,2}s_2+\overline q^{\,3}s_3$ and the differences
$s_c-s_0$, $d_c-d_0$, $e_c-e_0$ are of order $\overline q^{\,2}$.

For the graph residual, we have $\overline v_y=1/\sqrt3+\Psi(\overline{\mathcal U})$
and $a_0(\overline v_y)\overline v_{yy}=\overline{\mathcal U}_y$, since
$\Psi'=1/A$, hence
$\partial_y\mathcal S[\overline v]=\overline{\mathcal U}_{yy}
-\frac y2\Psi'(\overline{\mathcal U})\overline{\mathcal U}_y$ and
\[
\partial_y\overline R_v=\Psi'(\overline{\mathcal U})\overline R_{\mathcal U}\,.
\]
At the end--point, differentiating in time the identity
$\overline v(\overline q,\tau)=\overline p$ as in the derivation of
formula~\eqref{eq:core-angle-bc}, we get $\overline R_v(\overline q)=-\overline B$.
Integrating the previous identity from $\overline q$ we obtain the estimates in
formula~\eqref{eq:graph-core-residual}, and, squaring and integrating them on
$(0,\overline q)$, we get $\|\overline R_v\|_{L^2(0,\overline q)}\leqslant
C\overline q^{\,9/2}$ and $\|\partial_y\overline R_v\|_{L^2(0,\overline q)}\leqslant
C\overline q^{\,7/2}$. All the coefficients are smooth functions
of $b$ and $\partial_\tau=-\lambda b\partial_b$, hence the same bounds hold for the
$\tau$--derivatives.

Finally, a direct computation from the definition of $\overline G$ gives
$s_c=-l/2+(2\lambda+1)b/\sqrt3+O(b^2)$, hence
\[
\overline{\mathcal U}(\overline q)=s_c\overline q+O(\overline q^{\,3})
=-\frac l2b+\Big(\frac{2\lambda+1}{\sqrt3}-\frac l2q_2\Big)b^2+O(b^3)
\]
and
\[
\overline v_y(\overline q)=\frac1{\sqrt3}+\Psi\big(\overline{\mathcal U}(\overline q)
\big)=\frac1{\sqrt3}-\frac{2l}{3}b+\Big(\frac43\Big(\frac{2\lambda+1}{\sqrt3}
-\frac l2q_2\Big)+\frac{l^2}{3\sqrt3}\Big)b^2+O(b^3)\,.
\]
Comparing with the expansion of $H_2$, we see that $m=H_2^{-1}(\overline v_y(\overline
q))$ satisfies $m=\frac l2b+m_2b^2+O(b^3)$, with $m_2$ given by
formula~\eqref{eq:m2}.
\end{proof}

The first order term in the expansion of $m$ is the origin of the boundary
condition $W_1'(l)=\frac l2W_1(l)$ of the opening operator: since
$\overline v_{yy}\to-2l/3$, the slope $\overline v_y$ of the short core curve
decreases by $\frac{2l}3b+O(b^2)$ between $A$ and $J$, and, as $H_2'(0)=-4/3$, the
angle condition $v_y(q)=H_2(w_x(p))$ forces the slope $w_x(p)=\frac l2b+O(b^2)$ of
the boundary curve at $J$, where its height is $b+O(b^2)$.

\subsection{Exact conditions at the $3$--point}

We now correct the lens and boundary curves near $J$, so that all the conditions at
the $3$--point hold exactly. We fix smooth cut--off functions supported in
intervals of fixed width around $\overline p$, and functions $\varphi_0,\varphi_1,\varphi_2$
supported there such that $\varphi_i^{(j)}(\overline p)=\delta_{ij}$ for
$i,j\in\{0,1,2\}$, bounded in every fixed norm uniformly as $b\to0$. We let
$m=H_2^{-1}(\overline v_y(\overline q))$ and, adding to $u^0$ and $w^0$ suitable
multiples of $\varphi_0$ and $\varphi_1$, we prescribe their values at $\overline p$ to
be $\overline q$ and their slopes to be $H_1(m)$ and $m$, respectively. By the
computations of the previous subsections, the coefficients of these corrections are
of order $b^3$, and the resulting functions satisfy exactly the concurrency
conditions and the angle conditions in formulas~\eqref{eq:exact-boundary}
and~\eqref{eq:herring}.

There is a further condition at the $3$--point which is satisfied by every smooth
solution of the flow. Letting $(\overline f_1,\overline f_2,\overline f_3)=(\overline
u,\overline v,\overline w)$ be the three corrected graphs and
$\omega_j=\big(1+\overline f_j'^{\,2}\big)^{1/2}$ at the $3$--point, we define
\[
\mathcal R_J=-\frac{\overline u_{xx}}{\omega_1^3}+\frac{\overline v_{yy}}{\omega_2^3}
+\frac{\overline w_{xx}}{\omega_3^3}\,,
\]
which is a signed sum of the curvatures of the three curves at $J$. For every
family of concurrent graphs satisfying the angle conditions, we have
\begin{equation}\label{eq:curvature-residual-identity}
\mathcal R_J=\frac{\overline R_u}{\omega_1}-\frac{\overline R_v}{\omega_2}
-\frac{\overline R_w}{\omega_3}\,,
\end{equation}
where $\overline R_f=\overline f_\tau-\mathcal S[\overline f]$ are the residuals of
the three graph equations at $J$. Indeed, let
$Y=(\overline p_\tau-\overline p/2,\overline q_\tau-\overline q/2)$. Differentiating
in time the concurrency condition $\overline u(\overline p)=\overline q$ and using
the definition of $\overline R_u$ we obtain
$\overline u_{xx}/\omega_1^3=\langle Y\,\vert\,\nu_1\rangle-\overline R_u/\omega_1$, where
$\nu_1=(-\overline u_x,1)/\omega_1$, and in the same way
$\overline w_{xx}/\omega_3^3=\langle Y\,\vert\,\nu_3\rangle-\overline R_w/\omega_3$ and
$\overline v_{yy}/\omega_2^3=\langle Y\,\vert\,\nu_2\rangle-\overline R_v/\omega_2$, where
$\nu_3=(-\overline w_x,1)/\omega_3$ and $\nu_2=(1,-\overline v_y)/\omega_2$. The
vectors $\nu_3$, $-\nu_1$ and $\nu_2$ are obtained by rotating by a right angle the
outward unit tangent vectors of the boundary, lens and core curves at $J$, hence their
sum vanishes by the angle conditions, and formula~\eqref{eq:curvature-residual-identity}
follows.

By formula~\eqref{eq:curvature-residual-identity} and Lemma~\ref{lem:preparation},
we have $\mathcal R_J=O(b^3)$. Adding to $\overline u$ the function
$\omega_1^3\mathcal R_J\varphi_2$, which changes neither the value nor the slope of
the lens curve at $J$, we obtain $\mathcal R_J=0$. All these corrections, together
with their time derivatives and their spatial derivatives of any fixed order, are
of order $b^3$.

From now on, the \emph{reference network} is the symmetric network defined by the
corrected graphs $\overline u$, $\overline v$, $\overline w$ and by the segment from
the origin to $A$. It satisfies exactly the conditions in
formulas~\eqref{eq:exact-boundary} and~\eqref{eq:herring} and the condition
$\mathcal R_J=0$, its residuals on the lens and boundary curves are of order $b^3$ on
every fixed compact set, the residual of its core curve satisfies the estimates in
formula~\eqref{eq:graph-core-residual}, and for $x\geqslant L$ its boundary curve is
exactly $bW_1+b^2W_2$, which solves the linear equation $w_\tau=\mathcal L_0w$.

\section{The global construction}\label{sec:fixedpoint}

\subsection{The four inputs}\label{sec:construction-inputs}

We split the outer component of the correction at $L$. We write $X_-$ for its inner
part and $X_+$ for its continuation on the auxiliary ray $[L,+\infty)$, where
$(\partial_\tau+A_O)X_+=0$ with $A_O=-\partial_{xx}+(x/2)\partial_x-1/2$
and Gaussian weight $\rho=e^{-x^2/4}$. The physical curve runs from $L$ to
$R(\tau)=R_0e^{\tau/2}$ and uses the same height at $L$
(Figure~\ref{fig:virtual-and-physical-tail}). With $\nu$ as in formula~\eqref{eq:weights},
we write $h\in H^s_\nu$ if $e^{\nu\tau}h\in H^s(0,+\infty)$.

As $\overline q$ tends to zero, the auxiliary operator $A_\tau=A_{\overline q(\tau)}$
has just two eigenvalues below $\nu$, near $-1$ and $\lambda$, with a uniform
gap about $\nu$ (Proposition~\ref{prop:aux-spectrum}). We write
$\iota_0c=c_1\phi_1+c_2\phi_2$ in an orthonormal basis of this low spectral space
at $\tau=0$. A trial $(X,c)$ in the Banach space $\mathfrak E_{\mathrm{OU}}$ of
Definition~\ref{def:phase} satisfies the axial conditions, has a common trace
$\zeta=X_-(L,\cdot)=X_+(L,\cdot)$, and starts on the ray at $X_+(\cdot,0)=\iota_0c$.
Its two slopes at $L$ agree initially. The norm
$\|(X,c)\|_{\mathfrak E}=\|X\|_{\E^\sharp_\nu}+|c|$ controls $\zeta$ in $H^{5/4}_\nu$.

Theorem~\ref{thm:inverse} gives
$\G^\sharp:\D^\sharp_{\nu,\mathrm{adm}}\to\mathfrak E_{\mathrm{OU}}$
with norm at most $C_G$ for all sufficiently small $a$. It solves
$\mathcal L_{\mathrm{lin}}X=F$, $B_DX=g_D$ and $B_1X=g_N$, and selects the
initial state $X(0)=\ell_{01}(0)+\iota_0c$, where the boundary lift vanishes
on the ray. Admissible data have zero forcing on the ray, zero value jump at $L$
and a derivative jump that vanishes initially. The data norm~\eqref{eq:strong-data-norm}
includes $B_DF-\partial_\tau g_D$ and the forcing traces on the long curves,
including $F(L^-,\cdot)$.

Given a trial in the ball of radius $r$ with $r/a$ small,
Proposition~\ref{prop:inner-map} returns the residual forcing on the physical
inner curves and the data at the $3$--point. Before adding the jump data at $L$,
\[
\|\mathcal F_{\mathrm{in}}(0)\|_{\D^\sharp_\nu}\leqslant C_La^3\,,\qquad
\operatorname{Lip}(\mathcal F_{\mathrm{in}})
\leqslant C_L(r/a+r/\sqrt a+r+a^{5/2}+a^2)\,.
\]
The relative displacement $|q-\overline q|/\overline q$ of the height of the $3$--point is
at most $Cr/a$ by inequality~\eqref{eq:position-bounds}.

Theorem~\ref{thm:outer} takes $\mathfrak d=(\zeta,c)$ with $\zeta(0)=(\iota_0c)(L)$
and $N(\mathfrak d)=\|\zeta\|_{H^{5/4}_\nu}+|c|\leqslant r_{\mathrm{out}}$,
where $r_{\mathrm{out}}$ is a fixed multiple of $a^3$. For $R_0\geqslant2L+4$
and $\delta=C_L(aR_0^{2\lambda}+r_{\mathrm{out}}R_0^{2\nu})$ small, it gives
the angle $Z$ of the physical curve with height $g=w_*(L,\cdot)+\zeta$ at $L$,
where $w_*=bW_1+b^2W_2$. Let $V$ solve the auxiliary equation with data
$(\zeta,\iota_0c)$. Uniqueness in the Gaussian space gives $V=X_+$ for the trial.
The defect $j(\mathfrak d)=\tan Z(L,\cdot)-\partial_x(w_*+V)(L,\cdot)$
vanishes at $\tau=0$. With $\varepsilon(R_0)=C_L(1+R_0)^Me^{-R_0^2/64}$,
\[
\begin{aligned}
\|j(0)\|_{H^{3/4}_\nu}&\leqslant C_L(a^3+\varepsilon(R_0)a)\,,\\
\|j(\mathfrak d_1)-j(\mathfrak d_2)\|_{H^{3/4}_\nu}
&\leqslant C_L(\delta^2+\varepsilon(R_0))N(\mathfrak d_1-\mathfrak d_2)\,.
\end{aligned}
\]
The bound at zero input is independent of $r_{\mathrm{out}}$.

\MultiplicityTailDecompositionFigure

\Needspace{7\baselineskip}
\subsection{Matching the slopes and closing the contraction}

For a trial $(X,c)$ we set $\mathfrak d=(X(L,\cdot),c)$.
To the inner data $\mathcal F_{\mathrm{in}}(X,c)$ we append zero forcing on the
auxiliary ray, zero value jump at $L$, and derivative jump $-j(\mathfrak d)$
at $L$. We call the assembled datum $\mathcal F(X,c)$. The compatibility
$\zeta(0)=(\iota_0c)(L)$ holds for the trial, and $j(\mathfrak d)(0)=0$ by
Theorem~\ref{thm:outer}, so the datum is admissible for the linear inverse.
We write $(Y,c')=\mathcal T(X,c)=\G^\sharp\mathcal F(X,c)$. The output
belongs to $\mathfrak E_{\mathrm{OU}}$ and satisfies
\begin{equation}\label{eq:fixedpoint-jump}
Y_{+,x}(L,\tau)-Y_{-,x}(L,\tau)=-j(\mathfrak d)(\tau)\,.
\end{equation}
At a fixed point $Y=X$ and $c'=c$. Since the auxiliary slope of $X$ is
$\partial_x(w_*+X_+)(L,\tau)$, formula~\eqref{eq:fixedpoint-jump} gives
\[
\partial_x(w_*+X_-)(L,\tau)
=\partial_x(w_*+X_+)(L,\tau)+j(\mathfrak d)(\tau)=\tan Z(L,\tau)\,.
\]
The inner graph and the physical outer graph therefore have the same slope
as well as the same height $g(\tau)$ at $L$ (Figure~\ref{fig:slope}).
Formula~\eqref{eq:out-reconstruction}
recovers the latter graph from its angle.

\Needspace{7\baselineskip}
\begin{Teorema}\label{thm:fixedpoint}
There exist constants $a_*>0$ and $C_R,C_*,C_L^0>0$ such that, for every
$a\in(0,a_*)$, with the choices
\begin{equation}
R_0^2=C_R\log(1/a)+C_L^0\qquad\text{and}\qquad r_a=2C_*a^3\,,
\end{equation}
the map $\mathcal T$ is a contraction of the closed ball of radius $r_a$ of
$\mathfrak E_{\mathrm{OU}}$ into itself, with Lipschitz constant at most $1/2$. Its unique
fixed point $(X,c)$ in this ball satisfies
\begin{equation}\label{eq:fixedpoint-bound}
\|(X,c)\|_{\mathfrak E}\leqslant2C_*a^3\qquad\text{and}\qquad
\sup_{\tau\geqslant0}\frac{|q(\tau)-\overline q(\tau)|}{\overline q(\tau)}\leqslant Ca^2\,,
\end{equation}
and it defines a solution of the graph equations on the inner curves, of the
conditions at the $3$--points and of the equation of the boundary curves, for every
$\tau\geqslant0$.
\end{Teorema}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[mt base]
\node[mt box,text width=5.1cm,minimum height=1.3cm] (state) at (3.4,2.1)
  {\textbf{Trial inner correction \((X,c)\)}\\
   Height trace \(\zeta=X(L,\cdot)\)\\ and two initial coefficients \(c\)};
\node[mt box,text width=5.1cm,minimum height=1.3cm] (common) at (10.85,2.1)
  {\textbf{Common height at \(L\)}\\
   \(g=w_*(L,\cdot)+\zeta\), \quad \(\zeta(0)=(\iota_0c)(L)\)};
\draw[mt arrow] (state)--(common);
\node[mt box,text width=5.1cm,minimum height=1.6cm] (virt) at (3.4,.15)
  {\textbf{Auxiliary continuation on \([L,+\infty)\)}\\
   Linear equation for the\\ trial correction \(V=X_+\)\\
   \(z^\infty=\partial_x(w_*+V)\)};
\node[mt leaf,text width=5.1cm,minimum height=1.6cm] (phys) at (10.85,.15)
  {\textbf{Physical curve on \([L,R(\tau)]\)}\\
   Nonlinear equation for the angle \(Z\)\\
   Physical slope \(=\tan Z\)};
\draw[mt line] (common.south)--++(0,-.17) coordinate (div);
\draw[mt arrow] (div)-|(virt.north);
\draw[mt arrow] (div)--(phys.north);
\node[mt alt,text width=8.0cm] (jump) at (7.12,-1.45)
  {\textbf{The outer solver returns one slope defect}\\
   \(j(\mathfrak d)=\tan Z(L)-z^\infty(L),\quad j(\mathfrak d)(0)=0\)};
\draw[mt arrow] (virt.south)--++(0,-.2)-|(jump.north west |- jump.north);
\draw[mt arrow] (phys.south)--++(0,-.2)-|(jump.north east |- jump.north);
\node[mt label] (eq) at (7.12,-2.75)
  {\(\displaystyle Y_{+,x}(L)-Y_{-,x}(L)=-j(\mathfrak d)
    \quad\xrightarrow{\;Y=X\;}\quad (w_*+X_-)_x(L)=\tan Z(L).\)};
\draw[mt arrow] (jump)--(eq);
\end{tikzpicture}
\caption{The two outer problems use the same height trace and compatible initial data.
Theorem~\ref{thm:inverse} imposes their slope difference, with the sign
in formula~\eqref{eq:fixedpoint-jump}, on the next correction. At the fixed point of
Theorem~\ref{thm:fixedpoint} the inner and physical slopes agree.}\label{fig:slope}
\end{figure}

\begin{proof}
Let $C_G$ be the uniform inverse bound of Theorem~\ref{thm:inverse} and let $C_0$ be a
constant which bounds the sum of the constants in the first inequality of
formula~\eqref{eq:inner-map-bounds} and the first inequality of
formula~\eqref{eq:out-return}; the latter concerns the outer problem with zero data,
and by the statement of Theorem~\ref{thm:outer} its constant depends neither on $C_*$
nor on the radius of the ball. Hence $C_G$ and $C_0$ are fixed first, and we fix
$C_*=2C_GC_0$ and $C_L^0$ such that $R_0\geqslant2L+4$.
If $C_{\mathrm{tr}}$ is the norm of the map
$(X,c)\mapsto(X(L,\cdot),c)$, the data of the outer problem associated with the
elements of the ball have norm at most $2C_{\mathrm{tr}}C_*a^3$, and we apply
Theorem~\ref{thm:outer} with the constant $2C_{\mathrm{tr}}C_*$ in place of $C_*$,
which does not change the constants of the estimates for zero data; the remaining
constants of Section~\ref{sec:outer}, which depend on $2C_{\mathrm{tr}}C_*$, are fixed only
now, and $C_R$ and $a_*$ are chosen below. Possibly
decreasing $a_*$, we also have $r_a\leqslant a$. Applying the four inputs gives
\begin{equation}
\begin{gathered}
\|\mathcal T(0,0)\|_{\mathfrak E}\leqslant C_GC_0\big(a^3+\varepsilon(R_0)a\big)\,,\\
\operatorname{Lip}(\mathcal T)\leqslant C_L\Big(\frac{r_a}a+\frac{r_a}{\sqrt a}+r_a
+a^{5/2}+a^2+\delta^2+\varepsilon(R_0)\Big)\,,
\end{gathered}
\end{equation}
where $\varepsilon(R_0)=C_L(1+R_0)^Me^{-R_0^2/64}$ and
$\delta=C_L(aR_0^{2\lambda}+C_{\mathrm{tr}}r_aR_0^{2\nu})$. We choose $C_R>128$. Since the
powers of $\log(1/a)$ grow slower than every negative power of $a$, we have
$\varepsilon(R_0)\leqslant a^2$ for every $a$ sufficiently small, hence
$\|\mathcal T(0,0)\|_{\mathfrak E}\leqslant2C_GC_0a^3=C_*a^3$. Moreover,
\[
\delta^2\leqslant C_La^2\big(\log(1/a)\big)^{2\lambda}+o(a^2)\to0\,,
\]
and the terms $r_a/a$, $r_a/\sqrt a$ and $r_a$ also tend to zero.
The constants are uniform in $R_0$ and in the length of the time interval.
We can therefore choose $a_*>0$ so that for $0<a<a_*$ the Lipschitz constant is
at most $1/2$, the position map of Section~\ref{sec:nonlinear} is a
diffeomorphism, and the smallness hypotheses of the four inputs hold.
Then, for every $(X,c)$ in the ball we have
\[
\|\mathcal T(X,c)\|_{\mathfrak E}\leqslant C_*a^3+\frac12r_a=r_a\,,
\]
and, since the ball is a complete metric space and the conditions of
Definition~\ref{def:phase} are preserved, the contraction principle gives the
fixed point. The first estimate in formula~\eqref{eq:fixedpoint-bound} is the bound
on the radius, and the second one follows from inequality~\eqref{eq:position-bounds},
since $\overline q$ is comparable to $ae^{-\lambda\tau}$ and the norm of $H^{5/4}$
controls the supremum. The equations defining $\mathcal F$ are the graph equations
and the conditions at the $3$--point, with the linear terms of
$\mathcal L_{\mathrm{lin}}$ subtracted, hence the fixed point satisfies them. On every
bounded time interval the maps $T_j$ of Section~\ref{sec:nonlinear} have
time derivatives in $L^4$ and spatial derivatives bounded away from zero, hence the
chain rule in Sobolev spaces allows us to pass from equation~\eqref{eq:nonlinear-exact}
back to the graph equations. Finally, the boundary curves are the solutions constructed in
Section~\ref{sec:outer}.
\end{proof}

We remark that the initial value of the correction is
$X(0)=\ell_{01}(0)+\iota_0c$, by formula~\eqref{eq:linear-affine-selection}, where the
lift $\ell_{01}$ is determined by the boundary data at the $3$--point, and that the
height of the fixed end--points is given by formula~\eqref{eq:out-fixed-endpoint}. Hence
the construction determines both the initial network and its fixed end--points, and the
uniqueness holds in the ball of $\mathfrak E_{\mathrm{OU}}$ considered in the theorem.

\section{The auxiliary operator and uniform spectral estimates}
\label{sec:actualfamily}

In this section we study the linearization of the flow along the reference
network. We write it, in a suitable Hilbert space with a time--dependent weight,
as a self--adjoint operator plus a small perturbation, and we show that the
spectrum of this self--adjoint operator below the threshold $\nu$ consists of two
eigenvalues, uniformly as the core curves collapse. The coefficients of this
operator coincide with those of the Ornstein--Uhlenbeck operator $A_O$ beyond the
fixed abscissa $L$.

\subsection{The reference geometry at the $3$--point}

We use $q=\overline q=b+q_2b^2$ as a parameter: possibly decreasing the upper bound
for $a$, the map $b\mapsto q$ has a smooth inverse near zero, hence
\[
p=\overline p=l-b/\sqrt3+p_2b^2\,,\qquad b_\tau=-\lambda b\qquad\text{and}\qquad
q_\tau=q\upsilon(q)
\]
are smooth functions of $q$, with $\upsilon(0)=-\lambda$. In this section the
spatial derivatives of the graph functions are always taken with respect to their
original variables $x$ or $y$. At the $3$--point we let
\begin{gather*}
s=\overline u_x(p)\,,\qquad t=\overline v_y(q)\,,\qquad m=\overline w_x(p)\,,\\
\omega_1=(1+s^2)^{1/2}\,,\qquad\omega_2=(1+t^2)^{1/2}\,,\qquad
\omega_3=(1+m^2)^{1/2}\,,
\end{gather*}
and, by the construction of Section~\ref{sec:reference}, as $q\to0$ we have
\begin{equation}\label{eq:aux-endpoint-limits}
(s,t,m)\to(-\sqrt3,1/\sqrt3,0)\qquad\text{and}\qquad
\big(\overline u_{xx}(p),\overline v_{yy}(q),\overline w_{xx}(p)\big)\to
(-2\sqrt3l,-2l/3,0)\,.
\end{equation}
We remark that the curvature of the core curve has a nonzero limit, which will
contribute to the limit of the form at the $3$--point.

The reference core curve is given by formula~\eqref{eq:core-reference}, where the
coefficients $s_c$, $d_c$ and $e_c$ are smooth functions of $q$, with
$s_c(0)=-l/2$ and with $\tau$--derivatives of order $q$. Hence
\[
\overline v_y=1/\sqrt3+O(q)\,,\qquad\overline v_{yy}=-2l/3+O(q)\qquad\text{and}\qquad
\partial_y^k\overline v=O(1)\quad\text{for every fixed }k\geqslant1\,,
\]
on $[0,q]$. Differentiating in time the definition of $\overline v$ at a fixed $y$,
we get
\[
\overline v_\tau=p_\tau-\frac{q_\tau}{\sqrt3}-q_\tau\Psi\big(\overline{\mathcal U}(q)
\big)-\int_y^q\Psi'\big(\overline{\mathcal U}(z)\big)\overline{\mathcal U}_\tau(z)\,dz\,,
\]
hence $\overline v_\tau=O(q)$ and $\partial_y\overline v_\tau=O(q^2)$. Since
$\mathcal S[\overline v]=\overline v_\tau-\overline R_v$, the estimates in
formula~\eqref{eq:graph-core-residual} give
\begin{equation}\label{eq:aux-small-drift}
\|\mathcal S[\overline v]\|_{C^1([0,q])}\leqslant Cq\,,
\end{equation}
and the same bound holds on every fixed compact part of the lens and boundary curves.
All these estimates hold also for any fixed number of $\tau$--derivatives.

For a graph of a function $f$ of a variable $r$, we let
\[
M_f(r)=\frac{e^{-(r^2+f(r)^2)/4}}{\sqrt{1+f'(r)^2}}\qquad\text{and}\qquad
\mathsf p_f(r)=\frac{M_f(r)}{1+f'(r)^2}\,.
\]
A direct computation shows that, for every smooth function $f$,
\begin{equation}\label{eq:aux-divergence}
D\mathcal S[f]\eta=M_f^{-1}(\mathsf p_f\eta')'+\frac\eta2
+\frac{f'\mathcal S[f]}{1+f'^2}\,\eta'\,.
\end{equation}
Indeed, the coefficient of $\eta'$ in the divergence term is
$-3f'f''/(1+f'^2)^2-(r+ff')/(2(1+f'^2))$, while in $D\mathcal S[f]\eta$ it is
$-2f'f''/(1+f'^2)^2-r/2$, and their difference is the last coefficient in
formula~\eqref{eq:aux-divergence}. Hence the linearization of $\mathcal S$ is
symmetric in $L^2(M_f\,dr)$, up to a first order term which vanishes when $f$ is a
shrinker and which, along the reference network, has a coefficient of order $q$ in
$C^1$, by inequality~\eqref{eq:aux-small-drift}.

\subsection{Variations of the $3$--point and the end--point form}

We consider variations $\eta_1,\eta_2,\eta_3$ of the three graph functions
$\overline u,\overline v,\overline w$ which displace the $3$--point by a vector
$(\alpha,\beta)$ and rotate the three curves at the $3$--point by a common angle
$\vartheta$, hence preserve, at first order, the concurrency and the angle
conditions. Differentiating the concurrency conditions, for instance
$(\overline u+\varepsilon\eta_1)(p+\varepsilon\alpha)=q+\varepsilon\beta$, and the
slopes of the curves at the displaced $3$--point, we obtain
\begin{equation}\label{eq:aux-variations}
\begin{gathered}
\eta_1=\beta-s\alpha\,,\qquad\eta_2=\alpha-t\beta\,,\qquad\eta_3=\beta-m\alpha\,,\\
\eta_1'=\omega_1^2\vartheta-\overline u_{xx}\alpha\,,\qquad
\eta_2'=-\omega_2^2\vartheta-\overline v_{yy}\beta\,,\qquad
\eta_3'=\omega_3^2\vartheta-\overline w_{xx}\alpha\,,
\end{gathered}
\end{equation}
at the $3$--point, where the sign in the second line is due to the fact that a
rotation of the core curve by the angle $\vartheta$ decreases its slope with respect
to the vertical axis. Since the vectors $(-s,1)/\omega_1$, $(1,-t)/\omega_2$ and
$(-m,1)/\omega_3$ are the rotations by a right angle of the outward unit tangent
vectors of the three curves at $J$, up to the signs, the angle conditions give
\begin{equation}\label{eq:aux-normals}
\frac{(-s,1)}{\omega_1}-\frac{(1,-t)}{\omega_2}-\frac{(-m,1)}{\omega_3}=0\,,
\qquad\text{hence}\qquad
\frac{\eta_1}{\omega_1}-\frac{\eta_2}{\omega_2}-\frac{\eta_3}{\omega_3}=0\,,
\end{equation}
which is the linearized concurrency condition: the variations of the three graphs
at the $3$--point are not independent, since they are determined by the two
components of the displacement.

Let $\rho_J=e^{-(p^2+q^2)/4}$ and let $\mathsf p_j^\partial=\rho_J/\omega_j^3$ be the
values at the $3$--point of the functions $\mathsf p_{\overline f_j}$, where
$(\overline f_1,\overline f_2,\overline f_3)=(\overline u,\overline v,\overline w)$,
the core stiffness being evaluated at $y=q$. If $\xi_1,\xi_2,\xi_3$ is a second
variation, with displacement $(A,B)$, the integration by parts of the integrals
$\int\mathsf p_{\overline f_j}\eta_j'\xi_j'$ on the three curves produces at the
$3$--point the boundary terms
$\mathsf p_1^\partial\eta_1'\xi_1+\mathsf p_2^\partial\eta_2'\xi_2
-\mathsf p_3^\partial\eta_3'\xi_3$. Substituting the expressions in
formula~\eqref{eq:aux-variations}, the terms containing $\vartheta$ cancel, by the
second identity in formula~\eqref{eq:aux-normals} for the variation $\xi$, and we
obtain the \emph{end--point form}
\begin{equation}
\begin{split}
\mathcal Q_q\big((\alpha,\beta),(A,B)\big)={}&
\big(\mathsf p_1^\partial\overline u_{xx}s-\mathsf p_3^\partial\overline w_{xx}m\big)
\alpha\overline A+\big(\mathsf p_3^\partial\overline w_{xx}
-\mathsf p_1^\partial\overline u_{xx}\big)\alpha\overline B\\
&-\mathsf p_2^\partial\overline v_{yy}\beta\overline A
+\mathsf p_2^\partial\overline v_{yy}t\,\beta\overline B\,,
\end{split}
\end{equation}
where we allow complex variations and the bar denotes the complex conjugate. The
two off--diagonal coefficients of $\mathcal Q_q$ coincide if and only if
$-\overline u_{xx}/\omega_1^3+\overline v_{yy}/\omega_2^3+\overline w_{xx}/\omega_3^3=0$,
that is, if and only if $\mathcal R_J=0$. Hence the form $\mathcal Q_q$ is Hermitian,
by the last correction in Section~\ref{sec:reference}. By the limits in
formula~\eqref{eq:aux-endpoint-limits}, a direct computation gives
\begin{equation}\label{eq:aux-Q-limit}
\mathcal Q_0=\frac{l\rho_l}{4}\eta_1\overline{\xi_1}-\frac{l\rho_l}{2}
\eta_3\overline{\xi_3}\,,\qquad\text{where}\quad\rho_l=e^{-l^2/4}\,,
\end{equation}
and $\eta_1=\beta+\sqrt3\alpha$, $\eta_3=\beta$, $\xi_1=B+\sqrt3A$, $\xi_3=B$ are the
limit values of the variations at the $3$--point. Hence $-\mathcal Q_0$ is the sum of
the boundary terms of the quadratic forms of the lens operator and of the opening
operator, which correspond to the boundary conditions $\eta'(l)=2l\eta(l)$ and
$f'(l)=\frac l2f(l)$ (see formula~\eqref{eq:aux-limit-form} below).

\subsection{Fixed coordinates}

We fix smooth cut--off functions $\rchi,\rchi_0,\theta$ on $[l,+\infty)$, equal to one
in a common neighborhood of $l$, vanishing on $[L,+\infty)$ and such that
$\theta=1$ on the supports of $\rchi$ and $\rchi_0$, and we enlarge $L$, if necessary,
so that their transition regions are contained in $[l,L)$. We describe the three
curves on the fixed intervals $I_1=(0,l)$, $I_2=(0,1)$ and $I_3=(l,+\infty)$, by
means of the maps
\[
T_1(x)=px/l\,,\qquad T_2(Y)=qY\,,\qquad T_3(x)=x+(p-l)\rchi(x)\,,
\]
whose derivatives $h_j=T_j'$ satisfy $h_j>1/2$ for $j=1,3$, if $q$ is small. The
weights and the stiffnesses of the lens and boundary curves in these coordinates are
$m_j^{\,g}=h_jM_{\overline f_j}(T_j)$ and
$p_j^{\,g}=h_j^{-1}\mathsf p_{\overline f_j}(T_j)$, and we let
\[
\widehat m_1=m_1^{\,g}\,,\qquad\widehat p_1=p_1^{\,g}\,,\qquad
\widehat m_3=\theta m_3^{\,g}+(1-\theta)\rho\,,\qquad
\widehat p_3=\theta p_3^{\,g}+(1-\theta)\rho\,,
\]
so that the coefficients of the boundary curve coincide with $\rho$ for $x\geqslant L$,
and only the values of the reference boundary curve on a fixed compact set are used.
On the physical outer interval where $\theta\ne1$ we have $T_3(x)=x$ and
$\overline w,\overline w_x=O(b)$, hence $M_{\overline w}-\rho$ and
$\mathsf p_{\overline w}-\rho$, together with their derivatives of any fixed order,
are of order $b^2$ there.

We then normalize the variations at the $3$--point by the amplitude factors
\[
\sigma_1=\omega_1/2\,,\qquad\sigma_2=\sqrt3\omega_2/2\,,\qquad
\sigma_3(x)=1+\rchi_0(x)(\omega_3-1)\,,
\]
which are positive for small $q$ and tend to one as $q\to0$, and $\sigma_3'$ vanishes
at $x=l$. The unknown is a triple $X=(X_1,U,X_3)$ of functions on $I_1$, $I_2$ and
$I_3$, and the corresponding variations of the three graphs are
\[
\eta_1=\sigma_1X_1\circ T_1^{-1}\,,\qquad\eta_2=\sigma_2U\circ T_2^{-1}\,,\qquad
\eta_3=\sigma_3X_3\circ T_3^{-1}\,.
\]
We call $X_1$ and $X_3$ the long components of $X$, and the lens and boundary curves the
long curves, as opposed to the core curve, whose length tends to zero. Since
$\sigma_1/\omega_1=1/2$, $\sigma_2/\omega_2=\sqrt3/2$ and
$\sigma_3(l)/\omega_3=1$, the linearized concurrency condition in
formula~\eqref{eq:aux-normals} becomes the fixed linear condition
\begin{equation}\label{eq:aux-BD}
B_DX=X_1(l)-\sqrt3U(1)-2X_3(l)=0\,,
\end{equation}
which does not depend on $q$, and the displacement of the $3$--point is recovered
from the values of the long components at $l$ by
\begin{equation}\label{eq:aux-alpha-beta}
\alpha_X=\frac{\sigma_1X_1(l)-\sigma_3(l)X_3(l)}{m-s}\qquad\text{and}\qquad
\beta_X=\frac{m\sigma_1X_1(l)-s\sigma_3(l)X_3(l)}{m-s}\,,
\end{equation}
where the denominator tends to $\sqrt3$.

On the core curve we let
\[
\mu_q(Y)=\sigma_2^2M_{\overline v}(qY)\qquad\text{and}\qquad
\pi_q(Y)=\sigma_2^2\mathsf p_{\overline v}(qY)\,,
\]
which converge, as $q\to0$, to the constants
\begin{equation}
M_C=\frac{\sqrt3}{2}\rho_l\qquad\text{and}\qquad\mathsf p_C=\frac{3\sqrt3}{8}\rho_l\,.
\end{equation}
The weighted $L^2$ scalar product is
\begin{equation}\label{eq:aux-mass}
m_q(X,Z)=\sum_{j=1,3}\int_{I_j}\widehat m_j\sigma_j^2X_j\overline{Z_j}
+q\int_0^1\mu_qU\overline V\,,
\end{equation}
where $Z=(Z_1,V,Z_3)$, and we denote by $H_q$ the corresponding Hilbert space. We
let $V$ be the space of the triples $X$ such that $X_1\in H^1(I_1)$,
$X_3\in H^1(I_3,\rho\,dx)$ and $U\in H^1(0,1)$, satisfying
condition~\eqref{eq:aux-BD}, which is a fixed space, endowed with the norm
\begin{equation}\label{eq:aux-Vnorm}
\|X\|_{V_q}^2=\int_0^lM_L\big(|X_1|^2+|X_1'|^2\big)+\int_l^{+\infty}\rho
\big(|X_3|^2+|X_3'|^2\big)+q\int_0^1|U|^2+q^{-1}\int_0^1|U_Y|^2\,,
\end{equation}
where $M_L=M_*=e^{-(x^2+u_*^2)/4}/\sqrt{1+u_*'^2}$. This norm is uniformly
equivalent to the weighted $H^1$ norm of the physical variations. Finally, the
\emph{auxiliary form} is
\begin{equation}\label{eq:aux-form}
\begin{split}
\mathfrak a_q(X,Z)={}&\sum_{j=1,3}\int_{I_j}\widehat p_j(\sigma_jX_j)'
\overline{(\sigma_jZ_j)'}-\frac12\sum_{j=1,3}\int_{I_j}\widehat m_j\sigma_j^2X_j
\overline{Z_j}\\
&+q^{-1}\int_0^1\pi_qU_Y\overline{V_Y}-\frac q2\int_0^1\mu_qU\overline V
-\mathcal Q_q\big((\alpha_X,\beta_X),(\alpha_Z,\beta_Z)\big)\,,
\end{split}
\end{equation}
which is Hermitian, since the form $\mathcal Q_q$ is Hermitian. By
formula~\eqref{eq:aux-divergence}, the linearized operator differs from the
operator associated with $\mathfrak a_q$, which we introduce in the next
subsection, by first order terms with coefficients of order $q$ and by the terms
due to the motion of the coordinates, which are estimated in
Lemma~\ref{lem:linear-perturbations}, and, on the boundary curve, by terms of order
$b^2$ supported in the closure of $\{x<L\,\,\vert\,\,\theta(x)\ne1\}$, which we keep
in the nonlinear problem.

\begin{lem}\label{lem:aux-coefficients}
The coefficients of the lens and boundary curves in formulas~\eqref{eq:aux-mass}
and~\eqref{eq:aux-form}, together with their first derivatives with respect to
$q$, are smooth up to $q=0$, and they differ by $O(q)$, in every fixed $C^k$ norm,
from the coefficients of the lens operator and of the Gaussian ray, the
differences on the boundary curve being supported in $[l,L)$. On the core curve we have
\[
\mu_q=M_C+O(q)\qquad\text{and}\qquad\pi_q=\mathsf p_C+O(q)
\]
in every fixed $C^k([0,1])$ norm, the derivatives of $\mu_q$ and $\pi_q$ with
respect to $q$ are bounded, and $\mu_q$, $\pi_q$ are bounded from below by a
positive constant. Moreover, for every fixed $k\geqslant1$ the derivatives
$\partial_Y^k\mu_q$ and $\partial_Y^k\pi_q$ are $O(q^k)$ on $[0,1]$, that is, the
derivatives of the core coefficients of every fixed order with respect to the
original variable $y=qY$ are bounded uniformly in $q$, and so are their
$\tau$--derivatives. The coefficients of the end--point form differ by $O(q)$ from
those of formula~\eqref{eq:aux-Q-limit}. Finally, the $\tau$--derivatives of all
these $O(q)$ remainders are of order $q$.
\end{lem}
\begin{proof}
All the coefficients are obtained from the reference network, from the function
$p(q)$ and from the fixed cut--off functions, by composition, products and
divisions by quantities bounded away from zero. On the core curve we have
$\overline v(qY)=l+O(q)$, $\overline v_y(qY)=1/\sqrt3+O(q)$ and
$\partial_Y^k[g(qY)]=q^k(\partial_y^kg)(qY)$, hence the estimates on the
derivatives of $\overline v$ proved above give the claims on $\mu_q$ and $\pi_q$.
More precisely, by formula~\eqref{eq:core-reference}, whose coefficients are smooth
functions of $q$, the function $\overline v$ is a smooth function of $(y,q)$, hence
$\mu_q(Y)$ and $\pi_q(Y)$ are smooth functions of $(qY,q)$, and
$q^{-k}\partial_Y^k\mu_q=\sigma_2^2(\partial_y^kM_{\overline v})(qY)$ and
$q^{-k}\partial_Y^k\pi_q=\sigma_2^2(\partial_y^k\mathsf p_{\overline v})(qY)$ are bounded,
together with their $\tau$--derivatives, since $q_\tau=q\upsilon(q)$. On
the lens and boundary curves all the changes of coordinates and the amplitude factors
are the identity up to $O(q)$, and beyond $L$ the coefficients coincide with $\rho$.
Finally, the relation $q_\tau=q\upsilon(q)$ transforms bounded derivatives with
respect to $q$ into $\tau$--derivatives of order $q$.
\end{proof}

\subsection{The auxiliary operator}

We let $A_q$ be the self--adjoint operator in $H_q$ associated with the form
$\mathfrak a_q$ on $V$. Integrating by parts, it acts as
\begin{equation}\label{eq:aux-expression}
\begin{gathered}
(A_qX)_j=\sigma_j^{-1}\Big[-\widehat m_j^{-1}\big(\widehat p_j(\sigma_jX_j)'\big)'
-\frac12\sigma_jX_j\Big]\quad\text{for }j=1,3\,,\\
(A_qX)_2=-\frac{1}{q^2\mu_q}(\pi_qU_Y)_Y-\frac12U\,,
\end{gathered}
\end{equation}
and for $x\geqslant L$ it coincides with the operator
$A_O=-\partial_{xx}+\frac x2\partial_x-\frac12$. Its domain consists of the
elements $X$ of $V$ such that the expressions in formula~\eqref{eq:aux-expression}
belong to $H_q$, which are locally of class $H^2$ and satisfy the conditions
$X_1'(0)=0$ and $U_Y(0)=0$ on the axes and, at the $3$--point, the two conditions
\begin{equation}\label{eq:aux-BN}
\begin{gathered}
c_1D_1X_1-c_3D_3X_3+\Big(\frac{\overline u_{xx}}{\omega_1^2}
-\frac{\overline w_{xx}}{\omega_3^2}\Big)\alpha_X=0\,,\\
-c_2D_2U-c_3D_3X_3-\frac{\overline v_{yy}}{\omega_2^2}\beta_X
-\frac{\overline w_{xx}}{\omega_3^2}\alpha_X=0\,,
\end{gathered}
\end{equation}
where $D_1=h_1^{-1}\partial_x$, $D_2=q^{-1}\partial_Y$ and $D_3=h_3^{-1}\partial_x$
are the derivatives with respect to the original variables and
\[
c_1=\frac{\sigma_1}{\omega_1^2}\,,\qquad c_2=\frac{\sigma_2}{\omega_2^2}\,,\qquad
c_3=\frac{\sigma_3(l)}{\omega_3^2}\,.
\]
Indeed, integrating by parts in formula~\eqref{eq:aux-form} we obtain at the
$3$--point the boundary terms
$\mathsf p_1^\partial\eta_1'\xi_1+\mathsf p_2^\partial\eta_2'\xi_2
-\mathsf p_3^\partial\eta_3'\xi_3-\mathcal Q_q$. Defining the angle variations
$\vartheta_j$ of the three curves by the second line of
formula~\eqref{eq:aux-variations}, with three possibly different angles, these
boundary terms are equal to
$\rho_J(\vartheta_1\xi_1/\omega_1-\vartheta_2\xi_2/\omega_2-\vartheta_3\xi_3/\omega_3)$,
and, since the values $\xi_j/\omega_j$ of the test variations are only subject to
the second identity in formula~\eqref{eq:aux-normals}, they vanish for all the test
variations if and only if $\vartheta_1=\vartheta_2=\vartheta_3$. These two
equalities are exactly the conditions~\eqref{eq:aux-BN}, since $\sigma_3'(l)=0$,
that is, the linearized angle conditions. Conversely, these conditions cancel all
the boundary terms, hence they characterize the domain of $A_q$. If the boundary curve
is split at $L$, the additional conditions at $L$ are the continuity of the values
and of the first derivatives, and there is no condition at infinity.

The constants $c_1,c_2,c_3$ converge to $1/4$, $3/4$ and $1$, respectively. Hence,
given the derivative $D_2U$ and the values at the $3$--point, the two long first
derivatives at $l$ are determined by the conditions~\eqref{eq:aux-BN}, since the
matrix of their coefficients has determinant $-c_1c_3$, which is bounded away from
zero, while the value $U(1)$ is determined by condition~\eqref{eq:aux-BD}. Moreover,
in the expression $B_DA_qX$ the coefficient of the second derivative $D_2^2U$ is
$\sqrt3\pi_q/\mu_q$, which is also bounded away from zero, hence $D_2^2U(1)$ is
determined by $B_DA_qX$ and by the second jets of the long components, with
uniformly bounded coefficients. We remark that all these statements concern the
derivatives $D_j$ with respect to the original variables.

\begin{lem}\label{lem:aux-forms}
There exist constants $\gamma,c,C>0$ such that
\begin{equation}\label{eq:aux-coercivity}
c\|X\|_{V_q}^2\leqslant\mathfrak a_q(X,X)+\gamma m_q(X,X)\leqslant C\|X\|_{V_q}^2
\end{equation}
for every $X\in V$. The forms are closed and densely defined, the operators $A_q$
have compact resolvent and are uniformly bounded from below. Moreover, denoting by
$\mathfrak a_\tau'$ and $m_\tau'$ the forms obtained by differentiating the
coefficients with respect to $\tau$, along the reference network, we have
\begin{gather}
|\mathfrak a_\tau'(X,Z)|\leqslant C\|X\|_{V_q}\|Z\|_{V_q}\,,\qquad
|m_\tau'(X,Z)|\leqslant C\|X\|_{H_q}\|Z\|_{H_q}\,,
\label{eq:aux-form-derivatives}\\
|m_\tau'(X,X)|\leqslant Cq\|X\|_{V_q}^2\,.\label{eq:aux-small-mass}
\end{gather}
\end{lem}
\begin{proof}
By formula~\eqref{eq:aux-alpha-beta}, the end--point form is bounded by a constant
times $|X_1(l)|^2+|X_3(l)|^2$. On the lens interval and on a fixed interval
$[l,l+1]$ of the boundary curve, for every $\varepsilon>0$ we have
\[
|X_1(l)|^2+|X_3(l)|^2\leqslant\varepsilon\sum_{j=1,3}\|X_j'\|_{L^2}^2
+C_\varepsilon\sum_{j=1,3}\|X_j\|_{L^2}^2\,,
\]
by the fundamental theorem of calculus and the Cauchy--Schwarz inequality, and the
weights are bounded from below there. Since the stiffnesses are positive, this
inequality allows us to absorb the end--point form, and the terms containing the
derivative of $\sigma_3$, which is bounded and supported in the same interval, are
absorbed in the same way. Choosing $\gamma$ large we obtain
inequality~\eqref{eq:aux-coercivity}, which implies that the forms are closed. They
are densely defined, since condition~\eqref{eq:aux-BD} involves only finitely many
traces.

To prove the compactness of the resolvent on the boundary curve, we let
$h=\sqrt\rho\,X_3$ and integrate by parts, obtaining
\[
\int_l^{+\infty}\rho|X_3'|^2=\int_l^{+\infty}\Big(|h'|^2+\frac{x^2}{16}|h|^2
-\frac14|h|^2\Big)-\frac l4|h(l)|^2\,,
\]
where the boundary term is controlled by the previous trace inequality. Hence on a
bounded set of $V$ the weighted $L^2$ norm of $X_3$ on $[R,+\infty)$ is bounded by
$CR^{-2}\int x^2|h|^2$, which is small for large $R$, and on bounded intervals the
compactness follows from the compactness of the embedding of $H^1$ in $L^2$, which
also gives the compactness on the lens and on the core.

The $\tau$--derivatives of the coefficients of the long curves and of the end--point
form are of order $q$, by Lemma~\ref{lem:aux-coefficients}. The logarithmic
derivatives of the coefficients $q\mu_q$ and $q^{-1}\pi_q$ of the core are
$q_\tau/q+\mu_{q,\tau}/\mu_q$ and $-q_\tau/q+\pi_{q,\tau}/\pi_q$, which are bounded.
This proves the inequalities in formula~\eqref{eq:aux-form-derivatives}. For
inequality~\eqref{eq:aux-small-mass}, we observe that
\[
q\int_0^1|U|^2\leqslant2q|U(1)|^2+2q\int_0^1|U_Y|^2\leqslant Cq\|X\|_{V_q}^2\,,
\]
since $U(1)=(X_1(l)-2X_3(l))/\sqrt3$, by condition~\eqref{eq:aux-BD}, and since the
last integral is $q^2$ times the energy of the core in the norm $\|X\|_{V_q}$, while
the long part of $m_\tau'$ already contains the factor $q$.
\end{proof}

\subsection{Elimination of the core}

The limit of the long part of the operator is the direct sum $A_0=A_L\oplus A_O^l$
of the lens operator and of the opening operator, whose forms are
\begin{equation}\label{eq:aux-limit-form}
\begin{gathered}
a_L[\xi]=\int_0^l\Big(\mathsf p_L|\xi'|^2-\frac12M_L|\xi|^2\Big)-\frac{l\rho_l}4
|\xi(l)|^2\,,\qquad\mathsf p_L=\frac{M_L}{1+u_*'^2}\,,\\
a_O^l[\psi]=\int_l^{+\infty}\rho\Big(|\psi'|^2-\frac12|\psi|^2\Big)
+\frac{l\rho_l}{2}|\psi(l)|^2\,,
\end{gathered}
\end{equation}
corresponding to the boundary conditions $\xi'(0)=0$, $\xi'(l)=2l\xi(l)$ and
$\psi'(l)=\frac l2\psi(l)$. By Lemma~\ref{lem:gap}, the operator $A_0$ has exactly
two eigenvalues below $\nu$, which are $-1$ and $\lambda$, and the rest of its
spectrum lies in $[\min\{\lambda_{L,1},\lambda_{O,1}\},+\infty)$, strictly above
$\nu$.

To compare $A_q$ with $A_0$, we let $H_L=L^2((0,l),M_L\,dx)$ and
$H_R=L^2((l,+\infty),\rho\,dx)$, and we normalize the weights by the maps
\[
(J_{L,q}X)_j=\Big(\frac{\widehat m_j\sigma_j^2}{m_{j,0}}\Big)^{1/2}X_j\,,
\qquad J_qX=\big(J_{L,q}(X_1,X_3),\sqrt{q\mu_q}\,U\big)\,,
\]
where $m_{1,0}=M_L$ and $m_{3,0}=\rho$, so that $J_q$ is an isometry from $H_q$ onto the fixed space
$\mathcal H=H_L\oplus H_R\oplus L^2(0,1)$. The energy space of the long components
$E=H^1((0,l),M_L\,dx)\oplus H^1((l,+\infty),\rho\,dx)$ is also fixed, and, in the
normalized variables $v=J_{L,q}(X_1,X_3)$, the value $U(1)$ is given by the
functional
\[
c_q(v)=\frac{(J_{L,q}^{-1}v)_1(l)-2(J_{L,q}^{-1}v)_3(l)}{\sqrt3}\,,
\]
which is a bounded functional on $E$, of class $C^1$ in $q$ up to $q=0$. For
$z\in\mathbb C$ we denote by $\ell_q(z)$ the normalized long part of the form
$\mathfrak a_q+zm_q$, including the end--point form and excluding the two integrals on
the core. By Lemma~\ref{lem:aux-coefficients}, for $z$ in a compact set
$\mathcal Z$ we have
\begin{equation}\label{eq:aux-long-perturb}
\|\ell_q(z)-\ell_0(z)\|_{E\to E^*}\leqslant C_{\mathcal Z}q\qquad\text{and}\qquad
\|\partial_q\ell_q(z)\|_{E\to E^*}\leqslant C_{\mathcal Z}\,,
\end{equation}
where $\ell_0(z)=a_L+a_O^l+zm_0$ and $m_0$ is the scalar product of
$H_L\oplus H_R$.

On the space $W=\{v\in H^1(0,1)\,\,\vert\,\,v(1)=0\}$ we consider the operator
\begin{equation}
T_q(z)=-\partial_Y(\pi_q\partial_Y)+q^2\Big(z-\frac12\Big)\mu_q\,,\qquad
\text{with the conditions}\quad v_Y(0)=0\,,\ v(1)=0\,.
\end{equation}
For $z\in\mathcal Z$ and $q$ small, $T_q(z)$ is invertible, with inverse uniformly
bounded from $W^*$ to $W$ and from $L^2$ to $H^2$. Indeed, the inverse of the
operator without potential is
\[
\big((-\partial_Y(\pi_q\partial_Y))^{-1}F\big)(Y)=\int_Y^1\frac1{\pi_q(t)}
\Big(\int_0^tF(r)\,dr\Big)\,dt\,,
\]
which is bounded from $L^2$ to $H^2$, uniformly in $q$, and the potential is a
perturbation of norm $O(q^2)$, hence the inverse of $T_q(z)$ is given by a
convergent Neumann series. Differentiating the resolvent identity with respect to
$q$, we see that $T_q(z)^{-1}$ and its derivative with respect to $q$ are uniformly
bounded, and they are analytic in $z$. We let $\rchi_q(z,\cdot)$ be the solution of
\[
T_q(z)\rchi_q=0\,,\qquad\partial_Y\rchi_q(z,0)=0\,,\qquad\rchi_q(z,1)=1\,,
\]
which is given by $\rchi_q=1-q^2(z-\frac12)T_q(z)^{-1}\mu_q$, since
$T_q(z)1=q^2(z-\frac12)\mu_q$, hence
$\|\rchi_q-1\|_{H^2}\leqslant C_{\mathcal Z}q^2$ and
$\|\partial_q\rchi_q\|_{H^2}\leqslant C_{\mathcal Z}q$. Integrating the equation of
$\rchi_q$ on $(0,1)$, we obtain the Dirichlet--to--Neumann coefficient
\begin{equation}\label{eq:aux-dtn}
d_q(z)=q^{-1}\pi_q(1)\partial_Y\rchi_q(z,1)=q\Big(z-\frac12\Big)\int_0^1\mu_q\rchi_q
\,dY\,,
\end{equation}
hence $d_q(z)=O(q)$ and $\partial_qd_q(z)=O(1)$, uniformly in $\mathcal Z$.

Let now $f=(f_L,f_C)\in\mathcal H$ and let $X\in V$ solve the equation
$(z+A_q)X=J_q^{-1}f$. Testing the equation with the triples $(0,V,0)$, $V\in W$,
which satisfy condition~\eqref{eq:aux-BD} and have zero displacement at the
$3$--point, we see that $T_q(z)U=q^{3/2}\sqrt{\mu_q}f_C$ with $U(1)=c_q(v)$, where
$v=J_{L,q}(X_1,X_3)$, that is,
\begin{equation}\label{eq:aux-core-solution}
U=c_q(v)\rchi_q+q^{3/2}T_q(z)^{-1}\sqrt{\mu_q}\,f_C\,.
\end{equation}
Then, testing the equation with the triples whose core component is
$c_q(w)\rchi_q(\overline z)$, for $w\in E$, and integrating by parts on the core, we
obtain the equation for the long components
\begin{equation}\label{eq:aux-Schur}
\mathcal C_q(z)(v,w)=\ell_q(z)(v,w)+d_q(z)c_q(v)\overline{c_q(w)}
=\langle f_L,w\rangle_{H_L\oplus H_R}+\sqrt q\,h_q(z)f_C\,\overline{c_q(w)}
\end{equation}
for every $w\in E$, where
$h_q(z)f_C=\langle f_C,\sqrt{\mu_q}\rchi_q(\overline z)\rangle_{L^2(0,1)}$, whose
coefficients are uniformly bounded and of class $C^1$ in $q$. Conversely, if $v$
solves equation~\eqref{eq:aux-Schur} and $U$ is given by
formula~\eqref{eq:aux-core-solution}, then $X$ solves the equation
$(z+A_q)X=J_q^{-1}f$.

Let now $\mathcal Z$ be a compact subset of the resolvent set of $-A_0$. Then the
inverse $\ell_0(z)^{-1}:E^*\to E$ is uniformly bounded for $z\in\mathcal Z$, as one
can see by expanding in the eigenfunctions of $A_0$: after adding a fixed constant
which makes the form coercive, the multipliers $(\zeta+\gamma)/(\zeta+z)$, where
$\zeta$ runs over the eigenvalues of $A_0$, are uniformly bounded. By
formulas~\eqref{eq:aux-long-perturb} and~\eqref{eq:aux-dtn} we have
$\|\mathcal C_q(z)-\ell_0(z)\|_{E\to E^*}\leqslant C_{\mathcal Z}q$, hence, by a
Neumann series, $\mathcal C_q(z)$ is invertible for $q$ small, uniformly in
$\mathcal Z$, and its inverse is of class $C^1$ in $q$ up to $q=0$, with bounded
derivative. Thus formulas~\eqref{eq:aux-core-solution} and~\eqref{eq:aux-Schur}
give the resolvent of $A_q$. More precisely, let $i:E\to H_L\oplus H_R$ be the
inclusion and $c_q^*:\mathbb C\to E^*$ the adjoint of $c_q$, and let
\[
k_q(z)c=\sqrt{\mu_q}\rchi_q(z)c\qquad\text{and}\qquad
K_q(z)=\sqrt{\mu_q}\,T_q(z)^{-1}\sqrt{\mu_q}\,.
\]
Then the four blocks of the normalized resolvent
$\widetilde R_q(z)=J_q(z+A_q)^{-1}J_q^{-1}$, with respect to the decomposition of
$\mathcal H$ into its long and core parts, are
\begin{equation}\label{eq:aux-resolvent-blocks}
\begin{gathered}
R_{LL}=i\,\mathcal C_q(z)^{-1}i^*\,,\qquad
R_{LC}=\sqrt q\,i\,\mathcal C_q(z)^{-1}c_q^*h_q(z)\,,\qquad
R_{CL}=\sqrt q\,k_q(z)c_q\mathcal C_q(z)^{-1}i^*\,,\\
R_{CC}=q\,k_q(z)c_q\mathcal C_q(z)^{-1}c_q^*h_q(z)+q^2K_q(z)\,,
\end{gathered}
\end{equation}
where all the factors after the powers of $q$ are bounded and of class $C^1$ in
$q$ up to $q=0$. Hence, in operator norm on $\mathcal H$,
\begin{equation}\label{eq:aux-resolvent-estimate}
\widetilde R_q(z)=\begin{pmatrix}R_0(z)+O(q)&O(\sqrt q)\\O(\sqrt q)&O(q)
\end{pmatrix}\qquad\text{and}\qquad
\|q\partial_q\widetilde R_q(z)\|\leqslant C_{\mathcal Z}\sqrt q\,,
\end{equation}
where $R_0(z)=(z+A_0)^{-1}$. In particular, if $i_L$ is the inclusion of
$H_L\oplus H_R$ in $\mathcal H$, we have
\[
\big\|\widetilde R_q(z)-i_L(z+A_0)^{-1}i_L^*\big\|_{\mathcal H\to\mathcal H}
\leqslant C_{\mathcal Z}\sqrt q\,.
\]
The limit operator vanishes on the core summand, hence it is not the resolvent of
an operator on $\mathcal H$, but its contour integrals give the spectral
projections of $A_0$, extended by zero on the core summand, which is what we need
(see~\cite{Kato} for the construction of spectral projections by contour
integrals).

\begin{proposizione}\label{prop:aux-spectrum}
There exist $d>0$ and $C>0$ such that, for every $q$ sufficiently small, the
operator $A_q$ has exactly two eigenvalues, counted with multiplicity, below $\nu$
and, denoting by $P_q$ the orthogonal projection in $H_q$ onto the corresponding
eigenspace, we have
\[
\operatorname{spec}\big(A_q|_{P_qH_q}\big)\subseteq[-C,\nu-d]\qquad\text{and}\qquad
A_q|_{(I-P_q)H_q}\geqslant\nu+d\,.
\]
These two eigenvalues are simple, and as $q\to0$ one of them converges to $-1$ and the
other one converges to $\lambda$.
Moreover, if $P_\infty$ is the spectral projection of $A_0$ onto the eigenspace of
the eigenvalues $-1$ and $\lambda$, extended by zero on the core summand of
$\mathcal H$, then
\begin{equation}\label{eq:aux-projection}
\|\widetilde P_q-P_\infty\|+\|q\partial_q\widetilde P_q\|\leqslant C\sqrt q\,,\qquad
\text{where}\quad\widetilde P_q=J_qP_qJ_q^{-1}\,.
\end{equation}
\end{proposizione}
\begin{proof}
We fix $d>0$ such that $\nu+d<\min\{\lambda_{L,1},\lambda_{O,1}\}$, and two
disjoint closed balls in $\mathbb C$ centered at the poles $z=1$ and $z=-\lambda$ of
$R_0(z)$, contained in the half--plane $\{\operatorname{Re}z>-\nu-d\}$. By
Lemma~\ref{lem:aux-forms}, we have $A_q\geqslant-\gamma$, with $\gamma\geqslant1$,
hence the eigenvalues of $A_q$ below $\nu+d$ are the numbers $-z$ with $z$ in the
interval $[-\nu-d,\gamma]$. The compact set $\mathcal Z$ obtained by removing from
this interval the interiors of the two balls is contained in the resolvent set of
$-A_0$, hence the previous construction shows that $z+A_q$ is invertible for every
$z\in\mathcal Z$, if $q$ is small. Thus all the eigenvalues of $A_q$ below $\nu+d$,
including the possible eigenvalues concentrated on the core, are of the form $-z$
with $z$ in one of the two balls.

Integrating the estimate~\eqref{eq:aux-resolvent-estimate} on the two circles, we
obtain the first estimate in formula~\eqref{eq:aux-projection}, since the limit
integral is $P_\infty$. If $q$ is small, then $\|\widetilde P_q-P_\infty\|<1$, which
implies that the two projections have the same rank, since each of them is
injective on the range of the other, hence the rank of $P_q$ is two. In the same way,
the integral of $(2\pi i)^{-1}(z+A_q)^{-1}$ on each of the two circles separately,
oriented counterclockwise, is the spectral projection of $A_q$ onto the eigenvalues
$-z$ with $z$ in the corresponding ball, and its normalization by $J_q$ converges to
the integral of $(2\pi i)^{-1}i_L(z+A_0)^{-1}i_L^*$ on the same circle, which is the
spectral projection of $A_0$ onto the eigenvalue $-1$ or $\lambda$, extended by
zero on the core summand. These eigenvalues of $A_0$ are simple, since $-1$ and
$\lambda$ are the first eigenvalues of $A_L$ and $A_O$, while $A_O\geqslant\lambda>-1$
and $\lambda<\lambda_{L,1}$, by Lemma~\ref{lem:gap}. Hence each of these projections has rank one for $q$ small,
that is, $A_q$ has exactly one eigenvalue $-z$ with $z$ in each ball, and it is simple.
Since the radii of the balls can be taken arbitrarily small, these two eigenvalues
converge to $-1$ and to $\lambda$, respectively.
Differentiating the blocks in formula~\eqref{eq:aux-resolvent-blocks} under the
integral sign we obtain the second estimate, and, choosing the radii of the balls
smaller than $(\nu-\lambda)/2$ and possibly reducing $d$, we get the
conclusion.
\end{proof}

\subsection{Derivatives of the projections}

Since the weight of the core changes by a factor of order one in logarithmic
scale, we need to distinguish between the derivatives of the projections in the
normalized and in the original coordinates. We let $B_\tau=J_\tau'J_\tau^{-1}$,
where we write $J_\tau=J_{q(\tau)}$ and the prime denotes the derivative with
respect to $\tau$. This is a multiplication operator of the form
\begin{equation}\label{eq:aux-Bmetric}
B_\tau=\frac{q_\tau}{2q}\Pi_C+E_\tau\,,\qquad\text{with}\quad
\|E_\tau\|_{\mathcal H\to\mathcal H}\leqslant Cq\,,
\end{equation}
where $\Pi_C$ is the projection on the core summand. Writing $P_\tau=P_{q(\tau)}$
and $\widetilde P_\tau=\widetilde P_{q(\tau)}$, a direct computation gives
\begin{equation}
J_\tau P_\tau'J_\tau^{-1}=\widetilde P_\tau'+[\widetilde P_\tau,B_\tau]\,.
\end{equation}
Since $P_\infty\Pi_C=\Pi_CP_\infty=0$, formulas~\eqref{eq:aux-projection}
and~\eqref{eq:aux-Bmetric} imply
$\|[\widetilde P_\tau,B_\tau]\|\leqslant C\|\widetilde P_\tau-P_\infty\|+Cq\leqslant
C\sqrt q$, and, since $q_\tau=O(q)$, we conclude that
\begin{equation}\label{eq:aux-two-P-derivatives}
\|\widetilde P_\tau'\|_{\mathcal H\to\mathcal H}+\|P_\tau'\|_{H_\tau\to H_\tau}
\leqslant C\sqrt q\,,
\end{equation}
where $H_\tau=H_{q(\tau)}$. In the same way, in the sequel we write $m_\tau$,
$\mathfrak a_\tau$ and $A_\tau$ for the forms $m_q$, $\mathfrak a_q$ and the operator
$A_q$ with $q=q(\tau)$.
All the constants of this section are independent of the minimum value of $q$ and
of the length of the time interval.

\subsection{The low eigenfunctions on the boundary curve}

\begin{lem}\label{lem:low-tail}
Let $\phi_1,\phi_2$ be an orthonormal basis of $P_qH_q$ made of eigenfunctions of
$A_q$, and for $c=(c_1,c_2)\in\mathbb C^2$ let $\psi_c$ be the component on the
boundary curve of $c_1\phi_1+c_2\phi_2$, restricted to $[L,+\infty)$. Then, uniformly for
small $q$,
\[
\|\psi_c'\|_{H^1([L,+\infty),\rho\,dx)}+\sum_{j=0}^3\sup_{x\geqslant L}
(1+x)^{j-2\nu}|\partial_x^{j+1}\psi_c(x)|\leqslant C_L|c|\,.
\]
The same estimate holds for every orthonormal basis of $P_qH_q$.
\end{lem}
\begin{proof}
For $x\geqslant L$ an eigenfunction of eigenvalue $\zeta$ solves the equation of
Lemma~\ref{lem:ou-recessive} with $\alpha=1+2\zeta$. By
Proposition~\ref{prop:aux-spectrum}, the eigenvalues belong to a fixed compact set
and satisfy $\zeta\leqslant\nu-d<1/2$, hence $\alpha<2$ uniformly, and the outer
component of the eigenfunction on $[L,+\infty)$ is $a_\zeta\Phi_{1+2\zeta}$, for some
constant $a_\zeta$. The weighted $L^2$ norm of $\Phi_{1+2\zeta}$ on $[L,L+1]$ is a
continuous positive function of $\zeta$, hence it has a positive minimum on the
compact set of the possible eigenvalues, and the normalization of the
eigenfunction gives $|a_\zeta|\leqslant C_L$. Then the bounds of
Lemma~\ref{lem:ou-recessive} give the estimate for the eigenfunctions, since
$(1+x)^{j-2\nu}(1+x)^{2\zeta-j}\leqslant1$ for $\zeta\leqslant\nu$, and the
estimate for $\psi_c$ follows by the Cauchy--Schwarz inequality. Finally, a change
of orthonormal basis is a unitary transformation of the coefficients.
\end{proof}
The coefficients of $A_q$ are real, hence the eigenfunctions $\phi_1,\phi_2$ can be
chosen real--valued, and with such a basis the lemma is applied with $c\in\R^2$ in
Definition~\ref{def:phase}.

\section{Function spaces}\label{sec:spaces}

In this section and in the next one, the time derivatives are taken in the fixed
coordinates of Section~\ref{sec:actualfamily}, while the spatial derivatives and the
spatial measures in the norms are the ones of the original variables. In particular,
if $U(Y)$ is the core component of a triple $X$, the integrals of its square and of
the square of its derivative carry the factors $\overline q$ and $\overline q^{-1}$,
respectively. We denote by $H_\tau$ and $V_\tau$ the spaces of
Section~\ref{sec:actualfamily} at time $\tau$, with the norms in
formulas~\eqref{eq:aux-mass} and~\eqref{eq:aux-Vnorm}, and by $W^1_\tau$ the space
of triples which are of class $H^1$ on each curve, with the same norm as $V_\tau$ but
without condition~\eqref{eq:aux-BD}. On the boundary curve the weight is
$\rho(x)=e^{-x^2/4}$. When we prescribe data at the abscissa $L$, we consider the
boundary curve as split into the two intervals $[l,L]$ and $[L,+\infty)$, and we denote
by $X_-$ and $X_+$ the restrictions of the outer component to them. In this case
we include in $B_D$ also the jump $X_+(L)-X_-(L)$, and we denote by $B_1$ the two
rows in formula~\eqref{eq:aux-BN} together with the jump of the first derivatives at
$L$.

For a family of Hilbert norms $Z_\tau$ and for a real number $\nu$ we let
\[
\|u\|_{L^2_\nu Z}^2=\int_0^{+\infty}e^{2\nu\tau}\|u(\tau)\|_{Z_\tau}^2\,d\tau
\qquad\text{and}\qquad
H^s_\nu=\big\{h\,\,\vert\,\,e^{\nu\tau}h\in H^s(0,+\infty)\big\}\,,
\]
where $H^s(0,+\infty)$ is the space of restrictions to $(0,+\infty)$ of functions
in $H^s(\R)$, with the quotient norm. The same notation on a bounded time interval
denotes the restrictions to that interval. Given a function $F$ on the network, we
denote by $F_b$ its value at an end--point $b$ of a curve.

We let $\mathcal J_{\mathrm{long}}$ be the set consisting of the end--points of the
lens and boundary curves at the $3$--point and of the two sides of $L$, and we let
$\mathcal J$ be the set obtained by adding to $\mathcal J_{\mathrm{long}}$ the
end--point of the core curve at the $3$--point. The data of the linear problem are a
forcing term $F$, the data $g_D$ of the rows $B_D$ and the data $g_N$ of the rows
$B_1$, including their terms of order zero, while the conditions on the axes are
always homogeneous. We endow them with the norm
\begin{equation}\label{eq:strong-data-norm}
\begin{split}
\|(F,g_D,g_N)\|_{\D^\sharp_\nu}={}&\|F\|_{L^2_\nu W^1}+\|g_D\|_{H^{5/4}_\nu}
+\|g_N\|_{H^{3/4}_\nu}\\
&+\|B_DF-\partial_\tau g_D\|_{H^{1/4}_\nu}
+\sum_{b\in\mathcal J_{\mathrm{long}}}\|F_b\|_{H^{1/4}_\nu}\,,
\end{split}
\end{equation}
and we call \emph{admissible} the data such that $F$ vanishes on $[L,+\infty)$,
the datum of the jump of the values at $L$ vanishes and the datum $j$ of the jump of
the first derivatives at $L$ satisfies $j(0)=0$, which makes sense since the
functions in $H^{3/4}$ have a continuous trace at $\tau=0$. We denote by
$\D^\sharp_{\nu,\mathrm{adm}}$ the subspace of the admissible data.

We use $A_\tau X$ for the expression~\eqref{eq:aux-expression} on each curve
with or without the operator's boundary conditions. We consider the auxiliary problem
$X_\tau+A_\tau X=F$, $B_DX=g_D$, $B_1X=g_N$. In fixed coordinates $B_D$ is
independent of time, so
\begin{equation}\label{eq:linear-compatibility-row}
B_DA_\tau X=R\,,\qquad R=B_DF-\partial_\tau g_D\,.
\end{equation}
On fixed collars of the long curves, the bulk estimates control the slopes in
$H^{3/4}_\nu$ and the second derivatives in $H^{1/4}_\nu$. The equation and the
forcing traces $F_b$ in the norm~\eqref{eq:strong-data-norm} give the values in $H^{5/4}_\nu$,
as shown in Section~\ref{sec:traces}.

At the $3$--point, we write $g_D^J$ and $R^J$ for the concurrency components of
$g_D$ and $R$, and $g_{N,2}^J$ for the datum of the second angle row. We set
$d_2=\overline v_{yy}/\omega_2^2$ and $d_3=\overline w_{xx}/\omega_3^2$ at the
reference $3$--point. We write $Z_1=(A_\tau X)_1(l)$ and $Z_3=(A_\tau X)_3(l)$.
By equation~\eqref{eq:linear-compatibility-row}, the core trace of the operator is
\[
Z_2=(A_\tau X)_2(1)=\frac{Z_1-2Z_3-R^J}{\sqrt3}\in H^{1/4}_\nu\,.
\]
Solving the concurrency row~\eqref{eq:aux-BD}, the second angle
row~\eqref{eq:aux-BN} with datum $g_{N,2}^J$, and the core
expression~\eqref{eq:aux-expression}, in that order, yields
\begin{equation}\label{eq:linear-core-traces}
\begin{aligned}
U(1)&=\frac{X_1(l)-2X_3(l)-g_D^J}{\sqrt3} &&\in H^{5/4}_\nu\,,\\
D_2U(1)&=-\frac{g_{N,2}^J+c_3D_3X_3(l)+d_2\beta_X+d_3\alpha_X}{c_2}
&&\in H^{3/4}_\nu\,,\\
D_2^2U(1)&=-\frac{\mu_q}{\pi_q}
\Big(Z_2+\frac{\partial_Y\pi_q}{q\mu_q}D_2U(1)+\frac12 U(1)\Big)
&&\in H^{1/4}_\nu\,.
\end{aligned}
\end{equation}
Here $q=\overline q(\tau)$, $D_2=q^{-1}\partial_Y$, and the core coefficients
are evaluated at $Y=1$. The displacements $\alpha_X,\beta_X$ are given
by formula~\eqref{eq:aux-alpha-beta}. The data norm supplies $R^J$ in $H^{1/4}_\nu$, so
the estimates use only the fixed collars of the long curves and the rows at the $3$--point.
The coefficients $c_2$ and $\pi_q/\mu_q$ are bounded away from zero, and
$\partial_Y\pi_q/q=\sigma_2^2(\partial_y\mathsf p_{\overline v})(qY)$ has bounded time
derivatives of each fixed order by the reference estimates of
Lemma~\ref{lem:aux-coefficients}. For the full equation
$(\partial_\tau+A_\tau-\mathcal K_\tau)X=F$ of Section~\ref{sec:linear}, the same
formulas use $F+\mathcal K_\tau X$ in place of $F$ in equation~\eqref{eq:linear-compatibility-row}.

We measure the solution by
\begin{equation}\label{eq:strong-output-norm}
\begin{split}
\|X\|_{\E^\sharp_\nu}={}&\|X_\tau\|_{L^2_\nu W^1}+\|A_\tau X\|_{L^2_\nu W^1}
+\|X\|_{L^2_\nu W^1}\\
&+\sup_{\tau\geqslant0}e^{\nu\tau}\big(\|X(\tau)\|_{W^1_\tau}
+\|A_\tau X(\tau)\|_{H_\tau}\big)
+\sum_{b\in\mathcal J}\sum_{j=0}^2\|D_x^jX_b\|_{H^{5/4-j/2}_\nu}\,,
\end{split}
\end{equation}
where $D_x$ is the derivative with respect to the original variable of the curve. We
denote by $\E^\sharp_{\nu,0}$ the subspace of the triples with finite norm which
satisfy the conditions $X_1'(0)=0$ and $U_Y(0)=0$ on the axes and such that the two
functions $e^{\nu\tau}\|X(\tau)\|_{W^1_\tau}$ and $e^{\nu\tau}\|A_\tau
X(\tau)\|_{H_\tau}$ are continuous and tend to zero as $\tau\to+\infty$. The
conditions at the $3$--point and at $L$ are not imposed in this space: they will be
imposed by the linear problem.

The trace exponents reflect the parabolic scaling, in which a time derivative
counts as two spatial derivatives.

\begin{lem}\label{lem:linear-elliptic}
The norm $\|X\|_{L^2_\nu W^1}+\|A_\tau X\|_{L^2_\nu W^1}$ controls the norm of $X$ in
the space $L^2_\nu H^3$ of the original variables, and the norm
$\|X(\tau)\|_{W^1_\tau}+\|A_\tau X(\tau)\|_{H_\tau}$ controls the $H^2$ norm of
$X(\tau)$, with constants independent of $\inf_\tau\overline q$, where on the boundary
curve the Sobolev norms are weighted by $\rho$.
\end{lem}
\begin{proof}
On the core and on every fixed bounded part of the lens and boundary curves, the
expression $A_\tau X$ has the form $-aX_{xx}+bX_x+cX$, in the original variable,
where the coefficient $a$ is bounded from below by a positive constant and, by
Lemma~\ref{lem:aux-coefficients}, the coefficients and their spatial derivatives
are uniformly bounded. Solving for $X_{xx}$ and differentiating once, we obtain
\[
\|X\|_{H^2}\leqslant C\big(\|A_\tau X\|_H+\|X\|_{W^1}\big)\qquad\text{and}\qquad
\|X\|_{H^3}\leqslant C\big(\|A_\tau X\|_{W^1}+\|X\|_{W^1}\big)\,,
\]
and we remark that these estimates do not involve any trace inequality on the
shrinking core.

On $[L,+\infty)$ we let $L_0=-\partial_{xx}+\frac x2\partial_x$, so that
$A_O=L_0-\frac12$. For a smooth function $f$ with compact support in $[L,+\infty)$,
integrating by parts the term $-\int_L^{+\infty}xf''f'\rho$, which cancels the term
$\int_L^{+\infty}\frac{x^2}4|f'|^2\rho$, we obtain the identity
\begin{equation}\label{eq:gaussian-elliptic}
\|L_0f\|_{L^2_\rho}^2=\|f''\|_{L^2_\rho}^2+\frac12\|f'\|_{L^2_\rho}^2
+\frac L2\rho(L)|f'(L)|^2\,,
\end{equation}
where $L^2_\rho=L^2((L,+\infty),\rho\,dx)$, hence $A_Of$ and $f$ control $f''$.
Moreover, we have
\[
(A_Of)'=L_0(f')\,,\qquad xf'=2(L_0f+f'')\qquad\text{and}\qquad
xf''=2\big((A_Of)'+f'''\big)\,,
\]
and applying identity~\eqref{eq:gaussian-elliptic} to $f'$ we see that $(A_Of)'$
controls $f'''$. For a general function $f$ with finite norm, we multiply it by a
cut--off function equal to one on $[L,R]$ and vanishing on $[2R,+\infty)$, whose
first and second derivatives are of order $R^{-1}$ and $R^{-2}$. Its commutator with
$L_0$ is a sum of bounded multiples of $f$ and of $R^{-1}f'$, supported in $[R,2R]$,
whose weighted norm tends to zero as $R\to+\infty$. Hence, by the local regularity
of the solutions of the equation $A_Of=g$ and by this cut--off argument, the
identities and the estimates hold for every function with finite norm.
\end{proof}

\begin{lem}\label{lem:linear-completeness}
The spaces $\D^\sharp_\nu$ and $\E^\sharp_{\nu,0}$ are Banach spaces. The values at
$\tau=0$ of the functions $X_b$ and $D_xX_b$ depend continuously on $X$ in the norm
of $\E^\sharp_\nu$, and so does the function $X(0)$ in the local $H^2$ norm.
\end{lem}
\begin{proof}
Let $(X_n)$ be a Cauchy sequence. On every bounded time interval the quantity
$\overline q$ is bounded away from zero, hence the norms are equivalent to the usual
Sobolev norms in the fixed coordinates, and the limits in the sense of distributions
identify the time derivative and the expression $A_\tau X$ of the limit $X$. By
Lemma~\ref{lem:linear-elliptic}, the spatial traces of $X_n$ converge to the ones
of $X$, and the limits of the time traces in the norms of
formula~\eqref{eq:strong-output-norm} coincide with them. Exhausting the time
halfline and using the weighted norms, we obtain the convergence of $X_n$ to $X$
in $\E^\sharp_\nu$, and the condition that the weighted pointwise norms are
continuous and tend to zero is closed under uniform convergence. The same argument,
using the boundedness of the traces on bounded time intervals, applies to the data.
Finally, the functions in $H^{5/4}$ and $H^{3/4}$ have continuous values at $\tau=0$,
and the pointwise estimate of Lemma~\ref{lem:linear-elliptic} gives the continuity
of $X(0)$ in $H^2$.
\end{proof}

\subsection{The space of corrections}

The solution of the nonlinear problem will be a correction $X$ of the reference
network, which on the lens, core and boundary curves, up to the abscissa $L$, describes
the actual network. Beyond $L$, instead, we keep in the inner problem an
\emph{auxiliary continuation} of the outer component, which solves the linear
equation $X_\tau+A_OX=0$ and has no geometric meaning: the outer part of the actual
network, from the abscissa $L$ to the fixed end--point, will be described in
Section~\ref{sec:outer} by a different function, which coincides with the inner
correction at $L$ (see Figure~\ref{fig:virtual-and-physical-tail}).

To describe the initial values, we let $P_0$ be the projection onto the two low
eigenvalues of the operator $A_q$ at the initial time $\tau=0$, given by
Proposition~\ref{prop:aux-spectrum}, we fix an orthonormal basis $\phi_1,\phi_2$ of
its range, made of real--valued functions, which exists since the coefficients of
$A_q$ are real, and we let $\iota_0c=c_1\phi_1+c_2\phi_2$ for every $c\in\R^2$. All the
constants below are independent of the choice of this basis.

\begin{definizione}[Admissible corrections]\label{def:phase}
We denote by $\mathfrak E_{\mathrm{OU}}$ the space of the pairs
$(X,c)\in\E^\sharp_{\nu,0}\times\R^2$ such that
\begin{equation}\label{eq:phase-constraints}
\begin{gathered}
X_-(L,\tau)=X_+(L,\tau)\quad\text{for every }\tau\geqslant0\,,\qquad
(\partial_\tau+A_O)X_+=0\quad\text{in }(L,+\infty)\times(0,+\infty)\,,\\
X_+(x,0)=(\iota_0c)(x)\quad\text{for every }x\geqslant L\,,\qquad
X_{-,x}(L,0)=X_{+,x}(L,0)\,,
\end{gathered}
\end{equation}
endowed with the norm $\|(X,c)\|_{\mathfrak E}=\|X\|_{\E^\sharp_\nu}+|c|$.
\end{definizione}

We remark that the elements of $\mathfrak E_{\mathrm{OU}}$ satisfy the linear
conditions on the axes, but they are not required to satisfy the nonlinear
concurrency and angle conditions at the $3$--point. All the conditions in
formula~\eqref{eq:phase-constraints} are closed in the space $\E^\sharp_{\nu,0}\times\R^2$,
which is a Banach space by Lemma~\ref{lem:linear-completeness}: the norm of $X_b$ in
$H^{5/4}_\nu$ controls its values at every time, the values at $\tau=0$ of $D_xX_b$
and of $X(0)$, in the local $H^2$ norm, depend continuously on $X$ by the same lemma,
and the equation $(\partial_\tau+A_O)X_+=0$ passes to the limit in the sense of
distributions. Hence
$\mathfrak E_{\mathrm{OU}}$ is a Banach space, and its closed balls are complete
metric spaces.

The equation satisfied by the auxiliary continuation is essential for the fixed
point argument of Section~\ref{sec:fixedpoint}. Indeed, without it, adding to $X_+$
a function $h(\tau)\psi(x)$, with $h(0)=0$, $\psi(L)=0$ and $\psi'(L)=1$, would not
change the values of $X$ at $L$, which are the only data passed to the outer
problem, nor its initial values, but it would change by $-h$ the difference between
the slopes of the boundary curve and of the auxiliary continuation at $L$, which is the
datum returned by the outer problem, and the Lipschitz estimate of
Section~\ref{sec:fixedpoint} would fail.

\section{A global linear inverse}\label{sec:linear}

In this section we construct a bounded inverse of the linearized problem on the
whole halfline $\tau\geqslant0$, in the weighted spaces of
Section~\ref{sec:spaces}, with constants independent of the minimum of
$\overline q$. Since the weight of the core changes in time, we first recall how
the time derivative and the energy identity have to be understood.

In this section all the functions are real--valued, and the Hilbert spaces and their
duals are real. This agrees with Section~\ref{sec:actualfamily}: the coefficients of
the forms $m_\tau$ and $\mathfrak a_\tau$ are real, hence on real functions they are
symmetric bilinear forms, and the operators $A_\tau$ commute with the complex
conjugation, and so do their spectral projections $P_\tau$, which therefore map real
functions to real functions. The resolvents and the contour integrals are taken in the
complexified spaces, and the lift~\eqref{eq:explicit-parabolic-lift} maps real data to
real functions, since $\mu(-\xi)=\overline{\mu(\xi)}$. In particular, no real parts
are needed in the energy identities below.

\subsection{An energy identity with a variable weight}

Let $V\subseteq H\subseteq V^*$ be a fixed Hilbert triple, with $V$ dense in $H$, on
a bounded interval $[0,T]$, and let $m_\tau$ be a family of scalar products on $H$,
of class $C^1$ in $\tau$, uniformly equivalent to the scalar product of $H$, such that
the derivative $m_\tau'$ of $m_\tau$ with respect to $\tau$ satisfies
$|m_\tau'(u,v)|\leqslant C\|u\|_H\|v\|_H$. We let $I_\tau u=m_\tau(u,\cdot)\in V^*$
and, for a function $u:[0,T]\to V$, we define its time derivative with respect to
the weight as
\[
D_mu=(I_\tau u)'-I_\tau'u\,,
\]
which coincides with $m_\tau(u_\tau,\cdot)$ when $u$ is differentiable. We cannot
simply normalize the weight, since the normalization would not preserve the
condition~\eqref{eq:aux-BD} at the $3$--point.

\begin{lem}\label{lem:moving-metric-trace}
If $u\in L^2\big((0,T),V\big)$ and $D_mu\in L^2\big((0,T),V^*\big)$, then $u$ has a continuous
representative with values in $H$ and
\begin{equation}\label{eq:moving-metric-energy}
\frac{d}{d\tau}m_\tau(u,u)=2\langle D_mu,u\rangle+m_\tau'(u,u)
\end{equation}
in $L^1(0,T)$.
\end{lem}
\begin{proof}
We extend $u$, $I_\tau$ and $I_\tau u$ beyond the end--points of $[0,T]$ by
reflection: the function $I_\tau u$ belongs to $H^1(V^*)$ and so does its
reflection, while the reflected weight is Lipschitz and piecewise of class $C^1$.
For a smooth mollifier $k_\delta$ in time we let $u_\delta=k_\delta*u$, and we have
\[
I_\tau u_\delta'=\big[(Iu)'\big]_\delta+\int k_\delta'(\tau-s)(I_\tau-I_s)u(s)\,ds\,.
\]
Writing $I_\tau-I_s$ as the integral of its derivative, using the continuity of
the translations in $L^2(H)$ and the equality $\int rk_\delta'(r)\,dr=-1$, we see
that the last term converges to $-I_\tau'u$ in $L^2(V^*)$. Hence $u_\delta\to u$ in
$L^2(V)$ and $D_mu_\delta\to D_mu$ in $L^2(V^*)$. For smooth functions $z$ the
identity~\eqref{eq:moving-metric-energy} follows from the usual product rule and,
integrating it from a time where $\|z\|_H^2$ is not larger than its mean value, we
get
\[
\sup_{[0,T]}\|z\|_H^2\leqslant C_T\|z\|_{L^2V}^2+C\|D_mz\|_{L^2V^*}\|z\|_{L^2V}\,.
\]
Applying this inequality to the differences of the mollified functions, we see that
they converge in $C\big([0,T],H\big)$, and passing to the limit in their energy identities
we obtain formula~\eqref{eq:moving-metric-energy}.
\end{proof}

\subsection{The uniform hypotheses}

We fix a constant $\kappa$ so large that the norm
\[
\|u\|_{\mathcal V_\tau}^2=\mathfrak a_\tau(u,u)+\kappa m_\tau(u,u)
\]
dominates $\|u\|_{H_\tau}^2$. By Lemma~\ref{lem:aux-forms}, it is uniformly
equivalent to $\|u\|_{V_\tau}^2$, and we use it in the energy estimates. The
argument below uses only the following properties, where $P_\tau$ is the projection
of Proposition~\ref{prop:aux-spectrum} at time $\tau$ and $Q_\tau=I-P_\tau$:
\begin{gather}
|\mathfrak a_\tau'(u,v)|\leqslant C\|u\|_{\mathcal V_\tau}\|v\|_{\mathcal V_\tau}\,,
\qquad|m_\tau'(u,v)|\leqslant C\|u\|_{H_\tau}\|v\|_{H_\tau}\,,
\\
|m_\tau'(u,u)|\leqslant\varepsilon\|u\|_{\mathcal V_\tau}^2\,,\qquad
\|P_\tau'\|_{H_\tau\to H_\tau}\leqslant\varepsilon\,,\\
\operatorname{spec}\big(A_\tau|_{P_\tau H_\tau}\big)\subseteq[-C,\nu-d]\,,\qquad
A_\tau|_{Q_\tau H_\tau}\geqslant\nu+d\,,\qquad\operatorname{rank}P_\tau=2\,,
\label{eq:linear-gap-hyp}
\end{gather}
where the small number $\varepsilon$ will be chosen depending only on the gap $d$
and on $\kappa$. These properties follow from Lemma~\ref{lem:aux-forms},
Proposition~\ref{prop:aux-spectrum} and inequality~\eqref{eq:aux-two-P-derivatives},
where the small quantities are bounded by $C\overline q$ and $C\sqrt{\overline q}$,
hence they hold if $a$ is small. We remark that
inequality~\eqref{eq:aux-two-P-derivatives} concerns the derivative of the
projections in the original coordinates, which is the one needed here, and that the
projections $P_\tau$ are orthogonal both for $m_\tau$ and for the scalar product
associated with the norm $\|\cdot\|_{\mathcal V_\tau}$, since they commute with
$A_\tau$. On a bounded time interval the spaces are a fixed set with equivalent
norms, the forms are of class $C^1$ and the spectral projections, written as contour
integrals of the resolvents from $V^*$ to $V$, are of class $C^1$ as well, without
uniform bounds.

\subsection{Solutions on a bounded time interval}

\begin{lem}\label{lem:linear-preliminary}
Let $F$ be a smooth function of time with values in $V$ and let $u_0\in P_0H_0$.
Then the problem
\[
X_\tau+A_\tau X=F\,,\qquad X(0)=u_0\,,
\]
has a solution in $H^1\big((0,T),V\big)$, whose bounds may depend on $F_\tau$, on $T$ and on
$\min_{[0,T]}\overline q$.
\end{lem}
\begin{proof}
We fix an increasing sequence of finite--dimensional subspaces $V_N\subseteq V$,
whose union is dense in $V$, each of them containing $P_0H_0$, and we solve the
equations
\[
m_\tau\big((X_N)_\tau,\phi\big)+\mathfrak a_\tau(X_N,\phi)=m_\tau(F,\phi)\quad
\text{for every }\phi\in V_N\,,\qquad X_N(0)=u_0\,,
\]
which are linear systems of ordinary differential equations, since the matrix of
the scalar product $m_\tau$ on $V_N$ is positive definite. Testing with $X_N$,
adding $\gamma m_\tau(X_N,X_N)$ to obtain a coercive form and applying the Gronwall
inequality, we obtain bounds in $L^\infty(H)\cap L^2(V)$ independent of $N$. The
derivative $v_N=(X_N)_\tau$ satisfies
\begin{equation}\label{eq:linear-differentiated-galerkin}
m_\tau\big((v_N)_\tau,\phi\big)+\mathfrak a_\tau(v_N,\phi)
=m_\tau(F_\tau,\phi)+m_\tau'(F-v_N,\phi)-\mathfrak a_\tau'(X_N,\phi)
\end{equation}
for every $\phi\in V_N$ and, since $u_0\in D(A_0)\cap V_N$, its initial value
$v_N(0)$ is the $m_0$--orthogonal projection of $F(0)-A_0u_0$ onto $V_N$, whose norm
in $H_0$ is bounded independently of $N$. Testing
equation~\eqref{eq:linear-differentiated-galerkin} with $v_N$ and using the bounds
on the derivatives of the forms and the Young inequality, we get
\[
\frac{d}{d\tau}\|v_N\|_H^2+c\|v_N\|_V^2\leqslant C_T\big(\|v_N\|_H^2+\|X_N\|_V^2
+\|F\|_H^2+\|F_\tau\|_H^2\big)\,,
\]
hence $v_N$ is bounded in $L^\infty(H)\cap L^2(V)$. By weak compactness, a
subsequence of $X_N$ converges to a function $X\in H^1\big((0,T),V\big)$, which solves the
equation, as we see by testing with the vectors of each $V_N$ and using the density,
and satisfies $X(0)=u_0$. The energy estimate for the difference of two solutions
gives the uniqueness of the solution of this forward problem.
\end{proof}

\subsection{The problem with conditions at both ends}

We now solve the linear equation on $[0,T]$ prescribing the high component of the
solution at the initial time and its low component at the final time, as described
in Figure~\ref{fig:two-ended-selection}. This choice makes the estimates uniform in
$T$, and in the limit $T\to+\infty$ the low component will be selected by the decay
of the solution.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=1cm,y=1cm,
  font=\small,
  >=Latex,
  endpoint/.style={
    draw,rounded corners=2pt,fill=white,
    align=center,text width=2.45cm,
    minimum height=.70cm,inner sep=3pt,font=\scriptsize
  },
  flow/.style={line width=1pt,-{Latex[length=2.2mm]}},
  band/.style={rounded corners=4pt,line width=.6pt}
]
\node at (7,5.57)
  {$v=e^{\nu\tau}X,\qquad f=e^{\nu\tau}F,
    \qquad v_\tau+(A_\tau-\nu)v=f$};
\draw[->,draw=black!55,line width=.6pt] (.68,4.96)--(13.34,4.96);
\foreach \x/\lab in {1.55/0,7/\tau,12.45/T}{
  \draw[draw=black!55] (\x,4.89)--(\x,5.03);
  \node[above,font=\scriptsize] at (\x,5.03) {$\lab$};
}
\draw[band,draw=black!50,fill=black!3]
  (.16,2.88) rectangle (13.84,4.48);
\node at (7,4.12)
  {$\partial_\tau v_Q+(A_\tau-\nu)v_Q=Q_\tau f-P_\tau'v$};
\node[endpoint] (qinitial)
  at (1.88,3.45) {$v_Q(0)=0$\\initial condition};
\node[endpoint] (qfinal)
  at (12.12,3.45) {$v_Q(T)$\\resulting value};
\draw[flow] (3.43,3.45)--(10.57,3.45)
  node[midway,above=2pt,font=\scriptsize] {forward estimate};
\node[font=\scriptsize] at (7,3.04)
  {$v_Q(\tau)=Q_\tau v(\tau),\qquad
    (A_\tau-\nu)|_{Q_\tau H_\tau}\geqslant d$};
\draw[band,draw=black!50,fill=black!3]
  (.16,.62) rectangle (13.84,2.22);
\node at (7,1.86)
  {$\partial_\tau v_P+(A_\tau-\nu)v_P=P_\tau f+P_\tau'v$};
\node[endpoint] (pinitial)
  at (1.88,1.19) {$v_P(0)$\\chosen by shooting};
\node[endpoint] (pfinal)
  at (12.12,1.19) {$v_P(T)=0$\\final condition};
\draw[flow] (10.57,1.19)--(3.43,1.19)
  node[midway,above=2pt,font=\scriptsize] {backward estimate};
\node[font=\scriptsize] at (7,.78)
  {$v_P(\tau)=P_\tau v(\tau),\qquad
    (A_\tau-\nu)|_{P_\tau H_\tau}\leqslant-d$};
\draw[{Latex[length=1.7mm]}-{Latex[length=1.7mm]},
      draw=black!55,line width=.65pt] (7,2.29)--(7,2.81);
\node[anchor=east,font=\scriptsize] at (6.77,2.55)
  {coupling by the moving projections};
\node[anchor=west,font=\scriptsize] at (7.23,2.55)
  {$\|P_\tau'\|_{H_\tau\to H_\tau}\leqslant\varepsilon$};
\draw[flow,draw=black!55] (7,.55)--(7,-.10);
\node[anchor=east,font=\scriptsize] at (6.78,.25)
  {uniform estimates};
\node[anchor=west,font=\scriptsize] at (7.22,.25)
  {$T_n\to+\infty$};
\node[draw=black!35,rounded corners=3pt,fill=black!2,
      align=center,text width=12.85cm,inner sep=5pt,font=\scriptsize]
  at (7,-.65) {
    $Q_0X(0)=0,\qquad
      e^{\nu\tau}X\in L^2\big((0,+\infty),V_\tau\big)$\\[2pt]
    the decay condition selects $P_0X(0)$, and the weighted norms tend to zero};
\end{tikzpicture}
\caption{The problem with conditions at both ends of the time interval. The high
component $v_Q=Q_\tau v$ is estimated forward from $Q_0v(0)=0$, while the initial
value of the low component $v_P=P_\tau v$ is chosen so that $P_Tv(T)=0$, and its
estimate proceeds backward. The terms $P_\tau'v$ couple the two equations. The
estimates are uniform in $T$, and as $T_n\to+\infty$ the integrability of
$e^{\nu\tau}X$ selects the low component. For inhomogeneous boundary data the
construction is applied after subtracting a fixed lift of the data, which gives the
initial selection in formula~\eqref{eq:linear-affine-selection}.}
\label{fig:two-ended-selection}
\end{figure}

Given $F\in L^2\big((0,T),V^*\big)$, we call \emph{weak solution} of the equation
$X_\tau+A_\tau X=F$ on $(0,T)$ a function $X\in L^2\big((0,T),V\big)$ such that
$D_mX\in L^2\big((0,T),V^*\big)$, where $D_m$ is the time derivative with respect to
the weights $m_\tau$, and
\[
\langle D_mX,\phi\rangle+\mathfrak a_\tau(X,\phi)=\langle F,\phi\rangle\qquad
\text{for every }\phi\in V\text{ and almost every }\tau\in(0,T)\,,
\]
where $\langle F,\phi\rangle=m_\tau(F,\phi)$ if $F$ takes values in $H$; in this
case the equation reads $D_mX+\mathfrak a_\tau(X,\cdot)=I_\tau F$ in $V^*$ for almost
every $\tau$.
By Lemma~\ref{lem:moving-metric-trace}, a weak solution has a representative in
$C\big([0,T],H\big)$, hence its values at $\tau=0$ and $\tau=T$ are defined. If
$X\in H^1\big((0,T),V\big)$, then $D_mX=m_\tau(X_\tau,\cdot)$, hence the solutions
given by Lemma~\ref{lem:linear-preliminary} are weak solutions.

\begin{lem}\label{lem:linear-mass-weak}
For every $T\geqslant1$ and every $F\in L^2_\nu\big((0,T),V^*\big)$ the problem
\begin{equation}\label{eq:linear-two-ended}
X_\tau+A_\tau X=F\,,\qquad Q_0X(0)=0\,,\qquad P_TX(T)=0\,,
\end{equation}
has a unique weak solution, which satisfies
\begin{equation}\label{eq:linear-weak-est}
\|X\|_{L^2_\nu V}+\sup_{0\leqslant\tau\leqslant T}e^{\nu\tau}\|X(\tau)\|_H\leqslant
C\|F\|_{L^2_\nu V^*}\,,
\end{equation}
and, if $F\in L^2_\nu\big((0,T),H\big)$,
\begin{equation}\label{eq:linear-mass-est}
\|X_\tau\|_{L^2_\nu H}+\|A_\tau X\|_{L^2_\nu H}+\|X\|_{L^2_\nu V}\leqslant
C\|F\|_{L^2_\nu H}\,,
\end{equation}
with constants independent of $T$ and of $\inf\overline q$.
\end{lem}
\begin{proof}
We first prove the estimates for the solutions given by
Lemma~\ref{lem:linear-preliminary}, for smooth $F$. We let
\[
v=e^{\nu\tau}X\,,\qquad f=e^{\nu\tau}F\,,\qquad p=P_\tau v\,,\qquad z=Q_\tau v
\qquad\text{and}\qquad b_\tau=\mathfrak a_\tau-\nu m_\tau\,.
\]
By the spectral bounds in formula~\eqref{eq:linear-gap-hyp}, possibly increasing
$\kappa$, we have
\[
b_\tau(z,z)\geqslant c\|z\|_{\mathcal V_\tau}^2\qquad\text{and}\qquad
-b_\tau(p,p)\geqslant c\|p\|_{\mathcal V_\tau}^2\,,
\]
with $c=d/(\kappa+\nu+d)$. Since $v_\tau+(A_\tau-\nu)v=f$ and the projections
commute with $A_\tau$, we have $z_\tau+(A_\tau-\nu)z=Q_\tau f-P_\tau'v$ and
$p_\tau+(A_\tau-\nu)p=P_\tau f+P_\tau'v$, hence
\begin{equation}\label{eq:linear-split-energy}
\begin{gathered}
m_\tau(z_\tau,z)+b_\tau(z,z)=\langle f,z\rangle-m_\tau(P_\tau'v,z)\,,\\
m_\tau(p_\tau,p)+b_\tau(p,p)=\langle f,p\rangle+m_\tau(P_\tau'v,p)\,.
\end{gathered}
\end{equation}
We integrate the first equation forward from $z(0)=0$ and the second one,
multiplied by $-1$, backward from $p(T)=0$, using the identity
$m_\tau(u_\tau,u)=\frac12\partial_\tau m_\tau(u,u)-\frac12m_\tau'(u,u)$. The terms
containing $P_\tau'$ and $m_\tau'$ are bounded by
$C\varepsilon\int_0^T\|v\|_{\mathcal V}^2$, and the orthogonality of the projections
gives $\|v\|_{\mathcal V}^2=\|p\|_{\mathcal V}^2+\|z\|_{\mathcal V}^2$. Choosing
$\varepsilon$ such that $C\varepsilon<c/2$ and estimating the forcing terms by the
Young inequality, we obtain the estimate of $\|X\|_{L^2_\nu V}$, and the same forward
and backward integrations up to an intermediate time give the bound on
$e^{\nu\tau}\|X(\tau)\|_H$.

If $F$ takes values in $H$, Lemma~\ref{lem:linear-preliminary} allows us to use the
chain rule for the forms, and we obtain the identity
\begin{equation}
\begin{split}
\int_0^T\big(\|v_\tau\|_H^2+\|(A_\tau-\nu)v\|_H^2\big)\,d\tau={}&\int_0^T\|f\|_H^2\,d\tau
-b_T\big(v(T),v(T)\big)\\
&+b_0\big(v(0),v(0)\big)+\int_0^Tb_\tau'(v,v)\,d\tau\,,
\end{split}
\end{equation}
since $2m_\tau(v_\tau,(A_\tau-\nu)v)=2b_\tau(v,v_\tau)=\frac d{d\tau}b_\tau(v,v)
-b_\tau'(v,v)$. Since $v(T)=z(T)$ and $v(0)=p(0)$, both terms at the end--points are
nonpositive, while the last integral is controlled by the previous estimate.
Writing $v_\tau=e^{\nu\tau}(X_\tau+\nu X)$, we obtain
inequality~\eqref{eq:linear-mass-est}.

We now impose the final condition. Let $U(\tau,0)u_0$ be the solution of the
homogeneous problem with initial value $u_0\in P_0H_0$ and let $X^F$ be the solution
with forcing $F$ and initial value zero. The solution of
problem~\eqref{eq:linear-two-ended} is $U(\tau,0)u_0+X^F$, where $u_0\in P_0H_0$
solves the linear system
\[
\big(P_TU(T,0)|_{P_0H_0}\big)u_0=-P_TX^F(T)\,.
\]
By the homogeneous case of estimate~\eqref{eq:linear-weak-est}, the map on the left
is injective, and, since its domain and its target have dimension two, it is
invertible. Its inverse is not necessarily bounded uniformly in $T$, but the
estimates that we have proved bound the resulting solution uniformly.

Finally, smooth functions with values in $V$ are dense in both spaces of forcing
terms on $[0,T]$, and the estimates for the differences give the weak solution as a
limit in $L^2(V)\cap C(H)$, and in the second case also the convergence of $X_\tau$
and $A_\tau X$ in $L^2(H)$. The weak formulation passes to the limit, and so do the
conditions at the end--points, by the continuity of the traces in $H$. For an arbitrary
weak solution, Lemma~\ref{lem:moving-metric-trace} justifies the
identities~\eqref{eq:linear-split-energy}, which give the same estimates and hence
the uniqueness in the whole class of weak solutions.
\end{proof}

\subsection{Regularity in the form domain}

\begin{lem}\label{lem:linear-strong-upgrade}
For every $F\in L^2_\nu\big((0,T),V_\tau\big)$, the solution of
problem~\eqref{eq:linear-two-ended} satisfies
\begin{equation}\label{eq:linear-strong-est}
\begin{split}
\|X_\tau\|_{L^2_\nu V}+\|A_\tau X\|_{L^2_\nu V}+\|X\|_{L^2_\nu V}
+\sup_{0\leqslant\tau\leqslant T}e^{\nu\tau}\big(\|X(\tau)\|_V+\|A_\tau X(\tau)\|_H\big)
\leqslant C\|F\|_{L^2_\nu V}\,,
\end{split}
\end{equation}
with a constant independent of $T$ and of $\inf\overline q$.
\end{lem}
\begin{proof}
We first consider a smooth function $F$ with values in $V$. The initial value of
the solution belongs to $P_0H_0\subseteq D(A_0)$, hence, by
Lemma~\ref{lem:linear-preliminary}, $X\in H^1\big((0,T),V\big)$ and
$w=A_\tau X=F-X_\tau\in L^2\big((0,T),V\big)$. Differentiating the identity
$m_\tau(w,\phi)=\mathfrak a_\tau(X,\phi)$, we see that, for every $\phi\in V$,
\begin{equation}\label{eq:linear-w-equation}
m_\tau(w_\tau,\phi)+\mathfrak a_\tau(w,\phi)=\mathfrak a_\tau(F,\phi)
+\mathfrak a_\tau'(X,\phi)-m_\tau'(w,\phi)\,,
\end{equation}
where the time derivative on the left is understood in the sense of $D_m$. By
inequality~\eqref{eq:linear-mass-est}, the norm of the right--hand side in
$L^2_\nu V^*$ is bounded by $C\|F\|_{L^2_\nu V}$. Moreover, by
Lemma~\ref{lem:moving-metric-trace}, $w$ is continuous with values in $H$, and $X$
is continuous with values in $V$, hence the identity
$m_\tau(w(\tau),\phi)=\mathfrak a_\tau(X(\tau),\phi)$ holds for every $\tau\in[0,T]$
and every $\phi\in V$. Thus $X(\tau)\in D(A_\tau)$ and $w(\tau)=A_\tau X(\tau)$ for
every $\tau$, and, since the spectral projections commute with $A_\tau$, we have
$Q_0w(0)=0$ and $P_Tw(T)=A_TP_TX(T)=0$. Hence estimate~\eqref{eq:linear-weak-est},
applied to equation~\eqref{eq:linear-w-equation}, bounds $w$ in $L^2_\nu V$ and
$e^{\nu\tau}\|w(\tau)\|_H$, and the equality $X_\tau=F-w$ bounds $X_\tau$ in
$L^2_\nu V$. The bound on $e^{\nu\tau}\|X(\tau)\|_V$ follows from the equality
$\|X\|_{\mathcal V_\tau}^2=m_\tau(w,X)+\kappa\|X\|_{H_\tau}^2$. For a general
$F\in L^2_\nu V$, we approximate it by smooth functions with values in $V$: the
estimate on the differences gives the convergence in all the norms of
inequality~\eqref{eq:linear-strong-est}, and the identity $w=A_\tau X$ and the
conditions at the end--points pass to the limit.
\end{proof}

\subsection{The inverse on the halfline}

For $F\in L^2_\nu\big((0,+\infty),V\big)$ we solve problem~\eqref{eq:linear-two-ended} on
intervals $[0,T_n]$, with $T_n\to+\infty$. On every bounded time interval the
uniform estimates give weakly convergent subsequences in the usual Sobolev spaces in
the fixed coordinates, and a diagonal argument gives a limit $X$ which solves the
equation, satisfies $Q_0X(0)=0$ and, by the lower semicontinuity of the norms,
satisfies the global estimates of Lemmas~\ref{lem:linear-mass-weak}
and~\ref{lem:linear-strong-upgrade} on $[0,+\infty)$. The solution is unique among
the functions which are weak solutions on every bounded time interval, in the sense
defined before Lemma~\ref{lem:linear-mass-weak}, and satisfy $Q_0X(0)=0$ and
$e^{\nu\tau}X\in L^2(H_\tau)$. Indeed, for the
difference of two such solutions, the integrability of $e^{2\nu\tau}\|X\|_H^2$
gives a sequence $T_k\to+\infty$ such that $e^{2\nu T_k}\|P_{T_k}X(T_k)\|_H^2\to0$,
and the forward estimate of the high component on $[0,T_k]$, together with the
backward estimate of the low component from $T_k$, shows that the difference
vanishes. Hence the limit does not depend on the choice of the sequence $T_n$ and
defines a linear operator.

The weighted pointwise norms of this solution tend to zero as $\tau\to+\infty$.
Indeed, for $w=A_\tau X$, equation~\eqref{eq:linear-w-equation} and the energy
identity~\eqref{eq:moving-metric-energy} show that the derivative of the nonnegative
function $e^{2\nu\tau}m_\tau(w,w)$ is integrable, and since this function is also
integrable, it tends to zero. In the same way, since $X$ and $X_\tau$ belong to
$L^2_\nu V$, the bounds on the derivatives of the forms imply that the derivative of
$e^{2\nu\tau}\big(\mathfrak a_\tau(X,X)+\kappa m_\tau(X,X)\big)$ is integrable, and
this nonnegative function tends to zero as well. The continuity of these weighted
norms follows from the local regularity in time and from
Lemma~\ref{lem:moving-metric-trace}.

\subsection{Traces at the end--points}\label{sec:traces}

The traces of the forcing term in the norm~\eqref{eq:strong-data-norm} give the
time regularity of the boundary values of the solution, which is needed in the
nonlinear problem. They cannot be omitted: if $A$ is a time--independent operator of
our class and $\phi$ is an eigenfunction, $A\phi=\zeta\phi$, satisfying the
homogeneous boundary conditions and with $\phi(b)\neq0$ at an end--point $b$, and if
$h\in H^1\setminus H^{5/4}$ has compact support in $(0,+\infty)$, then $X=h\phi$
solves the equation with $F=(h'+\zeta h)\phi$, which belongs to the bulk space of
forcing terms and satisfies $B_DF=0$, but $X_b=\phi(b)h\notin H^{5/4}$.

We first prove a local trace estimate. If $u\in H^1_\tau L^2_r\cap L^2_\tau H^2_r$
on a fixed interval $r\in[0,r_0]$, then
\begin{equation}
u(\cdot,0)\in H^{3/4}\qquad\text{and}\qquad u_r(\cdot,0)\in H^{1/4}\,,
\end{equation}
with norms bounded by the norm of $u$. Indeed, after multiplying $u$ by a fixed
cut--off function in space, extending it to $\R$ by a bounded extension operator in
space and by reflection in time, for every $f\in H^2(\R)$ and $r\geqslant1$ the
Fourier transform and the Cauchy--Schwarz inequality give
\[
|f(0)|^2\leqslant C\big(r\|f\|_{L^2}^2+r^{-3}\|f''\|_{L^2}^2\big)\qquad\text{and}\qquad
|f'(0)|^2\leqslant C\big(r^3\|f\|_{L^2}^2+r^{-1}\|f''\|_{L^2}^2\big)\,,
\]
since $\int(r^4+\zeta^4)^{-1}\,d\zeta=Cr^{-3}$ and
$\int\zeta^2(r^4+\zeta^4)^{-1}\,d\zeta=Cr^{-1}$. We apply these inequalities to the
Fourier transform of $u$ in time, with $r=(1+\xi^2)^{1/4}$, and we integrate in the
dual variable $\xi$, obtaining the claim. Multiplying by $e^{\nu\tau}$ we get the
weighted version, and the reflections on time intervals of unit length near the
end--points give constants independent of the length of the time interval, if it is
at least one.

Applying this estimate to $u=X_x$, we see that the norm in
formula~\eqref{eq:strong-output-norm} controls the slopes in $H^{3/4}_\nu$ and the
second derivatives in $H^{1/4}_\nu$ at the end--points of the lens and boundary curves.
These traces can be equivalently computed in the fixed coordinates, since the
derivatives in the two coordinates differ by smooth known factors. Moreover, since
$X\in H^1_\tau H^1_x$, the values $X_b$ belong to $H^1_\nu$, and, writing the
equation at the end--point as
\[
(X_b)_\tau=F_b+a_bX_{xx,b}+b_bX_{x,b}+c_bX_b\,,
\]
we see that $(X_b)_\tau\in H^{1/4}_\nu$, by the hypothesis on $F_b$ in the
norm~\eqref{eq:strong-data-norm}. Hence $X_b\in H^{5/4}_\nu$, by the inequality
$\|h\|_{H^{5/4}}\leqslant C(\|h\|_{L^2}+\|h'\|_{H^{1/4}})$, where we used that the
coefficients are smooth functions of time with uniformly bounded derivatives, which
are bounded multipliers on the fractional Sobolev spaces, as one can see from their
characterization by difference quotients.

The core traces in formulas~\eqref{eq:linear-compatibility-row} and~\eqref{eq:linear-core-traces}
are defined locally in time, since $q$ is bounded below on every bounded time interval.
The estimates for the long curves just proved and the data norm~\eqref{eq:strong-data-norm}
bound all three core traces in the indicated spaces uniformly on the halfline.

\subsection{Lifts of the boundary data}

We now fix a linear operator which lifts the boundary data; its value at the initial
time is part of the definition of our inverse. On a fixed interval $r\geqslant0$
adjacent to an end--point, we let $\mu(\xi)=(1+i\xi)^{1/2}$, with
$\operatorname{Re}\mu>0$, and
\[
\psi_0(s)=\Big(1+s+\frac{s^2}2\Big)e^{-s}\,,\qquad\psi_1(s)=(s+s^2)e^{-s}\,,\qquad
\psi_2(s)=\frac{s^2}2e^{-s}\,,
\]
so that $\psi_j^{(k)}(0)=\delta_{jk}$ for $0\leqslant j,k\leqslant2$. Given three
functions $h_0,h_1,h_2$ on $\R$, we define $\mathcal Lh$ by its Fourier transform in
time
\begin{equation}\label{eq:explicit-parabolic-lift}
\widehat{\mathcal Lh}(\xi,r)=\rchi(r)\sum_{j=0}^2\mu(\xi)^{-j}\widehat h_j(\xi)
\psi_j(\mu(\xi)r)\,,
\end{equation}
where $\rchi$ is a cut--off function equal to one near zero and supported in the
fixed interval, so that $\partial_r^k\mathcal Lh(\tau,0)=h_k(\tau)$ for $k=0,1,2$. The
derivatives with respect to the original variables at the end--point differ from the
derivatives in $r$ by known smooth factors and signs, which are uniformly bounded
and invertible.

\begin{lem}\label{lem:linear-jet-lift}
The operator $\mathcal L$ is bounded from $H^{5/4}(\R)\times H^{3/4}(\R)\times
H^{1/4}(\R)$ to $H^1_\tau H^1_r\cap L^2_\tau H^3_r\cap C_0(\R,H^2_r)$, and it is
causal, that is, if $h_0,h_1,h_2$ vanish on $(-\infty,0)$, then $\mathcal Lh$
vanishes for $\tau<0$. The same holds after conjugation with $e^{\nu\tau}$.
\end{lem}
\begin{proof}
Since $\operatorname{Re}\mu\geqslant c|\mu|$, for every $j$ and every number $k$ of
spatial derivatives we have
\[
\int_0^{+\infty}\big|\partial_r^k\big(\mu^{-j}\psi_j(\mu r)\big)\big|^2\,dr
\leqslant C|\mu|^{2k-2j-1}\,.
\]
A time derivative and a spatial derivative cost $|\mu|^{5-2j}$, after squaring and
integrating in $r$, and three spatial derivatives cost the same, while the terms in
which a derivative falls on $\rchi$ are of lower order. Since
$|\mu|^{5-2j}=(1+\xi^2)^{5/4-j/2}$, the Plancherel theorem gives the estimate in
$H^1_\tau H^1_r\cap L^2_\tau H^3_r$. To see that the function is continuous with
values in $H^2_r$, we extend it to the whole line with a fixed extension operator
bounded in $H^1$ and in $H^3$, for instance by the values $6u(r)-8u(2r)+3u(3r)$ at
the point $-r$, which match its derivatives up to order two at zero. The Fourier
expression of the $H^2$ norm on the line gives
\[
\sup_\tau\|u(\tau)\|_{H^2}^2\leqslant C\|u_\tau\|_{L^2H^1}\|u\|_{L^2H^3}
+C\|u\|_{L^2H^3}^2\,,
\]
and applying this estimate to smooth approximations, to their differences and to
the tails in time, we obtain the continuity and the decay at $\pm\infty$.

The causality follows from the representation by the heat kernel. The function
\[
\mathsf H_r(t)=\frac{r}{2\sqrt\pi\,t^{3/2}}\exp\Big(-t-\frac{r^2}{4t}\Big)
\mathbf 1_{\{t>0\}}
\]
has Laplace transform $e^{-r\sqrt{1+\zeta}}$, and the three multipliers in
formula~\eqref{eq:explicit-parabolic-lift} are
\[
\Big(1+r\mu+\frac{r^2\mu^2}2\Big)e^{-r\mu}\,,\qquad(r+r^2\mu)e^{-r\mu}\qquad
\text{and}\qquad\frac{r^2}2e^{-r\mu}\,,
\]
which are combinations of $\mathsf H_r$ and of its spatial derivatives, with
polynomial coefficients in $r$. Hence they are supported in $t\geqslant0$, and the
multiplication by $\rchi(r)$ preserves this property. Finally, the weighted version
follows by lifting $e^{\nu\tau}h$ and multiplying the result by $e^{-\nu\tau}$.
\end{proof}

We also recall some elementary facts on the extension of functions defined for
$\tau\geqslant0$. The even reflection is bounded on $H^{3/4}(0,+\infty)$ and on
$H^{5/4}(0,+\infty)$, the latter because the derivative of the reflected function is
the odd reflection of the derivative, which is bounded on $H^{1/4}$. The extension by
zero is bounded on $H^{1/4}(0,+\infty)$ and on the subspace of $H^{3/4}(0,+\infty)$
of the functions vanishing at $\tau=0$. These facts follow from the norm defined by
difference quotients, since the extension by zero adds the term
$C\int_0^{+\infty}|h(t)|^2t^{-2s}\,dt$, which is bounded by the fractional Hardy
inequality when $s<1/2$, or when $s>1/2$ and $h(0)=0$. We apply these extensions to
the weighted data $e^{\nu\tau}h$.

\subsection{The boundary conditions and the initial selection}

At the $3$--point we choose the lift of the core component to be identically zero. We
first prescribe the values at $l$ of the two long components, so that $B_D\ell=g_D$,
by means of a fixed bounded right inverse of this row. Then the two first
derivatives of the long components at $l$ are determined by the conditions
$B_1\ell=g_N$, since the matrix of their coefficients is the one discussed after
formula~\eqref{eq:aux-BN}, up to the orientation signs, which has a uniformly bounded
inverse. In this way the jets of order zero and one depend only on $(g_D,g_N)$. We
extend these data to the whole time line by the extensions described above, and we
let $\ell_{01}$ be the function given by formula~\eqref{eq:explicit-parabolic-lift}
with $h_2=0$.

We then correct the second jets, preserving the first two. We want the lift $\ell$
to satisfy
\begin{equation}\label{eq:linear-lift-rows}
B_D\ell=g_D\,,\qquad B_1\ell=g_N\qquad\text{and}\qquad
B_DA_\tau\ell=B_DF-\partial_\tau g_D\,.
\end{equation}
In the last row, the coefficients of the two second derivatives of the long
components are the fixed nonzero coefficients of $B_D$ multiplied by the principal
coefficients of the operator, hence this row has a uniformly bounded right inverse.
The datum $B_DF-\partial_\tau g_D-B_DA_\tau\ell_{01}$ belongs to $H^{1/4}_\nu$, and
we choose the second jets by a fixed bounded right inverse, extend them by zero to
negative times and use only the term with $j=2$ in
formula~\eqref{eq:explicit-parabolic-lift}. We call $\ell_2$ the resulting function,
which is causal and continuous with values in $H^2$, hence
\begin{equation}\label{eq:linear-second-lift-zero}
\ell_2(0)=0\qquad\text{in }H^2\,.
\end{equation}
We remark that this follows from the causality and from the continuity of the
spatial trace, since a datum in $H^{1/4}$ has no value at $\tau=0$.

At the abscissa $L$, we place all the lifts on a fixed interval $[L-\delta,L]$ on the
side of the actual network, the lift on the side of the auxiliary continuation being
identically zero. The value, the first derivative and the second derivative of this
lift realize the three rows of formula~\eqref{eq:linear-lift-rows} at $L$. For
admissible data its value vanishes, while its first derivative belongs to
$H^{3/4}_\nu$ and vanishes at $\tau=0$, hence we can extend it by zero to negative
times, and its lift is causal and vanishes at $\tau=0$ in $H^2$. The same holds for
its second jet, by formula~\eqref{eq:linear-second-lift-zero}. The intervals used
for the lifts at the $3$--point are chosen far from $L$ and from the axes.

All the right inverses and the extensions in this construction are fixed once and
for all, and the multiplication by smooth functions of time is bounded on all the
spaces involved, uniformly in $a$. Hence, by Lemma~\ref{lem:linear-jet-lift}, the
lift $\ell=\ell_{01}+\ell_2$, including the lifts at $L$, satisfies
\begin{equation}\label{eq:linear-lift-bound}
\|\ell\|_{H^1_\nu W^1\cap L^2_\nu H^3}+\sup_{\tau\geqslant0}e^{\nu\tau}
\|\ell(\tau)\|_{H^2}+\sum_{b,j}\|D_x^j\ell_b\|_{H^{5/4-j/2}_\nu}\leqslant
C\|(F,g_D,g_N)\|_{\D^\sharp_\nu}\,,
\end{equation}
where $H^1_\nu W^1$ is the space of the functions $\ell$ such that $\ell$ and
$\ell_\tau$ belong to $L^2_\nu W^1$, with the sum of the two norms, and the norms are
computed on the fixed supports of the lifts. In particular
$\ell_\tau+A_\tau\ell\in L^2_\nu W^1$, and its traces at the end--points of the long
curves belong to $H^{1/4}_\nu$, since they are combinations of $h_0'$, $h_2$, $h_1$
and $h_0$.

We now let $F_0=F-\ell_\tau-A_\tau\ell$. By formula~\eqref{eq:linear-lift-rows}, we
have $B_DF_0=B_DF-\partial_\tau g_D-B_DA_\tau\ell=0$, hence $F_0\in L^2_\nu V$, with
norm bounded by the norm of the data. We let $Y$ be the solution given by the
inverse on the halfline with forcing $F_0$, and $X=Y+\ell$. Then $X$ solves the
equation $X_\tau+A_\tau X=F$ with the boundary conditions $B_DX=g_D$ and $B_1X=g_N$,
and the estimates of the previous subsections, together with
inequality~\eqref{eq:linear-lift-bound} and the trace estimates, give
\begin{equation}
\|X\|_{\E^\sharp_\nu}\leqslant C\|(F,g_D,g_N)\|_{\D^\sharp_\nu}\,.
\end{equation}
Since both $Y$ and $\ell$ satisfy the decay condition, we have
$X\in\E^\sharp_{\nu,0}$. Moreover, since $Y(0)\in P_0H_0$ and $\ell_2(0)=0$, the
initial value of $X$ is
\begin{equation}\label{eq:linear-affine-selection}
X(0)=\ell_{01}(0)+\iota_0c\,,\qquad\text{that is,}\qquad
Q_0\big(X(0)-\ell_{01}(0)\big)=0\,,
\end{equation}
where $c\in\R^2$ satisfies $|c|\leqslant C\|(F,g_D,g_N)\|_{\D^\sharp_\nu}$, by
inequality~\eqref{eq:linear-weak-est}. The important point is that $\ell_{01}$ depends
only on $(g_D,g_N)$ and not on $F$, while in general $Q_0X(0)\neq0$ for
inhomogeneous boundary data.

For admissible data all the lifts vanish on $[L,+\infty)$, and so do their initial
values at $L$, hence the solution satisfies
\begin{equation}\label{eq:linear-tail-phase}
\begin{gathered}
X_-(L,\tau)=X_+(L,\tau)\,,\qquad(\partial_\tau+A_O)X_+=0\,,\\
X_+(x,0)=(\iota_0c)(x)\quad\text{for every }x\geqslant L\,,\qquad
X_{-,x}(L,0)=X_{+,x}(L,0)\,,
\end{gathered}
\end{equation}
where the last equality follows by evaluating at $\tau=0$ the datum $j$ of the jump
of the slopes. These are exactly the conditions of Definition~\ref{def:phase}.

\subsection{Perturbations}

We finally add to the operator the terms of the linearized equation which are not
contained in the symmetric operator $A_\tau$. They are estimated in the following
lemma.

\begin{lem}\label{lem:linear-perturbations}
Let $\mathcal KX$ be a sum of linear terms of the following two kinds, whose
coefficients have uniformly bounded time derivatives up to the needed order:
\begin{enumerate}
\item differential terms of order at most two on the lens and core curves and on
fixed bounded parts of the boundary curve, whose coefficients have $C^1$ norms in the
original variables, and norms as multipliers in time, of order $a$;
\item the term $\upsilon(\overline q(\tau))yX_y$ on the core, where
$\upsilon(\overline q)=\overline q_\tau/\overline q$.
\end{enumerate}
If these terms vanish on $[L,+\infty)$, then for every $X\in\E^\sharp_{\nu,0}$ we have
\[
\|(\mathcal KX,0,0)\|_{\D^\sharp_\nu}\leqslant Ca\|X\|_{\E^\sharp_\nu}\,.
\]
If the coefficients of the terms of the first kind are of order $a^2$, their
contribution is bounded by $Ca^2\|X\|_{\E^\sharp_\nu}$, while the term of the second
kind still contributes $Ca\|X\|_{\E^\sharp_\nu}$.
\end{lem}
\begin{proof}
On a fixed bounded part of the long curves and on the core, the $H^3$ estimate of
Lemma~\ref{lem:linear-elliptic} controls the $H^1$ norm of a term of second order,
and its traces at the end--points are products of small smooth functions of time with
the traces of the second derivatives, of the slopes and of the values, which belong
to $H^{1/4}_\nu$. On the core, the condition $X_y(0)=0$, which holds since $X$
belongs to $\E^\sharp_{\nu,0}$, and the fundamental theorem of calculus give
$\|X_y\|_{L^2(0,\overline q)}\leqslant\overline q\|X_{yy}\|_{L^2(0,\overline q)}$,
hence
\[
\|\upsilon(\overline q)yX_y\|_{H^1(0,\overline q)}\leqslant C\overline q
\|X_{yy}\|_{L^2(0,\overline q)}\,.
\]
The value of this term at the $3$--point is $\upsilon(\overline q)\overline q
X_y(\overline q)=\overline q_\tau X_y(\overline q)$, where $\overline q_\tau$ and its
norms as a multiplier are of order $a$ and the slope belongs to $H^{3/4}_\nu$, hence
the contribution of the core to $B_D\mathcal KX$ is controlled in $H^{1/4}_\nu$,
while the contributions of the long curves are controlled by their traces.
\end{proof}

The terms of the linearized equation which are not in $A_\tau$ are of the kinds
considered in Lemma~\ref{lem:linear-perturbations}. To write them, we let
$T_j^{\mathrm{ref}}$ be the maps of Section~\ref{sec:actualfamily}, with variables
$s_1=s_3=x$ and $s_2=Y$, we write $X_2=U$, $h_j=\partial_{s_j}T_j^{\mathrm{ref}}$ and
\[
d_j^{\mathrm{ref}}(r,\tau)=\frac{\overline f_{j,r}(r,\tau)\,
\mathcal S[\overline f_j](r,\tau)}{1+\overline f_{j,r}(r,\tau)^2}\,,
\]
and we let
\[
(\mathcal K_\tau X)_j=\frac{\partial_\tau T_j^{\mathrm{ref}}
+d_j^{\mathrm{ref}}(T_j^{\mathrm{ref}},\tau)}{\sigma_jh_j}\,\partial_{s_j}(\sigma_jX_j)
-\frac{\partial_\tau\sigma_j}{\sigma_j}X_j
\]
on the lens, core and boundary curves up to $L$, and $\mathcal K_\tau X=0$ on
$[L,+\infty)$, where the time derivatives are taken at fixed $s_j$. Indeed, if
$\eta_j(T_j^{\mathrm{ref}}(s,\tau),\tau)=\sigma_j(s,\tau)X_j(s,\tau)$ is the variation of
the graph in the original variable, its time derivative at fixed $r$ is
$\partial_\tau(\sigma_jX_j)-\partial_\tau T_j^{\mathrm{ref}}\,\partial_r\eta_j$, and the
linearized equation $\partial_\tau\eta_j=D\mathcal S[\overline f_j]\eta_j$, written by
means of formula~\eqref{eq:aux-divergence}, becomes $X_\tau+A_\tau X=\mathcal K_\tau X$.
The terms containing $d_j^{\mathrm{ref}}$, the time derivatives of the maps of the
long curves and the time derivatives of the amplitude factors are of the first kind,
by Lemma~\ref{lem:aux-coefficients} and inequality~\eqref{eq:aux-small-drift}, while on
the core $\partial_\tau T_2^{\mathrm{ref}}=\overline q_\tau Y$ gives the term of the
second kind. The difference between the coefficients of the reference boundary curve and
those of the auxiliary operator wherever $x<L$ and $\theta(x)\ne1$,
which is of order $b^2$, is kept in the right--hand side of the nonlinear equation,
together with the residuals of the reference network. We let
\[
\mathcal L_{\mathrm{lin}}X=\partial_\tau X+A_\tau X-\mathcal K_\tau X\,,
\]
and we keep the spectral projections and the norms associated with $A_\tau$. The
equation $\mathcal L_{\mathrm{lin}}X=F$ has auxiliary forcing $F+\mathcal K_\tau X$,
which enters the compatibility row~\eqref{eq:linear-compatibility-row} used in
the lift of the second jets.

We denote by $G_0^\sharp$ the inverse constructed in the previous subsections,
which gives both $X$ and $c$. The equation $\mathcal L_{\mathrm{lin}}X=F$ with
boundary data $(g_D,g_N)$ is then equivalent to
\[
(X,c)=G_0^\sharp(F+\mathcal KX,g_D,g_N)\,,
\]
and, by Lemma~\ref{lem:linear-perturbations}, if $a$ is small the map
$(X,c)\mapsto G_0^\sharp(\mathcal KX,0,0)$ has norm smaller than one, hence the
Neumann series converges in $\E^\sharp_{\nu,0}\times\R^2$. In each term of the
series the boundary data vanish, hence only the lift of the second jets changes, and
its initial value is zero, while $\ell_{01}$ does not depend on the forcing term. Thus
the sum of the series satisfies the initial selection~\eqref{eq:linear-affine-selection},
and since the forcing terms vanish on $[L,+\infty)$, it also satisfies the
conditions~\eqref{eq:linear-tail-phase}.

\begin{Teorema}\label{thm:inverse}
There are $a_0>0$ and $C_G<+\infty$ such that for every $0<a<a_0$ there is a bounded linear operator
\[
\G^\sharp:\D^\sharp_{\nu,\mathrm{adm}}\to\E^\sharp_{\nu,0}\times\R^2\,,
\qquad\|X\|_{\E^\sharp_\nu}+|c|\leqslant C_G\|(F,g_D,g_N)\|_{\D^\sharp_\nu}\,,
\]
such that $X$ solves the equation $\mathcal L_{\mathrm{lin}}X=F$ with the boundary
conditions $B_DX=g_D$ and $B_1X=g_N$, and satisfies the initial
selection~\eqref{eq:linear-affine-selection} and the
conditions~\eqref{eq:linear-tail-phase}. In particular, its image is contained in the
space $\mathfrak E_{\mathrm{OU}}$ of Definition~\ref{def:phase}. The same $C_G$ applies to all these $a$ and all rescaled times.
\end{Teorema}
\begin{proof}
The existence and the estimate follow from the previous construction. The
solution is unique among the solutions in $\E^\sharp_{\nu,0}$ satisfying the
selection~\eqref{eq:linear-affine-selection}: for the symmetric operator, after
subtracting the lift, this follows from the uniqueness of the inverse on the
halfline, and for the perturbed operator from the convergence of the Neumann
series. The conditions~\eqref{eq:linear-tail-phase} are preserved in the limit by the
continuity of the traces.
\end{proof}

\section{The nonlinear inner problem}\label{sec:nonlinear}

In this section we write the flow of the networks close to the reference network
as a fixed point problem for the inverse of Theorem~\ref{thm:inverse}, and we estimate
the nonlinear terms. We work with the variations of the three graphs in the original
variables, that is, with the functions $\sigma_jX_j$ of
Section~\ref{sec:actualfamily}, composed with the inverse of the maps
$T_j^{\mathrm{ref}}$, which we still denote by $X_j$ in the first subsection: the
amplitude factors and the maps are applied again when we insert the resulting data
in the norm~\eqref{eq:strong-data-norm}, and they are bounded together with their
inverses, also as multipliers in time.

\subsection{The equations in coordinates moving with the \texorpdfstring{$3$--point}{3-point}}

The actual $3$--point is the point $(p,q)=(\overline p+\alpha,\overline q+\beta)$,
where the displacement $(\alpha,\beta)$ is determined by the values of the
variations of the lens and boundary curves at the $3$--point through the equations
\begin{equation}\label{eq:position-map}
X_{1,b}=\beta-\big(\overline u(\overline p+\alpha)-\overline q\big)\,,\qquad
X_{3,b}=\beta-\big(\overline w(\overline p+\alpha)-\overline q\big)\,,
\end{equation}
where $X_{1,b}=X_1(\overline p,\tau)$ and $X_{3,b}=X_3(\overline p,\tau)$ are the values
at the common end--point $\overline p$ of the reference intervals of the variations of the
lens and boundary curves, in the original variables of this subsection, that is, the values
$\sigma_1X_1(l)$ and $\sigma_3(l)X_3(l)$ in the notation of
Section~\ref{sec:actualfamily}. These equations express the fact that the actual lens
and boundary curves pass through the actual $3$--point. Subtracting the two equations we obtain a scalar equation for
$\alpha$, whose derivative $\overline w_x-\overline u_x$ is bounded away from zero,
uniformly for small $a$, and then the second equation gives $\beta$. Hence, by the
implicit function theorem, $(\alpha,\beta)$ is a smooth function of the traces
$(X_{1,b},X_{3,b})$ in a fixed neighborhood of zero, with uniformly bounded
derivatives of every order. By the one--dimensional product and chain rules in
fractional Sobolev spaces, which can be proved by differentiating once and using
the inclusion $H^{5/4}H^{1/4}\subseteq H^{1/4}$, for every $X$ in the ball of
radius $r$ of $\mathfrak E_{\mathrm{OU}}$ we have
\begin{equation}\label{eq:position-bounds}
\|\alpha\|_{H^{5/4}_\nu}+\|\beta\|_{H^{5/4}_\nu}\leqslant Cr\qquad\text{and}\qquad
\|\beta/\overline q\|_{H^{5/4}_{\nu-\lambda}}\leqslant Cr/a\,,
\end{equation}
and the analogous estimates hold for the differences, with the same constants. The
second estimate follows from the first one, since the multiplication by
$e^{-\lambda\tau}/\overline q$, which is of order $a^{-1}$, has uniformly bounded
derivatives. For the differences, let $G$ be the smooth map
$(X_{1,b},X_{3,b})\mapsto(\alpha,\beta)$, which depends smoothly also on $\tau$, through
the reference network, and let $\zeta_1,\zeta_2$ be the traces of two corrections: then
\[
G(\zeta_1)-G(\zeta_2)=\Big(\int_0^1DG\big(\zeta_2+\xi(\zeta_1-\zeta_2)\big)\,d\xi\Big)
(\zeta_1-\zeta_2)\,,
\]
where the averaged derivative is a bounded multiplier on $H^{5/4}$, by the same chain
rule, and we put the exponential weight on the difference $\zeta_1-\zeta_2$.

If $r/a$ is small, we describe the actual network by means of the maps
\[
T_1(s)=\frac p{\overline p}\,s\,,\qquad T_2(s)=\frac q{\overline q}\,s\,,\qquad
T_3(s)=s+\alpha\rchi_0(s)\,,
\]
where $\rchi_0$ is the cut--off function of Section~\ref{sec:actualfamily}, extended by
the value one to the left of $l$, so that it is equal to one near $\overline p$ and
vanishes beyond $L$. These are orientation preserving diffeomorphisms of the reference
intervals onto the actual ones (they are not the maps of
Section~\ref{sec:actualfamily}, which we denote by $T_j^{\mathrm{ref}}$ as in
Section~\ref{sec:linear} and which take the fixed intervals onto the reference ones),
and we define the
variations by subtracting the graphs in the original variables,
\[
X_j(s,\tau)=(f_j-\overline f_j)\big(T_j(s,\tau),\tau\big)\,,
\]
where $f_1=u$, $f_2=v$, $f_3=w$ are the graph functions of the actual network.
Letting $h_T=\partial_sT$, $V=\partial_\tau T$ and $S=\overline f_x(T)+X_s/h_T$, which is
the slope of the actual graph at the point $T(s)$, a direct computation, based on
the equation $f_\tau=\mathcal S[f]$, gives
\begin{equation}\label{eq:nonlinear-exact}
\begin{split}
X_\tau={}&\frac{a_0(S)}{h_T^2}X_{ss}+\Big(\frac{V}{h_T}-\frac{a_0(S)\partial_sh_T}{h_T^3}
-\frac{T}{2h_T}\Big)X_s+\frac X2\\
&+\big[a_0(S)-a_0(\overline f_x(T))\big]\overline f_{xx}(T)-\overline R_f(T)\,,
\end{split}
\end{equation}
where $\overline R_f=\overline f_\tau-\mathcal S[\overline f]$ is the residual of the
reference graph. Here the time derivative is taken at fixed $s$, that is, at a fixed
point of the reference curve, as the time derivative of $\eta_j$ at fixed $r$ in
Section~\ref{sec:linear}. If $X=0$, then $T$ is the identity, $h_T=1$ and $V=0$, and the
linearization at $X=0$ of the right--hand side of equation~\eqref{eq:nonlinear-exact}, with $T$
equal to the identity, is
\[
D\mathcal S[\overline f]X=a_0(\overline f_x)X_{ss}
+\Big(a_0'(\overline f_x)\overline f_{xx}-\frac s2\Big)X_s+\frac X2\,,
\]
where $\overline f_x$ and $\overline f_{xx}$ without argument are evaluated at $s$.
Subtracting it, we write equation~\eqref{eq:nonlinear-exact} as
$X_\tau=D\mathcal S[\overline f]X+\mathcal N(X)$, where
\[
\begin{split}
\mathcal N(X)={}&\Big(\frac{a_0(S)}{h_T^2}-a_0(\overline f_x)\Big)X_{ss}
+\Big(\frac V{h_T}-\frac{a_0(S)\partial_sh_T}{h_T^3}-\frac T{2h_T}+\frac s2\Big)X_s\\
&+\big[a_0(S)-a_0(\overline f_x(T))\big]\overline f_{xx}(T)
-a_0'(\overline f_x)\overline f_{xx}X_s-\overline R_f(T)\,.
\end{split}
\]
The map $T$ depends on $X$ through the displacement $(\alpha,\beta)$. We have
$\mathcal N(0)=-\overline R_f$, and the derivative of $\mathcal N$ at $X=0$ is
$\dot X\mapsto-\partial_s\overline R_f\,\dot T$, where $\dot T$ is the corresponding
variation of the map $T$. Indeed, the first two brackets vanish at $X=0$ and multiply
derivatives of $X$, hence they do not contribute to the derivative. The derivative of
the third term is $a_0'(\overline f_x)\overline f_{xx}\dot X_s$, since the displacement
$\dot T$ of the argument of $\overline f_x$ appears in both terms of the difference and
cancels, and it cancels with the fourth term, while the last term gives
$-\partial_s\overline R_f\,\dot T$. Hence, apart from the residual of the reference
network, $\mathcal N$ contains only terms which are at least quadratic in the
correction and the linear term $-\partial_s\overline R_f\,\dot T$, where
$\dot T=s\dot\beta/\overline q$ on the core curve, $\dot T=s\dot\alpha/\overline p$ on the
lens curve and $\dot T=\dot\alpha\rchi_0$ on the boundary curve, $(\dot\alpha,\dot\beta)$ being
the derivative of the displacement at $X=0$. This linear term is estimated in the next
subsection, by means of the estimates~\eqref{eq:graph-core-residual}, as a part of the
difference $\overline R_f(T)-\overline R_f$.

Passing to the fixed intervals by the maps $T_j^{\mathrm{ref}}$ and applying the
amplitude factors, by formula~\eqref{eq:aux-divergence} and by the computation at the
end of Section~\ref{sec:linear}, after Lemma~\ref{lem:linear-perturbations}, the
operator $\partial_\tau-D\mathcal S[\overline f]$ becomes $\mathcal L_{\mathrm{lin}}$, up
to the difference between the geometric and the auxiliary coefficients on the closure
of $\{x<L\,\,\vert\,\,\theta(x)\ne1\}$, which is a linear term of order $b^2$. Hence, on every
physical inner interval, the forcing term $F$ of the linear problem is obtained from
$\mathcal N(X)$ by composing with $T_j^{\mathrm{ref}}$ and dividing by $\sigma_j$, plus
this linear term of order $b^2$, which is kept in the forcing. Equivalently, we take the
complete transformed right--hand side of equation~\eqref{eq:nonlinear-exact} and subtract
$-A_\tau X+\mathcal K_\tau X$. On the auxiliary continuation $x>L$ we set the
forcing equal to zero. The difference between the geometric and the auxiliary
coefficients includes any collar on which $\theta=0$:
there $a_0(\overline w_x)-1=O(b^2)$, with the same bound for the fixed
coefficient derivatives used below. The one--sided forcing trace at $L^-$
is included in the norm~\eqref{eq:strong-data-norm}.

The boundary conditions must be normalized so that their linearizations are exactly
the rows $B_D$ and $B_1$. Denoting by $e_j$ the variations $X_j$ defined above,
the remaining concurrency condition, for the core curve, is
\[
R_D=e_{2,b}-\alpha+\overline v(\overline q+\beta)-\overline p=0\,,
\]
since $e_{2,b}=v(q)-\overline v(q)$ and $v(q)=p$ is the condition that the core curve
passes through the $3$--point. We let $s_{\mathrm{act}}$, $t_{\mathrm{act}}$ and
$m_{\mathrm{act}}$ be the slopes of the actual lens, core and boundary curves at the
$3$--point, which are given by $\overline f_j'(T_j)+e_{j,s}/h_{T_j}$, we let $\omega_j$ be
the quantities of Section~\ref{sec:actualfamily}, computed on the reference network,
and we define
\begin{equation}
\mathfrak B_D=-\frac{2R_D}{\omega_2}\qquad\text{and}\qquad
\mathfrak B_1=\begin{pmatrix}\big(s_{\mathrm{act}}-H_1(m_{\mathrm{act}})\big)/\omega_1^2\\
-\big(t_{\mathrm{act}}-H_2(m_{\mathrm{act}})\big)/\omega_2^2\end{pmatrix}\,,
\end{equation}
so that the actual network satisfies all the conditions at the $3$--point if and only
if $\mathfrak B_D=0$ and $\mathfrak B_1=0$. The derivatives of these maps at $X=0$
are exactly $B_D$ and $B_1$. Indeed, at first order we have
$e_1/\omega_1-e_2/\omega_2-e_3/\omega_3=-R_D/\omega_2$, by formula~\eqref{eq:aux-normals},
and the left--hand side is $\frac12B_DX$, by the choice of the amplitude factors.
For the angle conditions, we use the identities $H_1'(m)/\omega_1^2=1/\omega_3^2$ and
$H_2'(m)/\omega_2^2=-1/\omega_3^2$ at the slopes of the reference network, which
follow by differentiating the relations $H_1(\tan\phi)=\tan(\phi-\pi/3)$ and
$H_2(\tan\phi)=\cot(\phi+\pi/3)$: the linearizations of the two components of
$\mathfrak B_1$ are then $\vartheta_1-\vartheta_3$ and $\vartheta_2-\vartheta_3$, in the
notation of Section~\ref{sec:actualfamily}, that is, the two rows in
formula~\eqref{eq:aux-BN}. Without the normalizing factors, the linearizations would
differ from the rows of the linear problem by terms of order one. We then let
\[
g_D=B_DX-\mathfrak B_D(X)\qquad\text{and}\qquad g_N=B_1X-\mathfrak B_1(X)\,,
\]
in the fixed coordinates, which vanish together with their derivatives at $X=0$, so
that the equations $B_DX=g_D$ and $B_1X=g_N$ of the linear problem are exactly the
nonlinear conditions at the $3$--point. All the denominators appearing in these
expressions are bounded away from zero, and the formulas define the data for every
correction in the ball, without assuming any nonlinear condition.

\subsection{Estimates of the forcing term}

On the core curve, the condition $X_y(0)=0$ on the axis implies
\begin{equation}\label{eq:core-Poincare}
\|X_y\|_{L^\infty(0,\overline q)}\leqslant\sqrt{\overline q}\,\|X_{yy}\|_{L^2(0,\overline q)}
\qquad\text{and}\qquad
\|X_y\|_{L^2(0,\overline q)}\leqslant\overline q\,\|X_{yy}\|_{L^2(0,\overline q)}\,,
\end{equation}
and, rescaling the Gagliardo--Nirenberg inequality on the unit interval, for every
$f\in H^1(0,\overline q)$ we have
\begin{equation}\label{eq:core-square-GN}
\|f^2\|_{L^2(0,\overline q)}\leqslant C\big(\overline q^{-1/2}\|f\|_{L^2}^2
+\|f\|_{L^2}^{3/2}\|f_y\|_{L^2}^{1/2}\big)\,,
\end{equation}
where the first term on the right--hand side cannot be omitted on a short interval.
Applying this inequality to $f=X_{yy}$ and using the pointwise bound on
$e^{\nu\tau}\|X_{yy}\|_{L^2}$ and the integral bound on $\|X_{yyy}\|_{L^2}$, both
contained in the norm of $\E^\sharp_\nu$ by Lemma~\ref{lem:linear-elliptic}, we obtain
\begin{equation}\label{eq:core-square-estimate}
\|X_{yy}^2\|_{L^2_\nu L^2}\leqslant C\big(1+a^{-1/2}\big)r^2\,.
\end{equation}
Indeed, the square of the contribution of the first term is at most
$Ca^{-1}r^4\int_0^{+\infty}e^{-(2\nu-\lambda)\tau}\,d\tau$, since
$\overline q^{-1}\leqslant Ca^{-1}e^{\lambda\tau}$, while the second term contributes at most
$r^3\int_0^{+\infty}e^{-\nu\tau}\|X_{yyy}\|_{L^2}\,d\tau\leqslant Cr^4$, by the
Cauchy--Schwarz inequality. The same argument gives the bilinear estimate for the
differences.

The factor $h_T^{-2}$ of the principal term and all the ratios between the actual
and the reference lengths differ from one by at most $Cr/a$, by
inequality~\eqref{eq:position-bounds}. Differentiating once in space the principal
coefficient we obtain bounded derivatives of the reference network multiplied by
first derivatives of the correction, and the product $X_{yy}^2$ just estimated, and
by the Taylor formula with integral remainder for $a_0$ these remarks also apply to
the differences: every term of the remainder contains either two factors depending
on the correction or a factor $\beta/\overline q$ multiplying the correction. On the
fixed bounded parts of the long curves the same computation uses the usual product
estimates in $H^1$ and inequality~\eqref{eq:core-square-GN} on an interval of fixed
length.

On the core curve, the transport term which is not contained in the linear operator
is due to the motion of the height of the $3$--point with respect to the reference. Letting
\[
d=\beta_\tau-\beta\,\frac{\overline q_\tau}{\overline q}\qquad\text{and}\qquad
\varrho=1+\frac\beta{\overline q}=\frac q{\overline q}\,,
\]
so that $\varrho_\tau=d/\overline q$, this term is
\begin{equation}\label{eq:unknown-transport}
\frac{V}{h_T}X_y=\frac{d}{\overline q\varrho}\,yX_y\,.
\end{equation}
By inequality~\eqref{eq:core-Poincare}, its $H^1$ norm on $(0,\overline q)$ is bounded
by $C|d|\,\|X_{yy}\|_{L^2}$, the factor $\overline q^{-1}$ being compensated by the
factor $y$ and by the Poincar\'e inequality. Moreover $d\in H^{1/4}_\nu\subseteq L^4$,
with $\|e^{\nu\tau}d\|_{L^4}\leqslant Cr$, while, letting
$\mathfrak k_X(\tau)=\|X_{yy}(\tau)\|_{L^2(0,\overline q)}$, we have
$\|e^{\nu\tau}\mathfrak k_X\|_{L^\infty\cap L^2}\leqslant Cr$, hence
$\|\mathfrak k_X\|_{L^4}\leqslant Cr$ and $\|e^{\nu\tau}d\,\mathfrak k_X\|_{L^2}\leqslant Cr^2$.
The function $\varrho^{-1}-1$ belongs to $H^{5/4}$ with norm of order $r/a$, hence
$\varrho^{-1}$ is a bounded multiplier, and the difference of the multipliers associated
with two corrections is bounded by $Ca^{-1}\|\Delta X\|_{\mathfrak E}$, where
$\Delta X$ is the difference of the corrections. Estimating separately the
variations of the three factors of $d\varrho^{-1}X_y$, the variations of $d$ and of
$X_y$ contribute $Cr\|\Delta X\|_{\mathfrak E}$, and the variation of $\varrho^{-1}$
contributes $C(r^2/a)\|\Delta X\|_{\mathfrak E}$, which is smaller if $r/a$ is small.
The transport terms on the long curves have the same structure, without short
lengths.

For the residual of the reference core curve evaluated at the actual coordinates, the
mean value theorem and the estimates~\eqref{eq:graph-core-residual} give
\[
\big\|\partial_y\big(\overline R_v(\varrho y)-\overline R_v(y)\big)\big\|_{L^2(0,\overline q)}
\leqslant C\overline q^{\,5/2}|\beta|\,,
\]
since the difference of the derivatives is of order $|\beta|y^3/\overline q$, while
the difference of the values is bounded by $C\overline q^{\,7/2}|\beta|$ in $L^2$. Hence
these terms are Lipschitz with constant $Ca^{5/2}$ in the bulk and $Ca^3$ at the
$3$--point. On the fixed parts of the long curves the derivatives of the reference
residuals are of order $b^3$, and the mean value theorem bounds the differences of
their compositions by $Ca^3\|\Delta X\|_{\mathfrak E}$, also for their traces, while
the difference between the coefficients of the reference boundary curve and those of
the Ornstein--Uhlenbeck operator contributes a linear term with coefficient $Ca^2$.

\subsection{Traces of the forcing term and boundary data}

At the end--points we use the products of one--dimensional Sobolev spaces in time
\begin{equation}\label{eq:time-products}
H^{3/4}H^{1/4}\subseteq H^{1/4}\,,\qquad H^{3/4}H^{3/4}\subseteq H^{3/4}\,,\qquad
H^{5/4}H^{1/4}\subseteq H^{1/4}\,,
\end{equation}
which follow, for instance, from the characterization of the norms by difference
quotients and from the fact that the functions in $H^s$, with $s>1/2$, are bounded
multipliers on $H^\sigma$ for $0\leqslant\sigma\leqslant s$, as one can see by splitting the
Fourier convolution according to which frequency is larger and using the
Cauchy--Schwarz inequality with the weight $\langle\xi\rangle^{-s}$, which is square
integrable (see~\cite{BCD}). These inclusions hold on the halfline by means of a
bounded extension operator. In a weighted product we put the factor $e^{\nu\tau}$ on
the factor which we estimate in the weighted norm and we use the other one as an
unweighted multiplier.

In the terms which are at least quadratic in the correction, the coefficient of a
second derivative at an end--point of a long curve belongs to $H^{3/4}$, with norm of
order $r/a+r$, hence its product with the second derivative, which belongs to
$H^{1/4}_\nu$, belongs to $H^{1/4}_\nu$. The small known linear terms identified
above are estimated in the same way. At the end--point of the core curve, the
transport term~\eqref{eq:unknown-transport} is $d\varrho^{-1}$ multiplied by the slope
of the correction, that is, the product of a function in $H^{1/4}$ and a function in
$H^{3/4}$, and the transport terms at the end--points of the long curves have the same
structure. At the same end--point, the principal term of the forcing is the product of
the coefficient $c=a_0(S)h_T^{-2}-a_0(\overline v_y)$, where $h_T=\varrho$,
$S=\overline v_y(q)+X_y(\overline q,\cdot)/\varrho$ and $\overline v_y$ is evaluated at
$\overline q$, and of the second derivative $X_{yy}(\overline q,\cdot)$. By
inequality~\eqref{eq:position-bounds}, since $\nu>\lambda$, the function
$\varrho-1=\beta/\overline q$ belongs to $H^{5/4}$ with norm at most $Cr/a$ and $\beta$
belongs to $H^{5/4}$ with norm at most $Cr$, while the slope $X_y(\overline q,\cdot)$ of
the correction belongs to $H^{3/4}_\nu$. Since $c$ is a smooth function of these three
quantities and of $\tau$, which vanishes when they vanish, the chain rule and the
inclusions~\eqref{eq:time-products} give $c\in H^{3/4}$, with norm of order $r/a+r$. The
second derivative $X_{yy}(\overline q,\cdot)$ is, up to the amplitude factor $\sigma_2$,
the trace $D_2^2U(1)$ in formula~\eqref{eq:linear-core-traces}, which belongs to
$H^{1/4}_\nu$ and is one of the traces in the norm~\eqref{eq:strong-output-norm},
since the set $\mathcal J$ contains the end--point of the core curve. Hence the product
belongs to $H^{1/4}_\nu$, with norm at most $C(r/a+r)r$. For two corrections $X$ and
$\widetilde X$, with coefficients $c$ and $\widetilde c$, we write
$cX_{yy}-\widetilde c\widetilde X_{yy}=(c-\widetilde c)X_{yy}
+\widetilde c\,(X_{yy}-\widetilde X_{yy})$, where
$\|c-\widetilde c\|_{H^{3/4}}\leqslant C(1+a^{-1})\|\Delta X\|_{\mathfrak E}$, by the
estimates for the differences in inequality~\eqref{eq:position-bounds}. This gives the
contribution of the core curve to the row $B_DF-\partial_\tau g_D$. Hence the traces of the forcing term have the regularity required by the
norm~\eqref{eq:strong-data-norm}.

The nonlinear part of the concurrency condition is quadratic in the values and in
the displacement of the $3$--point, which belong to $H^{5/4}$, hence its time
derivative belongs to $H^{1/4}$ and $B_DF-\partial_\tau g_D$ has the required
regularity. The nonlinear parts of the angle conditions are quadratic in the slopes,
which belong to $H^{3/4}$, and in the displacements, which belong to $H^{5/4}$, and
the only coefficient containing an inverse length is $\varrho^{-1}$, in the slope of the
core curve, which differs from one by $O(r/a)$. This gives the estimates of $g_N$ in
$H^{3/4}_\nu$.

Finally, the part of the forcing term which does not depend on the correction comes
from the residuals of the reference network. On the long curves these residuals and
all their traces are of order $b^3$, while on the core curve their $H^1$ norm is of
order $\overline q^{\,7/2}$ and their value at the $3$--point is of order
$\overline q^{\,4}$, and the weights are integrable since $\nu<3\lambda$. Since the
reference network satisfies exactly the conditions at the $3$--point, its boundary
data vanish. We summarize these estimates in the following proposition, where we
denote by $\mathcal F_{\mathrm{in}}(X,c)$ the data $(F,g_D,g_N)$ of the inner problem
defined above, in which the data of the two jumps at $L$, of the values and of the
first derivatives, are zero: the datum $-j$ of the jump of the first derivatives is
added in Section~\ref{sec:fixedpoint}, and it is estimated separately in
Theorem~\ref{thm:outer}.

\begin{proposizione}\label{prop:inner-map}
If $r/a$ is sufficiently small, the map $\mathcal F_{\mathrm{in}}$ is defined on the
ball of radius $r$ of $\mathfrak E_{\mathrm{OU}}$ and
\begin{equation}\label{eq:inner-map-bounds}
\|\mathcal F_{\mathrm{in}}(0)\|_{\D^\sharp_\nu}\leqslant C_La^3\qquad\text{and}\qquad
\operatorname{Lip}(\mathcal F_{\mathrm{in}})\leqslant C_L\big(r/a+r/\sqrt a+r+a^{5/2}
+a^2\big)\,,
\end{equation}
where the norms include the forcing term, both rows of boundary data, the
compatibility row and all the traces of the forcing term at the end--points of the
long curves.
\end{proposizione}
\begin{proof}
The estimates of the forcing term in the bulk follow from
inequality~\eqref{eq:core-square-estimate}, from the estimate of the transport
term~\eqref{eq:unknown-transport}, from the estimates of the compositions of the
residuals and from the expansion of the principal coefficient, while the other
components of the data are estimated by the previous discussion. The Lipschitz
estimates follow by applying each bilinear estimate to a difference, replacing one
factor by the difference and bounding the other one by $r$, and by the Taylor formula
with integral remainder for the smooth coefficients.
\end{proof}

\section{The boundary curves}\label{sec:outer}

In this section we construct the part of the boundary curves between the abscissa $L$
and the fixed end--points, on the interval $[L,R(\tau)]$, which expands in the rescaled
variables, and we estimate the difference $j$ between its slope at $L$ and the
slope of the auxiliary continuation of the inner problem (see
Figure~\ref{fig:virtual-and-physical-tail}). All the constants of this section are
independent of the parameter $a$, of the radius $R_0$ and of the length
of the time interval, while they may depend on $L$, on the profiles of
Section~\ref{sec:reference}, on the exponents in formula~\eqref{eq:weights} and on
a constant $C_*$ fixed in Section~\ref{sec:fixedpoint}, with the exception of the
constant of the estimate for zero data in Theorem~\ref{thm:outer}, which does not
depend on $C_*$. When a construction on a
bounded time interval uses constants depending on that interval, we say it
explicitly.

\subsection{Data and the equation of the angle}

We fix $L\geqslant6$ as in Section~\ref{sec:reference} and we let
\[
\varpi=\frac L2\,,\qquad B=-\partial_{xx}+\frac x2\partial_x\,,\qquad A_O=B-\frac12\,.
\]
We recall that $0<\nu_{\mathrm{out}}<\lambda$ and $2\lambda<\nu<1/2$. For
$x\geqslant L$ the boundary curve of the reference network is the graph of
\begin{equation}\label{eq:out-reference}
w_*(x,\tau)=ae^{-\lambda\tau}W_1(x)+a^2e^{-2\lambda\tau}W_2(x)\,,\qquad
\text{which satisfies}\quad(\partial_\tau+A_O)w_*=0\,,
\end{equation}
and, by inequality~\eqref{eq:reference-tail}, for every integer $m\geqslant0$ we have
\begin{equation}\label{eq:out-reference-derivatives}
|\partial_x^mW_j(x)|\leqslant C_{m,L}(1+x)^{1+2j\lambda-m}\qquad\text{for }j=1,2\
\text{and}\ x\geqslant L\,.
\end{equation}

The data of the outer problem are a pair $\mathfrak d=(\zeta,c)$, where
$\zeta\in H^{5/4}_\nu(\R_+)$ is the value at $L$ of the inner correction and $c\in\R^2$
gives its initial value on $[L,+\infty)$, which is the function $\psi_c=\iota_0c$, and
they satisfy the compatibility condition $\zeta(0)=\psi_c(L)$. We call such pairs
admissible and we let $N(\mathfrak d)=\|\zeta\|_{H^{5/4}_\nu}+|c|$. By
Lemma~\ref{lem:low-tail} we have
\begin{equation}\label{eq:out-low-tail}
\|\psi_c'\|_{H^1(\rho)}+\sum_{m=0}^3\sup_{x\geqslant L}(1+x)^{m-2\nu}
|\partial_x^{m+1}\psi_c(x)|\leqslant C_L|c|\,,
\end{equation}
and we always assume $N(\mathfrak d)\leqslant r=C_*a^3$. We let $V$ be the solution
of the problem
\[
(\partial_\tau+A_O)V=0\quad\text{in }(L,+\infty)\times(0,+\infty)\,,\qquad
V(L,\tau)=\zeta(\tau)\,,\qquad V(x,0)=\psi_c(x)\,,
\]
in the Gaussian space, which, for a correction in $\mathfrak E_{\mathrm{OU}}$, is
exactly its auxiliary continuation $X_+$, and we let
\[
g=w_*(L,\cdot)+\zeta\qquad\text{and}\qquad z^\infty=\partial_x(w_*+V)\,,
\]
which are the height and the slope of the inner curve at $L$, the latter computed on
the auxiliary continuation.

We let $R(\tau)=R_0e^{\tau/2}$, with $R_0\geqslant2L+4$, so that the abscissa $R(\tau)$
corresponds to the fixed abscissa $R_0$ in the original coordinates. We fix a smooth
function $\rchi$ with values in $[0,1]$, vanishing on $[0,1/2]$ and equal to one near
$1$, and we let
\begin{equation}\label{eq:out-flatten}
T_Rz(x,\tau)=z(x,\tau)+\rchi\big(x/R(\tau)\big)\big(z(R(\tau),\tau)-z(x,\tau)\big)\,,
\end{equation}
which coincides with $z$ near $L$ and is constant near $R(\tau)$. The initial slope
and the initial angle of the boundary curve are
\begin{equation}
s_0=T_{R_0}z^\infty(\cdot,0)\qquad\text{and}\qquad Z_0=\arctan s_0\,,
\end{equation}
where the cut--off is applied to the slope before taking the arctangent.

We fix a large constant $C_L$ and we let
\begin{equation}\label{eq:out-delta}
\delta=C_L\big(aR_0^{2\lambda}+rR_0^{2\nu}\big)\,,
\end{equation}
which will be assumed smaller than a constant $\delta_0>0$ depending only on the
fixed quantities above. Since $aR_0^{2\lambda}\leqslant C_L^{-1}\delta$, the term of order
$a^2$ of $w_*$ is dominated by the term of order $a$ on $[L,R(\tau)]$, and
formulas~\eqref{eq:out-reference-derivatives}, \eqref{eq:out-low-tail} and the
estimates $\partial_x^m[\rchi(x/R)]=O(R^{-m})$ give
\begin{gather}
\|Z_0\|_{H^1(\rho)}\leqslant C_L(a+r)\,,\qquad\|Z_0\|_{L^\infty}\leqslant\delta/4\,,
\\
|\partial_x^mZ_0(x)|\leqslant C_L\delta(1+x)^{-m}\qquad\text{for }0\leqslant m\leqslant3
\text{ and }x\geqslant L+1\,,\label{eq:out-initial-physical}
\end{gather}
where the factor $1/4$ is obtained by the choice of the constant in
formula~\eqref{eq:out-delta}. For instance, on the support of the derivatives of the
cut--off function the abscissas $x$ and $R_0$ are comparable, hence a term
$R_0^{-m}\psi_c'(R_0)$ is bounded by $C|c|(1+x)^{2\nu-m}$, and integrating such
polynomial bounds against $\rho$ we obtain the Gaussian estimates without factors
depending on $R_0$. These estimates also hold, with a different constant, after an
even reflection with respect to $R_0$, in an interval of length comparable to $R_0$
around it, since the initial slope is constant near $R_0$.

If $w$ is the height of the boundary curve and $Z=\arctan w_x$ is its angle,
differentiating with respect to $x$ the equation
\[
w_\tau=\frac{w_{xx}}{1+w_x^2}-\frac x2w_x+\frac12w
\]
and using the identity $Z_x=w_{xx}/(1+w_x^2)$, we see that the angle solves the problem
\begin{equation}\label{eq:out-angle}
\begin{cases}
Z_\tau=\cos^2Z\,Z_{xx}-\dfrac x2Z_x & \text{for }L<x<R(\tau)\,,\\
Z_x(L,\tau)-\varpi\tan Z(L,\tau)=g_\tau-g/2\,,\\
Z_x(R(\tau),\tau)=0\,,\qquad Z(x,0)=Z_0(x)\,.
\end{cases}
\end{equation}
The condition at $L$ is the equation for $w$ at $x=L$, where $w=g$. The condition at
$R(\tau)$ says that the curvature vanishes at the end--point and, as we will see at the
end of this section, it is equivalent to the fact that the end--point is fixed in the
original coordinates, while its height is determined by the solution.

For $0<\omega<1/2$ and $T>0$ we denote by $\|Z\|_{M_\omega(0,T)}$ the sum of the
quantities
\begin{equation}\label{eq:out-M}
\begin{gathered}
\|Z_\tau\|_{L^2_\omega L^2(\rho)}+\|Z_{xx}\|_{L^2_\omega L^2(\rho)}
+\|xZ_x\|_{L^2_\omega L^2(\rho)}+\|Z\|_{L^2_\omega L^2(\rho)}\,,\\
\sup_{0\leqslant\tau\leqslant T}e^{\omega\tau}\|Z(\tau)\|_{H^1(\rho)}
\qquad\text{and}\qquad\|Z(L,\cdot)\|_{H^{3/4}_\omega(0,T)}\,,
\end{gathered}
\end{equation}
where the spatial norms are computed on the actual interval $[L,R(\tau)]$ and the
norms in time on $(0,T)$ are the restriction norms of the corresponding spaces on the
halfline, so that the embeddings and the product estimates are uniform in $T$.

\subsection{The linear problem on the expanding interval}

\begin{lem}\label{lem:out-linear}
For every $z_0\in H^1((L,R_0),\rho\,dx)$, $f\in L^2_\omega L^2(\rho)$ and
$h\in H^{1/4}_\omega$, the problem
\[
z_\tau+Bz=f\,,\qquad z_x(L)-\varpi z(L)=h\,,\qquad z_x(R(\tau))=0\,,\qquad z(0)=z_0\,,
\]
has a unique strong solution, which satisfies
\begin{equation}\label{eq:out-linear-estimate}
\|z\|_{M_\omega(0,T)}\leqslant C_{L,\omega}\big(\|z_0\|_{H^1(\rho)}
+\|f\|_{L^2_\omega L^2(\rho)}+\|h\|_{H^{1/4}_\omega(0,T)}\big)\,,
\end{equation}
with a constant independent of $R_0$ and $T$. The same holds on the halfline
$x>L$, with the Gaussian integrability condition at infinity.
\end{lem}
\begin{proof}
The quadratic form associated with the homogeneous problem is
\[
b_R[z]=\int_L^R\rho z_x^2\,dx+\varpi\rho(L)z(L)^2\,.
\]
On the halfline, writing $\psi=e^{-x^2/8}z$ and integrating by parts, we have
\[
b_\infty[z]=\int_L^{+\infty}\Big(|\psi_x|^2+\Big(\frac{x^2}{16}-\frac14\Big)|\psi|^2\Big)
\,dx+\frac L4|\psi(L)|^2\,,
\]
hence $b_\infty[z]\geqslant d_*\|z\|_\rho^2$, with $d_*=L^2/16-1/4\geqslant2$. Extending a
function defined on $[L,R]$ by its constant value beyond $R$, we preserve the form and
increase the weighted norm, hence
\begin{equation}\label{eq:out-gap}
b_R[z]\geqslant d_*\|z\|_{L^2((L,R),\rho\,dx)}^2
\end{equation}
for every $R$, and this gap is much larger than the exponents $\omega$ that we use.

For homogeneous boundary data we let $v=e^{\omega\tau}z$, which satisfies
$v_\tau+(B-\omega)v=e^{\omega\tau}f$, and $E_\omega(v)=b_R[v]-\omega\|v\|_\rho^2$. When
we differentiate $E_\omega(v)$, the moving end--point gives no contribution to the
energy of the derivative, since $v_x(R)=0$, and the boundary terms at $L$ cancel by
the Robin condition, hence
\[
\frac{d}{d\tau}E_\omega(v)=2\big\langle(B-\omega)v,v_\tau\big\rangle_\rho
-\omega R'\rho(R)v(R)^2\,.
\]
Expanding the square of the equation, we obtain the identity
\begin{equation}\label{eq:out-energy}
\int_0^T\big(\|v_\tau\|_\rho^2+\|(B-\omega)v\|_\rho^2\big)\,d\tau+E_\omega(v(T))
+\omega\int_0^TR'\rho(R)v(R)^2\,d\tau=E_\omega(v(0))
+\|e^{\omega\tau}f\|_{L^2L^2(\rho)}^2\,,
\end{equation}
where the terminal energy and the term due to the moving end--point are nonnegative,
by inequality~\eqref{eq:out-gap}. Moreover, integrating by parts the term
$-\int_L^Rx\rho v_xv_{xx}$, which cancels the term containing $x^2v_x^2$, we obtain
\begin{equation}\label{eq:out-graph}
\|Bv\|_\rho^2=\|v_{xx}\|_\rho^2+\frac12\|v_x\|_\rho^2+\frac L2\rho(L)v_x(L)^2\,,
\end{equation}
and $xv_x/2=Bv+v_{xx}$. Formulas~\eqref{eq:out-gap}, \eqref{eq:out-energy}
and~\eqref{eq:out-graph} control all the terms of the norm~\eqref{eq:out-M}, except
the trace at $L$.

For an inhomogeneous Robin datum, we extend $e^{\omega\tau}h$ to the halfline with
its restriction norm and then by zero to negative times, which is a bounded
operation on $H^{1/4}$. In the variable $y=x-L$ we let $U$ be the function whose
Fourier transform in time is
\[
\widehat U(\xi,y)=-\frac{\widehat{e^{\omega\cdot}h}(\xi)\,e^{-\mu y}}{\mu+\varpi}\,,
\qquad\mu=(M+i\xi)^{1/2}\,,\quad\operatorname{Re}\mu>0\,,
\]
where $M>1$ is fixed, so that $U_y(0)-\varpi U(0)=e^{\omega\tau}h$. Since
$\operatorname{Re}\mu$, $|\mu|$ and $(1+|\xi|)^{1/2}$ are comparable, we have
\[
\|U_\tau\|_{L^2L^2_y}+\|U\|_{L^2H^2_y}+\|U(0,\cdot)\|_{H^{3/4}_\tau}\leqslant
C_L\|e^{\omega\cdot}h\|_{H^{1/4}}\,.
\]
For instance, the square of the multiplier of $U_{yy}$, integrated in $y$, is
comparable to $|\mu|^4/(|\mu+\varpi|^2\operatorname{Re}\mu)$, hence to
$(1+|\xi|)^{1/2}$, which is the weight of $H^{1/4}$. The function $U$ is causal, as in
Lemma~\ref{lem:linear-jet-lift}, hence it vanishes at $\tau=0$ in $H^1$. Multiplying
it by a cut--off function supported in $0\leqslant y<1$ we introduce errors supported in
a fixed interval, and subtracting $e^{-\omega\tau}U$ we reduce the problem to the
homogeneous case. The estimate of the trace at $L$ in $H^{3/4}$ follows from the
trace inequality on the fixed interval $[L,L+1]$, as in Section~\ref{sec:linear}: on
the whole time line, with $\kappa=(1+\xi^2)^{1/4}$, we have
\[
\kappa^3|\widehat u(\xi,L)|^2\leqslant C_L\big(\kappa^4\|\widehat u(\xi,\cdot)\|_{L^2}^2
+\|\partial_{xx}\widehat u(\xi,\cdot)\|_{L^2}^2\big)\,,
\]
and on a bounded time interval $(0,T)$ we extend the solution to the whole time line:
after $T$ by the solution of the heat equation on the fixed interval, with homogeneous
Neumann conditions, starting from the final value, and before $0$ by the reflection
$\tau\mapsto-\tau$ of the solution of the same problem starting from the initial
value. After a cut--off in time, the cost of this extension is controlled by the
initial and final $H^1$ norms, which appear in formula~\eqref{eq:out-energy}.

Finally, on a bounded time interval we construct the solution in the variable
$y=(x-L)/(R(\tau)-L)\in[0,1]$, where the coefficients are smooth in time and the
equation is uniformly parabolic. Freezing the coefficients at a given time, we obtain
a Sturm--Liouville operator: for $-a(y)u_{yy}-b(y)u_y$ it suffices to take the weight
$p/a$, where $p'/p=b/a$. Its form domain is $H^1$ and its domain is the subspace of
$H^2$ defined by the first order conditions at the end--points, and the expansion in
its eigenfunctions gives the $L^2$ maximal regularity with initial data in $H^1$, while
the data at $L$ in $H^{1/4}$ are treated by the previous lift. On short time intervals
the variations of the coefficients are small, the variations of the boundary
conditions are controlled by the gain from $H^{3/4}$ to $H^{1/4}$, and a contraction
argument gives the solution of the problem with variable coefficients. The
identity~\eqref{eq:out-energy} gives a finite $H^1$ norm at every time, hence the
solution can be continued, and it is unique by the same identity. Exhausting the time
halfline we obtain the solution on $[0,+\infty)$ and, in the same way, on the
halfline in space. The constants depending on the time interval are used only for
the existence, while the estimate~\eqref{eq:out-linear-estimate} has uniform
constants.
\end{proof}

\subsection{Products in time}

\begin{lem}\label{lem:out-products}
Let $F(u)=\tan u-u$. If $|u|\leqslant\delta\leqslant\delta_0$ and $0<\theta<1$, then
\begin{equation}\label{eq:out-weighted-cubic}
\|F(u)\|_{H^\theta_\omega}\leqslant C_{\theta,\omega}\delta^2\|u\|_{H^\theta_\omega}
\end{equation}
on the time halfline and, for $\theta=1/4$, also on $(0,T)$ with the restriction
norms, with a constant independent of $T$. If the functions $u_1,u_2$ have norm in
$H^{3/4}_{\nu_{\mathrm{out}}}$ at most $Ca$, then, for $s=1/4$ and for $s=3/4$,
\begin{equation}\label{eq:out-cubic-difference}
\|F(u_1)-F(u_2)\|_{H^s_\nu}\leqslant Ca^2\|u_1-u_2\|_{H^s_\nu}\,,
\end{equation}
and the same holds on bounded time intervals, with uniform constants.
\end{lem}
\begin{proof}
We let $v(t)=e^{\omega t}u(t)$ and $\Phi_t(q)=e^{\omega t}F(e^{-\omega t}q)$, so that
$e^{\omega t}F(u(t))=\Phi_t(v(t))$. For $|u|\leqslant\delta$ we have
$|F(u)|+|uF'(u)-F(u)|\leqslant C\delta^2|u|$ and $|F'(u)|\leqslant C\delta^2$. For
$t\geqslant s$ we write
$\Phi_t(v(t))-\Phi_s(v(s))=\big(\Phi_t(v(t))-\Phi_t(v(s))\big)
+\big(\Phi_t(v(s))-\Phi_s(v(s))\big)$, where all the intermediate arguments satisfy
the bound $|e^{-\omega t'}v(s)|\leqslant|u(s)|\leqslant\delta$, for $t'\geqslant s$. By the mean
value theorem and by integrating the derivative of $\Phi_{t'}(v(s))$ with respect to
$t'$, which is $\omega e^{\omega t'}\big(F(u')-u'F'(u')\big)$ with $u'=e^{-\omega t'}v(s)$,
we get
\[
|\Phi_t(v(t))-\Phi_s(v(s))|\leqslant C\delta^2\big(|v(t)-v(s)|+\min\{1,\omega|t-s|\}
|v(s)|\big)\,.
\]
Squaring this inequality and integrating it with the kernel $|t-s|^{-1-2\theta}$, the
second term gives a kernel integrable both at zero and at infinity, and together with
the bound in $L^2$ we obtain inequality~\eqref{eq:out-weighted-cubic}. For
$\theta=1/4$ we extend the function by zero outside $(0,T)$, since the multiplication
by the characteristic function of an interval is bounded on $H^{1/4}$, and this
operation preserves the bound on the amplitude and the equality $F(0)=0$.

For the differences we write $F(u_1)-F(u_2)=(u_1-u_2)G_F(u_1,u_2)$, with
$G_F(u_1,u_2)=\int_0^1\tan^2\big(u_2+\theta(u_1-u_2)\big)\,d\theta$. The norms of $u_1$
and $u_2$ in $H^{3/4}$ are of order $a$, hence, since $H^{3/4}(\R_+)$ is an algebra
and the power series of $\tan^2$ converges near zero, we have
$\|G_F(u_1,u_2)\|_{H^{3/4}}\leqslant Ca^2$. In one dimension the functions in $H^{3/4}$
are bounded multipliers on $H^{3/4}$ and on $H^{1/4}$, and putting the weight on the
factor $u_1-u_2$ we obtain inequality~\eqref{eq:out-cubic-difference}. On bounded
time intervals we use extensions with almost minimal norms in $H^{3/4}$, whose
suprema are also of order $a$, and the same argument applies.
\end{proof}

\subsection{Local existence and the compatibility at the corner}

We use the following local existence result. On a fixed bounded interval, a scalar
equation with a smooth positive diffusion coefficient $a(U)$, smooth lower order
coefficients and boundary conditions $U_y(0)=b(t,U(0))+h(t)$ and $U_y(1)=0$ has a
unique local solution in the space
\[
\mathcal M_T=H^1\big((0,T),L^2\big)\cap L^2\big((0,T),H^2\big)\subseteq C\big([0,T],H^1\big)\,,
\]
for initial data in $H^1$ with values in a compact set where the equation is
uniformly parabolic and for $h\in H^{1/4}(0,T)$, and no compatibility condition
between $h(0)$ and the initial data is required in these spaces. Indeed, writing
$\ell(\tau)=R(\tau)-L$ and $U(y,\tau)=Z(L+\ell(\tau)y,\tau)$, the problem becomes
\begin{equation}\label{eq:out-fixed-coordinate}
U_\tau=\frac{\cos^2U}{\ell^2}U_{yy}-\frac{L(1-y)}{2\ell}U_y\,,\qquad
U_y(0)=\ell\big(\varpi\tan U(0)+h\big)\,,\qquad U_y(1)=0\,,
\end{equation}
where the drift follows from the relation $\ell'=R/2$, and we do not claim any
uniform equivalence between these coordinates and the actual interval. We freeze
the principal coefficient at the initial data, which is continuous and positive in
one dimension, so that the construction in the proof of Lemma~\ref{lem:out-linear}
applies, and we subtract the solution $U^{(0)}$ of the linear problem with the
given initial data. The remainder vanishes at the initial time and satisfies
$\|U-U^{(0)}\|_{CH^1}\leqslant C\|U-U^{(0)}\|_{\mathcal M_T}$. In the difference
$[a(U)-a(U_0)](U-V)_{yy}+[a(U)-a(V)]V_{yy}$ of the principal terms for two functions
$U$ and $V$, the first coefficient is small on a small ball and a short time
interval, while in the second term $\|U-V\|_{L^\infty}\leqslant C\|U-V\|_{\mathcal M_T}$
and $\|U^{(0)}_{yy}\|_{L^2((0,T),L^2)}\to0$ as $T\to0$. At the boundary, the value
belongs to $H^{3/4}$ and, for a function $d$ with $d(0)=0$, the fractional Poincar\'e
inequality and a scaling argument give
$\|d\|_{H^{1/4}(0,T)}\leqslant CT^{1/2}\|d\|_{H^{3/4}(0,T)}$ for $0<T\leqslant1$
(indeed, if $D(s)=d(Ts)$ and $[\cdot]_{\dot H^{3/4}}$ is the Gagliardo seminorm, then
$[D]_{\dot H^{3/4}(0,1)}=T^{1/4}[d]_{\dot H^{3/4}(0,T)}$ and
$\|D\|_{H^{1/4}(0,1)}\leqslant C[D]_{\dot H^{3/4}(0,1)}$, since $D(0)=0$, while, scaling
back an extension of $D$ to the line, we have
$\|d\|_{H^{1/4}(0,T)}\leqslant CT^{1/4}\|D\|_{H^{1/4}(0,1)}$ for $T\leqslant1$), hence the
Lipschitz constant of the nonlinear boundary term is small, while the datum $h$ has a
lift whose norm in $\mathcal M_T$ tends to zero with $T$. A contraction argument then
gives the local solution, and the same argument continues it from every time at which
its $H^1$ norm is finite and its values stay in the region of uniform parabolicity.

For the comparison arguments below we first consider smooth data satisfying a
compatibility condition at the corner $(x,\tau)=(L,0)$. Keeping $c$ and $Z_0$ fixed,
we choose smooth functions $\zeta_n\to \zeta$ in $H^{5/4}_\nu$ with $\zeta_n(0)=\zeta(0)$ and with
the derivative at zero modified in such a way that $g_n=w_*(L,\cdot)+\zeta_n$ satisfies
\begin{equation}\label{eq:out-corner}
g_n'(0)=\frac{g(0)}2+Z_0'(L)-\varpi\tan Z_0(L)\,,
\end{equation}
which is the boundary condition at $L$ at the initial time. If a first approximation
requires a change $A_n$ of the derivative at zero, we add the function
$A_n\tau\rchi_0(\tau/\epsilon_n)$, where $\rchi_0$ is equal to one near zero, whose norm
in $H^{5/4}$ is of order $|A_n|\epsilon_n^{1/4}$, hence it tends to zero for a suitable
choice of $\epsilon_n$, while the value at zero does not change. We remark that we
impose only the nonlinear condition~\eqref{eq:out-corner}: the corresponding
condition for the linear problem satisfied by $\partial_xV$ would involve $s_0'(L)$
instead of $Z_0'(L)=s_0'(L)/(1+s_0(L)^2)$, and the two conditions cannot hold at the
same time. This is not a problem, since the linear problem has Robin data in
$H^{1/4}$, which do not need any compatibility condition, and both solutions have the
prescribed initial slopes at $L$.

A strong solution on $[0,T]$ is a function $Z$ such that the function $U$ of
formula~\eqref{eq:out-fixed-coordinate} belongs to $\mathcal M_T$ and satisfies the
equation almost everywhere and the boundary conditions in the sense of traces. For
such solutions we use the following comparison lemma, which requires no condition at
$L$ besides bounds on the values there.

\begin{lem}\label{lem:out-comparison}
Let $T>0$ and let $Z$ be a strong solution on $[0,T]$ of the problem
\[
Z_\tau=\cos^2Z\,Z_{xx}-\frac x2Z_x\quad\text{for }L<x<R(\tau)\,,\qquad
Z_x(R(\tau),\tau)=0\,,
\]
with values in a compact subset of $(-\pi/2,\pi/2)$. If $m\leqslant Z(x,0)\leqslant M$
for $L\leqslant x\leqslant R_0$ and $m\leqslant Z(L,\tau)\leqslant M$ for
$0\leqslant\tau\leqslant T$, then $m\leqslant Z(x,\tau)\leqslant M$ for
$L\leqslant x\leqslant R(\tau)$ and $0\leqslant\tau\leqslant T$.
\end{lem}
\begin{proof}
Since $-Z$ solves the same problem, it suffices to prove the lower bound. We let
\[
H_m(u)=\int_u^m(m-z)_+\sec^2z\,dz\qquad\text{and}\qquad
I(\tau)=\int_L^{R(\tau)}H_m\big(Z(x,\tau)\big)\,dx\,.
\]
The function $H_m$ is nonnegative, it vanishes exactly for $u\geqslant m$, and it is of
class $C^1$, with $H_m'(u)=-(m-u)_+\sec^2u$, which is Lipschitz continuous on the
range of $Z$. In the variable $y$ of formula~\eqref{eq:out-fixed-coordinate}, where the
interval is fixed, we have $I=\ell\int_0^1H_m(U)\,dy$ with
$U\in\mathcal M_T\subseteq C([0,T],H^1)$, hence the chain rule gives
$\partial_\tau H_m(U)=H_m'(U)U_\tau\in L^2((0,T),L^2)$, and $I$ is absolutely
continuous. Going back to the variable $x$, with $U_\tau=Z_\tau+\ell'yZ_x$ and
$\ell'=R'$, we obtain, for almost every $\tau$,
\[
I'=R'H_m\big(Z(R,\tau)\big)+\int_L^RH_m'(Z)Z_\tau\,dx\,.
\]
For almost every $\tau$ we have $Z(\cdot,\tau)\in H^2$, hence $(m-Z)_+\in H^1$, with
derivative $-Z_x$ on $\{Z<m\}$ and zero elsewhere, and $(m-Z)_+$ vanishes at $L$, since
$Z(L,\tau)\geqslant m$. Since $H_m'(Z)\cos^2Z=-(m-Z)_+$ and $Z_x(R,\tau)=0$, we have
\[
\int_L^RH_m'(Z)\cos^2Z\,Z_{xx}\,dx=-\int_L^R(m-Z)_+Z_{xx}\,dx
=-\int_{\{Z<m\}}|Z_x|^2\,dx\,,
\]
because the boundary terms vanish. Moreover, since $H_m(Z(L,\tau))=0$,
\[
-\int_L^RH_m'(Z)\frac x2Z_x\,dx=-\int_L^R\frac x2\,\partial_x\big[H_m(Z)\big]\,dx
=-\frac R2H_m\big(Z(R,\tau)\big)+\frac12I\,.
\]
By the equation and the relation $R'=R/2$, the contribution of the moving end--point
cancels, and
\[
I'=-\int_{\{Z<m\}}|Z_x|^2\,dx+\frac12I\leqslant\frac12I\,.
\]
Since $Z(\cdot,0)\geqslant m$, we have $I(0)=0$, hence $e^{-\tau/2}I$ is nonincreasing
and $I\equiv0$ on $[0,T]$. Thus $H_m(Z)=0$, that is $Z\geqslant m$, almost everywhere,
and everywhere by continuity.
\end{proof}

\subsection{Global existence and uniform bounds}

Let $Z_n$ be the solution with data $g_n$ and let $T>0$ be such that
$|Z_n|\leqslant\delta$ on the time interval $[0,T]$. With respect to the linear operator $B$, the nonlinear terms of
problem~\eqref{eq:out-angle} are
\[
(\cos^2Z_n-1)(Z_n)_{xx}\qquad\text{and}\qquad\varpi F(Z_n(L))\,,
\]
whose norms are bounded by $C_L\delta^2\|Z_n\|_{M_{\nu_{\mathrm{out}}}(0,T)}$, by
Lemma~\ref{lem:out-products} for the second one. Since
$\|g_n\|_{H^{5/4}_{\nu_{\mathrm{out}}}}\leqslant C(a+r)$, Lemma~\ref{lem:out-linear} gives,
after absorbing the nonlinear terms,
\begin{equation}\label{eq:out-background}
\|Z_n\|_{M_{\nu_{\mathrm{out}}}(0,T)}\leqslant C_L(a+r)\qquad\text{and}\qquad
\sup_{0\leqslant\tau\leqslant T}|Z_n(L,\tau)|\leqslant C_L(a+r)\,,
\end{equation}
with constants independent of $n$, $T$ and $R_0$, possibly discarding finitely many
approximations. Since $Z_n$ is a strong solution on $[0,T]$ with values in
$[-\delta,\delta]$, Lemma~\ref{lem:out-comparison}, applied with $M=-m$ equal to the
right--hand side below, gives
\[
\sup_{L\leqslant x\leqslant R(\tau),\,\tau\leqslant T}|Z_n(x,\tau)|\leqslant
\max\Big\{\|Z_0\|_{L^\infty}\,,\,\sup_{\tau\leqslant T}|Z_n(L,\tau)|\Big\}\,,
\]
and by the choice of the constant in formula~\eqref{eq:out-delta} and for $a$ small
the right--hand side is at most $\delta/2$. This improves the assumption, hence the
solution exists for all times. Indeed, if $T_*<+\infty$ were the maximal time of
existence, the interval would be bounded up to $T_*$, and the
estimate~\eqref{eq:out-background}, in the coordinates of
formula~\eqref{eq:out-fixed-coordinate}, would give a finite norm in $\mathcal M_{T_*}$,
with constants depending on $R_0$ and $T_*$, hence a limit in $H^1$ at $T_*$, with
values in the region of uniform parabolicity, and the local existence would continue
the solution beyond $T_*$. Thus the estimate~\eqref{eq:out-background} and the bound
$|Z_n|\leqslant\delta/2$ hold for every time.

\subsection{Estimates in the original variables}

\begin{lem}\label{lem:outer-local-scalar}
Let $Q_j=(-j,j)\times(-j^2,0]$, for $j=1,2$, and let $u$ be a strong solution in
$W^{2,1}_2(Q_2)$ of the equation $u_t=A(u)u_{yy}$, with $|u|\leqslant1$,
$0<a_*\leqslant A\leqslant a^*$ and $\|A\|_{C^1([-1,1])}\leqslant M$. There exist
$\alpha\in(0,1)$ and $C>0$, depending only on $a_*$, $a^*$ and $M$, such that
\[
\|u\|_{C^{2+\alpha,1+\alpha/2}(Q_1)}\leqslant C\,.
\]
For cylinders truncated by an initial time, the same conclusion holds with a constant
depending also on the $C^{2+\alpha}$ norm of the initial function on the larger
interval. Moreover, if $v$ is a strong solution in $W^{2,1}_2(Q_2)$ of the linear
equation $v_t=a(y,t)v_{yy}+c(y,t)v+f$, where $a$ is bounded from below by a positive
constant and $a$, $c$ have bounded $C^{\alpha,\alpha/2}$ norms, then
\[
\|v\|_{C^{2+\alpha,1+\alpha/2}(Q_1)}\leqslant C\big(\|v\|_{L^\infty(Q_2)}
+\|f\|_{C^{\alpha,\alpha/2}(Q_2)}\big)\,,
\]
with the $C^{2+\alpha}$ norm of the initial function added on the right--hand side in
the case of truncated cylinders.
\end{lem}
\begin{proof}
The H\"older estimate for scalar equations with measurable uniformly parabolic
coefficients shows that $A(u)$ is H\"older continuous, and then the linear Schauder
estimates apply; these are the local estimates of~\cite[Chapters~IV and~VII]{Lieberman},
in their interior versions and in their versions at the initial time. No regularity
of the data on the lateral boundary of the larger cylinder is involved, since the
estimates are on the smaller cylinder. A homogeneous Neumann condition on a fixed
lateral boundary is removed by an even reflection, and at the initial time this
requires the initial function to have an even extension of class $C^{2+\alpha}$,
which holds in our case, since the initial angle is constant near the fixed
end--point.
\end{proof}

We now pass to the original variables, letting
\[
r=xe^{-\tau/2}\,,\qquad t=1-e^{-\tau}\qquad\text{and}\qquad\phi(r,t)=Z(x,\tau)\,,
\]
so that problem~\eqref{eq:out-angle} becomes
\begin{equation}\label{eq:out-physical}
\phi_t=\cos^2\phi\,\phi_{rr}\quad\text{for }L\sqrt{1-t}<r<R_0\,,\qquad
\phi_r(R_0,t)=0\,.
\end{equation}
For $x\geqslant L+2$ we consider the backward cylinder centered at the point $(r,t)$
with radius $\kappa_Lr$, where $\kappa_L=[32(L+3)^2]^{-1}$. At an earlier time $t'$
in the cylinder with the same center and radius $2\kappa_Lr$, which is the larger
cylinder of Lemma~\ref{lem:outer-local-scalar} after scaling, the moving left
end--point satisfies
\[
L\sqrt{1-t'}\leqslant Lr\sqrt{x^{-2}+4\kappa_L^2}<r(1-2\kappa_L)\,,
\]
hence the larger cylinder does not meet the left boundary, where the data
are not regular. Near $R_0$ we use an even reflection, and the reflected cylinder has
the same distance from the reflected left boundary. Scaling the space by $\kappa_Lr$ and the
time by $(\kappa_Lr)^2$, so that the two cylinders become the cylinders $Q_1$ and $Q_2$ of
Lemma~\ref{lem:outer-local-scalar}, and dividing the angle by $\delta$, the equation becomes
$u_t=\cos^2(\delta u)u_{yy}$, whose coefficient is bounded from below by a positive
constant and has bounded derivatives, uniformly for $|u|\leqslant1$. If the larger cylinder
meets the initial time $t=0$, then $t\leqslant4\kappa_L^2r^2$ and, since $x\geqslant L+2$,
\[
r\geqslant\frac{L+2}{\sqrt{1+4\kappa_L^2(L+2)^2}}\qquad\text{and}\qquad r(1-2\kappa_L)>L+1\,,
\]
hence the initial values in the cylinder are in the region where the
estimates~\eqref{eq:out-initial-physical} hold, which give the initial bounds in
$C^{2+\alpha}$ after scaling. Lemma~\ref{lem:outer-local-scalar} then gives
\begin{equation}\label{eq:out-far}
|\partial_x^jZ_n(x,\tau)|\leqslant C_L\delta(1+x)^{-j}\qquad\text{for }j=1,2\,,
\end{equation}
outside a fixed interval near $L$, together with the corresponding scaled H\"older
bounds, and these constants do not involve the derivatives of $\zeta_n$, since the
cylinders do not meet the left boundary.

\subsection{Estimates of the differences}

Let $Z_1$ and $Z_2$ be the solutions corresponding to two admissible data
$\mathfrak d_1=(\zeta_1,c_1)$ and $\mathfrak d_2=(\zeta_2,c_2)$, first smooth and satisfying the
compatibility condition~\eqref{eq:out-corner}, and let
\[
W=Z_1-Z_2\,,\qquad H=N(\mathfrak d_1-\mathfrak d_2)\qquad\text{and}\qquad a(u)=\cos^2u\,.
\]
Then $W$ solves
\begin{equation}\label{eq:out-difference}
\begin{gathered}
W_\tau+BW=\big(a(Z_1)-1\big)W_{xx}+\big(a(Z_1)-a(Z_2)\big)(Z_2)_{xx}\,,\\
W_x(L)-\varpi W(L)=(\zeta_1-\zeta_2)_\tau-\frac{\zeta_1-\zeta_2}2+\varpi\big(F(Z_1(L))-F(Z_2(L))\big)\,.
\end{gathered}
\end{equation}
The first term on the right--hand side of the equation is bounded by
$C\delta^2\|W\|_{M_\nu(0,T)}$. For the second one, we split the interval at a fixed
distance from $L$. Near $L$ we have $\|e^{\nu\tau}W\|_{L^\infty}\leqslant C_L\|W\|_{M_\nu(0,T)}$
and $\|(Z_2)_{xx}\|_{L^2L^2}\leqslant C_La$, and since $|a(Z_1)-a(Z_2)|\leqslant C\delta|W|$, its
contribution is bounded by $C_L\delta a\|W\|_{M_\nu}$. Far from $L$, the
estimate~\eqref{eq:out-far} gives
\[
\big|\big(a(Z_1)-a(Z_2)\big)(Z_2)_{xx}\big|\leqslant C_L\delta^2(1+x)^{-2}|W|\,,
\]
whose weighted Gaussian norm is bounded by $C_L\delta^2\|W\|_{M_\nu}$; we remark that no
embedding of the Gaussian space in $L^\infty$ is used here. By the
estimate~\eqref{eq:out-background}, the traces of $Z_1$ and $Z_2$ at $L$ have norm of
order $a$ in $H^{3/4}_{\nu_{\mathrm{out}}}$, hence Lemma~\ref{lem:out-products} bounds
the difference of the cubic terms at $L$ in $H^{1/4}_\nu$ by $C_La^2\|W(L)\|_{H^{3/4}_\nu}$.
Finally, differentiating the composition with the arctangent and using
inequality~\eqref{eq:out-low-tail}, we have
$\|Z_{1,0}-Z_{2,0}\|_{H^1(\rho)}\leqslant C_L|c_1-c_2|$. Hence
Lemma~\ref{lem:out-linear} gives, on every bounded time interval,
\[
\|W\|_{M_\nu(0,T)}\leqslant C_LH+C_L\big(\delta^2+\delta a+a^2\big)\|W\|_{M_\nu(0,T)}\,,
\]
and, choosing $\delta_0$ and $a$ small and absorbing the last term, we obtain
\begin{equation}\label{eq:out-difference-bound}
\|Z_1-Z_2\|_{M_\nu}\leqslant C_LN(\mathfrak d_1-\mathfrak d_2)\,.
\end{equation}

We also need an estimate of the differences in the original variables. Far from $L$,
the difference $\Omega=\phi_1-\phi_2$ satisfies
\[
\Omega_t=a(\phi_1)\Omega_{rr}+c(r,t)\Omega\,,\qquad\text{where}\quad
c=\Big(\int_0^1a'(\phi_2+\theta\Omega)\,d\theta\Big)(\phi_2)_{rr}\,,
\]
and, by the estimate~\eqref{eq:out-far}, $|c|\leqslant C_L\delta^2r^{-2}$. Letting $p=2\nu$,
which belongs to $(0,1)$ since $\nu<1/2$, we have
\[
\big(\partial_t-a(\phi_1)\partial_{rr}-c\big)r^p\geqslant\big(\cos^2\delta\,p(1-p)
-C_L\delta^2\big)r^{p-2}\geqslant0\,,
\]
hence $r^p$ is a supersolution. A multiple $C_LHr^p$ dominates the initial
difference and also the difference at the left boundary $r=L_1\sqrt{1-t}$ of the
region far from $L$, where $L_1$ is the corresponding abscissa, since the
estimate~\eqref{eq:out-difference-bound} bounds this difference by
$C_LHe^{-\nu\tau}=C_LH(r/L_1)^p$. At $R_0$ the outward derivative of the supersolution
is positive, as required by the Neumann condition. The comparison principle, which
we apply first on $t\leqslant T_1<1$, where the coefficient $c$ is bounded, with constants
independent of $T_1$, gives $|\Omega|\leqslant C_LHr^p$. Moreover, the scaled H\"older
bounds proved above show that $a(\phi_1)$ and $r^2c$ are uniformly H\"older continuous
on the scaled cylinders, and the initial difference and its first three derivatives
are bounded by $C_LH(1+r)^{2\nu-j}$, by the same computation as for the initial data.
Hence the linear estimate of Lemma~\ref{lem:outer-local-scalar} gives
\begin{equation}\label{eq:out-physical-difference}
|\partial_x^j(Z_1-Z_2)(x,\tau)|\leqslant C_LHe^{-\nu\tau}(1+x)^{2\nu-j}\qquad
\text{for }0\leqslant j\leqslant2\,,
\end{equation}
outside a fixed interval near $L$. We remark that this argument does not involve
any Gronwall factor diverging as $t\to1$.

\subsection{Solutions for general data}

We apply the estimate~\eqref{eq:out-difference-bound} to the solutions $Z_n$ with the
approximating data $\zeta_n$, all with the same initial angle $Z_0$. We fix one index $n_0$. The differences
$Z_n-Z_{n_0}$ form a Cauchy sequence in $M_\nu$. Adding $Z_{n_0}$ gives
a limit in $Z_{n_0}+M_\nu$. The sequence $Z_n$ is bounded in
$M_{\nu_{\mathrm{out}}}$, and its members
converge in $CH^1$ on fixed intervals near $L$, while far from $L$ the
estimate~\eqref{eq:out-physical-difference} gives their uniform convergence in the
original variables, since $e^{-\nu\tau}(1+R(\tau))^{2\nu}\leqslant CR_0^{2\nu}$, where this
factor is used only for the convergence at a fixed $R_0$ and not in the constants of
the Gaussian estimates. The diffusion coefficients converge uniformly, the estimates
of the two terms on the right--hand side of formula~\eqref{eq:out-difference} give the
strong convergence of the nonlinear terms in the weighted $L^2$ space, and the
estimate of the products gives the convergence of the boundary terms. Hence the
limit solves problem~\eqref{eq:out-angle} in the strong sense, with the given initial
data, and the estimates~\eqref{eq:out-far} and~\eqref{eq:out-physical-difference} pass
to the limit. In particular, it is a strong solution on every interval $[0,T]$, in the
sense defined before Lemma~\ref{lem:out-comparison}, since on a bounded time interval
the Gaussian weight is bounded from below and $U_\tau=Z_\tau+\ell'yZ_x$, where the
term $xZ_x$ is controlled by the norm~\eqref{eq:out-M}. The same estimate of the differences, applied to two approximating
sequences, shows that the limit does not depend on the approximation, and the local
uniqueness shows that it is the unique small strong solution. This defines the
solution of the outer problem for every admissible datum.

\subsection{Comparison between the halfline and the expanding interval}

Let $z=\partial_xV$ be the slope of the auxiliary continuation. It solves the linear
problem of Lemma~\ref{lem:out-linear} on the halfline, with Robin datum
$\zeta_\tau-\zeta/2$ and initial value $\psi_c'$, hence it satisfies the Gaussian estimate
in $M_\nu$, and moreover
\begin{equation}\label{eq:out-linear-physical}
|\partial_x^jz(x,\tau)|\leqslant C_LN(\mathfrak d)e^{-\nu\tau}(1+x)^{2\nu-j}\qquad
\text{for }0\leqslant j\leqslant2\,,
\end{equation}
outside a fixed interval near $L$. To prove these estimates, we first solve the
linear problems on expanding intervals with the same Robin datum and the initial
data modified by the operator $T_R$. Their values near $L$ are bounded by the Gaussian
estimate, and far from $L$ the functions $\pm CN(\mathfrak d)e^{-\nu\tau}x^{2\nu}$ are
supersolutions and subsolutions, since
\[
(\partial_\tau+B)\big(e^{-\nu\tau}x^{2\nu}\big)=2\nu(1-2\nu)e^{-\nu\tau}x^{2\nu-2}\geqslant0\,,
\]
the initial bounds follow from inequality~\eqref{eq:out-low-tail}, since $T_R$ takes
convex combinations, and the outward derivative at the right end--point has the
correct sign. Letting the right end--point go to infinity, by local compactness we
obtain a solution on the halfline with the same bounds, which is $\partial_xV$, by the
uniqueness given by the Gaussian energy identity. The derivative bounds then follow
from the heat equation in the original variables and from
Lemma~\ref{lem:outer-local-scalar}.

For every solution $z$ of the homogeneous linear equation, a direct computation gives
\begin{equation}\label{eq:out-remote-residual}
(\partial_\tau+B)T_Rz=\rchi\,z_{xx}(R,\tau)-\rchi_{xx}\big(z(R,\tau)-z(x,\tau)\big)
+2\rchi_xz_x\,,
\end{equation}
where $\rchi$ is evaluated at $x/R(\tau)$, since $\rchi_\tau+\frac x2\rchi_x=0$ and
\[
\frac{d}{d\tau}z(R(\tau),\tau)=z_\tau(R,\tau)+\frac R2z_x(R,\tau)=z_{xx}(R,\tau)\,.
\]
All the terms in formula~\eqref{eq:out-remote-residual} are supported in
$x\geqslant R(\tau)/2$, where $x$ and $R(\tau)$ are comparable, and, by the
estimates~\eqref{eq:out-linear-physical}, they are bounded by
$C_LN(\mathfrak d)e^{-\nu\tau}R^{2\nu-2}$. Since
$\int_{R/2}^{+\infty}e^{-x^2/4}\,dx\leqslant CR^{-1}e^{-R^2/16}$ and $d\tau=2\,dR/R$, the
norm of these terms in $L^2_\nu L^2(\rho)$ is at most
$C_LN(\mathfrak d)R_0^{2\nu-7/2}e^{-R_0^2/32}$. Let now $z^R$ be the solution of the
linear problem on the expanding interval with the same Robin datum and initial value
$T_{R_0}z(\cdot,0)$. The difference $z^R-T_Rz$ has zero initial value, homogeneous
boundary conditions and forcing term given by minus the right--hand side of
formula~\eqref{eq:out-remote-residual}. Since $T_Rz=z$ near $L$,
Lemma~\ref{lem:out-linear} gives
\begin{equation}\label{eq:out-remote-return}
\|z^R(L)-z(L)\|_{H^{3/4}_\nu}\leqslant C_L\varepsilon(R_0)N(\mathfrak d)\,,\qquad
\text{where}\quad\varepsilon(R_0)=C_L(1+R_0)^Me^{-R_0^2/64}\,,
\end{equation}
for a fixed exponent $M$. For the slopes $a^je^{-j\lambda\tau}W_j'$ of the reference
boundary curve, the same computation gives a bound
$C_La^jR_0^{2j\lambda-7/2}e^{-R_0^2/32}$ in the norm with weight $e^{\nu\tau}$, where
we replace the factor $e^{(\nu-j\lambda)\tau}$ by $(R/R_0)^{2(\nu-j\lambda)}$ before
integrating: the slower decay of the reference profiles is compensated by the
Gaussian weight on the expanding support, and their contribution to the slope at $L$
is bounded by $C_L\varepsilon(R_0)a$. We remark that the initial values of the two
compared functions coincide exactly, which would not be the case if we compared the
two problems only near $L$.

\subsection{The slope defect at the abscissa \texorpdfstring{$L$}{L}}

Let now $z^R$ be the solution of the linear problem on the expanding interval with
Robin datum $g_\tau-g/2$ and initial value $s_0$, and let $E=Z-z^R$. Then $E$ solves a
linear problem with the operator $B$ and with data
\[
\big(a(Z)-1\big)Z_{xx}\,,\qquad\varpi F(Z(L))\qquad\text{and}\qquad
E(0)=f(s_0)\,,\quad\text{where}\ f(s)=\arctan s-s\,.
\]
For two data, the difference of the forcing terms is exactly the right--hand side of
the equation in formula~\eqref{eq:out-difference}, already bounded by
$C_L\delta^2N(\mathfrak d_1-\mathfrak d_2)$, and the same bound holds for the Robin
data. For the initial data, we have $|f'(s)|\leqslant C\delta^2$ and
$|f''(s)|\leqslant C\delta$ for $|s|\leqslant C\delta$, and
\[
\partial_x\big(f(s_1)-f(s_2)\big)=f'(s_1)\partial_x(s_1-s_2)+\big(f'(s_1)-f'(s_2)\big)
\partial_xs_2\,,
\]
where $|\partial_xs_2|\leqslant C_L\delta(1+x)^{-1}$ and $s_1-s_2$ and its derivative are
controlled by inequality~\eqref{eq:out-low-tail}, hence
$\|f(s_{1,0})-f(s_{2,0})\|_{H^1(\rho)}\leqslant C_L\delta^2|c_1-c_2|$. Thus
Lemma~\ref{lem:out-linear} gives
$\|E_1-E_2\|_{M_\nu}\leqslant C_L\delta^2N(\mathfrak d_1-\mathfrak d_2)$. The difference
between the slope $\tan Z(L)$ and the slope $z^R(L)$ of the linear problem is
$E(L)+F(Z(L))$, and the case $s=3/4$ of inequality~\eqref{eq:out-cubic-difference}
bounds the second term in the norm of $H^{3/4}_\nu$. Together with
inequality~\eqref{eq:out-remote-return}, this gives the Lipschitz estimate of the
slope defect $j$ in Theorem~\ref{thm:outer} below.

\subsection{The slope defect for zero data}

We now estimate the slope defect when $\mathfrak d=0$, with a constant independent
of $R_0$. We compare the solution with the function $S=T_Rz_*$, where
$z_*=\partial_xw_*$. By the estimates~\eqref{eq:out-reference-derivatives} and since
$aR_0^{2\lambda}$ is small, on the actual interval we have
\[
|S|\leqslant C_Lae^{-\lambda\tau}(1+x)^{2\lambda}\qquad\text{and}\qquad
|S_{xx}|\leqslant C_Lae^{-\lambda\tau}(1+x)^{2\lambda-2}\,,
\]
and the terms containing the derivatives of the cut--off function satisfy the same
estimates, since $x$ and $R$ are comparable on their support. Hence
\[
\big|\big(a(S)-1\big)S_{xx}\big|\leqslant C_La^3e^{-3\lambda\tau}(1+x)^{6\lambda-2}\,,
\]
whose norm in $L^2_\nu L^2(\rho)$ is of order $a^3$, since $\nu<3\lambda$ and all the
polynomial moments of the Gaussian weight are finite. The function $F(S(L,\tau))$ has
norm of order $a^3$ in $H^{3/4}_\nu$, as one can see from its bound in $H^1_\nu$, and,
since $|f(S)|\leqslant C|S|^3$ and $|\partial_xf(S)|\leqslant C|S|^2|S_x|$, we also have
$\|\arctan S(\cdot,0)-S(\cdot,0)\|_{H^1(\rho)}\leqslant C_La^3$. The function $Y=Z-S$
satisfies
\begin{equation}
Y_\tau+BY=\big(a(Z)-1\big)Y_{xx}+\big(a(Z)-a(S)\big)S_{xx}+\big(a(S)-1\big)S_{xx}
-(\partial_\tau+B)S\,,
\end{equation}
with Robin datum $\varpi F(S(L))+\varpi\big(F(Z(L))-F(S(L))\big)$. The first two terms
and the last part of the Robin datum are absorbed as in the estimate of the
differences, while the last two terms have norm bounded by
$C_L(a^3+\varepsilon(R_0)a)$, by the previous subsection, and the initial datum is
the cubic term just estimated. Hence
\begin{equation}\label{eq:out-affine-bound}
\|Z-T_Rz_*\|_{M_\nu}\leqslant C_L\big(a^3+\varepsilon(R_0)a\big)\,,
\end{equation}
first on bounded time intervals and for the approximating solutions, adding the
small errors due to the approximation of the data, and then in the limit. At $L$ we
have $T_Rz_*=z_*$ and
\[
\tan Z(L)-z_*(L)=\big(Z(L)-S(L)\big)+F(S(L))+\big(F(Z(L))-F(S(L))\big)\,,
\]
and the estimate in $H^{3/4}_\nu$ follows from inequality~\eqref{eq:out-affine-bound}
and Lemma~\ref{lem:out-products}, with a constant independent of $R_0$. This constant
does not depend on $C_*$ either: the bounds on $S$ use only the
estimates~\eqref{eq:out-reference-derivatives} and the smallness of $aR_0^{2\lambda}$,
the terms of order $a^3$ and $\varepsilon(R_0)a$ involve only the reference profiles,
and the absorption, with the constants of Lemma~\ref{lem:out-linear} and of the
estimate of the differences, requires only $\delta_0$ and $a$ to be small, so that
the bound $C_*a^3$ on the data enters only through this smallness condition.

\begin{Teorema}\label{thm:outer}
For every admissible datum $\mathfrak d$ with $N(\mathfrak d)\leqslant C_*a^3$, if
$\delta$ is sufficiently small, problem~\eqref{eq:out-angle} has a unique small strong
solution, which is the limit constructed above and satisfies
\[
\|Z\|_{M_{\nu_{\mathrm{out}}}}\leqslant C_La\,,\qquad|Z|\leqslant\delta\qquad\text{and}\qquad
\|Z(\mathfrak d_1)-Z(\mathfrak d_2)\|_{M_\nu}\leqslant C_LN(\mathfrak d_1-\mathfrak d_2)\,.
\]
The slope defect
\[
j(\mathfrak d)=\tan Z(L,\cdot)-\partial_x(w_*+V)(L,\cdot)
\]
belongs to $H^{3/4}_\nu$ and satisfies $j(\mathfrak d)(0)=0$,
\begin{equation}\label{eq:out-return}
\|j(0)\|_{H^{3/4}_\nu}\leqslant C_L\big(a^3+\varepsilon(R_0)a\big)\qquad\text{and}\qquad
\|j(\mathfrak d_1)-j(\mathfrak d_2)\|_{H^{3/4}_\nu}\leqslant C_L\big(\delta^2+\varepsilon(R_0)\big)
N(\mathfrak d_1-\mathfrak d_2)\,,
\end{equation}
with constants independent of $a$, $R_0$ and of the length of the time interval.
The constant in the first inequality of formula~\eqref{eq:out-return}, the estimate for
zero data, does not depend on the constant $C_*$ which bounds the admissible data.
\end{Teorema}
\begin{proof}
It remains to prove that $j(\mathfrak d)(0)=0$. Both the angle of the nonlinear
problem and the slope of the linear problem have continuous traces at $\tau=0$ in
$H^1$ near $L$, and, since the cut--off function is the identity near $L$, we have
$\tan Z(L,0)=s_0(L)=z^\infty(L,0)$. Since $j(\mathfrak d)\in H^{3/4}_\nu$ has a continuous
value at $\tau=0$, this is the equality $j(\mathfrak d)(0)=0$, which is not affected by
the different compatibility conditions of the nonlinear and linear problems at the
corner.
\end{proof}

\subsection{The boundary curves and the fixed end--points}

Given the solution $Z$, we define the height of the boundary curve as
\begin{equation}\label{eq:out-reconstruction}
w(x,\tau)=g(\tau)+\int_L^x\tan Z(y,\tau)\,dy\,,
\end{equation}
so that $w_x=\tan Z$ and $w_{xx}/(1+w_x^2)=Z_x$. By the equation of the angle, the
derivative with respect to $x$ of the function
$w_\tau-\big(Z_x-\frac x2\tan Z+\frac12w\big)$ vanishes, and its value at $L$
vanishes by the Robin condition, hence $w$ solves the graph equation. These
computations are justified in the strong spaces: on every bounded time interval the
interval in space is bounded and the angle belongs to
$H^1_\tau L^2_x\cap L^2_\tau H^2_x$, with continuous traces in $H^1_x$, hence $Z_x\in L^4$
by interpolation, and
\[
w_{xxx}=\sec^2Z\,Z_{xx}+2\sec^2Z\tan Z\,Z_x^2\in L^2\qquad\text{and}\qquad
(w_\tau)_x=\sec^2Z\,Z_\tau\in L^2\,.
\]
Since $w_\tau(L)=g_\tau\in L^2$, it follows that $w\in H^1_\tau H^1_x\cap L^2_\tau H^3_x$
on every bounded time interval, and the chain rule along the curve $x=R(\tau)$ is
justified. For $E(\tau)=w(R(\tau),\tau)$ we have
\[
E'=w_\tau(R,\tau)+R'w_x(R,\tau)=Z_x(R,\tau)+\Big(R'-\frac R2\Big)w_x(R,\tau)+\frac E2
=\frac E2\,,
\]
by the condition $Z_x(R,\tau)=0$ and the relation $R'=R/2$, hence
\begin{equation}\label{eq:out-fixed-endpoint}
w(R(\tau),\tau)=H_0e^{\tau/2}\,,\qquad\text{where}\quad
H_0=g(0)+\int_L^{R_0}s_0(x)\,dx\,.
\end{equation}
Undoing the parabolic rescaling, the end--point of the boundary curve is the point
$(R_0,H_0)$ for all times. At the fixed point of Theorem~\ref{thm:fixedpoint}, this
point is one of the four end--points of the network reconstructed in
Section~\ref{sec:reconstruction}.

\section{The flow of the network and its singularity}\label{sec:reconstruction}

In this section we reconstruct the network from the fixed point of
Theorem~\ref{thm:fixedpoint}, we prove that it is a smooth embedded flow and we
identify its tangent flow at the singular point. Then we compute the rate of
blow--up of the curvature and we describe the network at the singular time, near the
singular point.

\subsection{Matching at the abscissa \texorpdfstring{$L$}{L}}\label{sec:matching}

The height of the boundary curve beyond $L$ is given by
\begin{equation}\label{eq:reconstructed-height}
w(x,\tau)=g(\tau)+\int_L^x\tan Z(y,\tau)\,dy\,,
\end{equation}
and, as we showed at the end of Section~\ref{sec:outer}, it solves the graph
equation. At the fixed point, the height and the slope of the inner curve at $L$
coincide with those of the boundary curve, hence the two equations give the same second
derivative at $L$,
\begin{equation}
w_{xx}(L,\tau)=\frac{g_\tau+(L/2)w_x(L,\tau)-g/2}{a_0(w_x(L,\tau))}\qquad
\text{in }H^{1/4}_{\mathrm{loc}}\,,
\end{equation}
and the function obtained by joining the two graphs solves the graph equation in the
sense of distributions across $L$, hence in the strong sense. The total heights and
slopes can be estimated with any weight $e^{\nu_{\mathrm{out}}\tau}$, with
$0<\nu_{\mathrm{out}}<\lambda$, while the corrections and the differences decay with the
faster weight $e^{\nu\tau}$. On bounded time intervals the regularity of the boundary
curve also follows directly: since $Z_x\in L^\infty L^2\cap L^2H^1$, by interpolation
$Z_x\in L^6$ locally, hence $w_{xxx}\in L^2$ and $(w_\tau)_x=\sec^2Z\,Z_\tau\in L^2$, and
the value at $L$ gives the remaining time regularity, so that
$w\in H^1_\tau H^1_x\cap L^2_\tau H^3_x$ on every bounded part.

\subsection{Positivity of the core curves and embeddedness}

By the position map and the estimate~\eqref{eq:fixedpoint-bound} we have
\begin{equation}\label{eq:q-positive}
|q-\overline q|\leqslant Ca^3e^{-\nu\tau}\qquad\text{and}\qquad
\frac{|q-\overline q|}{\overline q}\leqslant Ca^2e^{-(\nu-\lambda)\tau}\leqslant Ca^2\,,
\end{equation}
hence, possibly decreasing $a_*$, we have $q\geqslant\overline q/2>0$ for every $\tau$, and
similarly $p\to l$ as $\tau\to+\infty$. On the core curve, the estimates of the
derivatives and the reference network give
\begin{equation}\label{eq:core-geometric}
v_y=\frac1{\sqrt3}+O(b)+O(a^2e^{-\nu\tau})\,,\qquad\text{hence}\quad0<c\leqslant v_y\leqslant C\,,
\end{equation}
where a better estimate follows from inequality~\eqref{eq:core-Poincare}, and then
\[
cq\leqslant p-v(0)=\int_0^qv_y\,dy\leqslant Cq\,,\qquad v(0)\to l\,,
\]
in particular $v(0)>l/2$ if $a$ is small. Hence the core curves have positive length,
of order $q$.

The lens curve lies above the height $q$, except at the $3$--point. Indeed, in a fixed
neighborhood of $l$ the slope of the lens curve is smaller than a negative constant,
since the slope of the reference network at $l$ is $-\sqrt3$ and the correction is
small in $C^1$, hence $u(x)>u(p)=q$ for $x<p$ in this neighborhood. On the remaining
interval the function $u_*$ is bounded from below by a positive constant, while $q$ is
of order $a$ and the correction tends to zero, hence $u(x)>q$ also there. Every point
of the core curve, except $J$, has $0\leqslant y<q$ and $x<p$, hence it cannot belong to
the lens curve, nor to the boundary curve, whose points have $x\geqslant p$.

The boundary curve lies above the horizontal axis. Indeed, its initial slope on
$[L,R_0]$, before applying the cut--off function, is
$bW_1'+b^2W_2'+(\iota_0c)'$, where the first term is positive, by the choice of $L$,
and the relative size of the other ones is bounded by
$C\big(aR_0^{2\lambda}+a^2R_0^{2(\nu-\lambda)}\big)$, which is small. The cut--off
function takes convex combinations of positive slopes, hence the initial angle $Z_0$
is positive. At $L$, the slope of the boundary curve equals the slope of the inner curve,
which is the positive slope of the reference network plus a correction of order
$a^3e^{-\nu\tau}$, hence it is positive, since $\nu>\lambda$. On every bounded time
interval, the initial angle $Z_0$ on $[L,R_0]$ and the values $Z(L,\cdot)$ are continuous
and positive, hence bounded from below by a positive constant $m$, and they are bounded
from above by $\delta$, by Theorem~\ref{thm:outer}. Hence the comparison principle for
strong solutions with the Neumann condition at $R(\tau)$, Lemma~\ref{lem:out-comparison},
gives $Z\geqslant m>0$ on that interval, and since $g>0$,
formula~\eqref{eq:reconstructed-height} gives $w>0$. On the bounded part of the boundary
curve between $p$ and $L$ the height is positive, since $W_1>0$ and the correction is
smaller than the reference height.

Hence the upper and the lower boundary curves are disjoint, the upper and lower lens
curves are disjoint, and the core curves meet the central horizontal segment only at
their end--points, while the reflection with respect to the vertical axis does not
produce new intersections, since all the core and boundary curves on the right lie in
$\{x>l/2\}$. This proves that the network is embedded at every scale, including the
scale of the collapsing core curves. The network has the four $3$--points
$(\pm p,\pm q)$ and the two $3$--points $(\pm v(0),0)$, its curves are the two
lens curves, the four core curves, the central segment and the four boundary curves, it has
two bounded cells, and all the $3$--points satisfy the angle conditions, by
formulas~\eqref{eq:exact-boundary} and~\eqref{eq:herring}.

\subsection{The fixed end--points and a strictly convex domain}

As we showed in formula~\eqref{eq:out-fixed-endpoint}, the end--points of the boundary
curves are, in the original coordinates, the four fixed points
\begin{equation}\label{eq:physical-endpoints}
(\pm R_0,\pm H_0)\,,\qquad\text{where}\quad H_0=g(0)+\int_L^{R_0}s_0(x)\,dx>0\,.
\end{equation}
In the original coordinates, the parts of the boundary curves corresponding to
$x\geqslant L$ have positive slope, hence their points satisfy $0<y\leqslant H_0$ and
$0<x\leqslant R_0$, with equalities only at the end--points, while the remaining part of
the network lies in a fixed ball, independent of $R_0$. Possibly decreasing $a_*$, this
ball is contained in the ball
\[
\Omega=B_{\sqrt{R_0^2+H_0^2}}(0)\,,
\]
hence the whole network is contained in this smooth strictly convex set and meets its
boundary only at the four end--points~\eqref{eq:physical-endpoints}, where it is
transversal to the boundary, since the tangent vector of the boundary curve at the
end--point has positive scalar product with $(R_0,H_0)$, by the positivity of its slope,
and similarly at the other end--points by symmetry.

\subsection{Regularity}

On every bounded interval of rescaled time, $q$ is bounded from below and $R(\tau)$
is bounded from above, hence the Gaussian and the unweighted Sobolev norms are
equivalent, with constants depending on the interval. The norm of the correction
gives $f_{xx}\in L^\infty_\tau L^2_x\cap L^2_\tau H^1_x$ on every graph, and the
inequality $\|h\|_{L^6}^6\leqslant C\big(\|h\|_{L^2}^4\|h_x\|_{L^2}^2+\|h\|_{L^2}^6\big)$ gives
$f_{xx}\in L^6_{\tau,x}$. The positions of the $3$--points belong to $H^{5/4}$, hence their
velocities belong to $H^{1/4}\subseteq L^4$. If we parametrize the core curve by
$\gamma(\tau,s)=(v(q(\tau)s,\tau),q(\tau)s)$, for $s\in[0,1]$, its second derivative in
$s$ belongs to $L^4$, and its time derivative, by the graph equation, is the sum of a
curvature term in $L^6$, of bounded terms and of $q_\tau s(v_y,1)$, which belongs to
$L^4$. The lens and boundary curves are treated in the same way, and on the boundary curve
beyond $L$ we have $w_{xx}=\sec^2Z\,Z_x\in L^6$. For the central segment we also need
the regularity of $v(0,\tau)$, which is not one of the traces in the norm of the
correction: on a bounded time interval, the local trace theory gives
$v_{yy}(0,\cdot)\in H^{1/4}$, and the equation at the axial vertex,
\[
\partial_\tau v(0,\tau)=\frac34v_{yy}(0,\tau)+\frac12v(0,\tau)\,,
\]
shows that $v(0,\cdot)\in H^{5/4}$, so that its derivative belongs to $L^4$.

Hence, after joining the inner and boundary curves at $L$ and undoing the rescaling, the
parametrizations of all the curves belong, on every bounded time interval $I$, to the
space
\begin{equation}
W^1_4\big(I,L^4(0,1)\big)\cap L^4\big(I,W^2_4(0,1)\big)\,,
\end{equation}
which is continuously embedded in $C\big(\overline I,W^{3/2}_4(0,1)\big)$, by
\cite[Theorem~2.4]{GMP} with $p=4$, since in this case $W^{2-2/p}_p=W^{3/2}_4$.
Moreover, the networks at all times are regular, with concurrent curves satisfying the
angle conditions and with fixed end--points. Hence every network of the family is an admissible initial datum in the
sense of \cite[Definition~2.16]{GMP} and the family is a solution in the sense of
\cite[Definition~2.18]{GMP}, with $p=4$. We use the results of~\cite{GMP} in their
formulation for general regular networks, with any number of curves, fixed end--points and
$3$--points, which covers our networks, with six $3$--points, two loops and four
fixed end--points: the general setting is introduced in \cite[Section~2.2]{GMP}, and the
extension of the proofs, which are written there for a triod, is described in
\cite[Appendix~A]{GMP}. By the geometric uniqueness theorem \cite[Theorem~3.20]{GMP},
which is proved by means of the local uniqueness theorem \cite[Theorem~3.18]{GMP}, our
flow coincides, on the common bounded time intervals of existence,
with the solution given by \cite[Theorem~1.1]{GMP}, starting from any of its
networks, and that solution is smooth, up to reparametrization, at every positive
time. Hence our flow is smooth at every positive rescaled time. In particular, fixing
$\tau_0>0$ and translating the time so that the network at $\tau_0$ is the initial
one, we obtain a smooth regular embedded flow, with initial network of class
$C^\infty$, whose singular time is $T=e^{-\tau_0}$.

The normal velocity is the one of the curvature flow. Indeed, if a curve is the graph
$F=(x,f)$ in the rescaled variables, with unit normal $N=(-f_x,1)/\sqrt{1+f_x^2}$,
equation~\eqref{eq:graph} gives
\[
\langle F_\tau\,\vert\,N\rangle=\frac{f_\tau}{\sqrt{1+f_x^2}}=k+\frac12\langle F\,\vert\,N\rangle\,,
\]
and the same holds for the graphs over the vertical axis. Differentiating the
concurrency conditions, the velocities of each $3$--point computed on its three curves
coincide, while the central segment has zero curvature and its end--points move
tangentially. Undoing the rescaling, the normal velocity becomes $k$ in the original
time. The flow is smooth and its curves have positive length on every bounded
interval of rescaled time, hence there are no singularities before $T$. Moreover, it
is a Brakke flow in $\Omega$: differentiating the length tested with a smooth function
with compact support in $\Omega$, we obtain the Brakke identity on every curve, and at
each $3$--point the boundary terms cancel, since the velocity of the $3$--point is
the same on the three curves and the sum of the outward unit tangent vectors vanishes.

\subsection{The area of the bounded cells}\label{sec:cell-area}

Let $\mathcal A$ be the area of the half of the upper cell contained in
$\{x\geqslant0\}$, that is,
\[
\mathcal A(\tau)=\int_0^{p(\tau)}u(x,\tau)\,dx+\int_0^{q(\tau)}\big(v(y,\tau)-p(\tau)\big)\,dy\,.
\]
When we differentiate it, the terms due to the motion of the end--points cancel, by
the concurrency conditions, and integrating the two graph equations we get
\[
\mathcal A_\tau=\mathcal A+\arctan u_x(p)+\arctan v_y(q)-\arctan v_y(0)
=\mathcal A-\frac\pi3\,,
\]
since, if $\phi$ is the angle of the boundary curve at $J$, then $\arctan u_x(p)=\phi-\pi/3$,
$\arctan v_y(q)=\pi/6-\phi$ and $\arctan v_y(0)=\pi/6$. The area $\mathcal A$ is
bounded, by the estimates of the fixed point, and the only bounded solution of this
equation on a halfline is $\mathcal A\equiv\pi/3$. Hence every bounded cell has area
$2\pi/3$ in the rescaled variables, and area $\frac{2\pi}{3}(T-t)$ in the original
ones, as required by the law $\frac{d}{dt}\mathcal A=-(6-n)\pi/3$ for a cell bounded by $n=4$
curves. Letting $\tau\to+\infty$, we also obtain $\int_0^lu_*\,dx=\pi/3$, which is one
quarter of the area enclosed by the lens shrinker. Hence this area is $4\pi/3$, as
also given by the same law with $n=2$.

\subsection{Convergence of the rescaled networks}

For a regular network $\Gamma$, we count every curve with multiplicity one in its
varifold $V_\Gamma$, while the varifold $\Sigma$ of formula~\eqref{eq:target} has the
multiplicities described there. We denote by $\widetilde\Gamma(\tau)$ the rescaled
networks. By the estimates of the fixed point, on every fixed bounded interval of the
lens and boundary curves we have
\begin{equation}\label{eq:local-limit}
u\to u_*\,,\qquad w\to0\quad\text{in }C^1\,,\qquad p\to l\,,\qquad v(0)\to l\,,
\qquad q\to0\,.
\end{equation}
On the boundary curves beyond $L$ this follows from the weighted bound on the angle with
$\nu_{\mathrm{out}}>0$, which gives the convergence to zero of the angle in $H^1$ on
every bounded interval, and from the convergence of $g$ to zero, while on the lens
it follows from the pointwise bound in $H^2$. The interior regularity of the graph
equation improves this convergence to smooth convergence away from the points
$(\pm l,0)$, but we only need the convergence in $C^1$.

\begin{Teorema}\label{thm:varifold}
As $\tau\to+\infty$, the varifolds $V_{\widetilde\Gamma(\tau)}$ converge to $\Sigma$
locally as integral varifolds in $\R^2$. In particular, their mass measures converge
weakly as Radon measures, and each of the two exterior rays of the limit has
multiplicity two.
\end{Teorema}
\begin{proof}
Let $\Phi(x,S)$ be a continuous function with compact support on $\R^2\times G(2,1)$.
On a graph $y=f(x)$, the integral of $\Phi$ with respect to the varifold is
\[
\int\Phi\big((x,f(x)),\operatorname{span}(1,f_x(x))\big)\sqrt{1+f_x(x)^2}\,dx\,,
\]
and the dominated convergence theorem and formula~\eqref{eq:local-limit} apply to the
two lens curves and to the four boundary curves: their end--points at the $3$--points converge
to $(\pm l,0)$, their slopes are uniformly bounded and their other end--points leave every
compact set. The central segment converges to $[-l,l]\times\{0\}$, counted once. The
total length of the four core curves is bounded by
$4\int_0^q\sqrt{1+v_y^2}\,dy\leqslant Cq$, which tends to zero, hence they give no
contribution in the limit, and there is no concentration of mass at the points
$(\pm l,0)$: more precisely, the parts of the long curves in a ball of radius $\epsilon$
centered at one of these points have length at most $C\epsilon+Cq$, by the uniform
bounds on the slopes, and letting first $\tau\to+\infty$ and then $\epsilon\to0$ we
obtain the convergence also for test functions whose support contains these points.
Finally, the two boundary curves on the right are distinct curves at every time, and both
converge to $[l,+\infty)\times\{0\}$, hence their varifolds add and give multiplicity two
in the limit, and the same holds on the left. Summing all the contributions we obtain
exactly $\Sigma$.
\end{proof}

The same estimates give the convergence of the rescaled networks to the limit as a
degenerate regular network, in the sense of \cite[Definition~8.4]{MNPS}, including
the collapsing curves. For instance, we parametrize the upper right core curve by
\[
\gamma_\tau(s)=\big(v(q(\tau)s,\tau),q(\tau)s\big)\,,\qquad s\in[0,1]\,.
\]
Then $\gamma_\tau\to(l,0)$ uniformly, while its unit tangent vector
$(v_y(qs,\tau),1)/\sqrt{1+v_y(qs,\tau)^2}$ converges uniformly to $(1/2,\sqrt3/2)$, and the
other core curves have the reflected limit tangent vectors. We assign these vectors to
the four collapsed edges of the graph of the network. At each of the six vertices of
this graph the limit outward unit tangent vectors have zero sum: at the right axial
vertex they are $(-1,0)$ and $(1/2,\pm\sqrt3/2)$, and at the upper right vertex they are
$(-1/2,\pm\sqrt3/2)$ and $(1,0)$, while at the other vertices this follows by reflection.
Hence the limit is a degenerate regular network in the sense of
\cite[Definition~8.1]{MNPS}, and the convergence in $C^1$ of the other curves gives the
remaining conditions of \cite[Definition~8.4]{MNPS}. Since in~\cite[Section~8.1]{MNPS} the shrinkers
are normalized by the equation $\underline{k}+x^\perp=0$, the corresponding limit there is
$(D_{1/\sqrt2})_\#\Sigma$, which has the same multiplicities.

\begin{Teorema}[The tangent flow]\label{thm:tangent}
For the flow constructed above, all the parabolic rescalings around the point
$(0,T)$ converge, uniformly on compact intervals of negative times, to the flow
\begin{equation}\label{eq:tangent-flow}
\Sigma_s=(D_{\sqrt{-s}})_\#\Sigma\,,\qquad s<0\,,
\end{equation}
which is a self--similar integral Brakke flow whose exterior rays have multiplicity
two. Moreover, there exists $c_0>0$ such that $\sup_{\Gamma(t)}|k|\geqslant c_0(T-t)^{-1/2}$
for every $t$ close to $T$, hence $T$ is a singular time.
\end{Teorema}
\begin{proof}
For a sequence $r_j\to+\infty$ we let $\Gamma_j(s)=r_j\Gamma(T+s/r_j^2)$, and we have
\[
\Gamma_j(s)=\sqrt{-s}\,\widetilde\Gamma\big(2\log r_j-\log(-s)\big)\,,
\]
where the argument on the right tends to $+\infty$ uniformly for $s$ in a compact
subset of $(-\infty,0)$. Letting $d=\sqrt{-s}$, the varifolds satisfy
$V_{d\Gamma}(\Phi)=d\,V_\Gamma(\Phi_d)$, where $\Phi_d(x,S)=\Phi(dx,S)$. As $s$ varies in a
compact interval of negative times, the functions $\Phi_d$ form a compact set in the
uniform norm, with supports contained in a fixed compact set, on which the masses of
the rescaled networks are uniformly bounded. Hence, using a finite $\epsilon$--net of
these functions and the convergence of Theorem~\ref{thm:varifold} for each of them, we
obtain the convergence uniformly in $s$, and approximating continuous test functions
in space and time by finite sums of products we obtain the convergence of the flows.

The flow~\eqref{eq:tangent-flow} is a Brakke flow: differentiating the length of each
arc tested with a smooth function with compact support we obtain the Brakke identity,
and the boundary terms at the points $(\pm l,0)$ cancel, by the balance of the tangent
vectors after formula~\eqref{eq:target}, while on the rays both summands of $\Sigma$ have
zero curvature and their contributions add with multiplicity two. For every point
$z=(x_0,0)$ with $x_0>l$ and every $0<r<(x_0-l)/2$ we have $\mu_\Sigma(B_r(z))=4r$,
hence $\Theta^1(\mu_\Sigma,z)=2$, and the same holds on the left ray, while the central
segment and the lens arcs have multiplicity one.

Finally, we choose an interval contained in $(0,l)$ on which $u_*''$ does not vanish.
The convergence in $H^2$ of the rescaled lens curves gives a positive lower bound on the
$L^2$ norm of their curvature on this interval, and since their length is bounded, at
every rescaled time there is a point where the rescaled curvature is at least $c_0>0$.
By the scaling of the curvature, this gives $\sup_{\Gamma(t)}|k|\geqslant c_0(T-t)^{-1/2}$.
\end{proof}

\subsection{The rate of blow--up of the curvature}

We now compute the limit of the rescaled curvature, which improves the lower bound of
Theorem~\ref{thm:tangent}. In this subsection and in the next one we let
$s=\sqrt{T-t}$, so that $T-t=e^{-\tau}$, by the time translation of the subsection on
the regularity, and $b=ae^{-\lambda\tau}=as^{2\lambda}$, and the constants may depend
on~$a$.

\begin{Teorema}\label{thm:typeI}
For the flow constructed above we have
\begin{equation}
\lim_{t\to T}\sqrt{T-t}\,\sup_{\Gamma(t)}|k|=\frac{\sqrt3\,l}{4}\,,
\end{equation}
where $l$ is the number given by Lemma~\ref{lem:lens}. In particular, the singularity
at the time $T$ is of Type~I, in the sense of \cite[Remark~8.21]{MNPS}.
\end{Teorema}
\begin{proof}
The rescaled networks $\widetilde\Gamma(\tau)=s^{-1}\Gamma(t)$ have curvature
$\widetilde k=sk$, hence we have to show that the supremum of $|\widetilde k|$ on
$\widetilde\Gamma(\tau)$ converges to $\sqrt3\,l/4$ as $\tau\to+\infty$. By the symmetry
of the network it suffices to consider its lens, core and boundary curves in the first
quadrant, since the central segment has zero curvature. For a function $f$ of one
variable $r$ we let
\[
K[f]=\frac{f_{rr}}{(1+f_r^2)^{3/2}}\,,
\]
which is the curvature of the graph of $f$ with respect to the unit normal
$(-f_r,1)/\sqrt{1+f_r^2}$, and the same expression gives the curvature of a graph over
the vertical axis, exchanging the roles of the coordinates. We denote by $f=u,v,w$ the
lens, core and outer graphs of the rescaled network and by $\overline f=\overline
u,\overline v,\overline w$ the corresponding graphs of the reference network, and we let
$I_u=[0,p]$, $I_v=[0,q]$ and $I_w=[p,L]$ be the intervals of the first three graphs,
on which the reference graphs are defined, by the extensions fixed in
Section~\ref{sec:reference}.

By the estimate~\eqref{eq:fixedpoint-bound} and Lemma~\ref{lem:linear-elliptic}, at
every time the correction of the fixed point has norm at most $Ca^3e^{-\nu\tau}$ in
$H^2$, where, as in Section~\ref{sec:spaces}, the derivatives and the measures are the
ones of the original variables, also on the core curve, and on the boundary curve we
consider only the part $[l,L]$ of the fixed interval $I_3$ of
Section~\ref{sec:actualfamily}, where the Gaussian weight is bounded from below, and which
the changes of variables below take to the interval $I_w=[p,L]$ of the actual graph.
On the lens and boundary curves, the amplitude factors and the changes of variables of
Sections~\ref{sec:actualfamily} and~\ref{sec:nonlinear}, which take the fixed
intervals to the reference ones and these to the actual ones, are bounded together
with their inverses and their first two derivatives, while on the core curve, since the
norm is computed in the original variable, we only have to take into account the
amplitude factor, which is constant in space and close to one, and the linear change of
variables of Section~\ref{sec:nonlinear}, whose ratio $q/\overline q$ is close to one,
by inequality~\eqref{eq:q-positive}. Hence, comparing the graphs at
the same point of the actual intervals, we have
\begin{equation}\label{eq:typeI-H2}
\|f-\overline f\|_{H^2(I_f)}\leqslant Ca^3e^{-\nu\tau}\leqslant Cb^m\qquad
\text{for }f=u,v,w\,,\qquad\text{where}\quad m=\nu/\lambda>2\,,
\end{equation}
by formula~\eqref{eq:weights}. The reference graphs and their derivatives up to the
third order are bounded on these intervals, by the construction of
Section~\ref{sec:reference}, and $\overline v_y\to1/\sqrt3$ and
$\overline v_{yy}\to-2l/3$ uniformly on $I_v$, by the expansions after
formula~\eqref{eq:core-reference}. The slopes of the actual graphs are also bounded, by
inequality~\eqref{eq:typeI-H2} and the one--dimensional Sobolev embedding on the lens
and boundary curves, and, on the core curve, since $v_y(0)=\overline v_y(0)=1/\sqrt3$, which
gives
\begin{equation}\label{eq:typeI-core-slope}
\sup_{I_v}|v_y-\overline v_y|\leqslant\sqrt q\,\|v_{yy}-\overline
v_{yy}\|_{L^2(I_v)}\leqslant Cb^m\,.
\end{equation}
Writing
\[
K[f]-K[\overline f]=\frac{f_{rr}-\overline f_{rr}}{(1+f_r^2)^{3/2}}
+\Big(\frac1{(1+f_r^2)^{3/2}}-\frac1{(1+\overline f_r^2)^{3/2}}\Big)\overline f_{rr}\,,
\]
we then obtain
\begin{equation}\label{eq:typeI-L2}
\|K[f]-K[\overline f]\|_{L^2(I_f)}\leqslant Cb^m\qquad\text{for }f=u,v,w\,.
\end{equation}

We now estimate the positions of the $3$--points. By the position
map~\eqref{eq:position-map} and inequality~\eqref{eq:position-bounds}, we have
$|p-\overline p|+|q-\overline q|\leqslant Cb^m$. Since $v(q)=p$, $\overline
v(\overline q)=\overline p$ and $\overline v_y$ is bounded, it follows that
$|v(q)-\overline v(q)|\leqslant Cb^m$, and integrating
inequality~\eqref{eq:typeI-core-slope} on $I_v$ we get $|v(0)-\overline
v(0)|\leqslant Cb^m$. Then, by formula~\eqref{eq:reference-pq}, by the expansion of
$\overline v(0)$ after formula~\eqref{eq:core-reference} and since $m>2$, the axial
$3$--point $(v(0),0)$ and the $3$--point $(p,q)$ of the rescaled network satisfy
\begin{equation}\label{eq:typeI-junctions}
v(0)=l-\frac{2b}{\sqrt3}+O(b^2)\,,\qquad p=l-\frac b{\sqrt3}+O(b^2)\qquad
\text{and}\qquad q=b+O(b^2)\,.
\end{equation}

The main step of the proof is the estimate
\begin{equation}\label{eq:typeI-gradient}
|\partial_{\widetilde\ell}\,\widetilde k|\leqslant Cb^{-2}
\end{equation}
on the lens, core and boundary curves of $\widetilde\Gamma(\tau)$ up to the abscissa $L$,
for $\tau$ sufficiently large, where $\widetilde\ell$ is the arclength parameter of
$\widetilde\Gamma(\tau)$. If $\ell=s\widetilde\ell$ is the arclength parameter of
$\Gamma(t)$, we have $\partial_{\widetilde\ell}\,\widetilde k=s^2\partial_\ell k$, hence
inequality~\eqref{eq:typeI-gradient} is equivalent to the estimate
$|\partial_\ell k|\leqslant Ch^{-2}$ at the corresponding points of $\Gamma(t)$, where
\[
h=sb
\]
is the order of the length of the core curves of $\Gamma(t)$, by
formula~\eqref{eq:typeI-junctions}.

We first consider the points close to the $3$--points. For $t$ close to $T$, we let
$P=(sv(0,\tau),0)$ be the right axial $3$--point of $\Gamma(t)$ and we consider the flows
\[
\Gamma^t(\theta)=h^{-1}\big(\Gamma(t+h^2\theta)-P\big)\,,
\]
for $\theta$ in a bounded interval, which are defined if $t$ is close to $T$, since
$h^2=b^2(T-t)$. At the times $t+h^2\theta$ the numbers $s$ and $b$ differ from their
values at the time $t$ by a factor $1+O(b^2)$, hence, by
formula~\eqref{eq:typeI-junctions}, the three $3$--points of $\Gamma(t+h^2\theta)$ in the
half--plane $\{x>0\}$ differ from the ones of $\Gamma(t)$ by $O(sb^2)=O(hb)$, and the
corresponding $3$--points of $\Gamma^t(\theta)$ converge to the points $0$ and
$(1/\sqrt3,\pm1)$, uniformly for $\theta$ in bounded intervals, as $t\to T$. We denote
by $\mathcal W$ the network formed by the two segments from $0$ to the points
$(1/\sqrt3,\pm1)$, by the halfline $\{(x,0)\,\,\vert\,\,x\leqslant0\}$, by the two
halflines from $(1/\sqrt3,\pm1)$ with the directions $(-1/2,\pm\sqrt3/2)$ and by the
two halflines $\{(x,\pm1)\,\,\vert\,\,x\geqslant1/\sqrt3\}$, which satisfies the angle
conditions at its three vertices, hence it is a static flow. By
inequality~\eqref{eq:core-geometric}, the slope of the core curve converges uniformly
to $1/\sqrt3$, and, by inequality~\eqref{eq:typeI-H2} and the one--dimensional Sobolev
embedding, at distance of order $b$ from the $3$--point, in the rescaled variables, the
slopes of the lens and boundary curves converge uniformly to $-\sqrt3$ and to zero, which
are the slopes of the reference graphs at $l$, while all the other $3$--points and the
fixed end--points of $\Gamma^t(\theta)$ leave every compact set. Hence, as in the proof of
Theorem~\ref{thm:varifold}, the varifolds associated with the networks
$\Gamma^t(\theta)$ converge locally to the varifold associated with $\mathcal W$, with
multiplicity one, uniformly for $\theta$ in bounded intervals. Since the flows
$\Gamma^t$ are Brakke flows, as we showed in the subsection on the regularity, it
follows that, as $t\to T$, they converge to the static flow $\mathcal W$ as Brakke
flows, in the sense of \cite[Section~2]{SW}, on every bounded interval of times.

We fix $\rho_0>0$ such that the ball of radius $8\rho_0$ centered at each vertex of
$\mathcal W$ meets only the three segments or halflines of $\mathcal W$ issuing from
that vertex. In the backward parabolic cylinder of radius $8\rho_0$ centered at a
vertex of $\mathcal W$ at the time $\theta=\rho_0^2$, the flow $\mathcal W$ is a static union
of three halflines with multiplicity one, meeting at equal angles, and the flows
$\Gamma^t$ are smooth flows of networks with $3$--points and without end--points in
it, if $t$ is close to $T$. Hence, the local regularity theorem of Schulze and White
\cite[Theorem~1.1]{SW}, after a translation and a dilation of the cylinder, implies that
along every sequence of times converging to $T$ the flows $\Gamma^t$ converge smoothly
to $\mathcal W$, up to the $3$--points, in the cylinder of radius $4\rho_0$. For each
vertex $V$ the compact slice $\overline B_{7\rho_0/2}(V)\times\{0\}$ lies in this
open cylinder. Thus the arclength derivative of curvature is uniformly bounded there.
The vertices of $\Gamma^t(0)$ converge to those of $\mathcal W$, so the bound covers
the balls of radius $3\rho_0$ centered at the corresponding moving $3$--points. In physical units,
$|\partial_\ell k|\leqslant Ch^{-2}$ on $\Gamma(t)$ at the points at distance at most
$3\rho_0h$ from the $3$--points of $\Gamma(t)$ in the half--plane $\{x>0\}$.

At the remaining points we use the equation of the angle. Each of the lens, core and
boundary curves is the graph of a function over one of the coordinate axes, with slope
bounded by a constant, and, if $\xi$ is the corresponding coordinate in the original
variables and $\phi$ is the angle of the graph with this axis, the graph equation
in the original variables gives, as in formula~\eqref{eq:out-physical},
\begin{equation}
\phi_t=\cos^2\phi\,\phi_{\xi\xi}\,,\qquad\text{with}\quad|\phi|\leqslant\theta_*\,,
\end{equation}
for a constant $\theta_*<\pi/2$. Here we consider the lens curve on the whole interval
$[-sp,sp]$, by the symmetry of the network, and the boundary curve together with its part
beyond the abscissa $sL$, which joins it smoothly. Let $(\xi_0,t)$ be a point of one of
these graphs whose coordinate $\xi_0$ has distance at least $\rho_0h$ from the
coordinates of the $3$--points of the graph at the time $t$. By the bounds on the slopes
near the $3$--points, if $t$ is close to $T$ the other points of the graph are at
distance at most $3\rho_0h$ from the $3$--points, hence they are covered by the previous
argument. In the time interval
$[t-(\rho_0h/2)^2,t]$ the $3$--points move by $O(sb^2)=o(h)$, hence, for $t$ close to
$T$, the graph is defined on the interval $[\xi_0-\rho_0h/2,\xi_0+\rho_0h/2]$ at all
these times and, scaling the space by $\rho_0h/4$ and the time by $(\rho_0h/4)^2$, the
function $\phi/\theta_*$ satisfies the assumptions of
Lemma~\ref{lem:outer-local-scalar}, with the diffusion coefficient
$\cos^2(\theta_*z)$, whose bounds do not depend on the point. Hence
$|\phi_\xi|\leqslant Ch^{-1}$ and $|\phi_{\xi\xi}|\leqslant Ch^{-2}$ at the point
$(\xi_0,t)$, and since $k=\cos\phi\,\phi_\xi$, up to the sign, and
$\partial_\ell=\cos\phi\,\partial_\xi$, we obtain $|\partial_\ell k|\leqslant Ch^{-2}$
also at this point. By the symmetry with respect to the vertical axis, this proves
inequality~\eqref{eq:typeI-gradient}.

We now show that the curvature of the actual graphs is uniformly close to the one of
the reference graphs. On each interval $I_f$ the derivative of $K[f]$ is bounded by
$Cb^{-2}$, by inequality~\eqref{eq:typeI-gradient}, since the slopes of the actual
graphs are bounded, while the derivative of $K[\overline f]$ is bounded by a constant.
Let $E=K[f]-K[\overline f]$ and $d=b^{(2m+4)/3}$, which is smaller than the length of
$I_f$, for $\tau$ large, since the length of $I_v$ is of order $b$ and
$(2m+4)/3>1$. Every point $r\in I_f$ is an end--point of an interval $I'\subseteq I_f$ of
length $d$ and, for every $z\in I'$, we have $|E(r)|\leqslant|E(z)|+Cb^{-2}d$.
Averaging on $I'$ and using the Cauchy--Schwarz inequality and
inequality~\eqref{eq:typeI-L2}, we obtain
\[
|E(r)|\leqslant d^{-1/2}\|E\|_{L^2(I')}+Cb^{-2}d\leqslant
Cb^{m-(m+2)/3}+Cb^{(2m+4)/3-2}=Cb^{(2m-2)/3}\,,
\]
hence $K[f]-K[\overline f]$ converges to zero uniformly on $I_f$, since $m>1$.

By the construction of Section~\ref{sec:reference}, the reference lens curve
$\overline u$ converges to $u_*$ in $C^2$ on the interval $[0,p]$, where $u_*$ is
extended beyond $l$ as in that section if $p>l$. In the proof of
Lemma~\ref{lem:lens}, the absolute curvature of the graph of $u_*$ is $k/\sqrt2$, where $k$ is
positive and strictly decreasing as a function of the angle $\alpha$, and $\alpha=0$
corresponds to $x=l$, hence, by the relation $l=2\sqrt{2/3}\,k_0^*$,
\[
\max_{[0,l]}|K[u_*]|=\frac{k_0^*}{\sqrt2}=\frac{\sqrt3\,l}{4}\,,
\]
which is attained at $x=l$. Since $p\to l$, the supremum of $|K[u]|$ on $I_u$
converges to $\sqrt3\,l/4$. On the core curve, the uniform limits of $\overline v_y$ and
$\overline v_{yy}$ give
\[
K[\overline v]\to-\frac{2l/3}{(1+1/3)^{3/2}}=-\frac{\sqrt3\,l}{4}
\]
uniformly on $I_v$, and on the boundary curve we have $K[\overline w]=O(b)$ on $I_w$, since
$\overline w=bW_1+O(b^2)$ in $C^2$ there. Therefore, the supremum of $|\widetilde k|$
on the lens and core curves converges to $\sqrt3\,l/4$, and $\widetilde k$ converges to
zero uniformly on the boundary curves up to the abscissa $L$.

It remains to show that $\widetilde k$ converges to zero uniformly on the boundary curves
beyond $L$. We fix $M\geqslant L+2$. By formula~\eqref{eq:local-limit}, the angle of
the boundary curve with the horizontal axis converges to zero uniformly on the interval
$[L-1,M+1]$ of the rescaled variable $x$. For $x_0\in[L,M]$ we consider the backward
parabolic cylinder of radius $\eta s$ centered at the point of abscissa $sx_0$ at the
time $t$ and the concentric one of radius $2\eta s$, which reaches back in time
$4(\eta s)^2$, where $\eta>0$ is so small, depending on $M$, that at all the times of
the larger cylinder the corresponding interval of rescaled abscissas is contained in
$[L-1,M+1]$, which is possible since $s(t')/s(t)\in[1,(1+4\eta^2)^{1/2}]$ for these
times $t'$. Let $\epsilon(t)$ be the supremum of the absolute value of the angle in the
larger cylinders, which tends to zero as $t\to T$. Scaling the space by $\eta s$ and the
time by $(\eta s)^2$, after a translation, the two cylinders become the cylinders $Q_1$ and
$Q_2$ of Lemma~\ref{lem:outer-local-scalar}, and dividing the angle by
$\epsilon(t)$, we obtain a solution of the
equation $z_t=\cos^2(\epsilon(t)z)z_{yy}$ with $|z|\leqslant1$, whose coefficient
satisfies the assumptions of Lemma~\ref{lem:outer-local-scalar} uniformly in $t$.
Hence $|\widetilde k|\leqslant C_M\epsilon(t)$ on the boundary curve for $L\leqslant
x\leqslant M$, which tends to zero. For $M\leqslant x\leqslant R(\tau)$,
inequality~\eqref{eq:out-far}, which holds also for the limit solution $Z$, since its
constants do not depend on the approximations, gives
\[
|\widetilde k|=|\cos Z\,Z_x|\leqslant\frac{C_L\delta}{1+M}\,,
\]
with a constant independent of $M$. Letting first $\tau\to+\infty$ and then
$M\to+\infty$, we conclude that $\widetilde k$ converges to zero uniformly on the boundary
curves, and the theorem follows, by the symmetry of the network.
\end{proof}

\begin{oss}\label{rem:typeI}
By Theorem~\ref{thm:typeI}, the singularity of our flow is of Type~I, in agreement with
the Type~I conjecture \cite[Open Problem~8.29]{MNPS}. In \cite[Remark~8.27]{MNPS} it is
observed that, if the blow--up limit is unique and it is a regular shrinker with
multiplicity one, that is, without cores and with all its curves of multiplicity one,
then the singularity is of Type~I, by the smooth convergence of the rescaled networks.
Our example shows that a singularity of Type~I does not need to have such a blow--up
limit: the tangent flow is unique, but the limit is a degenerate regular shrinker with
two cores, formed by the collapsing core curves at the vertices of the lens, and with two
halflines of multiplicity two. Moreover, by the proof of Theorem~\ref{thm:typeI}, the
supremum of the rescaled curvature is asymptotically attained on the collapsing curves,
where the absolute value of the rescaled curvature converges uniformly to
$\sqrt3\,l/4$, which is also the curvature of the lens arcs at their end--points.
\end{oss}

\subsection{The network at the singular time}

We now describe the network at the time $T$ near the singular point. For
$Ls\leqslant r<R_0$ we let $F(r,t)=sw(r/s,\tau)$ be the height of the upper right boundary
curve of $\Gamma(t)$ at the abscissa $r$, where $w$ is given by
formula~\eqref{eq:out-reconstruction}, so that its angle with the horizontal axis is
$\phi(r,t)=\arctan F_r(r,t)=Z(r/s,\tau)$, which solves
equation~\eqref{eq:out-physical}. By Lemma~\ref{lem:ou-recessive}, since the profile
$W_j$ is a multiple of $\Phi_{1+2j\lambda}$ on $(l,+\infty)$, the limits
\begin{equation}\label{eq:terminal-d}
d_j=\lim_{x\to+\infty}\frac{W_j(x)}{x^{1+2j\lambda}}\qquad\text{for }j=1,2
\end{equation}
exist, and $W_j=d_j\Phi_{1+2j\lambda}$.

\begin{Teorema}\label{thm:terminal}
If $a_*$ is small enough, then for every $a\in(0,a_*)$ there exists $R_1>0$ such that, as
$t\to T$, the functions
$F(\cdot,t)$ converge smoothly on the compact subsets of $(0,R_1)$ to a function $F_T$,
which tends to zero at zero and satisfies
\begin{equation}\label{eq:terminal-expansion}
F_T(r)=ad_1r^{1+2\lambda}+a^2d_2r^{1+4\lambda}+\mathcal R(r)\,,\qquad\text{with}\quad
|\partial_r^j\mathcal R(r)|\leqslant Cr^{1+2\nu-j}\ \text{ for }0\leqslant j\leqslant3\,,
\end{equation}
where
\begin{equation}\label{eq:terminal-constants}
d_1=\frac1{\Phi_{1+2\lambda}(l)}>0\qquad\text{and}\qquad
d_2=-\frac{\sqrt3(\lambda+1/2)}{\Phi_{1+4\lambda}'(l)-(l/2)\Phi_{1+4\lambda}(l)}<0\,.
\end{equation}
Moreover, letting $F_T(0)=0$, a point $z\in B_{R_1}(0)$ is the limit of a sequence of
points $z_j\in\Gamma(t_j)$, with $t_j\to T$, if and only if it belongs to one of the two
graphs $y=\pm F_T(|x|)$, for $|x|<R_1$. These graphs are curves of class $C^{1,2\lambda}$,
tangent to each other and to the horizontal axis at the origin, and the exponent
$2\lambda$ is optimal, that is, their unit tangent vectors are not H\"older continuous
at the origin with any exponent larger than $2\lambda$.
\end{Teorema}
\begin{proof}
We let $L_1=L+1$ and we first estimate the angle at the abscissa $L_1s$. At the fixed
point, the datum $\mathfrak d=(X(L,\cdot),c)$ of the outer problem has norm
$N(\mathfrak d)\leqslant Ca^3$, by the estimate~\eqref{eq:fixedpoint-bound} and the
bound of the traces used in the proof of Theorem~\ref{thm:fixedpoint}. Hence, by
inequality~\eqref{eq:out-affine-bound} for the solution with zero datum and by
inequality~\eqref{eq:out-difference-bound}, since $\varepsilon(R_0)\leqslant a^2$, the
angle of the boundary curve satisfies $\|Z-T_Rz_*\|_{M_\nu}\leqslant Ca^3$, where
$z_*=\partial_xw_*$. The cut--off of formula~\eqref{eq:out-flatten} does not change
$z_*$ on $[L,R(\tau)/2]$, which contains $[L,L_1]$, and the Gaussian weight is bounded
from below on this interval, hence the supremum in time in the norm~\eqref{eq:out-M}
and the one--dimensional Sobolev embedding give
\begin{equation}\label{eq:terminal-inner}
\sup_{L\leqslant x\leqslant L_1}\big|Z(x,\tau)-\partial_xw_*(x,\tau)\big|\leqslant
Ca^3e^{-\nu\tau}\,.
\end{equation}

In the original variables, the reference boundary curve beyond $L$ is the graph of the
function
\[
H(r,t)=sw_*(r/s,\tau)=\sum_{j=1}^2a^js^{1+2j\lambda}W_j(r/s)\,,
\]
by formula~\eqref{eq:out-reference}, since $e^{-\lambda\tau}=s^{2\lambda}$, and $H$ solves
the heat equation $H_t=H_{rr}$, since $w_*$ solves the equation
$(\partial_\tau+A_O)w_*=0$, which is the linearization at zero of the rescaled graph
equation. We let
\[
S=H_r=\sum_{j=1}^2a^js^{2j\lambda}W_j'(r/s)\qquad\text{and}\qquad Y=\phi-S\,,
\]
so that $S_t=S_{rr}$ and, by equation~\eqref{eq:out-physical}, letting $a(z)=\cos^2z$,
\begin{equation}\label{eq:terminal-Y}
Y_t-a(\phi)Y_{rr}-c_YY=f_Y\,,
\end{equation}
where
\[
c_Y=S_{rr}\int_0^1a'\big(S+\eta(\phi-S)\big)\,d\eta\qquad\text{and}\qquad
f_Y=\big(a(S)-1\big)S_{rr}\,.
\]
By inequality~\eqref{eq:out-reference-derivatives}, for every integer $n\geqslant0$ we
have
\[
|\partial_r^nS(r,t)|\leqslant C_n\sum_{j=1}^2a^js^{2j\lambda-n}(1+r/s)^{2j\lambda-n}
=C_n\sum_{j=1}^2a^j(s+r)^{2j\lambda-n}\,,
\]
hence $|\partial_r^nS|\leqslant C_nar^{2\lambda-n}$ in the region where
$L_1s\leqslant r\leqslant1$, since $a<1$. It follows that $|f_Y|\leqslant Ca^3r^{6\lambda-2}$
and $r^2|c_Y|\leqslant Ca(a+\delta)$ in this region, since $|a'(z)|\leqslant2|z|$ and
$|\phi|\leqslant\delta$, by Theorem~\ref{thm:outer}.

As $2\nu<1$, by formula~\eqref{eq:weights}, and $a(\phi)\geqslant1/2$, we have
\[
\big(\partial_t-a(\phi)\partial_{rr}-c_Y\big)r^{2\nu}\geqslant
\big(\nu(1-2\nu)-Ca(a+\delta)\big)r^{2\nu-2}\geqslant\frac{\nu(1-2\nu)}2\,r^{2\nu-2}\,,
\]
possibly decreasing $a_*$, since $\delta$ tends to zero with $a$. We fix $t_0\in[0,T)$ such that
$L_1s(t_0)<1$, and we consider the region $D=\{(r,t)\,\,\vert\,\,t_0\leqslant t<T,\
L_1s(t)\leqslant r\leqslant1\}$, which is contained in the domain of $F$, since
$R_0>1$. Since $\nu<3\lambda$, a large multiple $Mr^{2\nu}$ satisfies
\[
\big(\partial_t-a(\phi)\partial_{rr}-c_Y\big)\big(Mr^{2\nu}\pm Y\big)\geqslant
\frac{M\nu(1-2\nu)}2\,r^{2\nu-2}-Ca^3r^{6\lambda-2}\geqslant0
\]
in $D$. On the left boundary of $D$, where $r=L_1s$, we have $\phi(r,t)=Z(L_1,\tau)$
and $S(r,t)=\partial_xw_*(L_1,\tau)$, hence inequality~\eqref{eq:terminal-inner} gives
$|Y|\leqslant Ca^3s^{2\nu}\leqslant Cr^{2\nu}$, since $e^{-\nu\tau}=s^{2\nu}$. On the
right boundary, where $r=1$, and at the initial time $t_0$, the function $Y$ is bounded,
since $|\phi|\leqslant\delta$ and $|S|\leqslant Ca$, while $r^{2\nu}$ is bounded from
below by $(L_1s(t_0))^{2\nu}$. Hence, if $M$ is large, the maximum principle in the
part of $D$ where $t\leqslant T'$, for every $T'<T$, where the coefficients are bounded,
applied to the functions $e^{-Kt}(Mr^{2\nu}\pm Y)$, with $K$ larger than the supremum of
$c_Y$ there, gives
\begin{equation}\label{eq:terminal-angle}
|Y|\leqslant Cr^{2\nu}\qquad\text{and}\qquad|\phi|\leqslant Cr^{2\lambda}
\qquad\text{in }D\,,
\end{equation}
since $M$ does not depend on $T'$.

We now estimate the derivatives. We fix $L_2>L_1$ and $\kappa\in(0,1/4)$ such that
$L_1(L_2^{-2}+4\kappa^2)^{1/2}<1-2\kappa$, and we let $R_1>0$ be so small that
$(1+2\kappa)R_1<1$ and $T-(L_2^{-2}+4\kappa^2)R_1^2>t_0$. Let $(r,t)$ be a point with
$0<r<R_1$ and $L_2s\leqslant r$. At the times $t'\in[t-4\kappa^2r^2,t]$ we have
$s(t')^2\leqslant s^2+4\kappa^2r^2$, hence $L_1s(t')<(1-2\kappa)r$, and $t'>t_0$, so
that the backward parabolic cylinder of radius $2\kappa r$ centered at $(r,t)$ is
contained in $D$. We scale the space by $\kappa r$ and the time by $(\kappa r)^2$, keeping $r$ fixed.
Lemma~\ref{lem:outer-local-scalar}, applied to the function $\phi/(C_0r^{2\lambda})$,
where $C_0$ is so large that its absolute value is at most one in the cylinder, by
inequality~\eqref{eq:terminal-angle}, gives a bound of its parabolic
$C^{2+\alpha,1+\alpha/2}$ norm in the smaller cylinder, since the diffusion coefficient
$a(C_0r^{2\lambda}z)$ satisfies the assumptions of the lemma uniformly in $r$. In
particular, $|\partial_r^n\phi|\leqslant Cr^{2\lambda-n}$ for $n=1,2$ at the point
$(r,t)$. Moreover, in the scaled variables the coefficient $a(\phi)$ has bounded
H\"older norm, the coefficient $(\kappa r)^2c_Y$ has H\"older norm at most
$Cr^{4\lambda}$, since $a'(0)=0$, and the function $(\kappa r)^2r^{-2\nu}f_Y$ has
H\"older norm at most $Cr^{6\lambda-2\nu}$, since $a(z)-1$ is the product of $z^2$ and
of a smooth function, where the time derivatives of $S$ are estimated by means of the
equation $S_t=S_{rr}$. Hence, the linear estimate of Lemma~\ref{lem:outer-local-scalar},
applied to the function $Y/r^{2\nu}$ and to equation~\eqref{eq:terminal-Y} in a smaller
pair of cylinders, gives $|\partial_r^nY|\leqslant Cr^{2\nu-n}$ for $n=1,2$ at the point
$(r,t)$. Since $F_r=\tan\phi$ and the function $\tan z-z$ vanishes at zero together
with its first two derivatives, we conclude that
\begin{equation}\label{eq:terminal-slope}
|\partial_r^n(F_r-S)(r,t)|\leqslant Cr^{2\nu-n}\qquad\text{for }0\leqslant n\leqslant2\,,
\ 0<r<R_1\ \text{and}\ L_2s\leqslant r\,.
\end{equation}

On every compact interval $[r_1,r_2]\subseteq(0,R_1)$ we have $L_2s\leqslant r_1$ for $t$
close to $T$, hence the angle $\phi$ and its first two derivatives are bounded on a
slightly larger interval, uniformly for $t$ close to $T$, and, since
equation~\eqref{eq:out-physical} is uniformly parabolic, the interior Schauder
estimates bound all the derivatives of $\phi$ on $[r_1,r_2]$, uniformly for $t$ close
to $T$. Hence $\phi(\cdot,t)$ converges smoothly on $[r_1,r_2]$ as $t\to T$, since its
time derivative is bounded, and the same holds for $F(\cdot,t)$, since
$F_t=F_{rr}/(1+F_r^2)=\phi_r$. We denote by $F_T$ the limit on $(0,R_1)$ and we let
\[
H_T(r)=\sum_{j=1}^2a^jd_jr^{1+2j\lambda}\,.
\]
For every integer $n\geqslant0$, inequality~\eqref{eq:out-reference-derivatives} bounds
$\partial_r^nH$ on every compact interval contained in $(0,R_1)$, uniformly for $t$
close to $T$, since $s^{1+2j\lambda-n}(1+r/s)^{1+2j\lambda-n}=(s+r)^{1+2j\lambda-n}$,
and the same holds for $\partial_t\partial_r^nH=\partial_r^{n+2}H$. Hence every
$\partial_r^nH(\cdot,t)$ converges locally uniformly in $(0,R_1)$ as $t\to T$, and
since $s^{1+2j\lambda}W_j(r/s)\to d_jr^{1+2j\lambda}$, by formula~\eqref{eq:terminal-d},
the limit is $\partial_r^nH_T$. Passing to the limit in
inequality~\eqref{eq:terminal-slope}, since $S=H_r$, we obtain
\[
|\partial_r^n(F_T'-H_T')(r)|\leqslant Cr^{2\nu-n}\qquad\text{for }0\leqslant n\leqslant2
\ \text{and}\ 0<r<R_1\,.
\]

To compute $F_T$ we also need its limit at zero. By
formula~\eqref{eq:out-reconstruction}, the height of the boundary curve at the abscissa
$L_1s$ is
\[
F(L_1s,t)=s\Big(g(\tau)+\int_L^{L_1}\tan Z(x,\tau)\,dx\Big)\,,
\]
where $g=w_*(L,\cdot)+X(L,\cdot)$ and the value $X(L,\cdot)$ of the correction
belongs to $H^{5/4}_\nu$, hence $|X(L,\tau)|\leqslant Ce^{-\nu\tau}$. Since $|w_*(L,\tau)|$ and, by
inequality~\eqref{eq:terminal-inner}, $|Z|$ on $[L,L_1]$ are bounded by
$Ce^{-\lambda\tau}=Cs^{2\lambda}$, we get $|F(L_1s,t)|\leqslant Cs^{1+2\lambda}$.
Moreover, by inequality~\eqref{eq:terminal-angle}, we have $|F_r(r,t)|=|\tan\phi(r,t)|\leqslant
Cr^{2\lambda}$ for $L_1s\leqslant r\leqslant1$, hence, integrating from $L_1s$ to $r$ and
applying the dominated convergence theorem as $t\to T$, we obtain
\[
F_T(r)=\int_0^rF_T'(\varrho)\,d\varrho\qquad\text{for }0<r<R_1\,,
\]
and, since $H_T(0)=0$, integrating the estimate of $F_T'-H_T'$ we get the estimate in
formula~\eqref{eq:terminal-expansion} for $j=0$, while the ones for $1\leqslant j\leqslant3$
were proved above.

We now compute the constants $d_1$ and $d_2$. Since $W_1(l)=1$ and
$W_1=d_1\Phi_{1+2\lambda}$, we have $d_1=1/\Phi_{1+2\lambda}(l)$, and $d_1>0$ since
$W_1$ is positive and $\Phi_{1+2\lambda}(x)/x^{1+2\lambda}\to1$ as $x\to+\infty$. We
let $\Phi=\Phi_{1+4\lambda}$, which solves the equation $A_O\Phi=2\lambda\Phi$, by
Lemma~\ref{lem:ou-recessive}, and we show that it is positive in $[l,+\infty)$. If it
vanished at a point $x_0\geqslant l$, the function $\psi$ equal to $\Phi$ in
$[x_0,+\infty)$ and to zero in $[l,x_0]$ would be a nonzero element of the form domain
of the Dirichlet problem for $A_O$, and, since $(\rho\Phi')'=-\rho(2\lambda+1/2)\Phi$,
integrating by parts we would get
\[
\int_l^{+\infty}\rho\Big(|\psi'|^2-\frac{|\psi|^2}2\Big)\,dx=
2\lambda\int_l^{+\infty}\rho|\psi|^2\,dx\,,
\]
where the boundary term at infinity vanishes, by the polynomial bounds of
Lemma~\ref{lem:ou-recessive}. This contradicts the equality $\lambda_D=\lambda+1/2>2\lambda$
of Lemma~\ref{lem:gap}, hence $\Phi$ does not vanish in $[l,+\infty)$ and it is positive,
since it is positive at infinity. Since $A_OW_1=\lambda W_1$, the weighted Wronskian of
$W_1$ and $\Phi$ satisfies
\[
\big(\rho(W_1\Phi'-W_1'\Phi)\big)'=-\lambda\rho W_1\Phi\,,
\]
and it tends to zero at infinity, by the same polynomial bounds, hence, by the
conditions $W_1(l)=1$ and $W_1'(l)=l/2$,
\[
\rho(l)\Big(\Phi'(l)-\frac l2\Phi(l)\Big)=\lambda\int_l^{+\infty}\rho W_1\Phi\,dx>0\,.
\]
Finally, the condition $W_2'(l)-(l/2)W_2(l)=-\sqrt3(\lambda+1/2)$ in
formula~\eqref{eq:profiles} and the equality $W_2=d_2\Phi$ give the value of $d_2$ in
formula~\eqref{eq:terminal-constants}, which is negative.

By formula~\eqref{eq:terminal-expansion}, we have $|F_T'(r)|\leqslant Cr^{2\lambda}$ and
$|F_T''(r)|\leqslant Cr^{2\lambda-1}$, hence the function $F_T(|x|)$ is of class $C^1$
on $(-R_1,R_1)$, with zero derivative at the origin, and its derivative is H\"older
continuous with exponent $2\lambda$: for $0\leqslant x<y<R_1$ we have
$|F_T'(y)-F_T'(x)|\leqslant C(y^{2\lambda}-x^{2\lambda})\leqslant C(y-x)^{2\lambda}$, and for
two points on opposite sides of the origin it suffices to add the two estimates with
respect to the origin. Since $r^{-2\lambda}F_T'(r)\to(1+2\lambda)ad_1>0$ as $r\to0$, no
H\"older exponent larger than $2\lambda$ is possible, and the same holds for the unit
tangent vectors, since the slopes are bounded. Finally, the lens and core curves, the
central segment and the parts of the boundary curves where the absolute value of the
abscissa is at most $L_1s$ are contained in a ball of radius $Cs$ centered at the origin,
since in the rescaled variables they are contained in a fixed ball, while, by the
estimate of $F(L_1s,t)$ and inequality~\eqref{eq:terminal-angle}, we have
$|F(r,t)|\leqslant Cr^{1+2\lambda}$ for $L_1s\leqslant r\leqslant1$. Together with the
locally uniform convergence of $F(\cdot,t)$ to $F_T$ on $(0,R_1)$ and the symmetry of the
network, this shows that a point $z\in B_{R_1}(0)$ is a limit of points
$z_j\in\Gamma(t_j)$ with $t_j\to T$ if and only if $z$ belongs to one of the
graphs $y=\pm F_T(|x|)$.
\end{proof}

\MultiplicityTerminalFigure

\begin{oss}\label{rem:terminal}
The four boundary curves are the curves of $\Gamma(t)$ which do not collapse as $t\to T$, and
Theorem~\ref{thm:terminal} describes their limit near the singular point (see
Figure~\ref{fig:terminal}). If the multiplicity--one conjecture and the uniqueness of
the blow--up limit hold, by \cite[Proposition~10.35]{MNPS} the noncollapsing curves
converge to curves of class $C^1$ up to the singular point, whose inner unit tangent
vectors there are the directions of the halflines of the blow--up limit, hence they
are mutually distinct, and whose curvature is of order $o(1/r)$, where $r$ is the
distance from the singular point. In \cite[Open Problem~10.39]{MNPS} it is asked whether
this curvature is actually bounded. In our example, the four limit curves are of class
$C^{1,2\lambda}$ up to the origin and their inner unit tangent vectors there are still
the directions of the halflines of $\Sigma$, but they coincide in pairs, being equal to
$e_1$ for the two curves on the right and to $-e_1$ for the two curves on the left,
according to the multiplicity two of the halflines. Moreover, by
formula~\eqref{eq:terminal-expansion}, the curvature of these curves is asymptotic to
$2\lambda(1+2\lambda)ad_1r^{2\lambda-1}$, hence it is of order $o(1/r)$, but it is
unbounded, and the curvature of the boundary curves of $\Gamma(t)$ is not uniformly bounded
near the origin as $t\to T$. Finally, the short--time existence theorem for nonregular
initial networks \cite[Theorem~11.9]{MNPS}, which is used in \cite[Section~10.4]{MNPS} to
continue the flow after a singular time, cannot be applied to the network at the time
$T$, not even in the form of \cite[Remark~11.19]{MNPS}, which allows initial curves with
curvature of order $o(1/r)$, since in both cases the exterior unit tangent vectors of
the curves concurring at a multi--point are required to be mutually distinct. For the
same reason, the short--time existence theorem \cite[Theorem~1.1]{LMPS} cannot be
applied either: it concerns initial networks whose curves are of class $C^2$ and meet
nontangentially at every vertex \cite[Section~2.1, Theorem~7.1 and
Proposition~7.2]{LMPS}, while here the curvature is unbounded and the curves are
tangent in pairs. This is
different from the case of the flows of trees in smooth strictly convex domains,
where, by the companion paper~\cite[Proposition~7.1]{BMNtrees}, if no curve collapses at the
boundary, the network at the singular time has at
every singular point a $4$--point, whose tangent cone is a standard cross,
and the flow is continued by the standard transition of~\cite{INS},
\cite[Section~8.3]{LMPS} and~\cite[Section~10.4]{MNPS} (see
also~\cite[Theorem~B]{BMNS}).
\end{oss}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The flow is the one obtained from Theorem~\ref{thm:fixedpoint}, translated in time
as described in the subsection on the regularity, in the strictly convex set $\Omega$,
with the fixed end--points~\eqref{eq:physical-endpoints}. It is smooth, regular and
embedded, with six $3$--points and two bounded cells, and all its curves have
positive length before $T$, by the previous subsections, which gives~(i).
Statement~(ii) follows from Theorems~\ref{thm:tangent} and~\ref{thm:typeI},
statements~(iii) and~(iv) are given by Theorems~\ref{thm:varifold}
and~\ref{thm:tangent}, and statement~(v) follows from Theorem~\ref{thm:terminal},
with $c_1=ad_1$ and $c_2=a^2d_2$.
\end{proof}

\begin{oss}[A double line at a smaller scale]\label{rem:double-line}
Let $x_0\in(l,L)$ and, for $t<T$, let $s=\sqrt{T-t}$ and $b=a(T-t)^\lambda$, which is
the value of $ae^{-\lambda\tau}$ at the rescaled time corresponding to $t$, since
$T-t=e^{-\tau}$ after the time translation. For $\tau$ large, in a fixed
neighborhood of the point $(x_0,0)$ the rescaled network consists only of the upper
and lower boundary curves, which are the graphs of $w$ and $-w$, and, by the
bound~\eqref{eq:fixedpoint-bound}, by Lemma~\ref{lem:linear-elliptic} and by the
inequality $\nu>2\lambda$, the correction of the fixed point and its first derivative
are of order $a^3e^{-\nu\tau}=o(b^2)$ there. Hence
\[
w=bW_1+O(b^2)\qquad\text{and}\qquad w_x=bW_1'+O(b^2)
\]
uniformly in a neighborhood of $x_0$, where $W_1(x_0)>0$. For $\eta>0$ we consider
(see Figure~\ref{fig:scales}) the dilated networks $(s\eta)^{-1}\big(\Gamma(t)-(sx_0,0)\big)$. In a fixed ball they
are the graphs of the functions $\pm\eta^{-1}w(x_0+\eta\,\cdot\,,\tau)$, while the other
curves leave every compact set as $t\to T$. If $\eta=\sqrt b$, these functions
converge to zero in $C^1$ on compact sets, hence the limit is a straight line with
multiplicity two, and the same holds for every choice of the scale $\eta=\eta(t)$ with
$\eta\to0$ and $b/\eta\to0$, since the values of these functions are of order $b/\eta$
and their slopes are of order $b$. If $\eta=b$, they converge to the constants $\pm W_1(x_0)$, hence
the limit consists of two parallel lines with multiplicity one. The same holds for
the parabolic rescalings of the flow around the points $(sx_0,0)$ and the times $t$,
uniformly on compact time intervals, since a time shift of order $(s\eta)^2$ changes
$s$ and $b$ by a factor $1+O(\eta^2)$, and the limit flows are static. In particular,
we obtain explicitly a straight line with multiplicity two as a limit of rescalings
of the flow, which contradicts the formulation of \cite[Open Problem~10.2]{MNPS} as a
no double--line conjecture. The centers $(sx_0,0)$ of these rescalings move with $t$,
hence this limit is not a tangent flow at a fixed point of space--time, and it does not
contradict the uniqueness of the tangent flow in Theorem~\ref{thm:main}(iii).

We also obtain the length of the collapsing curves. By the second estimate in
formula~\eqref{eq:position-bounds}, we have $q=b\big(1+o(1)\big)$, and the slope $v_y$
converges to $1/\sqrt3$ uniformly on $[0,q]$, hence each of the four core curves of
$\Gamma(t)$ has length
\[
\frac{2a}{\sqrt3}\,(T-t)^{1/2+\lambda}\big(1+o(1)\big)\qquad\text{as }t\to T\,.
\]
\end{oss}

\MultiplicityScalesFigure

\section{The topology of the example is minimal}\label{sec:minimal}

In this section we show that the networks of Theorem~\ref{thm:main} have the
simplest topology which can produce the tangent flow $\Sigma$. We consider a smooth
curvature flow of embedded regular networks $\Gamma(t)$, for $t\in[0,T)$, in a smooth,
bounded and convex open set $\Omega\subseteq\R^2$, with fixed end--points on
$\partial\Omega$, whose connected graph $G$ does not depend on $t$, and we allow $G$ to have
cycles. We denote by $V_3$, $L$ and $E$ the numbers of the $3$--points, of the
end--points and of the edges of $G$, and by $\beta_1=E-V_3-L+1$ the number of its
independent cycles. Since every vertex of $G$ has order one or three, we have
$2E=3V_3+L$, hence
\begin{equation}\label{eq:euler}
V_3=L+2\beta_1-2\,.
\end{equation}
A simple cycle $D$ of $G$ is a subgraph homeomorphic to a circle. For every $t$ its
image in $\Gamma(t)$ is a Jordan curve, and we denote by $A_D(t)$ the area of the
bounded component of its complement, which we call its interior. At every $3$--point
of $D$, the curve of $\Gamma(t)$ which does not belong to $D$, which we call the third
curve, starts either in the interior or in the exterior of $D$, and this alternative
does not depend on $t$, since the networks are embedded. We denote by $n_i$ and $n_o$
the numbers of the $3$--points of $D$ of the first and of the second kind,
respectively. If $D$ bounds a cell of $\Gamma(t)$, that is, a bounded connected
component of $\R^2\setminus\Gamma(t)$, then $n_i=0$, and the next lemma reduces to
\cite[formula~(8.4)]{MNPS}.

\begin{lem}\label{lem:cycle-area}
For every simple cycle $D$ of $G$ we have
\begin{equation}\label{eq:cycle-area}
A_D'(t)=-2\pi+(n_o-n_i)\frac\pi3\,.
\end{equation}
Consequently, there is $t_0\in[0,T)$ such that $A_D(t)\geqslant\frac\pi3(T-t)$ for every
simple cycle $D$ of $G$ and every $t\in[t_0,T)$.
\end{lem}
\begin{proof}
We orient the Jordan curve $D(t)$ counterclockwise, so that its interior lies on its
left, and we denote by $k$ the curvature of its arcs with respect to the unit normal
pointing to the interior. The interior angle of $D(t)$ at a $3$--point is
$\frac{2\pi}3$ if the third curve starts in the exterior, and $\frac{4\pi}3$ if it
starts in the interior, so that the tangent turns there by $\frac\pi3$ or by
$-\frac\pi3$, respectively, and the theorem of turning tangents gives
\[
\int_{D(t)}k\,ds+(n_o-n_i)\frac\pi3=2\pi\,.
\]
Every arc of $D(t)$ moves with normal velocity equal to its curvature vector, the
arcs are joined continuously at the $3$--points, and the tangential motion of the
$3$--points does not change the area, hence $A_D'(t)=-\int_{D(t)}k\,ds$, which is
formula~\eqref{eq:cycle-area}. In particular $A_D$ is an affine function of $t$,
positive on $[0,T)$, whose derivative is an integer multiple of $\pi/3$. If
$A_D'\leqslant-\pi/3$, then $A_D(t)\geqslant-A_D'\,(T-t)\geqslant\frac\pi3(T-t)$, since the
limit of $A_D(t)$ as $t\to T$ is nonnegative. If $A_D'\geqslant0$, then
$A_D(t)\geqslant A_D(0)>0$, and $A_D(t)\geqslant\frac\pi3(T-t)$ for
$T-t\leqslant3A_D(0)/\pi$. Since $G$ has finitely many simple cycles, the lemma follows.
\end{proof}

\begin{Teorema}\label{thm:minimal}
Let $\Gamma(t)$, for $t\in[0,T)$, be a smooth curvature flow of embedded regular
networks as above, and let $x_0\in\Omega$. We suppose that there are a rotation $R$
of the plane and a sequence $\lambda_j\to+\infty$ such that, for every $s<0$,
\[
(D_{\lambda_j})_\#V_{\Gamma(T+s/\lambda_j^2)-x_0}\to(D_{\sqrt{-s}})_\#R_\#\Sigma
\]
locally as integral varifolds, that is, a tangent flow at the point $(x_0,T)$ is
generated by a rotation of $\Sigma$. Then the following properties hold.
\begin{enumerate}[label=(\roman*)]
\item The graph $G$ contains two cycles $C_+$ and $C_-$ of four edges, with exactly
one common edge, which bound two distinct cells $\mathcal C_+(t)$ and
$\mathcal C_-(t)$ of every network $\Gamma(t)$, both with area $\frac{2\pi}3(T-t)$.
\item We have $\beta_1\geqslant2$ and $V_3\geqslant6$, and $L\geqslant4$ if $\beta_1=2$.
\item If $\beta_1=2$ and $V_3=6$, then $G$ is the graph of the networks of
Theorem~\ref{thm:main}, and the cyclic order of the three edges at every $3$--point is
the one shown in Figure~\ref{fig:network-and-varifold-limit}(a).
\end{enumerate}
\end{Teorema}

In particular, the networks of Theorem~\ref{thm:main}, with six $3$--points,
two independent cycles and four end--points, attain all the bounds in~(ii).

\MinimalityFigure

\begin{proof}
\emph{Step 1: the rescaled networks and their limit.} Rotating the coordinates, we
may assume that $R$ is the identity. By \cite[Lemma~8.16 and Proposition~8.17]{MNPS},
after passing to a subsequence, there is a time $s_0<0$ such that the networks
$\lambda_j\big(\Gamma(T+s_0/\lambda_j^2)-x_0\big)$ converge in
$C^{1,\alpha}_{\mathrm{loc}}\cap W^{2,2}_{\mathrm{loc}}$, in the sense of
\cite[Definition~8.4]{MNPS}, to a degenerate regular network whose length measure,
counting multiplicities, is the mass measure of $(D_{\sqrt{-s_0}})_\#\Sigma$. We put
$t_j=T+s_0/\lambda_j^2$ and
\[
\Gamma_j=(T-t_j)^{-1/2}\big(\Gamma(t_j)-x_0\big)\,,
\]
which is the image of the previous network under the dilation $D_{(-s_0)^{-1/2}}$.
Hence the networks $\Gamma_j$ converge in the same sense to a degenerate regular
network $S_\infty$ whose length measure, counting multiplicities, is $\mu_\Sigma$, and
their end--points leave every compact set, since $x_0\in\Omega$. We denote by
$\mathcal Y$ the finite set of the multi--points of $S_\infty$. We recall that, by
\cite[Definition~8.1]{MNPS}, a degenerate regular network is described by curves of
class $C^1$, possibly constant, parametrized on the edges of an underlying graph whose
vertices have order one or three, and that its multi--points are the images of the
vertices of order three.

We recall what this convergence means. On every open set with compact closure in
$\R^2\setminus\mathcal Y$, for $j$ large the network $\Gamma_j$ has no $3$--points and is
described by regular curves which converge in $C^1$, up to reparametrization, to the
curves describing $S_\infty$ there. Every point $z\in\mathcal Y$ has a neighborhood
$B_R(z)$ such that, for $j$ large, $\Gamma_j\cap B_R(z)$ is a regular network whose
graph does not depend on $j$, described by curves which converge in $C^0$ together
with their unit tangents, up to reparametrization, to curves describing
$S_\infty\cap B_R(z)$. Some of these limit curves may be constant, and they are then
assigned the limit of the unit tangents, and at every vertex the exterior unit
tangents of the limit curves, possibly assigned, have zero sum, since this holds at
the $3$--points of $\Gamma_j$. Finally, since the length measure of $S_\infty$ is
$\mu_\Sigma$, the two arcs of the lens and the central segment
$[-l,l]\times\{0\}$ are covered by exactly one curve of $S_\infty$, and each of the
two exterior halflines by exactly two curves. The two vertices $p_\pm=(\pm l,0)$ of
the lens belong to $\mathcal Y$, since the arcs of the lens end there and cannot be
continued by a curve of class $C^1$ contained in the support of $\Sigma$.

\emph{Step 2: the network near the vertices of the lens.} We fix
$\varrho\in(0,1/\sqrt3)$ such that $\overline B_\varrho(p_+)\cap\mathcal Y=\{p_+\}$, that
$B_\varrho(p_+)$ is contained in the neighborhood of $p_+$ given by Step~1, and that the
circle $\partial B_\varrho(p_+)$ meets the support of $\Sigma$ transversally. Let
$\omega_\pm=(-1/2,\pm\sqrt3/2)$ be the unit tangents at $p_+$ of the two arcs of the
lens, pointing into the arcs. For $j$ large, the network
$H_j=\Gamma_j\cap\overline B_\varrho(p_+)$ has a graph which does not depend on $j$, and
it meets $\partial B_\varrho(p_+)$ transversally at exactly five points, which we call
its exits: one close to each of the points $p_++\varrho\omega_+$, $p_++\varrho\omega_-$
and $p_+-\varrho e_1$, and two close to $p_++\varrho e_1$, one above the other. We call
the vectors $\omega_+$, $\omega_-$, $-e_1$, $e_1$ and $e_1$, respectively, the directions
of these exits: they are the unit tangents at $p_+$ of the corresponding limit curves
(see Figure~\ref{fig:minimal}). We regard $H_j$ as a network whose vertices are its
$3$--points, which converge to $p_+$, and its exits. A curve of $H_j$ joining two
$3$--points converges to the point $p_+$, since a regular curve contained in the
support of $\Sigma$ in $B_\varrho(p_+)$, which consists of two curved arcs and two straight pieces issuing
from $p_+$, cannot start and end at $p_+$. A curve joining a $3$--point to an exit
converges to a curve issuing from $p_+$ with the direction of the exit, and a curve
joining two exits converges to a curve of class $C^1$ through $p_+$, hence to the
diameter of $B_\varrho(p_+)$ on the horizontal axis.

The directions of the exits of every connected component of $H_j$ have zero sum.
Indeed, if the component has $3$--points, we add the zero sums of the exterior unit
tangents of the limit curves at the vertices of its graph: the contributions of the
curves joining two $3$--points cancel in pairs, and the curves ending at the exits
contribute the directions of the exits. Otherwise the component is a curve joining
the exits with directions $-e_1$ and $e_1$. Moreover, every component has at least
one exit, since $\Gamma_j$ is connected and it is not contained in $B_\varrho(p_+)$. The
nonempty subfamilies of $\{\omega_+,\omega_-,-e_1,e_1,e_1\}$ with zero sum are the
whole family, $\{-e_1,e_1\}$ and $\{\omega_+,\omega_-,e_1\}$, since the vertical
components of $\omega_+$ and $\omega_-$ have to cancel. Hence either $H_j$ is connected,
or it has two components, with the exits of directions $\{-e_1,e_1\}$ and
$\{\omega_+,\omega_-,e_1\}$, respectively. In the second case, the two exits of the
first component separate on the circle $\partial B_\varrho(p_+)$ the exits with
directions $\omega_+$ and $\omega_-$, hence a path in the first component joining its
exits and a path in the second component joining the exits with directions $\omega_+$
and $\omega_-$ intersect, by the Jordan curve theorem, which is impossible. Therefore
$H_j$ is connected.

The network $H_j$ contains no cycle. Indeed, the interior of a cycle of $H_j$ is
contained in $B_\varrho(p_+)$, hence its area is at most $\pi\varrho^2<\pi/3$, while, by
Lemma~\ref{lem:cycle-area} applied at the time $t_j$ and by the scaling, it is at
least $\pi/3$ for $j$ large. Hence $H_j$ is a tree whose vertices have order three,
the $3$--points, or one, the five exits, and it has exactly three $3$--points. They form a
path, whose middle $3$--point, which we call $A_+$, is joined to one exit, while each of
the other two $3$--points is joined to two exits. At each of these two $3$--points, the
exterior unit tangents of the three limit curves have zero sum, and the limit of the
curve joining it to $A_+$ is a point, with an assigned unit vector. Hence the directions
of its two exits have a sum of length one, that is, they form the angle
$\frac{2\pi}3$. The pairs of directions which form this angle are
$\{\omega_+,\omega_-\}$, $\{\omega_+,e_1\}$ and $\{\omega_-,e_1\}$. It follows that the exit
with direction $-e_1$ is joined to $A_+$, and, since the other two exits of the last
$3$--point cannot both have the direction $e_1$, that the two $3$--points different from
$A_+$, which we call $J_+$ and $J'_+$, are joined to the exits with directions
$\{\omega_+,e_1\}$ and $\{\omega_-,e_1\}$, respectively. Finally, the exit with
direction $e_1$ joined to $J_+$ is the upper one, since otherwise the paths of $H_j$
joining the exits of $J_+$ and the exits of $J'_+$ would join two pairs of points of
the circle which separate each other. By the symmetry of $\Sigma$ with respect
to the vertical axis, the same holds near $p_-$, with three $3$--points $A_-$, $J_-$ and
$J'_-$, where $J_-$ is joined to the exits in the directions of the upper arc of the
lens and of the upper exterior halfline, and $J'_-$ to those of the lower ones.

\emph{Step 3: the curves between the vertices of the lens.} Let $z\in\mathcal Y$ be a
point of an arc of the lens or of the central segment, different from $p_\pm$. Arguing
as in Step~2 in a small ball centered at $z$, in which the support of $\Sigma$ is an arc
leaving the ball in two opposite directions, we see that the network $\Gamma_j$ in this
ball is connected, since a single exit has a nonzero direction, and that it contains no
cycle. Hence it is a tree with two vertices of order one and no $3$--points, that is,
an arc, which contradicts the fact that $z$ is a multi--point of $S_\infty$. Hence the
arcs of the lens and the central segment contain no multi--point of $S_\infty$ other than
$p_\pm$, and in a neighborhood of each of them, outside $B_{\varrho/2}(p_+)$ and
$B_{\varrho/2}(p_-)$, the network $\Gamma_j$ consists, for $j$ large, of a single curve
without $3$--points, which converges to it. Consequently, the curve of $\Gamma_j$ issuing
from $J_+$ with the direction $\omega_+$ follows the upper arc of the lens up to the
$3$--point $J_-$, the curve issuing from $J'_+$ with the direction $\omega_-$ follows the
lower arc up to $J'_-$, and the curve issuing from $A_+$ with the direction $-e_1$
follows the central segment up to $A_-$. We call these three curves the upper, the
lower and the central curve, and the four curves joining $A_\pm$ to $J_\pm$ and to $J'_\pm$
the core curves. There are finitely many assignments of these seven curves to the
edges of the fixed graph $G$. Passing to a subsequence, we fix their labels. The subgraph $G_*$ of $G$ formed by the corresponding seven edges and by their six
vertices is connected, hence it has $7-6+1=2$ independent cycles. Therefore
$\beta_1\geqslant2$ and $V_3\geqslant6$.

\emph{Step 4: the two cells.} Let $C_+$ be the cycle of $G$ formed by the edges corresponding to the upper curve,
to the central curve and to the core curves joining $A_\pm$ to $J_\pm$, and let $C_-$ be the one
formed by the edges corresponding to the lower curve, to the central curve and to the core curves joining $A_\pm$ to
$J'_\pm$. They are simple cycles of four edges, whose only common edge is the one
corresponding to the central curve. We denote by $C_+^j$ the image of $C_+$ in $\Gamma_j$, and by $Q_+$ the region
bounded by the upper arc of the lens and by the central segment. Since the core curves
converge to the points $p_\pm$, the closed curves $C_+^j$ converge uniformly, up to
reparametrization, to the boundary of $Q_+$, hence their winding number around a point
$y$ is zero, for $j$ large, if $y$ has distance from $\overline Q_+$ bounded below.

We show that the third curves of $C_+^j$ start in its exterior. At $J_+$, the third curve
is the curve of $H_j$ ending at the upper exit with direction $e_1$, which is close to
$p_++\varrho e_1$, whose distance from $\overline Q_+$ is $\varrho$. The arc of this curve
from $J_+$ to the exit is connected, it meets $C_+^j$ only at $J_+$, and its end--point
has winding number zero, hence it lies in the exterior of $C_+^j$, except for $J_+$. At
$A_+$, the third curve is the core curve joining $A_+$ to $J'_+$, and the path formed by
this curve and by the curve of $H_j$ from $J'_+$ to the exit with direction $\omega_-$ meets
$C_+^j$ only at $A_+$, and it ends close to the point $p_++\varrho\omega_-$, whose distance
from $\overline Q_+$ is $\varrho\sqrt3/2$. Hence also this third curve starts in the
exterior of $C_+^j$, and the same holds at $J_-$ and at $A_-$. If a point of $\Gamma_j$
were in the interior of $C_+^j$, a path of $\Gamma_j$ joining it to $C_+^j$ would reach
$C_+^j$ for the first time at a $3$--point, along a third curve starting in the interior,
since two curves meet only at common end--points. Hence the interior of $C_+^j$ contains no
point of $\Gamma_j$, that is, $C_+^j$ bounds a cell of $\Gamma_j$. The same holds at
every time. Indeed, the flow is smooth and embedded with the fixed graph $G$ on $[0,T)$,
hence the image of $C_+$ in $\Gamma(t)$ is a Jordan curve which moves continuously with
$t$, and at each of its four $3$--points the third curve starts on a side of this curve
which cannot change, since the three unit tangents there are distinct at every time.
Hence the third curves of $C_+$ start in its exterior for every $t\in[0,T)$, as they do
in $\Gamma_j$, and the first--contact argument written above for $\Gamma_j$ applies to
$\Gamma(t)$: the cycle $C_+$ bounds a cell $\mathcal C_+(t)$ of $\Gamma(t)$ for every
$t\in[0,T)$, and in the same way $C_-$ bounds
a cell $\mathcal C_-(t)$. These cells are distinct, and they lie on the two sides of the
central curve.

By Lemma~\ref{lem:cycle-area}, with $n_o=4$ and $n_i=0$, the areas of these cells are
affine functions of $t$ with derivative $-2\pi/3$. At the times $t_j$ they are at most
$T-t_j$ times the area of a fixed ball containing the curves $C_\pm^j$, hence they tend
to zero as $t\to T$, and both of them are equal to $\frac{2\pi}3(T-t)$. This
proves~(i), and~(ii) follows from Step~3 and from formula~\eqref{eq:euler}, which gives
$L=V_3-2\geqslant4$ if $\beta_1=2$.

\emph{Step 5: the case of equality.} If $\beta_1=2$ and $V_3=6$, then $L=4$ and $E=11$,
by formula~\eqref{eq:euler}. All the $3$--points belong to $G_*$, so that the four edges of
$G$ which do not belong to $G_*$ contain the four end--points and the four edge--ends at
$J_\pm$ and $J'_\pm$ which do not belong to $G_*$. No edge joins two end--points, since $G$
is connected, hence each of these four edges joins one of the $3$--points $J_\pm$ and
$J'_\pm$ to an end--point. This is the graph of the networks of Theorem~\ref{thm:main}, and
the cyclic order of the edges at the $3$--points is given by the directions found in
Step~2. At $J_+$ the boundary curve, the upper curve and the core curve have the limit
directions $e_1$, $\omega_+$ and $-(e_1+\omega_+)$, respectively, while at $A_+$ the core
curves and the central curve have the limit directions $e_1+\omega_\pm$ and $-e_1$. These are
the cyclic orders of Figure~\ref{fig:network-and-varifold-limit}(a), and the same holds
at the other $3$--points, by symmetry.
\end{proof}

\begin{oss}
Theorem~\ref{thm:minimal} holds also if the convergence in its hypothesis is assumed
only at a single time $s_*<0$. Indeed, the hypothesis is used only in Step~1 of the
proof, to identify the length measure of the limit network at the time $s_0$. By
\cite[Proposition~8.17]{MNPS}, after passing to a subsequence, the networks
$\lambda_j\big(\Gamma(T+s/\lambda_j^2)-x_0\big)$ converge, as Radon measures for every
$s<0$, to a degenerate regular self--similarly shrinking flow, and in the strong sense of
Step~1 for almost every $s<0$. The measure of the limit flow at the time $s_*$ is the
mass measure of $(D_{\sqrt{-s_*}})_\#R_\#\Sigma$, and by self--similarity the limit
flow at a time $s<0$ is the image of the one at the time $s_*$ under the dilation
$D_{\sqrt{s/s_*}}$, hence its measure is the mass measure of
$(D_{\sqrt{-s}})_\#R_\#\Sigma$. Thus Step~1 applies at a time $s_0$ of strong
convergence, and the rest of the proof is unchanged.
\end{oss}

\begin{oss}\label{rem:obstruction}
By part~(i) of Theorem~\ref{thm:minimal}, if the initial
network contains no pair of quadrilateral cells sharing exactly one curve and
having equal areas, a rotation of $\Sigma$ cannot generate a tangent flow at
an interior point at the first singular time. In the example of Theorem~\ref{thm:main} there
are only two bounded cells. We choose an arc in the interior of a curve bounding
only the first cell, and we displace it by $\epsilon\psi n$, where $n$ is the
outward unit normal and $\psi$ is smooth, nonnegative, compactly supported
in the arc and not identically zero. The first variation of the area of that
cell is $\int\psi\,ds>0$, and the second cell is unchanged. For all sufficiently
small nonzero $\epsilon$ the network is still embedded, the $3$--points and their
angles are preserved, and the two areas are different. These perturbations
converge to the original network in $C^m$ for every finite $m$.
\end{oss}

\appendix

\section{An interval arithmetic certificate for the lens}\label{app:certificate}

In this appendix we describe the program which proves the numerical statements used
in Lemma~\ref{lem:lens}. It uses only the standard library of Python, and its
successful execution is a proof of the finitely many inequalities concerning the
solutions of problem~\eqref{eq:curvature-ode} listed below. We remark that it does not
verify any statement concerning the evolution of the network.

\subsection{The enclosures}

An interval $[a,b]$ is represented by two decimal numbers, and every sum, product and
quotient is computed separately with rounding towards $-\infty$ for the lower end--point
and towards $+\infty$ for the upper end--point, with $60$ significant digits, while the
change of sign is exact. All the decimal constants in the program are exact rational
numbers, hence, by induction on the arithmetic expressions, the computed intervals
contain the exact values of the corresponding rational or real quantities.

The two irrational constants are enclosed without floating point computations. For
$n=2,3,6$ we let $m=\lfloor10^{70}\sqrt n\rfloor$, computed as the integer square root
of $n\,10^{140}$, so that $m\,10^{-70}\leqslant\sqrt n\leqslant(m+1)10^{-70}$. For $\pi$ we use
Machin's formula
\[
\pi=16\arctan(1/5)-4\arctan(1/239)\,,
\]
and we enclose each arctangent between two consecutive partial sums of its
alternating series, with $45$ terms for $1/5$ and $15$ terms for $1/239$. Hence the
initial slope and the final value of the variable in problem~\eqref{eq:curvature-ode}
are enclosed in intervals with rational end--points.

Given an initial rectangle $I_k\times I_v$ for the values of $(k,k')$ and a step
$h>0$, the program enlarges each interval by $5h$ on both sides and checks that on the
resulting rectangle, which we call the tube of the step,
\[
k>0\,,\qquad|v|<5\qquad\text{and}\qquad|1/k-k|<5\,.
\]
If a solution starting in the initial rectangle left the tube before the time $h$, the
strict bounds on the vector field $(v,1/k-k)$ in the tube would imply that at the
first exit time the coordinate which reaches the boundary of the tube has moved by
less than $5h$, which is a contradiction. The same argument, together with the
positive lower bound on $k$, shows that the solution exists on the whole step, and it
applies simultaneously to all the initial values in the rectangle and to all the
steps not larger than $h$.

For the Taylor coefficients we write $k(s)=\sum a_ns^n$ and $1/k(s)=\sum b_ns^n$ around
any point. The equation $k''=1/k-k$ gives the exact recurrences
\begin{equation}
a_0=k\,,\quad a_1=v\,,\quad b_0=1/k\,,\qquad b_n=-\frac1k\sum_{j=1}^na_jb_{n-j}\,,
\qquad a_{n+2}=\frac{b_n-a_n}{(n+1)(n+2)}\,.
\end{equation}
The program evaluates these recurrences both on the initial rectangle and on the
tube. The new value of $k$ is enclosed by the Taylor polynomial of degree four plus
the interval obtained by evaluating $a_5h^5$ on the tube, and the new value of $v=k'$
is enclosed by
\[
\sum_{n=0}^4(n+1)a_{n+1}h^n+6\,[a_6]_{\mathrm{tube}}\,h^5\,.
\]
By the Taylor formula with the Lagrange remainder, the exact values belong to these
intervals, since $a_5$ and $6a_6$ are the fifth derivatives of $k$ and of $v$ at an
intermediate point, divided by $5!$, and the intermediate point lies in the tube,
where the recurrences enclose them.

The program performs $1047$ steps of length $0.001$ and a last step, whose length is
an interval, up to $\pi/3$. It does three computations: one for each end--point of the
interval $[1.0323,1.0324]$ of initial values $k_0$ and one for the whole interval. The
first two prove that the final slopes $k'(\pi/3)$ have opposite signs, while the third
one proves the positive lower bound on $k$, the negativity of $k'$ on $[0,1]$ and the
inequality $k<1$ on $[1,\pi/3]$, which implies $k''>0$ there. These are exactly the
facts used in the proof of Lemma~\ref{lem:lens}.

\subsection{Execution and results}

The program below, saved as \texttt{geometry\_certificate\_\allowbreak v3.py}, requires Python~3.8 or
later, because it uses the function \texttt{math.isqrt}, and it is executed by the command
\begin{quote}\footnotesize\ttfamily
python3 geometry\_certificate\_v3.py -{}-output geometry\_certificate\_v3.json
\end{quote}
and it terminates successfully only if all the inclusions and all the final
inequalities hold. Its output gives the following bounds, where the numbers are
outward roundings of the computed intervals, which have $60$ significant digits, and
the last four bounds hold for every $k_0\in[1.0323,1.0324]$.
\begin{center}
\begin{tabular}{ll}
\toprule
Quantity & Certified bound\\
\midrule
$k'(\pi/3)$ for $k_0=1.0323$ & $[0.0000951355741015693,\ 0.0000951355741547240]$\\
$k'(\pi/3)$ for $k_0=1.0324$ & $[-0.0000542019208135390,\ -0.0000542019207603769]$\\
$\inf_{[0,\pi/3]}k$ & $>0.6064579314612779$\\
$\sup_{[0,1]}k'$ & $<-0.0439321334759905$\\
$\sup_{[1,\pi/3]}k$ & $<0.6179526931602926$\\
$l=2\sqrt{2/3}\,k_0$ & $(1.6857388409833831,\ 1.6859021402995688)$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The program}
\leavevmode\par
\begin{lstlisting}[language=Python]

#!/usr/bin/env python3
"""Directed-interval certificate for the half-lens shooting prerequisite.

Uses only the Python standard library. Every arithmetic operation on intervals
is rounded outwards with decimal. Pi is enclosed by the exact rational Machin
formula with alternating-series bounds; sqrt(2), sqrt(3) and sqrt(6) are
enclosed by integer square roots. The ODE is k'=v, v'=1/k-k.

Each step has a rigorous enclosing tube: both coordinates stay within the
initial interval plus/minus 5*h, because both vector-field components have
absolute value strictly below 5 throughout that box. The strict first-exit
argument proves existence and enclosure over the step. A fourth-order Taylor
formula uses interval derivatives on this tube for its fifth-order remainder.

Taylor jets are generated algebraically from k''=1/k-k. If
  k(s)=sum a_n s^n, 1/k(s)=sum b_n s^n,
then b_0=1/a_0,
  b_n=-sum_{j=1}^n a_j*b_{n-j}/a_0,
  a_{n+2}=(b_n-a_n)/((n+1)*(n+2)).
At any base point these are derivatives divided by factorials. Evaluating
the same recurrence on a tube bounds the fifth and sixth derivatives used
for k and v respectively. No floating-point ODE solver is used.
"""

from __future__ import annotations

import argparse
import json
from dataclasses import dataclass
from decimal import Decimal, localcontext, ROUND_FLOOR, ROUND_CEILING
from fractions import Fraction
from math import isqrt
from pathlib import Path

PRECISION = 60
D = Decimal


def down(op):
    with localcontext() as ctx:
        ctx.prec = PRECISION
        ctx.rounding = ROUND_FLOOR
        return +op()


def up(op):
    with localcontext() as ctx:
        ctx.prec = PRECISION
        ctx.rounding = ROUND_CEILING
        return +op()


@dataclass(frozen=True)
class I:
    lo: Decimal
    hi: Decimal

    def __post_init__(self):
        assert self.lo <= self.hi

    @staticmethod
    def point(x):
        z = D(str(x))
        return I(z, z)

    def __add__(self, other):
        b = other if isinstance(other, I) else I.point(other)
        return I(down(lambda: self.lo+b.lo), up(lambda: self.hi+b.hi))

    __radd__ = __add__

    def __neg__(self):
        # Decimal unary '-' may round in the ambient context; copy_negate is exact.
        return I(self.hi.copy_negate(), self.lo.copy_negate())

    def __sub__(self, other):
        b = other if isinstance(other, I) else I.point(other)
        return self + (-b)

    def __rsub__(self, other):
        return I.point(other) - self

    def __mul__(self, other):
        b = other if isinstance(other, I) else I.point(other)
        pairs = [(x,y) for x in (self.lo,self.hi) for y in (b.lo,b.hi)]
        return I(min(down(lambda x=x,y=y: x*y) for x,y in pairs),
                 max(up(lambda x=x,y=y: x*y) for x,y in pairs))

    __rmul__ = __mul__

    def reciprocal(self):
        assert self.lo > 0 or self.hi < 0, "interval division by zero"
        return I(down(lambda: D(1)/self.hi),
                 up(lambda: D(1)/self.lo))

    def __truediv__(self, other):
        b = other if isinstance(other, I) else I.point(other)
        return self*b.reciprocal()

    def __rtruediv__(self, other):
        return I.point(other)*self.reciprocal()

    def absmax(self):
        return max(self.lo.copy_abs(),self.hi.copy_abs())

    def width(self):
        return up(lambda: self.hi-self.lo)

    def strings(self):
        return [str(self.lo),str(self.hi)]


def rational_interval(lo: Fraction, hi: Fraction) -> I:
    return I(down(lambda: D(lo.numerator)/D(lo.denominator)),
             up(lambda: D(hi.numerator)/D(hi.denominator)))


def atan_fraction_bounds(denominator: int, terms: int):
    z = Fraction(1, denominator)
    total = sum(((-1)**j*z**(2*j+1)/Fraction(2*j+1)
                 for j in range(terms)), Fraction(0))
    next_partial = total+(-1)**terms*z**(2*terms+1)/Fraction(2*terms+1)
    return min(total,next_partial), max(total,next_partial)


def pi_interval():
    alo, ahi = atan_fraction_bounds(5,45)
    blo, bhi = atan_fraction_bounds(239,15)
    return rational_interval(16*alo-4*bhi, 16*ahi-4*blo)


def sqrt_integer_interval(n: int):
    digits = 70
    scale = 10**digits
    m = isqrt(n*scale*scale)
    # Decimal construction from a string is exact, independently of context.
    return I(D(f"{m}e-{digits}"), D(f"{m+1}e-{digits}"))


def jets(k: I, v: I, degree: int = 6):
    aa = [k,v]
    bb = [1/k]
    for n in range(degree-1):
        if n:
            bb.append(-sum((aa[j]*bb[n-j] for j in range(1,n+1)),
                           I.point(0))/k)
        aa.append((bb[n]-aa[n])/((n+1)*(n+2)))
    assert len(aa) == degree+1
    return aa


def step(k: I, v: I, h: I):
    assert h.lo > 0
    padding = up(lambda: D(5)*h.hi)
    tube_k = I(down(lambda: k.lo-padding), up(lambda: k.hi+padding))
    tube_v = I(down(lambda: v.lo-padding), up(lambda: v.hi+padding))
    assert tube_k.lo > 0
    vector_k = tube_v
    vector_v = 1/tube_k-tube_k
    assert vector_k.absmax() < 5 and vector_v.absmax() < 5

    aa = jets(k,v)
    bounds = jets(tube_k,tube_v)
    powers = [I.point(1)]
    for _ in range(5):
        powers.append(powers[-1]*h)
    new_k = sum((aa[n]*powers[n] for n in range(5)), I.point(0))
    new_k = new_k+bounds[5]*powers[5]
    new_v = sum(((n+1)*aa[n+1]*powers[n] for n in range(5)), I.point(0))
    new_v = new_v+6*bounds[6]*powers[5]
    return new_k,new_v,tube_k,tube_v


def integrate(k0: I, target: I, root_three: I):
    k, v = k0, -k0/root_three
    h = I.point("0.001")
    lower_k = k.lo
    upper_k = k.hi
    widest_k = widest_v = D(0)
    min_tube_lower = k.lo
    max_vector_bound = D(0)
    max_v_tube_until_one = D("-Infinity")
    max_k_tube_after_one = D("-Infinity")
    steps = 0
    for index in range(1047):
        k,v,tk,tv = step(k,v,h)
        lower_k=min(lower_k,k.lo)
        upper_k=max(upper_k,k.hi)
        min_tube_lower=min(min_tube_lower,tk.lo)
        max_vector_bound=max(max_vector_bound,tv.absmax(),(1/tk-tk).absmax())
        widest_k=max(widest_k,k.width())
        widest_v=max(widest_v,v.width())
        if index < 1000:
            max_v_tube_until_one=max(max_v_tube_until_one,tv.hi)
        else:
            max_k_tube_after_one=max(max_k_tube_after_one,tk.hi)
        steps+=1
    last = target-I.point("1.047")
    assert D(0) < last.lo <= last.hi < h.lo
    k,v,tk,tv=step(k,v,last)
    min_tube_lower=min(min_tube_lower,tk.lo)
    max_vector_bound=max(max_vector_bound,tv.absmax(),(1/tk-tk).absmax())
    widest_k=max(widest_k,k.width())
    widest_v=max(widest_v,v.width())
    max_k_tube_after_one=max(max_k_tube_after_one,tk.hi)
    steps+=1
    return {
        "initial_k0":k0.strings(),
        "steps":steps,
        "last_step":last.strings(),
        "k_at_pi_over_3":k.strings(),
        "kprime_at_pi_over_3":v.strings(),
        "certified_k_lower_on_entire_interval":str(min_tube_lower),
        "max_tube_vector_field_abs_bound":str(max_vector_bound),
        "maximum_endpoint_interval_width_k":str(widest_k),
        "maximum_endpoint_interval_width_kprime":str(widest_v),
        "max_kprime_tube_upper_on_0_to_1":str(max_v_tube_until_one),
        "max_k_tube_upper_on_1_to_pi_over_3":str(max_k_tube_after_one),
    }


def main():
    parser=argparse.ArgumentParser()
    parser.add_argument("--output",type=Path,
                        default=Path(__file__).with_suffix(".json"))
    args=parser.parse_args()

    pi=pi_interval()
    target=pi/3
    root_three=sqrt_integer_interval(3)
    left=integrate(I.point("1.0323"),target,root_three)
    right=integrate(I.point("1.0324"),target,root_three)
    bracket=integrate(I(D("1.0323"),D("1.0324")),target,root_three)

    assert D(left["kprime_at_pi_over_3"][0]) > 0
    assert D(right["kprime_at_pi_over_3"][1]) < 0
    assert D(bracket["certified_k_lower_on_entire_interval"]) > D("0.6")
    assert D(bracket["max_kprime_tube_upper_on_0_to_1"]) < 0
    assert D(bracket["max_k_tube_upper_on_1_to_pi_over_3"]) < 1

    # l=2 sqrt(2/3) k0 = 2 sqrt(6) k0/3.
    ell=2*sqrt_integer_interval(6)*I(D("1.0323"),D("1.0324"))/3
    assert ell.lo > sqrt_integer_interval(2).hi
    assert ell.hi < D("1.7")

    result={
        "status":"PASS: all assertions verified by directed interval arithmetic",
        "arithmetic":"Python Decimal with per-operation ROUND_FLOOR/ROUND_CEILING",
        "precision_decimal_digits":PRECISION,
        "method":"validated Picard tubes plus order-4 Taylor steps with interval order-5 remainder",
        "pi_interval_from_exact_Machin_series":pi.strings(),
        "sqrt3_interval_from_integer_isqrt":root_three.strings(),
        "target_pi_over_3":target.strings(),
        "left_endpoint_shoot":left,
        "right_endpoint_shoot":right,
        "whole_initial_parameter_bracket_shoot":bracket,
        "ell_interval_for_every_root_in_bracket":ell.strings(),
        "mathematical_conclusion":[
            "By continuity in k0, there exists k0_star in (1.0323,1.0324) with k'(pi/3)=0.",
            "For every k0 in this bracket, k(s)>3/5 on the entire interval 0<=s<=pi/3.",
            "For every k0 in the bracket, k'<0 up to s=1 and k<1 from s=1 to pi/3. "
                "Thus any root k'(pi/3)=0 in the bracket is its first critical point "
                "and is a strict minimum.",
            "For every such k0, sqrt(2)<ell=2sqrt(2/3)k0<17/10.",
            "This certificate proves existence of a shooting root, "
                "not uniqueness or full network existence."
        ],
    }
    args.output.write_text(json.dumps(result,indent=2)+"\n")
    print(json.dumps({"status":result["status"],
                      "left_residual":left["kprime_at_pi_over_3"],
                      "right_residual":right["kprime_at_pi_over_3"],
                      "whole_bracket_k_lower":bracket["certified_k_lower_on_entire_interval"],
                      "kprime_upper_before_1":bracket["max_kprime_tube_upper_on_0_to_1"],
                      "k_upper_after_1":bracket["max_k_tube_upper_on_1_to_pi_over_3"],
                      "ell":ell.strings(),"output":str(args.output)},indent=2))


if __name__=="__main__":
    main()

\end{lstlisting}

\raggedbottom
\section*{Acknowledgments}
The authors are members of INdAM--GNAMPA.
This work was supported in part by a grant of access to OpenAI models
through the ChatGPT for Academic Researchers program.

\end{document}